\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,booktabs,xcolor,fancyhdr}
\usepackage[margin=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\definecolor{ink}{HTML}{15374D}
\definecolor{teal}{HTML}{116863}
\newcommand{\authorid}{b604812530b3535b23d6dbb0f5abe32d1ed1a9de35fb4f7d04d62cff08ea19c8}
\newcommand{\authorname}{Antoine-Auguste Le Blanc}
\title{Arakelov geometry and global shtukas over Spec Z}
\author{\authorname}
\date{December 21, 2026}
\newcommand{\paperkeywords}{formal multiplicative group, local shtukas, Wach modules,
Arakelov slopes, eñe product, big Witt ring, adelic tensors, cyclotomic integers}
\usepackage[unicode,hyperfootnotes=false,bookmarksdepth=2,linktoc=all,colorlinks=true,
 linkcolor=teal,citecolor=teal,urlcolor=teal,
 pdftitle={SHTUKA I — Arakelov geometry and global shtukas over Spec Z},
 pdfauthor={\authorname},
 pdfkeywords={SHTUKA I, \paperkeywords, MSC 2020, 14G40, 14G20, 11S23, 13F35, Author Id \authorid},
 pdfsubject={Second edition. Arakelov geometry, the big Witt ring and tensor heights}]{hyperref}
\ifdefined
\fi
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{addedthm}{Theorem}

\newtheorem{addedprop}{Proposition}

\newtheorem{addedcor}{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\W}{\mathbb W}
\newcommand{\cP}{\mathcal P}
\newcommand{\cH}{\mathsf H}
\newcommand{\cL}{\mathsf L}
\newcommand{\ind}{\mathbf 1}
\newcommand{\g}[1]{\operatorname{gh}_{#1}}
\newcommand{\OO}{\mathcal O}
\newcommand{\Sp}{\operatorname{Spec}}
\newcommand{\ph}{\varphi}
\newcommand{\Ai}{A_{\mathrm{inf}}}

\newcommand{\cont}{\operatorname{cont}}

\newcommand{\rk}{\operatorname{rank}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\NN}{\mathbb N}

\newcommand{\smallhead}[1]{\par\medskip\noindent\textbf{\color{ink}#1.}\enspace}

\allowdisplaybreaks[2]
\newcommand{\cD}{\mathcal D}
\newcommand{\cG}{\mathcal G}
\newcommand{\cT}{\mathcal T}
\newcommand{\cJ}{\mathcal J}
\newcommand{\cE}{\mathcal E}
\newcommand{\cM}{\mathcal M}

\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\newcommand{\cF}{\mathcal F}
\newcommand{\cU}{\mathcal U}
\newcommand{\cO}{\mathcal O}

\newcommand{\degh}{\widehat{\deg}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\qint}[1]{[#1]_q}
\newcommand{\triv}{\mathbf 1}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\Spf}{\operatorname{Spf}}
\newcommand{\vol}{\operatorname{covol}}
\newcommand{\Frac}{\operatorname{Frac}}
\newcommand{\diag}{\operatorname{diag}}

\newcommand{\gr}{\operatorname{gr}}
\newcommand{\sat}{\mathrm{sat}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\HB}{H_{\rm bin}}

\newcommand{\Fil}{\operatorname{Fil}}
\newtheorem{example}[theorem]{Example}

\newcommand{\secmark}[2]{\section{#1}\markboth{\thesection\quad #2}{}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\tte}[1]{\langle #1\rangle}
\DeclareMathOperator{\conv}{conv}
\newtheorem{addedlemma}{Lemma}

\begin{document}
\thispagestyle{plain}
\pdfbookmark[1]{SHTUKA I — Title and summary}{title}
\vspace*{4mm}
\begin{center}
 {\small\color{teal}\href{https://hexagonmath.org/2612.03516v1}{\textbf{SHTUKA~I}}%
  \enspace\textperiodcentered\enspace\textsc{A model on the formal multiplicative group}\par}
 \vspace{18pt}
 {\LARGE\bfseries\color{ink}Arakelov geometry and global shtukas\\[4pt]
 over $\operatorname{Spec}\mathbb Z$\par}
 \vspace{14pt}
 {\large\textsc{\authorname}\par}
 \vspace{4pt}
 {\small Second edition\enspace\textperiodcentered\enspace December 21, 2026\par}
 \vspace{14pt}
 {\itshape In memory of Yuri I. Manin\par}
\end{center}
\makeatletter
\begingroup
\renewcommand{\thefootnote}{}
\renewcommand{\@makefntext}[1]{\noindent#1}
\footnotetext{\par
  \textit{Author's email.}\enspace
  \href{mailto:leblanc.antoine.auguste@gmail.com}{\texttt{leblanc.antoine.auguste@gmail.com}}\par
  \textit{Cryptographic Author ID}\quad\texttt{\authorid}\par
  \textit{Author's note.} This paper was prepared with ChatGPT under the guidance of the author.}
\endgroup
\makeatother
\vspace{5mm}
\begin{abstract}
\normalsize\linespread{1.08}\selectfont
\noindent
We study global shtukas on the formal multiplicative group over
$\Z$. The eñe product on the big Witt ring describes how pairs of
cycles decompose under simultaneous iteration. Its structure
constants occur as intersection multiplicities on the formal
disc. We recover integral objects of finite support from local
Wach modules with a common lattice and compute the index lost
under specialization from a finite jet.

\smallskip\noindent
For two families of modifications we determine the Arakelov
slopes of mixed tensor products, including repeated primes.
Their slope polynomials multiply by the eñe product. For general
placed tensors we construct a spectral evaluation on the Euclidean
plane and prove a height bound for integral congruences. A common
quotient lattice combines approximations at different primes
and retains the angle to their span. Its height inequality
bounds the total finite degree of a labelled tensor by the
logarithmic norm of the tensor without the labels.

\smallskip\noindent
On a cyclotomic cover, the two projections of the intersection
at $p^j$ have normalized degrees $\log p$ and $p^{-j}\log p$.
We compute the conormal and its deformation class and recover
Fontaine's rings by completion. Completing the normal directions
separately gives a fully faithful realization with independent
local Frobenius maps. We characterize its essential image.

\end{abstract}

\clearpage
\begingroup
\small
\makeatletter
\renewcommand*\l@section[2]{%
 \ifnum\c@tocdepth>\z@
 \addpenalty{-\@highpenalty}\vskip 2.45pt plus .2pt
 \begingroup\parindent\z@\rightskip\@pnumwidth\parfillskip-\@pnumwidth
 \leavevmode\bfseries\setlength\@tempdima{2.25em}%
 \advance\leftskip\@tempdima\hskip-\leftskip
 #1\nobreak\hfil\nobreak\hb@xt@\@pnumwidth{\hss #2}\par
 \endgroup\fi}
\makeatother
\tableofcontents
\endgroup
\par\vfill
\begingroup
\footnotesize
\pdfbookmark[1]{The SHTUKA series}{shtuka-series}
\noindent\begin{minipage}{\linewidth}
{\color{teal}\hrule height .35pt}
\vspace{5pt}
{\sffamily\bfseries\color{teal}The five papers\hfill\mdseries First public editions on Hexagon\par}
\vspace{3pt}
\renewcommand{\arraystretch}{1.15}
\begin{tabular*}{\linewidth}{@{}l@{\hspace{1.25em}}l@{\extracolsep{\fill}}r@{}}
\textcolor{ink}{\bfseries SHTUKA~I} & \textcolor{ink}{\bfseries Arakelov geometry and global shtukas over $\operatorname{Spec}\mathbb Z$} & \href{https://hexagonmath.org/2612.03516v1}{Hexagon~2612.03516v1}\\
\textcolor{ink}{SHTUKA~II} & Arithmetic differentials and global shtukas over $\operatorname{Spec}\mathbb Z$ & \href{https://hexagonmath.org/2612.03639v1}{Hexagon~2612.03639v1}\\
\textcolor{ink}{SHTUKA~III} & Arithmetic differentials and Weil positivity & \href{https://hexagonmath.org/2612.03712v1}{Hexagon~2612.03712v1}\\
\textcolor{ink}{SHTUKA~IV} & Absolute arithmetic geometry and the Frobenius flow & \href{https://hexagonmath.org/2612.03822v1}{Hexagon~2612.03822v1}\\
\textcolor{ink}{SHTUKA~V} & Cyclotomic divisors and a global trace formula & \href{https://hexagonmath.org/2612.04656v1}{Hexagon~2612.04656v1}
\end{tabular*}
\end{minipage}\par
\endgroup
\clearpage
\secmark{Introduction}{Introduction}\label{sec:intro}

Two calculations led us to the geometry of this paper. The first
concerns the eñe product of two polynomials. The second asks how
much simultaneous divisibility can be forced by an integral tensor
of given Euclidean norm. They meet in the study of a lattice
with a distinguished vector and a filtration.

\smallhead{From cycles to the big Witt ring}
Let $A$ be a commutative ring and put $\langle x\rangle=1-xz$.
In the determinant convention for $\W(A)=1+zA[[z]]$, multiplication
of series adds lists of factors. The eñe product \cite{PM,BPR}
multiplies the entries of two lists in all possible pairs,
\[
 \left(\prod_i\langle x_i\rangle\right)\star
 \left(\prod_j\langle y_j\rangle\right)
       =\prod_{i,j}\langle x_i y_j\rangle .
\]
For matrices the right side is the determinant polynomial of a
tensor product. The logarithmic coordinates
$\chi_m(F)=[z^m](-zF'/F)$, called ghosts, are traces of powers.
They convert $\star$ into pointwise multiplication. Witt's
integral formula \cite{Witt} extends this description to all
coefficient rings, even when the ghosts lose information.

Take the simultaneous shift on a cycle of length $4$ and one of
length $8$. The $32$ pairs form four orbits of length $8$. Thus
\[
           (1-z^4)\star(1-z^8)=(1-z^8)^4 .
\]
The same $4$ occurs as the intersection length of $q^4=1$ and
$\Phi_8(q)=0$ at the prime $2$. Indeed $\Phi_8(q)=q^4+1$
restricts to $2$ on the first divisor, whose fibre modulo $2$
has length four at the identity. Section~\ref{sec:base} proves
the general formula. Rotations of the variable $z$ then separate
the towers of indices $u,up,up^2,\ldots$ in the big Witt ring.
These operations allow one to read a local modification in a
global list of cycles.

One can see the orbit count in a single trace computation.
The ghost of $1-z^a$ at $m$ is $a$ if $a\mid m$ and zero
otherwise. Thus for two cycles of lengths $a,b$ the product
trace first becomes nonzero at $l=\operatorname{lcm}(a,b)$,
where it is $ab$. Each orbit contributes $l$ to this trace.
The number of orbits is $ab/l=\gcd(a,b)$. This calculation
takes place over $\Z$. Over $\F_p$, for example, the ghosts
of $1-z^p$ all vanish, although the series differs from $1$.
This is one reason to retain the integral product throughout.

\smallhead{From tensor estimates to degrees}
The geometry of the asymptotic spectrum of tensors
\cite{Geom,ATG} assigns costs to placing and moving the legs of a
tensor. The adelic comparison of \cite{ACH} and its arithmetic use
in \cite{OAI} lead to a question about a prescribed metric.
Suppose that an integral tensor admits, at several primes,
approximations of smaller spectral value. How much does their
combined divisibility cost at the real place? The graph construction
of \cite{LB,FS} gives integral maps on which this question can be
asked. We shall keep both the lattice and the metric.

\smallhead{Where the shtuka enters}
The arithmetic datum at a prime will be a linear comparison
from the pullback of a module by $q\mapsto q^p$ to the module
itself. Its determinant records how much has been modified.
Its kernel on the divisor of modification records in which
directions. The comparisons at distinct primes satisfy a common
composition law. This makes it possible to measure the cost of
a single rational direction at all primes and at the real place.
The two examples that follow illustrate the roles of the metric
and of the comparison maps separately.

\clearpage
\subsection*{The eñe product of decomposition lists}
\pdfbookmark[2]{The eñe product of decomposition lists}{decomplists}
On a fixed placement of width $w>0$, write $\cH(Y)$ for the
spectral value. For a rational decomposition $T=\sum_i Y_i$
and a price $\lambda>0$, form
\[
 a_i=\cH(Y_i)+\lambda\log\norm{Y_i}_p,\qquad
 K_p=\prod_i(1-e^{a_i/w}z).
\]
Its cost is $w\log\chi_1(K_p)$. Concatenating lists multiplies
their series, while tensoring lists takes their eñe product and
adds their costs. Passing to powers and minimizing gives a local
cost $P_{p,\lambda}(T)$. The gain per unit price has a limiting
value $b_p(T)$ as $\lambda$ decreases to zero.

To understand the gain, first consider a nonzero integral matrix
$T$ of rank $r$ at two sites of distance one. Rational row and
column operations give $\cH(T)=\log r$. Let $D_r(T)$ be the
positive gcd of the minors of order $r$. If $p^{a_i}$ are its
nonzero Smith factors at $p$ up to units, the local list is
$\prod_{i=1}^r(1-p^{-\lambda a_i}z)$. Taking the negative
derivative of the logarithm of its first ghost at zero gives
\[
 b_p(T)=\frac{\log p}{r}\sum_i a_i,\qquad
 \sum_p b_p(T)=\frac1r\log D_r(T).
\]
Section~\ref{sec:matrixcost} proves that the Smith list minimizes
the cost, even when arbitrary rational decompositions are allowed.

\smallhead{A two-prime calculation}
For $T=\diag(2,6)$, the exponents at $2$ are $(1,1)$, those at
$3$ are $(0,1)$, and at every other prime both are zero. The
first ghosts at the two relevant primes are
\[
  2\cdot 2^{-\lambda}\quad\text{and}\quad 1+3^{-\lambda}.
\]
Thus $b_2(T)=\log2$ and $b_3(T)=\tfrac12\log3$. Their sum is
$\tfrac12\log12$, as one can check directly from the determinant.

Now tensor $T$ with the two by two identity matrix. This places
one extra binary index at both sites. The local polynomial at each
prime is replaced by its eñe product with $(1-z)^2$, hence by
its ordinary square. The first ghost doubles. Both the spectral
value and the local cost increase by $\log2$, so every $b_p$
is unchanged. Meanwhile the Euclidean norm has increased by
a factor of $\sqrt2$. Charging for this factor at each repetition
would give a progressively weaker estimate.

For a tensor with more legs one usually has no simultaneous
diagonal form. Instead we use a sequence of quotient lattices
and evaluate the height of a primitive line in each quotient.

\smallhead{The arithmetic assertion}
Suppose $T=T_0D$, where $T_0$ is nonzero and integral and $D$
consists of independent binary diagonals. A diagonal shares one
bit among a prescribed set of sites. Theorem~\ref{th:labelleddegree}
gives
\[
                    \sum_p b_p(T)\le\log\norm{T_0}.
\]
The right side is independent of the number of shared bits.
The eñe product organizes the local lists. The saving on the
right comes from integral comparisons on a plane and an average
over parity checks. Theorem~\ref{th:jointangle} measures, in
addition, the angle of the real vector to the span of the local
approximations. It explains why one should combine the
approximations before projecting away the span.

\clearpage
\subsection*{The integral fibre}
\pdfbookmark[2]{The integral fibre}{integralfibre}
What can one learn about a modification at a prime by looking
at a single integral fibre? Consider the power maps on the
formal multiplicative group
\[
       \cD=\Spf\Z[[q-1]],\qquad \psi_s(q)=q^s\quad(s\ge1).
\]
The identity $q^p-1=(q-1)P_p(q)$ gives two divisors. The first
is the section $q=1$. The second, defined by $P_p(q)=1+q+\cdots
+q^{p-1}$, meets it in $\Sp\F_p$ since $P_p(1)=p$. This is
the simplest occurrence of the degree $\log p$ in the paper.

A global shtuka in our sense has a finite free module $M$ and
compatible comparisons $\psi_s^*M\to M$. The comparison at $p$
is invertible off the second divisor, called a leg. Its determinant
measures the multiplicity of the modification. Its kernel at
the leg records which directions of the fibre $E=M/(q-1)M$
are modified, since the $p$-th power map sends a primitive $p$-th root to $1$.
Definition~\ref{def:global} specifies the comparisons. In the
category $\cG$ all but finitely many prime operators act as the
identity on $E$. The base carries every power map.

\smallhead{Two modifications at $2$}
In local bases the following two matrices have determinant
$1+q$ and specialize to $\diag(1,2)$ at $q=1$.
\[
 \begin{pmatrix}1&0\\0&1+q\end{pmatrix},
 \qquad
 \begin{pmatrix}1&(q-1)^2\\0&1+q\end{pmatrix}.
\]
At $q=-1$ their kernels are spanned respectively by $e_2$
and $e_2-4e_0$. The corresponding global objects are the split
extension and the extension $\cE_2$ of Example~\ref{ex:leg-two}.
Give $e_0,e_2$ orthogonal lengths $1,1/2$. A line with finite
multiplicity one at $2$ and length $1/2$ has degree
$\log2-\log(1/2)=2\log2$. In the split object this line is
a subobject. In the other it occurs only as a quotient.
Its only proper nonzero saturated invariant submodule
is the degree-zero line generated by $e_0$.

For these objects the total degree is the sum of the finite contribution $\log2$ and the
negative logarithm of the covolume $1/2$, hence $2\log2$.
The slope is degree divided by rank. Stability asks whether
every proper invariant subobject of positive rank has slope
strictly below the mean $\log2$. A stable object contributes
its mean once per dimension to the slope list.

\begin{center}
\small
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}lll@{}}
\toprule
 & $\triv\oplus\cL(2)$ & $\cE_2$\\
\midrule
Witt character $\mathcal W$ & $(1-z)(1-2z)$ & $(1-z)(1-2z)$\\
Arakelov slopes & $2\log2,\ 0$ & $\log2,\ \log2$\\
Slope polynomial $K_1$ & $(1-z)(1-z/4)$ & $(1-z/2)^2$\\
Stability & unstable & stable\\
\bottomrule
\end{tabular}
\end{center}
The character $\mathcal W$ uses the eigenvalues on the common
fibre. The polynomial $K_1$ uses the numbers $e^{-\mu_j}$ formed
from the slopes. The table follows from
Proposition~\ref{prop:extcomplex} and
Theorems~\ref{th:pointed} and~\ref{th:star}. It illustrates
why we retain the maps of lattices when passing to degrees.

\smallhead{The local comparison}
A map between lattices and a local realization in $p$-adic Hodge
theory contain different data. For instance the fibre operators
alone in this example give no way to recover the two kernels.
Theorem~\ref{th:glue} describes the extra data needed for integral
descent. For the converse direction in Theorem~\ref{th:iso},
from rational filtered data to local objects, we use the
crystalline realization theorem of Colmez--Fontaine \cite{CF}
and the lattice comparison of Berger \cite{Ber,BerErr}.
Section~\ref{sec:local} explains what happens to the maps when
part of the descent data is forgotten.

\clearpage
\subsection*{The five papers}
\pdfbookmark[2]{The five papers}{fivepapers}
The constructions of this paper provide a cyclotomic model for
several features of the absolute arithmetic geometry envisaged
by Scholze \cite{SchP,SchQ,SchS}. The arithmetic diagonal, its
normal directions, simultaneous Frobenius comparisons and
arithmetic intersection degrees admit explicit realizations in
this model. Subsequent papers in the series develop its
differential, dynamical and cohomological aspects. The intrinsic
characterization of the underlying arithmetic base remains a
separate question.

One calculation links the five papers. For $n>1$ let
$\Phi_n$ be the cyclotomic polynomial. The primitive factor of
$(q^n-1)/(q-1)$ meets the identity in degree
\[
  \log\Phi_n(1)=\Lambda(n)=
  \begin{cases}
     \log p & n=p^j,\ j\ge1,\\
     0 & n\text{ has at least two distinct prime divisors}.
  \end{cases}
\]
Indeed $\prod_{1<d\mid n}\Phi_d(1)=n$, and taking logarithms
and applying Möbius inversion gives the formula.

\smallhead{I. The integral fibre and tensor heights}
Here we recover the same number on the formal disc and on
the cyclotomic cover. On the disc every prime power contributes one branch, and
the other primitive factors are units. A framed modification also remembers
the integral maps from which a sequence of such degrees is
computed. This additional information enters the slope filtration.
The eñe calculus and the arithmetic comparison of placed tensors
are developed here for use throughout the series.

\smallhead{II. Infinitesimal variation}
Which directions survive descent when the modification varies?
In \cite{AD} we compare the Galois relation on the cyclotomic
cover with the relation in the multiplicative big Witt stack.
The relative cotangent complex of the graph of the Witt centre has a torsion
summand for each prime power. Section~44 of that paper identifies the truncated
intersection ideals of Theorem~\ref{th:trunc} with conductors of
projected Witt orders.

\smallhead{III. The Weil form}
In \cite{WeilPos} we work on the torus before completion.
The same primitive factor yields a finite cycle whose primitive
Laplacian has determinant $\exp(2\Lambda(n))$. The paper studies
Weil positivity by combining a heat kernel on these cycles with
upper and lower bounds on a common family of arithmetic tensors.

\smallhead{IV. The Frobenius flow}
The value $\Lambda(p^j)$ alone forgets $j$. In \cite{Flow}
we keep the translates together and study the flow given by
rescaling norms. We compare its orbits with Deninger's character
construction and analyze the deformation of Frobenius in families.
The primitive period at $p$ is $\log p$.

\smallhead{V. The global trace}
At the $j$-th return, the two projections of the intersection
have degrees $\log p$ and $p^{-j}\log p$. The logarithm of
their ratio is $j\log p$. In the global trace formula of
\cite{Trace} the contribution of these two directions to a test
function $f\in C_c^\infty(\R)$ is
\[
       (\log p)\big(f(j\log p)+p^{-j}f(-j\log p)\big).
\]
For the unit coefficient the resulting alternating trace,
including the real place, gives the Weil explicit formula.
Thus the direction of an intersection affects its trace weight.

\clearpage
\subsection*{The model and the main results}
\pdfbookmark[2]{The model and the main results}{modelresults}
\smallhead{Three spaces}
In ordinary algebraic geometry the product of $\Sp\Z$ with
itself over $\Sp\Z$ is just $\Sp\Z$, and $L_{\Z/\Z}=0$.
To exhibit a transverse direction, Section~\ref{sec:base}
begins with the diagonal of $\mathbb G_m^2$ over $\Z$.
The ratio $q=y/x$ gives the formal disc after division by
simultaneous translation. Here we can put the different primes
on the same fibre and compare their lattices.

To follow a section and its translates under rational powers,
Section~\ref{sec:cover} passes to $\Sp\Z[\Q]$. The distinguished
cyclotomic quotient there has a nonzero conormal, computed
in Theorem~\ref{th:conormal}. Its cotangent complex is relative
to $\Z$. Finally Section~\ref{sec:adelic} completes the normal
directions separately at the finite places. On this thickening
the full cyclotomic Galois group acts, and a common integral
fibre relates the local realizations.

Commuting Frobenius lifts are natural in $\Lambda$-geometry
\cite{Borger}. Scholze relates the formal disc to a possible
completion along an arithmetic diagonal in \cite[\S10]{SchP}
and gives the expected local operators of the $q$-Tate line
in \cite[Example 6.3]{SchQ}. Our positive lines give the
corresponding tensor powers after normalization. The uniform
Tate line of Theorem~\ref{th:lines}, used in \cite[\S2.1]{WeilPos},
has infinite support. We impose finite support in the theory
of Arakelov slopes.

\smallhead{From local to global}
Write $h=q-1$, $R=\Z[[h]]$, and $K=\Frac R$. Each object in
$\cG$ has a unique rational formal normalization fixing the fibre.
The integral descent theorem, Theorem~\ref{th:glue}, reconstructs
the object and its maps from a finite list of local Wach modules
with a common lattice at zero and commuting lifts of the actions
of the other primes. The local modules originate in Nathalie
Wach's work on crystalline representations and their torsion
subquotients \cite{Wa96,Wa97}.

The distinction between $K$ and $\Q((h))$
is already visible in rank two. A splitting over the
second field may have a meromorphic continuation with poles at
infinitely many cyclotomic points and fail to exist over the first.

Theorem~\ref{th:admissible} gives a criterion entirely on the
fibre. A rational subspace invariant under the prime operators
comes from an invariant $K$-subspace precisely when its Hodge
and Newton numbers agree at every prime. The proof uses
exterior vectors and a Gauss norm estimate on the open $p$-adic
disc. The local geometry is related to the open-disc construction
of Kisin \cite{Kisin} and the filtered differential modules of
Berger \cite{BerDiff}. The issue here is simultaneous descent
to a single fraction field. The converse realization of arbitrary
compatible rational data in Theorem~\ref{th:iso} uses the local
theorems of Colmez--Fontaine \cite{CF} and Berger
\cite{Ber,BerErr}, including at $p=2$. At the real place,
Proposition~\ref{prop:arch} gives convergent bases and transport
of any chosen Euclidean metric on the fibre.

\smallhead{What the legs remember}
Theorem~\ref{th:ext} computes the integral extensions of the
positive line supported once at $p$ by the trivial line.
Evaluation at a primitive $p$-th root detects one extension,
as Example~\ref{ex:leg-two} illustrates at $p=2$.
This extension remains nonsplit with cyclotomic descent, although its underlying
local shtuka splits over the completed algebraic closure. An
elementary modification along $q=1$ retains a nonzero class even
after that descent is forgotten. The cost of this operation is a
uniform Tate line in the modified object.

For a chain of lattices one can avoid that infinite contribution.
Theorems~\ref{th:pointed} and~\ref{th:chain} realize the original
maps, and Corollary~\ref{cor:single} recovers every consecutive
composite from the linearized Frobenius at a leg, up to a known
scalar, after adjoining a second prime if necessary. This uses the weight summands of the fibre. In particular
one can read all the content orders before taking any determinant.
Section~\ref{sec:diagram} shows how much information can be put
in a diagram by choice of a frame. Two primes suffice with
integral edge labels. One suffices with a fixed local parameter
(Corollary~\ref{cor:oneprime}).
A geometric application must specify which choices arise from
its original data.

\smallhead{Degrees and the arithmetic application}
For a saturated invariant submodule $X$ we use
\[
       \delta(X)=\sum_p k_p(X)\log p
                       -\log\vol(X/hX) .
\]
The lattice in the last term can fail to be saturated in the
fibre. Theorem~\ref{th:jetindex} computes the $p$-part of the index from the
jet of order $k_p(X)$. By Proposition~\ref{prop:weightindices},
specialization is saturated at $p$ if every induced weight
is less than $p-1$. The first possible
failure occurs in Section~\ref{sec:torsion}. We retain the
index in the intersection formula and prove existence and
duality of the slope filtration. For general
background on filtrations and tensor products see \cite{Cornut},
and on tensor semistability for Euclidean and adelic bundles see
\cite{BC,CY}. Here the comparison-invariant subspaces and their
specialization indices define the slope problem.
Theorems~\ref{th:star} and~\ref{th:integralpoly} determine tensor
semistability for two classes of nonsplit integral objects.
Theorems~\ref{th:mixedgrid} and~\ref{th:mixeddefect} compute
the entire polygon of mixed products of the specified grids
and rank-two examples. Primes may repeat. The proof uses
a single nonzero determinant coordinate to compare the
Archimedean norm with all the local indices.
Theorem~\ref{th:optimal} computes the least total slope excess
for several sections of a fixed lattice when the lengths of the
added columns vary subject to a prescribed mean slope.

Starting from the graphs of \cite{LB,FS}, Theorem~\ref{th:trunc}
treats every truncation for a normalized series and
Theorem~\ref{th:euler} treats prime displacement with arbitrary
Euler exponents. The eñe product on these graphs and the product
on slope polynomials are both instances of the Witt operations
of Section~\ref{sec:base}.

For the spectral flags of Section~\ref{sec:application},
Appendix~\ref{app:costs} derives the local cost from the integral
chain and justifies the limit over all primes. The exact slope
defect in Theorem~\ref{th:height} holds for any prescribed column
lengths of the indicated form. Bounding that defect for the metric
specified by the labels takes an arithmetic argument.
Appendix~\ref{app:angle} derives the line and higher rank estimates
from a single integral congruence and a directional estimate for
binary codes. We prove both inputs in Appendix~\ref{app:square}.

\smallhead{Extent of the model}
Theorem~\ref{th:Hab} in Section~\ref{sec:hab} treats extension across all roots of unity.
Requiring integral comparisons on the Habiro ring forces uniform
determinant multiplicities. In $\cG$ this forces all multiplicities
to vanish. Thus this natural proposal for extending the formal
model cannot retain a nonzero finite divisor. The conclusion
depends on the specified ring and on integrality of every power
comparison. There is also an obstruction on the formal chart
itself. By Theorem~\ref{th:transc} and Corollary~\ref{cor:meromorphic}, algebraicity over $\Q(q)$ of
even one determinant with $s>1$ in a basis over $K$ forces
a constant profile. This uses cyclotomic Hilbert irreducibility
and a separation property of the splitting fields under iteration
of a power map.

Corollary~\ref{cor:algclosure} extends the obstruction to
algebraic changes of basis. Theorem~\ref{th:Rees} identifies
the systems admitting integral Habiro lifts with Rees lattices
of filtered integral representations by automorphisms. A
horizontal logarithmic connection with bounded denominators gives
the same class. Theorem~\ref{th:real} shows that continuous
interpolation of all the power comparisons on real jets forces
integral splitting into uniform Tate lines. The interpolation
condition is a test of this model, not an axiom taken from
\cite{SchS}.

\smallhead{A cyclotomic neighbourhood}
The second part of the paper asks whether the modifications at
different primes can arise from one ambient ring. Put
\[
 P=\Z[\Q],\qquad \theta(T^a)=\exp(2\pi i a),\qquad
 I=\ker\theta,\qquad Y=\Sp(P/I).
\]
Theorem~\ref{th:powerintersection} identifies the normalized
intersection of $Y$ with its $s$-th power translate as $\Lambda(s)$
for every integer $s>1$. Theorem~\ref{th:chart} identifies the
$(p,I)$-adic completion of $P$ with Fontaine's ring of the
$p$-completed cyclotomic integers. Thus a single embedding has
both the prime-power intersection numbers and the local period
rings. Its conormal is flat of rank one but infinitely generated.

Theorems~\ref{th:Gfail} and~\ref{th:adelic} give the obstruction
to lifting the full cyclotomic action and a way to lift it by
completing only the normal directions at the finite places.
For $F\subseteq\Q(\zeta_m)$, Theorem~\ref{th:orders} shows that
every element of $m^{n-1}\cO_F$ has a lift to order $n$ fixed by
the subgroup fixing $F$. This exponent is optimal when $m$ is a prime greater
than $n$ and $F=\Q(\zeta_m)$. Proposition~\ref{prop:hermite}
computes the fixed rings by finite polynomial interpolation.
Finally Theorems~\ref{th:allplaces} and~\ref{th:fully} give a
category with independent Frobenius maps, simultaneous rational
unit actions and a fully faithful realization on this thickening.
Theorem~\ref{th:essential} characterizes its essential image.
The loss of the comparisons between different primes is measured
by an explicit nonsplit extension of the uniform Tate line.
For conventions see Sections~\ref{sec:base}--\ref{sec:glue}, and for
the example and choice of untilt see Sections~\ref{sec:ext}--\ref{sec:local}.
The sign characters modulo $3$ and $4$ following
Theorem~\ref{th:essential} distinguish the two conditions there.

\smallhead{How to read the tensor arguments}
The local constructions and the arithmetic comparison can be read
independently up to Section~\ref{sec:application}. For the arithmetic
route, begin with the operations on series in Section~\ref{sec:base},
the definition of the cost in \eqref{eq:cost}, and the two-site
calculation in Section~\ref{sec:matrixcost}. For the general case
the following table gives the order of proof. The middle column
records the corresponding statements in the first public edition
of \cite{WeilPos}. All proofs in the last column are given here.
\begin{center}
\small
\renewcommand{\arraystretch}{1.09}
\begin{tabular}{@{}lll@{}}
\toprule
Argument & In SHTUKA III & In this paper\\
\midrule
Selection and field change & Lemmas 16.5--6 & Lemmas \ref{tensor:lem:mselect} and \ref{tensor:sp:field}\\
Motion and reveal & Lemmas 16.9, 16.14 & Lemmas \ref{tensor:lem:motion} and \ref{tensor:lem:reveal}\\
Planar width & Lemma 24.6 & Lemma \ref{tensor:gm:width}\\
Modular plane & Theorem A.3 & Theorem \ref{tensor:mp:flat}\\
Minimality and one modulus & Lemmas B.4--5 & Lemmas \ref{tensor:ac:min} and \ref{tensor:sq:unlabelled}\\
Binary codes & Equation (B.6) & Equation \eqref{tensor:sq:information}\\
Independent labels & Lemma B.10, Cor.~B.11 & Thm.~\ref{th:relheight}, Cor.~\ref{cor:free}\\
Labelled height & Theorem C.4 & Theorem \ref{th:labelleddegree}\\
Two sites & Proposition C.3 & Proposition \ref{tensor:loc:smith}\\
\bottomrule
\end{tabular}
\end{center}
Appendix~\ref{app:costs} supplies a second path from the height
of a line to the prime sum, identifying it with integral contents
along a flag. It uses only the elementary rules for the evaluation.
The two paths meet in Theorem~\ref{th:labelleddegree}.

\smallhead{Sources and scope}
The tensor arguments draw on the spectral and arithmetic comparison
methods of \cite{Geom,ATG,ACH,OAI}. We give the proofs needed here,
specializing to the plane and to rational arrays in the arithmetic
part. Some of these arguments first appeared in this series in
\cite[\S\S16, 24 and Appendices A--C]{WeilPos}. We include them
here in an order independent of the applications.
In the proof of Lemma~\ref{tensor:mp:routing} we keep the costs
of the two cuts separate when summing over routing choices.
Section~\ref{tensor:mp:controller} also separates the possible
exponents before fixing the data for compression. In particular
Corollary~\ref{cor:finiteprimes} recovers the finite-prime statement
of \cite[Lemma B.5]{FS}. The subsequent papers are cited for
orientation and comparisons only. Besides the realization theorems
just described, we use cyclotomic Hilbert irreducibility, Kummer
theory and Chebotarev in Section~\ref{sec:hab}
\cite{Zan,MiF,MiC}. The period-ring comparisons in
Sections~\ref{sec:local} and~\ref{sec:periodrings}--\ref{sec:realization}
use \cite{BMS,SW,Ked,AbP}.

\smallhead{Notation}
The coordinate on the formal disc is $h=q-1$. We write
$H_{\rm bin}$ for binary entropy. In descent calculations $B$
denotes a normalizing matrix. In the cyclotomic construction
$\cB=\Z[\mu_\infty]$ is a ring and $T^a$ is a group-ring monomial.
In Sections~\ref{sec:Rees}--\ref{sec:real} we use
$\mathsf T_s$ for the semilinear operators over the power maps. In Section~\ref{sec:application} and the
appendices, powers of a tensor $T$ are tensor powers.

\secmark{The formal diagonal and its divisors}{The formal diagonal}\label{sec:base}

Write $R=\Z[[h]]$, $q=1+h$, $\cD=\Spf R$ for the $h$-adic
completion and $D=\Sp R$. We work with finite modules on $D$ and
continuous power maps. This lets us use the height-one points of
$D$, including those absent from the topological space of $\cD$.
If $x,y$ are the coordinates on $\mathbb G_m^2$, the change
$(x,y)\mapsto(x,q=y/x)$ identifies the completion along $x=y$ with
$\mathbb G_m\times\cD$ in the category of formal schemes. Dividing by
simultaneous translation gives $\cD$. Thus the diagonal here belongs
to an ordinary group scheme over $\Z$. The identity section $Z$ is
$V(h)$. Its translates under pullback come from the endomorphisms
\[
 \psi_s(q)=q^s,\qquad
 \qint{s}=\frac{q^s-1}{q-1},\qquad
 \psi_s(h)=h\qint{s}\quad (s\ge1).
\]
They commute, lift Frobenius at primes and satisfy
$\qint{st}=\qint{s}\psi_s(\qint{t})$. The invariant relative
differential $\omega=dq/q$ satisfies $\psi_s^*\omega=s\omega$.
Interchanging the two factors sends $\omega$ to $-\omega$ and
$\qint{s}$ to a unit times itself.

\subsection{Cyclotomic branches and intersections}

For a prime $p$ and $j\ge1$ put
$D_{p,j}=V(\Phi_{p^j}(q))$, where $\Phi_m$ is the cyclotomic polynomial.
Set $P_p=\qint p$ and $R_p=\Z_p[[h]]$. The following computations use
the arithmetic intersection number of two divisors meeting in a
finite scheme, namely the logarithm of the cardinality of its ring.

\begin{proposition}\label{prop:intersection}
The divisors $D_{p,j}$ are prime and
\begin{align}
 \psi_s^*Z&=Z+\sum_{p\mid s}\sum_{j=1}^{v_p(s)}D_{p,j},
 &\psi_s^*D_{p,j}&=D_{p,j+v_p(s)} .\label{eq:div}
\end{align}
Branches belonging to different primes are disjoint. For a fixed prime
and $j\ge1$ one has
\[
 Z\cdot D_{p,j}=\log p,\qquad
 D_{p,i}\cdot D_{p,j}=\phi(p^i)\log p,\qquad
 (\psi_{p^i}^* Z)\cdot D_{p,j}=p^i\log p ,
\]
where $\phi$ denotes Euler's totient. The middle formula holds
for $1\le i<j$ and the last for $0\le i<j$. At $i=0$ the
pullback is $Z$ itself.
\end{proposition}
\begin{proof}
The quotient by $\Phi_{p^j}(q)$ is the $(\zeta_{p^j}-1)$-adic
completion of $\Z[\zeta_{p^j}]$, hence $\Z_p[\zeta_{p^j}]$.
Indeed completion of the polynomial quotient commutes with the
quotient, and $p$ is a unit times the $\phi(p^j)$-th power of
$\zeta_{p^j}-1$. The cyclotomic factors of order $m>1$ with
$m$ not a prime power are units in $R$, since $\Phi_m(1)=1$.
Factoring $q^s-1$ gives the first identity. Applying the same argument
to $(q^{sp^j}-1)/(q^{sp^{j-1}}-1)$ gives the second. On the branch
of smaller index the larger cyclotomic polynomial takes the value
$p$. On a branch at a different prime it is a unit, by reduction
at the closed point. Evaluation at $1$ gives the first intersection.
The last equality follows from
$1+\sum_{a=1}^i\phi(p^a)=p^i$.
\end{proof}

\smallhead{From an intersection to a product of cycles}
The factor $p^i$ in the last intersection formula counts the
branches with their degrees. It also counts the orbits of the
simultaneous shift on a pair of cycles of lengths $p^i,p^j$.
Indeed for lengths $d,e$ the orbit length is $\ell=\lcm(d,e)$,
so there are $de/\ell=\gcd(d,e)$ orbits. The determinant
$\det(1-zA)$ of a cyclic permutation $A$ of length $d$ is
$V_d=1-z^d$. Its $m$th power trace is the number of fixed points
of the $m$th shift. In the eñe product of Pérez-Marco \cite{PM}
the two counts read
\begin{equation}\label{eq:witt}
 \chi_m(V_d)=d\,\ind_{d\mid m},\qquad
 V_d\star V_e=\gcd(d,e)V_{\lcm(d,e)} .
\end{equation}
The integer in front means repeated Witt addition, hence an
ordinary power of the series. In particular for $0\le i<j$ the
multiplier in $V_{p^i}\star V_{p^j}$ is
$(\psi_{p^i}^*Z)\cdot D_{p,j}/\log p$. The valuation of $p^i$
itself is $i$.

\smallhead{The two operations on series}
For a commutative ring $A$ with unit write
$\W(A)=1+zA[[z]]$. We use the determinant convention for the
big Witt ring \cite{Witt,PM,BPR}. Ordinary multiplication of
series is addition, with zero $1$. Write
$\langle x\rangle=1-xz$. The multiplicative unit is
$\langle1\rangle$ and the rule on two finite lists is
\[
  \left(\prod_i\langle x_i\rangle\right)\star
  \left(\prod_j\langle y_j\rangle\right)
       =\prod_{i,j}\langle x_i y_j\rangle .
\]
Thus one operation joins lists and the other forms all pairwise
products. Ordinary inversion $f\mapsto f^{-1}$ passes to the
convention with Teichmüller representative $(1-xz)^{-1}$. In
that convention the product is
$u\odot v=(u^{-1}\star v^{-1})^{-1}$, as in
\cite[Theorem~14]{BPR}. The additive inverse of $f$ in our ring
is $f^{-1}$. We write $f^{\star(-1)}$ for a multiplicative inverse.

Every $f$ factors uniquely as $\prod_{d\ge1}(1-x_dz^d)$.
Divide out earlier factors and take the negative of the
coefficient of $z^d$. The $x_d$ are Witt coordinates. The ghosts are
\[
 \chi_m(f)=[z^m]\frac{-zf'(z)}{f(z)}
          =\sum_{d\mid m}d\,x_d^{m/d}.
\]
Thus $\chi_m(f)$ is also the $m$th coefficient of the
\emph{positive} logarithmic derivative $zu'/u$ for $u=f^{-1}$.
With $g=\gcd(d,e)$ and $\ell=de/g$, Witt's factor formula
\cite{Witt} gives the integral construction
\[
 (1-xz^d)\star(1-yz^e)
      =\bigl(1-x^{e/g}y^{d/g}z^\ell\bigr)^g .
\]
Take the ordinary product over all pairs of factors. Only
finitely many pairs affect each degree. The ghost of the right
side vanishes unless $\ell\mid m$, in which case it equals
$de\,x^{m/d}y^{m/e}$. Therefore
\[
 \chi_m(fh)=\chi_m(f)+\chi_m(h),\qquad
 \chi_m(f\star h)=\chi_m(f)\chi_m(h).
\]
The ghost map is injective over a torsion-free ring by the
triangular formula. Check the ring laws first with indeterminate
coordinates over $\Z$. All coefficients are integral polynomials,
so the identities specialize to every $A$, including in positive
characteristic. Over a $\Q$-algebra the inverse ghost map is
$(u_m)\mapsto\exp(-\sum_{m\ge1}u_mz^m/m)$.

\smallhead{The matrix cycle formula}
For square matrices $M,N$ put $P_M(z)=\det(1-zM)$.
The identity $\chi_m(P_M)=\operatorname{tr}(M^m)$ follows by
differentiating the determinant and expanding $(1-zM)^{-1}$.
For $d,e,g,\ell$ as above,
\[
 P_{M\oplus N}=P_MP_N,\qquad
 P_M(z^d)\star P_N(z^e)
  =P_{M^{e/g}\otimes N^{d/g}}(z^\ell)^g .
\]
At $m$ divisible by $\ell$, both sides of the second identity
have ghost $de\,\operatorname{tr}(M^{m/d})\operatorname{tr}(N^{m/e})$.
All other ghosts vanish. Apply the polynomial argument in the
matrix entries. The case $d=e=1$ is the tensor product formula
of \cite[Theorem~7.1]{PM}. The case $M=N=(1)$ gives
\eqref{eq:witt}.

\smallhead{Frobenius, Verschiebung and truncation}
We distinguish the Witt operators $\mathsf F_i,\mathsf V_i$
from the comparisons on modules. Set $\mathsf V_i f=f(z^i)$,
so $V_i=\mathsf V_i\langle1\rangle$. Define $\mathsf F_i$
on the factors of $f$ and extend by ordinary multiplication,
\[
 \mathsf F_i(1-xz^d)=
 (1-x^{i/g}z^{d/g})^g,\qquad g=\gcd(i,d).
\]
The degree $d/g$ is at least $d/i$. The formula gives
$\chi_m(\mathsf F_i f)=\chi_{im}(f)$, so $\mathsf F_i$ is a
ring homomorphism. The operator $\mathsf V_i$ is additive.
The ghost identities give
\[
 \mathsf F_i\mathsf F_j=\mathsf F_{ij},\qquad
 \mathsf F_i\mathsf V_i f=f^i,\qquad
 \mathsf V_i\mathsf F_i f=V_i\star f .
\]
In the middle expression the power is ordinary. The last
expression is the rotation norm $\mathcal N_i f$. Indeed it is
$\prod_{\zeta^i=1}f(\zeta z)$ on adjoining complex roots of
unity to the universal coefficient ring. The integral formula
then defines the norm over every $A$.

A set $S$ of positive integers closed under divisors defines a
truncation $\W_S(A)$ by retaining the coordinates $x_d$ for
$d\in S$. Each output coordinate of a ring operation at $d$
uses only indices dividing $d$, by recursion in the ghost
formula over the universal ring. An initial interval
$\{1,\ldots,n\}$ amounts to reduction modulo $z^{n+1}$.
In general put $S/i=\{d:id\in S\}$. The maps are
\[
 \mathsf F_i:\W_S(A)\longrightarrow\W_{S/i}(A),\qquad
 \mathsf V_i:\W_{S/i}(A)\longrightarrow\W_S(A).
\]
For example $\mathsf F_p$ needs the coordinate at $p$ even
to compute its first ghost. A vector $h$ is a unit if and
only if all its retained ghosts are units. Indeed the $d$th
coordinate of $f\star h$ equals $\chi_d(h)x_d$ plus a
polynomial in the earlier $x_j$ and the coordinates of $h$,
by comparison of ghosts. This solves for the inverse recursively.

\smallhead{Two reductions at a prime}
The identity $\mathsf F_p f\equiv f^{\star p}\bmod p\W(A)$
is a congruence in the Witt ring. On $1-xz^d$ the eñe power is
$(1-x^pz^d)^{d^{p-1}}$. If $p\nmid d$, use
$d^{p-1}\equiv1\bmod p$. If $p\mid d$, both the power and the
Frobenius image are ordinary $p$th powers. Mixed terms in the
expansion of $f^{\star p}$ occur in cyclic orbits of size $p$.
After dividing their Witt multiplicities by $p$, their first
possible degree is at least the largest index involved.
For the Frobenius terms it is at least $d/p$. Thus the quotient
exists even for an infinite list.

On the other hand, coordinatewise reduction modulo $p$ sends
the $d$th coordinate of $\mathsf F_p f$ to $x_d^p$. In the
universal ring the difference between $\chi_{pd}(f)$ and
$\sum_{j\mid d}j x_j^{pd/j}$ is divisible by $p^{v_p(d)+1}$.
Induct on $d$ in the ghost formula. For a proper divisor $j$
the coordinate congruence modulo $p$ gains $v_p(d/j)$ powers of
$p$ on raising to the power $d/j$. Multiplication by $j$ supplies
the remaining $v_p(j)$ powers. Cancelling $d$ in the last term
gives the claimed congruence, which then specializes.

\smallhead{The typical blocks as rotation projectors}
Let $A$ be a $\Z_{(p)}$-algebra. For $\alpha\in\Z_{(p)}$ ordinary
powers $f^\alpha$ are defined by the binomial series.
Indeed $\binom{\alpha}{k}\in\Z_{(p)}$ by approximating $\alpha$
$p$-adically by nonnegative integers for each fixed $k$.
With $\mu$ the Möbius function put
\[
 \cP_p(z)=\prod_{p\nmid d}(1-z^d)^{\mu(d)/d},\qquad
 E_{u,a}=\cP_p(z^{up^a})^{1/u}\quad(p\nmid u,\ a\ge0).
\]
The reciprocal Artin--Hasse series $\cP_p$ has logarithm
$-\sum_{j\ge0}z^{p^j}/p^j$ over $\Q$ by Möbius inversion.
Consequently
\[
 \chi_m(E_{u,a})=p^a\ind_{\{m=up^j,\ j\ge a\}},\qquad
 E_{1,0}\star f=\prod_{p\nmid d}(\mathcal N_d f)^{\mu(d)/d}.
\]
For the latter formula sum the ghost contributions over $d\mid m$
prime to $p$. All products converge coefficientwise. The $E_{u,0}$
are pairwise orthogonal idempotents with Witt sum $V_1$, first
over $\Z_{(p)}$ and then by specialization. Thus multiplication
by $E_{u,0}$ projects onto the tower $u,up,up^2,\ldots$.

Write $W_p^{(e)}(A)$ for the $p$-typical ring with indices
$1,p,\ldots,p^{e-1}$, allowing $e=\infty$ and writing $W_p(A)$
in that case. The decomposition of \cite[Proposition~1.10]{Hess}
takes the form
\[
 \W_S(A)\xrightarrow{\ \sim\ }
 \prod_{\substack{u\in S\\p\nmid u}} W_p^{(e(u))}(A),\qquad
 f\longmapsto
  \bigl(\operatorname{res}_{1,p,\ldots}\mathsf F_u f\bigr)_u,
 \qquad e(u)=\#\{j:up^j\in S\}.
\]
In fact if $y_{u,j}$ are the coordinates in the indicated factors,
the inverse is the restriction to $S$ of
\[
             \prod_{\substack{u\in S,\ p\nmid u\\0\le j<e(u)}}
                 \cP_p(y_{u,j}z^{up^j})^{1/u}.
\]
At $up^i\in S$ its ghost is precisely
$\sum_{j=0}^i p^j y_{u,j}^{p^{i-j}}$. This checks both
compositions over torsion-free polynomial rings over $\Z_{(p)}$,
hence over $A$. In particular the formula works even when
the ghosts fail to distinguish vectors. For example $1-z^p$ and
$1$ have the same ghosts over $\F_p$, but their Witt coordinates
at $p$ differ. On each tower $\mathsf F_p$ advances the ghosts
by one step, shortening a finite tower by one. For $p\nmid i$
the $u$th component of $\mathsf F_i f$ reads the $iu$th component
of $f$ by $\mathsf F_u\mathsf F_i=\mathsf F_{ui}$.
For $S=\Z_{>0}$ we obtain $\W(A)\simeq\prod_{p\nmid u}W_p(A)$.

Finally, over $\Z_{(p)}$ itself one can use ordinary exponents
instead of Witt coordinates. Since $E_{u,a}-1$ starts with
$-z^{up^a}/u$, successive matching of coefficients writes every
series uniquely as a product of $E_{u,a}^{b_{u,a}}$ with
$b_{u,a}\in\Z_{(p)}$. Thus the possible ghosts $x_j$ in positions
$up^j$ are exactly the sequences satisfying
$x_j-x_{j-1}\in p^j\Z_{(p)}$ for $j\ge1$. Indeed
$x_j=\sum_{a=0}^j p^a b_{u,a}$.

\subsection{Integral comparisons}

\begin{definition}\label{def:global}
An effective system on $\cD$ consists of a finite free $R$-module
$M$ and linear maps $F_s:\psi_s^*M\to M$, written as semilinear
operators $C_s\psi_s$ in a basis. We require
\begin{equation}\label{eq:cocycle}
 C_1=1,\quad C_{st}=C_s\psi_s(C_t),\quad
 (\det C_p)=(P_p^{k_p}),\quad k_p\in\Z_{\ge0}.
\end{equation}
Maps commute with the operators. A frame at the section is an
identification of $M/hM$ with a specified free $\Z$-module $E$.
We write $A_s=C_s(0)$, using $h=0$ throughout. For a finite set
of primes $S$, the full subcategory $\cG_S$ has the additional
condition $A_p=1$ for $p\notin S$. Write
$\cG=\bigcup_{S\ {\rm finite}}\cG_S$.
\end{definition}

The term \emph{global shtuka} in this paper refers to these simultaneous
comparisons on the indicated model. Their determinants are invertible
off the prescribed divisors by \eqref{eq:div}. Marking the section $Z$ and
choosing a rational frame of $M_K$ gives the relative data
of \cite[Definition 1.2]{FS} on $D$. One may use an $R$-basis
for the rational frame. A basis of $M/hM$ alone does not specify it. It is useful to
require identity on the fibre away from $S$, a stronger condition
than $k_p=0$ there. For instance a nontrivial constant unipotent
matrix can have determinant one.

Use short exact sequences that are exact on the underlying modules.
They split as sequences of $R$-modules, with no splitting required
for the operators. For fixed $S$ these give an exact category.
Indeed pull back an admissible surjection or push out an admissible
injection along a morphism. The resulting sequences split on underlying
$R$-modules, so reduction modulo $h$ preserves these pullbacks and
pushouts. Away from $S$ the induced operators on the fibre are
therefore identities. The determinant condition follows from block
triangularity. For compositions of admissible surjections the new
kernel is an extension of the two kernels and its fibre embeds in
the original source fibre. Dually the new cokernel for compositions
of admissible injections has fibre a quotient of the final target
fibre. This verifies both determinant and identity conditions again.
The same reasoning applies to the union by enlarging $S$.
Tensor products, exterior and symmetric powers carry the induced
operators. For example
\[
 k_p(M\otimes N)=\rk(N)k_p(M)+\rk(M)k_p(N).
\]
The rule for the other powers follows by the determinant character
of the corresponding polynomial representation, checked on diagonal
matrices and hence identically. Duals exist with meromorphic
comparisons. The effective category alone need not contain them.

\secmark{Lines, local Tate operators and integral jets}{Lines and jets}\label{sec:line}
Let $\mathbf k=(k_p)_p$ be any family of nonnegative integers. Write
\[
 a_s(\mathbf k)=\prod_{p\mid s}p^{v_p(s)k_p},\qquad
 J=\frac{h}{\log(1+h)}\in 1+h\Q[[h]] .
\]
A positive line is a rank-one system with $C_p(0)>0$ at every
prime. The negative signs possible for other lines constitute an
independent character with values in $\{\pm1\}$.

\begin{theorem}[Classification of positive lines]\label{th:lines}
There is a positive line $\cL_{\mathbf k}$ with the given profile,
unique up to a unique isomorphism inducing the identity in the
chosen frame at $h=0$. Its multipliers can be written
\begin{equation}\label{eq:Bline}
 \tau_s=a_s(\mathbf k)\frac{\psi_s B}{B},\qquad
 B\in1+h\Q[[h]],\qquad B/J^{k_p}\in1+hR_p\quad\text{for all }p .
\end{equation}
Tensor product adds profiles. In particular write $\cL(d)$ for
$\mathbf k=(v_p(d))_p$, with $d$ a positive integer. The constant
profile $1$ gives the ideal $\cT=(h)$ with comparisons $\qint{s}$
in generator $h$.
\end{theorem}
\begin{proof}
Suppose $B$ has been found through degree $n-1$. Integrality at
degree $n$ prescribes its next coefficient modulo $\Z_p$ for each
$p$. Only finitely many nonzero residue classes occur because a
fixed jet of $J$ and its inverse is integral outside finitely many
primes, independently of the exponents. Use
\begin{equation}\label{eq:approx}
 \Q/\Z\xrightarrow{\sim}\bigoplus_p\Q_p/\Z_p ,
\end{equation}
obtained by taking finite negative parts of $p$-adic expansions.
Set $B_{(p)}=B/J^{k_p}$. Since $\psi_sJ/J=\qint{s}/s$, the local formula is
\begin{equation}\label{eq:localU}
 \tau_s=a_s(\mathbf k)\left(\frac{\qint{s}}s\right)^{k_p}
                         \frac{\psi_s B_{(p)}}{B_{(p)}}.
\end{equation}
The scalar $a_s/s^{k_p}$ is a $p$-adic unit. Therefore all
coefficients lie in $\bigcap_p R_p$ inside the rational series,
hence in $R$. At $s=p$ the quotient by $P_p^{k_p}$ is a unit
at $p$ and at every other prime. The cocycle follows by cancellation.

For uniqueness, the ratio $u_s$ of two such systems is a cocycle
in $1+hR$. Solve $\psi_2 b=u_2 b$ for $b\in1+h\Q[[h]]$ successively
by dividing by $2^n-1$ in degree $n>0$. Commutation makes
$u_s b/\psi_s b$ invariant under $\psi_2$, hence constant and equal
to one. Using the equation for $s=p$ instead, every divisor $p^n-1$
is a $p$-unit. This proves $b\in1+hR$. Uniqueness gives the tensor
identifications and their coherence. Take $B=J$ for the last assertion.
\end{proof}

After replacing the local generator by $B_{(p)}^{-1}$ times itself, keep
$C_p\psi_p$ unchanged and divide each prime-to-$p$ comparison by
$a_s(\mathbf k)$. The resulting operators in this generator are
\begin{equation}\label{eq:Tate}
 \varphi_p e_p=P_p^{k_p}e_p,\qquad
 \gamma_a e_p=U_a(q)^{k_p}e_p,\qquad
 U_a(q)=\frac{\qint a}{a}\quad(a\in\Z_p^\times).
\end{equation}
Here $q^a$ is defined by the binomial series.
The formulas extend continuously in the $(p,h)$-adic topology.
The two operators commute by the identity for $\qint{pa}$. For
$k_p=1$ these are precisely the formulas proposed for the twist
$\{-1\}$ in \cite[Example 6.3]{SchQ}. They are identities of
operators in this model. A cohomological realization of the
global line would be extra structure.

\begin{example}
For $\cL(6)$ the normalized operators have weight one at $2$ and
$3$ and weight zero at $5$. At $5$ choose $a_j\equiv1\bmod 5^j$
and $a_j\equiv 2\bmod 12$. Then $\tau_{a_j}(0)=2$ although
$a_j\to 1$ in $\Z_5^\times$. Removing the scalar is necessary for
continuity. Section~\ref{sec:glue} gives the matrix version of this
operation.
\end{example}

\begin{proposition}[Rigidity of the arrows]\label{prop:hom}
If $d,e$ are positive integers and $d\ne e$, the comparison lines
$\cL(d)$ and $\cL(e)$ admit no nonzero equivariant map even over
$\Q((h))$. Their integral endomorphisms are the integers.
\end{proposition}
\begin{proof}
If an intertwiner has leading term $c h^j$, then
$v_p(d)-v_p(e)=j$ for every $p$, by comparing leading terms in
$f\tau_p(d)=\tau_p(e)\psi_p f$. A prime outside both supports gives
$j=0$. In the endomorphism case $\psi_2 f=f$ gives constancy.
\end{proof}

\subsection{The cost of a constant framing on a finite jet}

The conormal line $(h)/(h^2)$ carries the character $s$. One can
measure exactly how far a thickening of a comparison line is from
the constant system with its character at $h=0$. A framed
trivialization through order $N$ is an intertwiner congruent to
one at the section, invertible over $R/(h^{N+1})$.

\begin{proposition}\label{prop:jets}
For $\cL_{\mathbf k}$ such a trivialization exists precisely when
\begin{equation}\label{eq:at}
 v_p(k_p)\ \ge\ b_p(N):=
 \max_{1\le j\le N/(p-1)}\{j+v_p(j)\}\quad\text{for every }p .
\end{equation}
The empty maximum is zero and $v_p(0)=+\infty$.
\end{proposition}
\begin{proof}
The unique rational framed intertwiner to the constant system is
$B$ modulo $h^{N+1}$, by the recursion for $\psi_2$. At $p$ it is
integral precisely when $J^{k_p}$ is integral on this jet.
Write $k=k_p$. Since $\psi_p J^k/J^k=(P_p/p)^k$, this is
equivalent to integrality of $(P_p/p)^k$. The converse uses the
same recursion, now with unit divisors $p^n-1$.

Write $P_p/p=u+h^{p-1}/p$ with $u\in1+h\Z_p[h]$. Dividing by $u^k$
and inspecting degrees $j(p-1)$ successively shows that integrality
is equivalent to $v_p\binom{k}{j}\ge j$ for the indicated $j$.
The earlier terms of the expansion are integral by induction and
the leading coefficient of $u^{-j}$ is one. The identity
$\binom{k}{j}=(k/j)\binom{k-1}{j-1}$ gives sufficiency. If $k>0$
and $r=v_p(k)$ is too small, take the first $j$ with
$j+v_p(j)>r$. Then $j\le r+1\le p^r$. Each factor $(k-i)/i$,
$1\le i<j$, is a $p$-unit. Thus $\binom{k-1}{j-1}$ is a unit,
contradicting the required divisibility.
\end{proof}

The numbers in \eqref{eq:at} are the familiar valuations in the
Atiyah--Todd numbers \cite{AT,Davis}. Here they measure an integral
equivariance obstruction. For example, the first jet tests only
the parity of $k_2$. At an odd prime with $p\nmid k_p$ the first
local obstruction is in degree $p-1$. A differential on the
arithmetic base of an absolute theory would require a further
construction beyond these relative jets.

\secmark{Descent from a finite set of Wach modules}{Adelic descent}\label{sec:glue}

We distinguish $R[1/p]$, $\Frac R$, $\Q[[h]]$ and $\Q((h))$.
The rational change of basis used below takes place in $\Q[[h]]$.
Its coefficients can have unbounded denominators. In particular,
a rational formal splitting need not induce a meromorphic splitting
over $D$.

\begin{lemma}[Simultaneous rational normalization]\label{lem:normal}
For $M\in\cG_S$ and a basis lifting a basis of $E=M/hM$ there
is a unique $B\in 1+h M_r(\Q[[h]])$ such that
\begin{equation}\label{eq:gauge}
 B C_s=A_s\psi_s B \qquad(s\ge1).
\end{equation}
In the normalized bases every equivariant map over $\Q[[h]]$ is
constant. The same holds for maps over $\Q((h))$.
\end{lemma}
\begin{proof}
Choose a prime $\ell\notin S$. In $\psi_\ell B=B C_\ell$ the
coefficient of degree $n>0$ is obtained by dividing known entries
by $\ell^n-1$. The cocycle makes
$B C_s(\psi_s B)^{-1}$ fixed by $\psi_\ell$. An invariant Laurent
series has no nonzero terms of nonzero degree, by comparing the
first such degree after subtracting its constant term. This gives
\eqref{eq:gauge}. Use a prime outside both supports for maps.
\end{proof}

The condition on the action of $\Gamma_p$ modulo $h$ comes
from Wach's crystallinity criterion \cite[\S A.5]{Wa96}.
For her study of torsion subquotients and the height criterion
in a restricted range of weights, see \cite[\S\S2--3]{Wa97}.
We use effective cyclotomic Wach modules with weights in
$[-b,0]$ in the convention of \cite[Definition 3.1]{Abh}.
The common lattice and the lifts at the other primes are
additional descent data. We use the same definition at $p=2$.

\begin{definition}\label{def:local}
Let $\cA_S$ have the following objects.
\begin{enumerate}
\item A finite free $\Z$-module $E$ with commuting injective endomorphisms
$A_\ell$ for $\ell\in S$, satisfying
$|\det A_\ell|=\ell^{k_\ell}$ with $k_\ell\ge0$. Extend these
multiplicatively with $A_\ell=1$ elsewhere.
\item For $p\in S$, a finite free $R_p$-module $N_p$ with
$N_p/hN_p=E\otimes\Z_p$. It has a semilinear $\varphi_p$ over
$\psi_p$ with determinant ideal $(P_p^{k_p})$ and reduction $A_p$,
and a commuting continuous semilinear action of
$\Gamma_p=\Z_p^\times$ over $\psi_a(q)=q^a$, trivial on $N_p/hN_p$.
Continuity uses $(p,h)$. The linearization of $\varphi_p$ is
injective with cokernel killed by $P_p^{k_p}$ by the adjugate formula.
\item For each $\ell\ne p$ in $S$, commuting $R_p$-linear
automorphisms of $N_p$ lifting $A_\ell$, compatible with
$\varphi_p$ and $\Gamma_p$.
\end{enumerate}
A morphism has a map of lattices and compatible local maps respecting
these operations. Exactness is tested on $E$ and on each $N_p$.
\end{definition}

\begin{theorem}[Integral descent]\label{th:glue}
There is an exact tensor equivalence
\[
                         \cG_S\simeq\cA_S .
\]
In particular a family of flags and maps satisfying the local
conditions with a common integral fibre descends with its maps.
The automorphisms in part 3, if they exist, are unique.
\end{theorem}
\begin{proof}
\smallhead{From a global module to local data}
In the basis of Lemma~\ref{lem:normal}, put
$\Lambda_p=B R_p^r\subset E_{\Q_p}[[h]]$. It is a free lattice
over $R_p$ with its specified fibre at zero. It is closed in the
coefficientwise $p$-adic topology, since multiplication by $B$ and its
inverse are continuous for this topology. The operators
$A_s\psi_s$ preserve it. For positive integers $a$ coprime to
$p\prod_{\ell\in S}\ell$, this includes pure substitution $\psi_a$.
Such integers are dense in $\Z_p^\times$ by the Chinese remainder
theorem. The binomial coefficients in each fixed degree are continuous
in $a$. Closure, applied also to $a^{-1}$, now gives
$\psi_a\Lambda_p=\Lambda_p$ for every $a\in\Gamma_p$. In any
lattice basis the matrices depend continuously on $a$, since checking
modulo $(p,h)^m$ uses finitely many coefficients. They reduce to
the identity at $h=0$.

For $\ell\ne p$ it follows that $A_\ell$ itself preserves
$\Lambda_p$. Its determinant is a $p$-unit, so it acts invertibly.
The operator $A_p\psi_p$ gives the required Frobenius. If $p\notin S$,
solving $\psi_p B=B C_p$ uses only $p$-unit denominators $p^n-1$.
Thus $\Lambda_p=R_p^r$ there. This also explains precisely how the
prime-to-$p$ action is normalized. It is obtained by removing the
linear actions of the other primes in the common rational basis.

\smallhead{From local modules to rational lattices}
Conversely choose a basis of $E$ and lifting bases of $N_p$.
For any integer $a>1$ prime to $p$, normalize the action of
$\gamma_a$ to pure substitution over $\Q_p[[h]]$ by the recursion
with divisors $a^n-1$. Its commutant among the other semilinear
operators has constant matrices in this basis, since the base
substitutions commute. Thus all of $\Gamma_p$ acts by substitution,
the Frobenius is $A_p\psi_p$ and the remaining lifts equal
$A_\ell$. The rational identification is unique with the prescribed
fibre. We obtain lattices $\Lambda_p=B_p R_p^r$ with $B_p(0)=1$,
taking $B_p=1$ off $S$. They are stable under all $A_s\psi_s$.

\smallhead{Gluing}
Find $B\in1+hM_r(\Q[[h]])$ with
$B_p^{-1}B\in\GL_r(R_p)$ for every prime. Given its lower
coefficients, the coefficient of degree $n$ in $B_p^{-1}B$ is
$B_n$ plus a known matrix. Hence integrality imposes just one
residue matrix modulo $\Z_p$ at each $p$. Outside a finite set it
is zero. Apply \eqref{eq:approx} entrywise. The constant term
ensures invertibility. It follows that
\[
 C_s=B^{-1}A_s\psi_s B\in M_r(R)
\]
by coefficientwise intersection. The determinants have the prescribed
ideals since the quotient of $\det C_p$ by $P_p^{k_p}$ is a unit
over every $R_\ell$, hence over $R$. Changing the patching matrix
amounts to an integral basis change reducing to the identity.
This proves essential surjectivity.

\smallhead{Maps}
In normalized coordinates a map is exactly a constant rational
intertwiner $f$ carrying every $\Lambda_p$ into $\Lambda'_p$.
Indeed this criterion makes $(B')^{-1}fB$ integral at every prime.
It implies $f(E)\subset E'$ by taking constant terms. A local
map in normalized coordinates commutes with pure substitution
by the chosen $a>1$, so is constant as well, and its reduction
is the specified map on the fibre. In particular at $p\notin S$
integrality of this map on the fibre is the entire local condition.
This proves full faithfulness. The same argument for a local
endomorphism commuting with $\Gamma_p$ shows that its fibre map
determines it, giving uniqueness of the lifts in part~3.

\smallhead{Tensor products}
In $\cA_S$ tensor the fibres over $\Z$ and the local modules
over $R_p$, with diagonal actions. The actions are continuous
and have the required reductions. For ranks $r,r'$ the
determinant ideal at $p$ has exponent $r'k_p+rk'_p$ by the
determinant of the tensor product of the linearizations. In
product bases $B\otimes B'$ solves \eqref{eq:gauge} for the
tensor comparison and has constant term one, so it is the
unique normalizing matrix. In particular the normalized lattice
is the image of
\[
  \Lambda_p\otimes_{R_p}\Lambda'_p
       \longrightarrow (E\otimes E')_{\Q_p}[[h]]
\]
sending $(\sum_i v_i h^i)\otimes(\sum_j w_jh^j)$ to
$\sum_n(\sum_{i+j=n}v_i\otimes w_j)h^n$.
This map is injective, since the tensor basis has invertible
matrix $B\otimes B'$ over $\Q_p[[h]]$. The same argument applies
to the local normalizations. In gluing, the tensor product of
two patching matrices is therefore a patching matrix for the
product data. The identifications send pure tensors to pure
tensors, and so respect maps, associativity, symmetry and the
unit. This also shows that choices made in gluing introduce no
extra tensor data.

\smallhead{Exactness}
Under the lattice basis supplied by $B$, the underlying
$R_p$-module of $\Lambda_p$ is identified with $M\otimes_R R_p$,
naturally on maps. A short exact sequence of free $R$-modules
splits over $R$, hence stays exact on the fibre and on these
local modules. Conversely suppose the image of
$M_1\xrightarrow{i}M_2\xrightarrow{j}M_3$ is short exact.
Full faithfulness gives $ji=0$. Choose a section of $j$ on
the integral fibre and lift it to an $R$-linear map
$u:M_3\to M_2$ using freeness. Both
\[
 (i,u):M_1\oplus M_3\longrightarrow M_2,\qquad
 ju:M_3\longrightarrow M_3
\]
are isomorphisms modulo $h$, so their determinants have
constant term $\pm1$ and they are isomorphisms over $R$.
Thus $u(ju)^{-1}$ splits $j$ and $i$ identifies $M_1$ with
its kernel. These splittings need not respect the operators.
This proves reflection of exactness and completes the proof.
\end{proof}

One cannot discard the integral fibre from the statement. For
$S=\{p\}$ with $p$ odd, take $E=\Z^2$ with
$A_p=\left(\begin{smallmatrix}1&b\\0&p\end{smallmatrix}\right)$
and $b=0$ or $1$. Both give the split local module with weights
$0,1$ after choosing the fibre identification, since $p-1$ is a
$p$-unit. The sums of the two eigenlattices have respective
indices $1$ and $p-1$ in $E$. Hence the two integral objects
are distinct.

A separate point concerns continuity. Indeed,
if the original comparisons at all positive $p$-units extended
continuously without normalization at every $p$, their actions on the
fibre would be the identity on a dense set. This forces $A_\ell=1$
for each $\ell$ by taking a different $p$. The proof then gives the
trivial system. The normalized action and the other prime operators
play distinct roles.

\begin{corollary}[Rigidity at the generic point]\label{cor:rigid}
Put $K=\Frac R$. Every invariant $K$-subspace of $M_K$ becomes,
in the normalized basis over $\Q((h))$, the scalar extension of an
$A_s$-invariant rational subspace of $E_\Q$. This operation preserves
dimensions, intersections and sums.
\end{corollary}
\begin{proof}
Invariance means that the span of the semilinear image is contained
in the subspace. Its dimension is unchanged since the substitutions
are injective and the matrices invertible over $K$. At a good prime
$\ell$ the normalized comparison is $\psi_\ell$. Normalize a nonzero
Pl\"ucker coordinate of the subspace to one. All ratios are then
fixed by $\psi_\ell$, hence constant. Faithful extension of fields
preserves the indicated operations.
\end{proof}
The converse is false. A constant subspace in the normalized basis
may fail to be defined over $K$ in the original basis. This distinction
will give the strict stability examples below.

\secmark{Analytic continuation and the filtration at a leg}{Filtration at a leg}\label{sec:fil}

Fix $M\in\cG_S$, a basis and the normalization \eqref{eq:gauge}.
Put $H=B^{-1}$. In this section $p$ may be any prime. The variable
of the analytic disc is $h$ with $|h|_p<1$. The lattice used in
Theorem~\ref{th:glue} has a geometric description on this disc.

\begin{lemma}\label{lem:convergence}
The entries of $H$ converge on the open unit disc. The only possible
zeros of $\det H$ there are $q=\zeta$ of exact order $p^j$, $j\ge1$.
At each such point the order is $k_p$.
\end{lemma}
\begin{proof}
First we give a positive radius of convergence. Choose an integer
$a>1$ prime to $p\prod_{\ell\in S}\ell$, with $a\equiv1\bmod p$
and also $a\equiv1\bmod 4$ when $p=2$. In $H=C_a\psi_a H$ the
recursion at degree $n$ divides a linear combination of the
earlier coefficients with integral coefficients by $1-a^n$.
Consequently the maximum $p$-adic norm of all coefficients through
degree $n$ is at most $p^{\sum_{j=1}^n v_p(a^j-1)}$. The exponent
is $n v_p(a-1)+v_p(n!)=O(n)$ by the binomial theorem, iterating
the $p$-th power. This proves the claimed positive radius.

Now $H=C_p\psi_p H\, A_p^{-1}$ and
$|\psi_p h|_p\le\max(p^{-1}|h|_p,|h|_p^p)$. Iteration tends
uniformly to zero on every smaller closed disc. This extends $H$
to the open disc. Its determinant is a unit near zero. In a finite
iteration reaching that neighbourhood the only zeros come from
the factors $\psi_{p^i} P_p^{k_p}$. Each primitive root belongs
to exactly one of these factors, with simple zero before raising
to the $k_p$-th power. All matrix identities used here are
identities of power series on their common discs of convergence.
\end{proof}

At a primitive $p^j$-th root $\zeta$, put $z=\log(q/\zeta)$ as a
local parameter and $L=\Q_p(\zeta)$. Take the lattice of Laurent
series
\[
 \cM_\zeta=\{v(z)\in E_L((z)):H(q)v(z)\in L[[z]]^r\}.
\]
It contains $E_L[[z]]$ and is contained in $z^{-k_p}E_L[[z]]$.
Define $F_\zeta^i=\{v\in E_L:z^{-i}v\in\cM_\zeta\}$, with
$F_\zeta^i=E_L$ for $i\le0$. Equivalently, $H(q)v$ vanishes to
order at least $i$ there. All local expansions use characteristic
zero.

\begin{proposition}[Homogeneity at the legs]\label{prop:fil}
One has
\begin{equation}\label{eq:hom}
 \cM_\zeta=\sum_{i=0}^{k_p}z^{-i} F_\zeta^i[[z]],\qquad
 F_\zeta^i=A_p^j\,\Fil_p^i E_{\Q_p}\otimes_{\Q_p} L
\end{equation}
for a single decreasing filtration $\Fil_p^\bullet$ defined over
$\Q_p$. Its total weight is $\sum_{i\ge1}\dim\Fil_p^i=k_p$.
In particular the residue of the logarithmic connection in
\eqref{eq:connection} below has integral eigenvalues at every leg.
\end{proposition}
\begin{proof}
Take $a>1$ congruent to $1$ modulo $p^j$ and prime to all primes
of $S$. The equation $H=C_a\psi_a H$ has $C_a$ invertible over
$R_p$. Thus $\cM_\zeta$ is preserved by $z\mapsto az$ in both
directions. On the finite quotient
$z^{-k_p}E_L[[z]]/E_L[[z]]$ the distinct degrees have distinct
eigenvalues. Polynomial interpolation projects onto the individual
degrees. This proves the first equality.

At roots of the same order, substitution by positive integers prime
to $p$ and to $S$ permutes the roots transitively. The equation for
$H$ shows that the resulting constant subspaces are identical under
the identification of their coefficient fields inside
$\overline{\Q}_p$. They are therefore Galois invariant and defined
over $\Q_p$ (use ratios of Pl\"ucker coordinates). At a primitive
$p^j$-th root with $j>1$, $C_p$ is invertible. The identity
$H=C_p\psi_p H\,A_p^{-1}$ then gives $F_\zeta^i=A_p F_{\zeta^p}^i$
after scalar extension. Define $\Fil_p^i=A_p^{-1}F_{\zeta_p}^i$
over $\Q_p$. The assertion on total weight follows by taking a
basis adapted to the filtration and using Lemma~\ref{lem:convergence}.
\end{proof}

Equivalently, the filtration is computed directly on the Wach
module by
\begin{equation}\label{eq:Wachfil}
 \Fil_p^i=\{m(0):m\in N_p[1/p],\
                 \varphi_p(m)\in P_p^i N_p[1/p]\}\quad (i\ge0),
\end{equation}
with the obvious trivial module when $p\notin S$.
Indeed $C_p\psi_p m=H A_p\psi_p(Bm)$. At $\zeta_p$ the last
factor $A_p\psi_p(Bm)$ has constant coefficient $A_pm(0)$.
Homogeneity of the lattice makes membership in $F_{\zeta_p}^i$
necessary for this coefficient. Conversely for $v\in\Fil_p^i$
choose $m$ to be a polynomial truncation of $Hv$ at zero through
degree at least $i$. The last factor then agrees with $A_p v$
modulo $z^{i+1}$. Vanishing at $\zeta_p$ through the required
order implies divisibility by $P_p^i$ in $R_p[1/p]$ by division
by the distinguished polynomial $P_p^i$ and conjugacy of its roots.
The vanishing is imposed at every conjugate with multiplicity $i$.

There is a flat meromorphic connection on the local analytic
realization given in the original basis by
\begin{equation}\label{eq:connection}
             \nabla=d+B^{-1}dB=d-(dH)H^{-1}.
\end{equation}
All $C_s$ are horizontal over their substitutions by \eqref{eq:gauge}.
For a basis $v_i$ adapted to $F_\zeta$ with weights $b_i$,
\eqref{eq:hom} says that $z^{-b_i}Hv_i$ form a regular basis.
In this basis the connection matrix is diagonal with entries
$-b_i\,dz/z$. Thus the poles are logarithmic. The differential is
relative to the coefficient field. Its definition does not supply
a sheaf of absolute arithmetic differentials.

\secmark{A numerical criterion for subspace descent}{Subspace descent}\label{sec:weak}

For an $A_p$-invariant subspace $W\subset E_{\Q_p}$ put
\[
 t_{N,p}(W)=v_p(\det(A_p|W)),\qquad
 t_{H,p}(W)=\sum_{i\ge1}\dim_{\Q_p}(W\cap\Fil_p^i).
\]
For a rational subspace invariant under all $A_s$ we use the same
symbols after extension to $\Q_p$.

\begin{theorem}[Admissibility and descent]\label{th:admissible}
For each $p$ and each $A_p$-invariant $W\subset E_{\Q_p}$,
\begin{equation}\label{eq:wa}
 t_{H,p}(W)\le t_{N,p}(W),\qquad
 t_{H,p}(E_{\Q_p})=t_{N,p}(E_{\Q_p}).
\end{equation}
The image of Corollary~\ref{cor:rigid} consists precisely of the
rational subspaces stable under all $A_s$ for which equality holds
at every $p$. In particular the subspace over $K$ corresponding
to such a $W$ is unique.
\end{theorem}

The inequalities are the usual weak admissibility inequalities.
We give a direct proof that also controls denominators simultaneously
at all primes, including $2$.

\begin{proof}
\smallhead{The exterior vector}
Write $d=\dim W$, $n=t_{N,p}(W)$, $t=t_{H,p}(W)$ and
$\alpha=\det(A_p|W)$. Let $w$ be a nonzero constant vector in
$\bigwedge^d W$. Set $f=(\bigwedge^d H)w$. At a primitive
$p^j$-th root its order, the minimum of the orders of its coordinates,
is exactly $t$. To see this, choose a basis of $W$ adapted to
$W\cap F_\zeta^i$ and extend it to an adapted basis of $E_L$.
The regular basis after \eqref{eq:connection} gives the assertion
since $A_p^j W=W$. This also proves the equality for the full space.

The series $J$ is meromorphic on the disc, with a simple pole at
each of these roots and no other poles. Indeed successive $p$-th
powers enter the neighbourhood on which the logarithm and exponential
are inverse. Thus the kernel of the logarithm there and the identity
$\log(q^{p^a})=p^a\log q$ give precisely the indicated zeros of
$\log q$ besides $q=1$. The derivative is $1/q$. It follows that
$g=J^t f$ is analytic on the open disc. Equivalently, on each closed
subdisc one divides out the finitely many cyclotomic factors there.
The Frobenius equation becomes
\begin{equation}\label{eq:norm}
             (\textstyle\bigwedge^d C_p)\psi_p g
                      =\alpha\,p^{-t} P_p^t g .
\end{equation}

\smallhead{The Gauss norm}
Denote the maximum of the coordinate Gauss norms at radius $\rho$
by $|\,\cdot\,|_\rho$. For
$p^{-1/(p-1)}<\rho<1$ we have
$|P_p|_\rho=\rho^{p-1}$ and $|\psi_p h|_\rho=\rho^p$.
The matrix on the left of \eqref{eq:norm} has norm at most one,
so multiplicativity of scalar Gauss norms gives
\[
 p^{t-n}\rho^{(p-1)t}|g|_\rho
       \le |g|_{\rho^p}\le |g|_\rho .
\]
Letting $\rho$ tend to one proves $t\le n$. If $t=n$, iterate
until $\rho^{p^a}\le p^{-1/(p-1)}$ for the first time.
The accumulated factor on the right is
$\rho^{-t(p^a-1)}\le p^{pt/(p-1)}$. Thus $g$ has bounded
coefficients, or equivalently $g\in R_p[1/p]^{\binom rd}$.

\smallhead{Sufficiency over the fraction field}
Take $W$ rational and choose $w$ primitive and integral.
If there is equality at every prime, let $\mathbf t=(t_{H,p}(W))_p$
and take the rational series $B_{\mathbf t}$ in \eqref{eq:Bline}
for that profile. The profile has finite support since
$t_{H,p}(W)=0$ off $S$. The vector
\[
                G=B_{\mathbf t}(\textstyle\bigwedge^d H)w
\]
is locally a unit times the preceding $g$, and is integral outside
$S$ by Theorem~\ref{th:glue}. Hence one positive integer clears all
its denominators. Its entries belong to $R\otimes_\Z\Q\subset K$.
The Pl\"ucker relations hold over $\Q((h))$ and therefore over
$K$. Dividing by any nonzero Pl\"ucker coordinate gives the desired
$K$-subspace. Its stability follows after extending the field.

\smallhead{Necessity}
Conversely take an invariant $K$-space with normalized image $W$.
A primitive Pl\"ucker vector $w'\in R^{\binom rd}$ exists by
clearing denominators and removing all common height-one factors.
Here $R$ is factorial. Indeed it is regular of dimension two with
maximal ideals $(p,h)$, and every invertible module is free by
reduction modulo $h$ and Nakayama's lemma. Equivalently use that
regular local rings are factorial and the Picard group is zero.
In particular $w'(0)\ne0$.

The vector $\psi_p w'$ is still primitive. A height-one prime
containing its entries would contract under $\psi_p$ to a prime
of height two, hence would contain $\ell$ and $hP_p$ for some
prime $\ell$. A height-one prime containing $\ell$ is $(\ell)$,
which does not contain $hP_p$. Now write
\[
       (\textstyle\bigwedge^d C_p)\psi_p w'=a_p w'.
\]
Primitivity gives $a_p\in R$, and the matrix on the left is
invertible away from $P_p$. Thus $a_p$ is a unit times a power of
$P_p$. The reduction $w'(0)$ spans the same line as $w$, since
$H(0)=1$. Consequently $a_p(0)=\alpha$ and the exponent is $n$.
Writing $w'=b f$ gives
$\psi_p b/b=a_p/\alpha$, with $b(0)\ne0$.
Then $b/(b(0)J^n)\in1+hR_p$ by the recursion with divisors
$p^i-1$, applied to the integral unit
$(a_p/\alpha)/(P_p/p)^n$. These meromorphic identities hold
on the entire open disc since they agree at zero. At a primitive
$p$-th root, regularity of $w'$ now gives $t-n\ge0$. This proves
necessity and completes the proof.
\end{proof}

\begin{corollary}[Rational maps]\label{cor:maps}
For $M,M'\in\cG$ the map on fibres identifies
$\Hom_{\cG}(M,M')\otimes\Q$ with the rational maps $f:E_\Q\to E'_\Q$
commuting with all $A_s$ and preserving all the filtrations
$\Fil_p^\bullet$.
\end{corollary}
\begin{proof}
An integral map preserves \eqref{eq:Wachfil}. Conversely use the
graph of $f$. Its induced filtration is the filtration of $E$
because $f$ preserves it, so there is equality at all primes.
For this graph the vector $G$ in the proof has as coordinate on
the first factor $B_{\mathbf t}\det H$ up to a nonzero rational
constant. This is a unit in $R$ after normalizing the constant
to one. Indeed $\det B$ for $M$ satisfies \eqref{eq:Bline} up to
a unit, since the determinant signs cancel in
$\det C_s/\det A_s$. Each entry of $H'fB$ is, up to sign, the ratio of a one-row
replacement Pl\"ucker coordinate to this one. Thus they have one common integer denominator. Clearing it
gives a morphism in $\cG$.
\end{proof}

\subsection{The isogeny category}\label{sec:isog}

We now identify the essential image over $\Q$. This step uses two
substantial local theorems. All the preceding results, including the
inequalities and the criterion of Theorem~\ref{th:admissible}, were
obtained without those theorems.

\begin{definition}
Let $\cF_S$ consist of finite dimensional rational spaces $V$ with
commuting $A_p\in\GL(V)$ for $p\in S$, each with integral
characteristic polynomial and $|\det A_p|=p^{k_p}$ for some
$k_p\ge0$. At each $p\in S$ give $V_{\Q_p}$ a decreasing,
eventually zero filtration with $\Fil_p^0=V_{\Q_p}$. Require
\eqref{eq:wa} for every local $A_p$-invariant subspace and require
$A_\ell$ to preserve $\Fil_p^\bullet$ for $\ell\ne p$.
Morphisms are rational intertwiners preserving all filtrations.
\end{definition}

\begin{theorem}[Rational description]\label{th:iso}
The fibre with its endomorphisms and filtrations gives a tensor
equivalence
\[
                        \cG_S\otimes\Q\simeq\cF_S .
\]
On the left one tensors the morphism groups with $\Q$.
\end{theorem}
\begin{proof}
The functor lands in $\cF_S$ by Theorem~\ref{th:admissible} and
\eqref{eq:Wachfil}. It is fully faithful by Corollary~\ref{cor:maps}.
Tensor compatibility follows from the adapted bases in
\eqref{eq:hom}. For essential surjectivity fix $V\in\cF_S$.

\smallhead{The local representation and its lattice}
Fix $p\in S$, put $D_p=V_{\Q_p}$ and give $D_p$ Frobenius
$A_p$ and zero monodromy. Over $\Q_p$ the coefficient Frobenius
on the maximal unramified subfield of the base is the identity.
Thus \eqref{eq:wa} tests exactly the subobjects in the
weak admissibility criterion. Colmez and Fontaine
\cite[Theorem A, Proposition 4.2 and Theorem 4.3]{CF}
give a semistable representation $U$ with filtered module
$D_p$. It is crystalline since $D_{\rm cris}(U)$ is the kernel
of monodromy on $D_{\rm st}(U)$. If $\Fil_p^{b+1}=0$, the
Hodge--Tate weights in Berger's convention belong to $[-b,0]$.

By full faithfulness the $A_\ell$ for $\ell\ne p$ give commuting
Galois-equivariant automorphisms of $U$. In fact they commute with
$A_p$ and preserve each filtration step, hence carry it onto itself
by invertibility. Their monic characteristic polynomials on $V$
annihilate the lifted operators by faithfulness, and have $p$-unit
constant terms. Consequently the $\Z_p$-algebra generated by these
operators and their inverses is finite over $\Z_p$. Apply it to
any Galois-stable lattice in $U$, which exists by compactness, to
obtain a lattice $T_p$ preserved in both directions by all the
operators.

\smallhead{The integral local module, including the prime two}
Apply \cite[Proposition II.1.1, Definition III.4.1 and
Proposition III.4.2]{Ber} to $T_p\subset U$, with residue field
$\F_p$ and base field $\Q_p$. The inputs here are the construction
for a crystalline representation of nonpositive Hodge--Tate
weights and its integral lattice statement. In Berger's notation
$\pi=h$, $\mathbf A_F^+=R_p$ and his element
$\varphi(\pi)/\pi$ is our $P_p$. We obtain a free
$N_p=N(T_p)$, with the full cyclotomic action trivial modulo $h$,
and commuting Frobenius satisfying
\[
           P_p^b N_p\ \subseteq\ R_p\varphi_p(N_p)
                         \ \subseteq\ N_p .
\]
The action is continuous for the weak topology, which on
$R_p$ is the $(p,h)$-adic topology. Each lifted automorphism
acts on $N_p$ by functoriality, or by uniqueness of the submodule
in \cite[Proposition II.1.1]{Ber} applied to its image. The
additional \'etaleness condition of
\cite[correction to Definition III.4.1]{BerErr} holds here.
Indeed $P_p\equiv h^{p-1}\bmod p$ is a unit in the $p$-adic
completion of $R_p[1/h]$, so the extended integral module has
invertible linearized Frobenius.

At $p=2$ these statements use $P_2=h+2$ and the group
$\Gamma_2=\{\pm1\}\times(1+4\Z_2)$. In particular the involution
$h\mapsto(1+h)^{-1}-1$ acts on the same integral module as
$h\mapsto(1+h)^5-1$. The construction uses the entire group in
\cite[Proposition II.1.1]{Ber}. We neither choose a generator
of $\Z_2^\times$ nor take a projection by division by two.
The odd-prime convention in \cite{Abh} is unnecessary for
this construction.

\smallhead{Comparison of filtrations}
For clarity we detail the reduction step of
\cite[Theorem III.4.4]{Ber} with \cite[correction to Theorem
III.4.4]{BerErr}. Write $N=N_p[1/p]$ and let $\mathcal R^+$
denote the ring of $\Q_p$-series converging on the open unit
disc. Put $\mathcal N=\mathcal R^+\otimes_{R_p[1/p]}N$ and
\[
 \mathcal F^i=\{x\in\mathcal N:\varphi_p(x)\in P_p^i\mathcal N\}.
\]
The period-ring input in \cite[Proposition II.2.1 and proof
of Theorem III.4.4]{Ber} identifies $D_{\rm cris}(U)$ with
$\mathcal N^{\Gamma_p}$ and its $i$th filtration step with
$D_{\rm cris}(U)\cap\mathcal F^i$. Reduction modulo $h$
is injective on the invariants. Indeed on
$h^j\mathcal N/h^{j+1}\mathcal N$ a unit $a$ acts by $a^j$,
so an invariant of positive initial degree is impossible
for a nontorsion $a$. The reduction is then bijective by
dimension, and respects Frobenius.

The image of $\mathcal F^i$ in $\mathcal N/h\mathcal N=N/hN$
is exactly the right side of \eqref{eq:Wachfil}. For $i\ge1$
truncate in a module basis modulo $h^i$. The error lies in
$h^i\mathcal N\subset\mathcal F^i$ since $\psi_p(h)=hP_p$.
The Frobenius of the polynomial truncation belongs to
$N\cap P_p^i\mathcal N=P_p^iN$, by division by the distinguished
polynomial $P_p^i$ as in Section~\ref{sec:fil}. The case $i=0$
is immediate.

Conversely, an invariant $y$ with reduction in this image
lies initially in $\mathcal F^i+h\mathcal N$. For $j\ge1$,
$\gamma_a-a^j$ carries $\mathcal F^i+h^j\mathcal N$ into
$\mathcal F^i+h^{j+1}\mathcal N$. Here $\gamma_a$ denotes
the action of $a\in\Gamma_p$, and $\mathcal F^i$ is stable
because $\gamma_a(P_p)/P_p=\psi_p(u_a)/u_a$ with
$u_a=\gamma_a(h)/h$ a unit. On $y$ the operator acts by
$1-a^j$, invertible over $\Q_p$ for a nontorsion $a$.
Take $a=5$ at $p=2$ and $a=1+p$ otherwise. Iterating for
$1\le j<i$ gives $y\in\mathcal F^i+h^i\mathcal N=\mathcal F^i$.
This proves the required filtered comparison without any
integral division by $1-a^j$.

The integral fibre $E(p)=N_p/hN_p$ now gives a lattice
in $D_p$ stable under $A_p$ and all the other operators.
The two inclusions for $R_p\varphi_p(N_p)$ show that the
linearized determinant is a unit times a power of $P_p$, since
$P_p$ is prime. Evaluating at zero gives exponent $k_p$.
This verifies every local requirement of
Definition~\ref{def:local} without prescribing $E(p)$ in advance.

\smallhead{The common lattice}
To construct a full lattice $E^0\subset V$ stable under all $A_p$,
apply the ring $\Z[A_p:p\in S]$ to any full lattice.
This ring is finite as a $\Z$-module by the monic equations and
commutativity. Replace its completions
at $p\in S$ by $E(p)$. Explicitly take the intersection in $V$
of these local conditions and $E^0\otimes\Z_\ell$ off $S$.
A common integer bounds the new lattices above and below by scalar
multiples of the old one. The Chinese remainder theorem on the
resulting finite quotient shows that this intersection has precisely
the prescribed completions. It is stable under every $A_p$.
Theorem~\ref{th:glue} now gives the global object.
\end{proof}

The theorem uses rational local comparison and the existence of
compatible integral lattices. It makes no assertion that the integral
Wach functor preserves arbitrary short exact sequences of Galois
lattices. See also \cite[Remark 3.11]{Abh}. The shared vector space
and its commuting rational endomorphisms form part of the input.
No global Galois representation is asserted.

\subsection{A realization at infinity}\label{sec:infty}

An arbitrary series in $\Z[[h]]$ need have no positive complex radius
of convergence. A choice of basis resolves this issue for the systems
under consideration.

\begin{proposition}\label{prop:arch}
There is a basis lifting any given basis of $E$ in which $B$ and
$H$ are holomorphic inverses on $|h|<1$ over $\C$. The comparisons
there are holomorphic on the common domains $|h|<1$,
$|q^s-1|<1$. Every Euclidean metric on $E_\R$ determines a flat
Hermitian metric in this realization. In normalized coordinates
the comparison is the constant linear map $A_s$ on the fibres.
\end{proposition}
\begin{proof}
Start with the patching matrix $B$ in \eqref{eq:gauge}. Right
multiplication by $L\in1+hM_r(R)$ is an integral basis change.
In degree $n$ of the formal matrix logarithm $\log(BL)$, the
coefficient $L_n$ enters additively, with all other terms already
determined. Choose its entries in $\Z$ so that every coefficient
of the logarithm lies entrywise in $[-1/2,1/2)$. The logarithm now
converges on the indicated disc. Exponentiating it and its negative
gives the claimed matrices. The formula $C_s=H A_s\psi_s B$ gives
holomorphic representatives on the possibly disconnected common
domains, with the required germs at $q=1$. The Taylor series
of $C_s$ need not converge throughout. For instance the integral
gauge $B=(1-h)^{-1}$ on the trivial line gives
$C_2=(2-q)/(2-q^2)$. The point $q=1/2$ lies in the common
domain but outside the Taylor radius $\sqrt 2-1$. For any two
convergent choices the transition matrix $H_1 B_2$ is holomorphic
and has the prescribed formal expansion. The same holds for
morphisms in normalized coordinates.

Give a vector $x$ at $q$ the norm $\norm{B(q)x}_E$, using the
complexified metric. The transition maps are isometries, the
connection \eqref{eq:connection} is flat for this metric, and
\[
              \norm{C_s(q)x}_q=\norm{A_s B(q^s)x}_E .
\]
The real interval $0<q\le1$ is stable under every positive power,
so all comparisons are simultaneously defined there.
\end{proof}

This analytic construction transports the metric at the section.
It does not select that metric. In the applications below the
lattice of tensors with its Euclidean entry norm supplies the
metric and all the subspace and quotient norms.

\secmark{Extensions with one unit of weight}{Extensions}\label{sec:ext}

We begin with extensions of $\cL(p)$ by the trivial line.
Fix a prime $p$, put $P=P_p$ and abbreviate $\psi_p$
to $\psi$ in local computations. Write
\begin{equation}\label{eq:x}
 c_p=\begin{cases}p&p>2,\\4&p=2,\end{cases}
 \qquad
 X_p=\begin{cases}
 p-(1-\tfrac{p-1}{2}h)P&p>2,\\
 h^2&p=2 .
 \end{cases}
\end{equation}
In both cases $X_p\in h^2 R_p$ and $X_p(\zeta_p)=c_p$, where
evaluation at $\zeta$ means $q=\zeta$. Use $\triv$ for the trivial
line.

\begin{theorem}\label{th:ext}
In the exact category of Definition~\ref{def:global},
\[
 \Ext^1_{\cG}(\cL(p),\triv)
   \simeq \Z/(p-1)\Z\ \oplus\ \Z_p\ \oplus\
   \begin{cases}0&p>2,\\ \Z/2\Z&p=2.\end{cases}
\]
The three entries record a fibre extension, a value at the leg
and a possible integral unit-action class. The class $(0,1,0)$,
omitting the last entry for odd $p$, has a representative $\cE_p$
whose local Frobenius and unit actions at $p$ are
\begin{equation}\label{eq:localext}
 C_p=\begin{pmatrix}1&X_p\\0&P\end{pmatrix},\qquad
 C_a=\begin{pmatrix}1&U_a z_a\\0&U_a\end{pmatrix}
 \quad(a\in\Gamma_p),\qquad z_a\in h^2R_p .
\end{equation}
It is nonsplit over $K$ and even over $\Frac R_p$. It becomes
split over $\Q[[h]]$ as a global formal system.
\end{theorem}

\begin{proof}
\smallhead{The fibre}
Fix generators of the two ends of the extension. In a lifting
basis at $h=0$ the matrix at $p$ is
$\left(\begin{smallmatrix}1&b\\0&p\end{smallmatrix}\right)$.
Every other prime acts by a unipotent upper triangular matrix
commuting with it, hence by the identity. Changing the lift
changes $b$ by an element of $(p-1)\Z$. Locally at $p$ there is
a unique splitting of this fibre with the generators fixed, because
$p-1$ is a $p$-unit. In this splitting the local extension has
matrices as in \eqref{eq:localext}, with $X_p$ temporarily replaced
by $x\in hR_p$ and $z_a\in hR_p$. The reduction of $\Gamma_p$
is the identity. At all other primes the local lattice in the
rational normalization is standard.

\smallhead{The commutation equation}
Multiplying the two semilinear matrices gives
\begin{equation}\label{eq:diff}
         (\psi-P)z_a=\frac{\psi_a x}{\psi U_a}-x .
\end{equation}
The coefficient of $h$ on the left vanishes. On the right it is
$(a-1)x'(0)$, so $x\in h^2R_p$. At $\zeta_p$ the left hand side
is zero and $\psi U_a=1$. Thus $x(\zeta_p)$ is fixed by all
automorphisms of $\Q_p(\zeta_p)$ over $\Q_p$. It is integral, and
$h^2$ gives $v_p(x(\zeta_p))\ge 2/(p-1)$. In other words,
$x(\zeta_p)\in c_p\Z_p$. A further lift change by $y\in hR_p$
adds $(\psi-P)y$ to $x$ and leaves this evaluation unchanged.

Conversely, if $x\in h^2R_p$ has this constant value at all
primitive roots, the right side of \eqref{eq:diff} lies in
$P h^2R_p$. On $h^2R_p$ the operator $\psi-P$ is a bijection
onto $P h^2R_p$, since
\[
             (\psi-P)(hf)=hP(\psi f-f)
\]
and $\psi-1$ has inverse $-\sum_{j\ge0}\psi^j$ on $hR_p$.
The sum converges $(p,h)$-adically as the powers of $\psi$ send
$h$ to zero in that topology. Hence there is a unique $z_a$
in $h^2R_p$ and it depends continuously on $a$. Indeed substitution
is continuous modulo every power of $(p,h)$, division on the fixed
principal ideal is continuous, and the sum converges uniformly on
$hR_p$. The product of two such unit operators commutes with
Frobenius and again has its normalized upper entry in $h^2R_p$.
Uniqueness for $ab$ gives the group law. Taking $x=X_p$ proves
existence in \eqref{eq:localext}.

\smallhead{The residual class}
The coordinate in $\Z_p$ is $x(\zeta_p)/c_p$. Work first in
the local category at $p$, before integral gluing.
Subtract the multiple $x(\zeta_p)X_p/c_p$ of the displayed
extension, with its unit actions. The new $x$ lies in $Ph^2R_p$.
A unique shear in $h^2R_p$ kills it. What remains satisfies
$(\psi-P)z_a=0$, so $z_a=h d_a$ with $d_a\in\Z_p$.
The group law reads $d_{ab}=d_a+a d_b$. Commutativity gives
$d_a=(a-1)d$ for one $d\in\Q_p$. The condition that these
coefficients be integral says $d\in\Z_p$ at odd $p$, and
$d\in\tfrac12\Z_2$ at $2$. Shearing by $h u$, $u\in\Z_p$,
changes $d$ by $u$. This proves the asserted last summand.

The local computations in the uniquely split $p$-fibre are
independent of the integral lift of the quotient at zero. Conversely
one can prescribe $b$ and the computed local data independently,
identifying the $p$-fibre by that unique splitting and gluing by
Theorem~\ref{th:glue} with $S=\{p\}$. The maps from and to the
two lines glue as well. Addition of the upper entries represents
Baer addition, and the fibre splitting over $\Z_p$ is additive
in $b$. This proves the stated group isomorphism.

\smallhead{Nonsplitting}
In the standard basis of the fibre the filtration of $\cE_p$ is
\begin{equation}\label{eq:filstar}
 \Fil_p^1=\Q_p(e_p-c_p e_0),\qquad\Fil_p^2=0 ,
\end{equation}
where $e_0$ is in the subline. Indeed $\Fil_p^1=\{v\in E_{\Q_p}:C_p(\zeta_p)v=0\}$
by \eqref{eq:Wachfil}. The only possible invariant complement
on the fibre is $\Q e_p$. Its Hodge weight is zero and its Newton
weight is one, excluding descent by Theorem~\ref{th:admissible}.

For the stronger local assertion, a Frobenius splitting over
$\Frac R_p$ would give, up to sign, an element $y$ with
$\psi y-Py=X_p$. Its Laurent expansion at zero has no negative
terms, since $p^j-p\ne0$ for $j<0$, and $y(0)=0$. Thus $f=y/h$
is regular at zero and
\[
                   \psi f-f=\frac{X_p}{hP}.
\]
The right hand side has a pole at each primitive $p$-th root.
Since $\psi f$ is regular there, $f$ has a pole there. Inductively
it must have a pole at every primitive $p^j$-th root, since the
right hand side is regular at the higher roots and the power map is
\'etale there in characteristic zero. This contradicts Weierstrass
preparation applied to the denominator in $R_p$. The formal
splitting follows from Lemma~\ref{lem:normal} and the split fibre.
\end{proof}

\begin{example}[What the determinant misses at $2$]\label{ex:leg-two}
In the local basis of \eqref{eq:localext} over $R_2=\Z_2[[h]]$,
the extension $\cE_2$ and the split extension have respective
Frobenius matrices
\[
 C_2(q)=\begin{pmatrix}1&h^2\\0&1+q\end{pmatrix},
 \qquad
 C_2^{\mathrm{sp}}(q)=\begin{pmatrix}1&0\\0&1+q\end{pmatrix}.
\]
Both have determinant $1+q$ and specialize to
$\diag(1,2)$ at $q=1$. At the leg $q=-1$ their kernels are
\[
 \ker C_2(-1)=\Q_2(e_2-4e_0),\qquad
 \ker C_2^{\mathrm{sp}}(-1)=\Q_2 e_2 .
\]
Indeed $h=-2$ at the leg, so every upper entry in $h^2 R_2$
has value divisible by $4$, and $X_2=h^2$ attains $4$.
Theorem~\ref{th:ext} shows that $\cE_2$ remains nonsplit over $K$.
The determinant $1+q$ is computed in a basis over $R_2$.
Both global systems have determinant multiplicity one at $2$
and zero at every other prime. By Theorem~\ref{th:transc}, in
any basis over $\Z[[h]]$ their determinants at $2$ are
transcendental over $\Q(q)$.

The $\Z/2\Z$ summand of Theorem~\ref{th:ext} records a different
phenomenon. Its generator has $x=0$ and $z_a=h(a-1)/2$.
It has the same filtration as the split extension and splits
after inverting $2$.

For a vector $v$ in a free lattice, pushing out the subline by
$1\mapsto v$ replaces $h^2$ by the column $h^2v$. Its value
$4v$ at $q=-1$ recovers $v$ in the given frame.
Section~\ref{sec:flags} extends this construction to a chain
of lattice maps.
\end{example}

\secmark{Local shtukas and the effect of forgetting descent}{Local shtukas}\label{sec:local}

Let $C$ be the completed algebraic closure of $\Q_p$ and
$K_\infty$ the completion of $\Q_p(\mu_{p^\infty})$.
Choose compatible primitive roots and put
$\epsilon=(1,\zeta_p,\zeta_{p^2},\ldots)\in\cO_{K_\infty^\flat}$.
For $L=K_\infty$ or $C$ put $\Ai(L)=W(\cO_{L^\flat})$. With
Teichm\"uller brackets denoted by $[\,\,]$, specialize by
\begin{equation}\label{eq:untilt}
 q\longmapsto [\epsilon^{1/p}],\qquad
 h\longmapsto u=[\epsilon^{1/p}]-1,\qquad
 P_p\longmapsto \xi=\frac{[\epsilon]-1}{[\epsilon^{1/p}]-1}.
\end{equation}
The map converges for the weak topology, since $u$ modulo $p$ is
topologically nilpotent. It takes $\psi_p$ to Witt Frobenius
$\varphi$ and $\xi$ generates the kernel of Fontaine's map
$\theta:\Ai(L)\to\cO_L$, with $\theta(u)=\zeta_p-1$.
See \cite[Example 3.16]{BMS} and \cite[Example 6.2.4]{SW}.
We use the convention $\varphi(u)=\xi u$.

We use the convention of \cite[Definition 11.4.3]{SW}.
Frobenius pullback gives the convention with $\ph(\xi)$ of
\cite[Definition 4.22]{BMS}, as in \cite[Remark 11.4.6]{SW}.
For any effective system, the linearized Frobenius after this base
change is invertible away from $\xi$. This gives a finite free
Breuil--Kisin--Fargues module, abbreviated BKF. Over $C$ the
equivalence of Fargues \cite[Theorem 11.4.5]{SW} gives a local
shtuka with one leg at the untilt. In particular the length of
the determinant modification over $B_{\rm dR}^+(C)$ is $k_p$.
The normalized unit action for an object of $\cG$ supplies a
semilinear cyclotomic action. On extending to $\Ai(C)$ the
semilinear Galois action uses $\gamma_{\chi(\sigma)}$ on the
Wach factor and $\sigma$ on the coefficients, where $\chi$ is
the cyclotomic character. This is well-defined over the common
base by \eqref{eq:untilt}.

\begin{proposition}[A change in splitting behaviour]\label{prop:as}
The specialization of $\cE_p$ over $\Ai(K_\infty)$ is nonsplit
as a Frobenius extension, even after inverting $p$. Over $\Ai(C)$
it splits after forgetting the Galois action. It admits no
Galois-equivariant Frobenius splitting even after inverting $p$.
\end{proposition}
\begin{proof}
A splitting amounts, up to sign, to
\begin{equation}\label{eq:AS}
                 \varphi(y)-\xi y=X_p(u).
\end{equation}
Write $t=\epsilon^{1/p}-1$ in the tilt. Modulo $p$ we have
$\bar\xi=t^{p-1}$. On dividing by $t^p$ we obtain
\[
  (\bar y/t)^p-\bar y/t=
  \begin{cases}-t^{-1}-1/2 & p>2,\\ 1&p=2 .\end{cases}
\]
The field $K_\infty^\flat$ is the completed perfection of
$\F_p((t))$ by \cite[Example 6.2.4]{SW}, replacing the parameter
there by its $p$-th root. At $2$ the equation has no solution,
by valuation and reduction to $\F_2$. At odd $p$ a solution in
the completion could be approximated in some
$\F_p((t^{1/p^n}))$ with error of positive valuation. The resulting
error in the equation can be removed in that same complete field
because $z\mapsto z^p-z$ is surjective on the maximal ideal by
the convergent sum of iterated powers with a minus sign. Modulo
this map $t^{-1}$ is equivalent to $(t^{1/p^n})^{-1}$. A simple
pole cannot occur in its image, since a pole of order $b>0$
produces one of order $pb$.

If a solution has a denominator $p^m$ with $m>0$, multiply by
$p^m$ and reduce. The homogeneous solutions modulo $p$ are
exactly $\F_p t$. Subtracting a corresponding $\Z_p$-multiple
of $u$ from $p^m y$ and dividing by $p$ reduces the denominator.
This proves the assertion over $K_\infty$. Over $C$ one solves
the monic polynomial modulo $p$ in $\cO_{C^\flat}$ and repeats
for each $p$-adic digit, obtaining an integral solution.

For the equivariant assertion the subgroup fixing all $p$-power
roots of unity acts trivially on the chosen basis. Its fixed ring
in $\Ai(C)[1/p]$ is $\Ai(K_\infty)[1/p]$. Indeed the fixed
field in $C$ is $K_\infty$ by the Ax--Sen--Tate theorem
\cite{Ax}. Take fixed elements in the multiplicative inverse
limit description of the tilt and then in Teichm\"uller expansions.
An equivariant solution would therefore contradict the first part.
\end{proof}

There is a general reason for the splitting over the algebraically
closed field.

\begin{proposition}\label{prop:split}
Every extension of two positive lines in $\cG$ splits as an
extension of BKF modules after specialization to $\Ai(C)$ and
forgetting descent data.
\end{proposition}
\begin{proof}
Work in the local Tate bases and let $k,l$ be the weights of the
subline and quotient. Write $x$ for the upper entry of Frobenius,
$P=P_p$ and $r=\min(k,l)$. If $x\ne0$, let $j$ be its $P$-order.
For $a>1$ congruent to $1$ modulo $p$, the commutation with
$\gamma_a$ gives
\[
    x\,\psi_p(U_a^l)\equiv U_a^k\psi_a x\pmod{P^r}.
\]
Indeed $\psi_a P/P=\psi_p U_a/U_a$ is a unit. If $j<r$, divide
by $P^j$ and evaluate at $\zeta_p$. There $U_a=1/a$,
$\psi_p U_a=1$ and $\psi_a P/P=a$. The nonzero residue would
equal $a^{j-k}$ times itself, a contradiction. Thus $P^r\mid x$.

After specialization the equation for the shear is
$\xi^{k-r}\varphi(y)-\xi^{l-r}y=b$ for integral $b$.
For $k\le l$ solve the monic reduction over $\cO_{C^\flat}$.
For $k>l$ use the strict contraction
$z\mapsto\bar\xi^{k-l}z^p-\bar b$ on the valuation ring.
In both cases lift one $p$-adic digit at a time. This gives
the splitting.
\end{proof}

\subsection{The elementary modification at the section}

Let $\cE_p^\circ$ be the inverse image in $\cE_p$ of the
$p$-eigenline of its fibre at zero. Thus in a basis adapted to the
split fibre we replace $e_0$ by $h e_0$ and keep the quotient
generator. This is intrinsic to the split fibre and gives
\begin{equation}\label{eq:boundary}
 0\longrightarrow\cT\longrightarrow\cE_p^\circ
    \longrightarrow\cL(p)\longrightarrow0,\qquad
 C_p^\circ=\begin{pmatrix}P_p&X_p/h\\0&P_p\end{pmatrix}
 \quad\text{locally at }p .
\end{equation}
The comparisons are integral because the chosen fibre line is
invariant. Over $\Ai(C)$ the upper entry reduces modulo $\xi$ to
\begin{equation}\label{eq:residue}
                    \frac{c_p}{\zeta_p-1}\in\cO_C\setminus\{0\}.
\end{equation}
A shear changes the upper entry by a multiple of $\xi$.
Consequently this extension remains nonsplit even after forgetting
descent and inverting $p$. Over $B_{\rm dR}^+$ its elementary
divisor exponents are $0,2$ since the upper entry is a unit there
and the determinant has order two. The precise $p$-adic size of
\eqref{eq:residue} is recorded over $\cO_C$ and is lost if one
retains only those two exponents.

Pushing out by $\cT=(h)\hookrightarrow\triv$ recovers $\cE_p$.
The full comparison on $\cT$ has weight one at every prime.
In particular $\cE_p^\circ$ lies in the effective category, but
outside $\cG$. Its uncorrected sum of determinant degrees is
infinite. In the applications we keep the finite-degree object and
its elementary modification together.

\secmark{An ordinary subcategory and its operators}{Ordinary objects}\label{sec:ordinary}

Here we describe one part of the isogeny category in which the
maps between the members of a flag become particularly simple.
For a multi-index $\nu\in\NN^S$ write $\nu_p$ for its component
at $p$ and $\mathbf e_p$ for the unit multi-index. We include
zero in $\NN$. Say that $V$ in $\cF_S$ is \emph{ordinary} in the
following restricted sense. We require
\begin{equation}\label{eq:ordinary}
 V=\bigoplus_{\nu}V_\nu,\qquad A_p|V_\nu=p^{\nu_p},\qquad
 \dim\Fil_p^i=\sum_{\nu_p\ge i}\dim V_\nu .
\end{equation}
Only finitely many summands are nonzero. Put
$V_{p,\ge i}=\bigoplus_{\nu_p\ge i}V_\nu$ and use analogous
notation for the other inequalities. Here scalars are extended
to $\Q_p$ when appropriate. The condition combines split
simultaneous Frobenius eigenspaces with equality of the local
Hodge and Newton polygons. It is an extra hypothesis.

\begin{theorem}[Description by lowering operators]\label{th:ordinary}
The full ordinary subcategory is tensor equivalent to the category
of finite dimensional multigraded rational spaces of the above
form with arbitrary maps
\begin{equation}\label{eq:operators}
 N_{p,j}: V_\nu\otimes\Q_p\longrightarrow
              V_{\nu-j\mathbf e_p}\otimes\Q_p,\qquad p\in S,\ j\ge1 ,
\end{equation}
where targets of negative weight are zero. Morphisms are graded
rational maps commuting with these operators locally. The tensor
law is
\[
 N_{p,j}^{V\otimes V'}=N_{p,j}^{V}\otimes 1+1\otimes N_{p,j}^{V'} .
\]
An invariant subspace over $K$ is equivalent to a graded rational
subspace preserved by all the operators in \eqref{eq:operators}.
\end{theorem}
\begin{proof}
Fix $p$. For $W=V_{p,<i}$, dimension alone gives
\[
 \dim(W\cap\Fil_p^b)\ge
 \max(0,\dim W+\dim\Fil_p^b-\dim V)
       =\sum_{b\le\nu_p<i}\dim V_\nu\quad(b\ge1).
\]
The right sides sum to $t_{N,p}(W)$. Weak admissibility forces
equality term by term. In particular
$V_{\Q_p}=V_{p,<i}\oplus\Fil_p^i$ for all $i$.
There is a unique lower weight unipotent $U_p$ inducing the
identity on graded pieces and carrying $V_{p,\ge i}$ onto
$\Fil_p^i$ simultaneously. Indeed lift each vector of exact
weight $i$ uniquely into $\Fil_p^i$ by adding terms of lower
weight. The other $A_\ell$ preserve the filtration and the
weight spaces, so they commute with this lift. Consequently
$\log U_p=\sum_{j\ge1} N_{p,j}$ has the stated degrees. These
are finite nilpotent series.

Conversely, given arbitrary maps as in \eqref{eq:operators}, set
\begin{equation}\label{eq:filN}
 \Fil_p^i=\exp\left(\sum_{j\ge1} N_{p,j}\right)V_{p,\ge i}.
\end{equation}
For an $A_p$-invariant $W$ projection to weights at least $i$
embeds $W\cap\Fil_p^i$ into $W\cap V_{p,\ge i}$, because $W$ is
graded by the $p$-weight. Summing proves weak admissibility.
Equality holds exactly when every such projection is onto.
By the uniqueness of the lifts this says $U_p W=W$, equivalently
that all homogeneous parts of its logarithm preserve $W$.
Use Theorem~\ref{th:admissible} for simultaneous subspace descent.
Over $\Q$ simultaneous eigenspace projections are polynomials
in the commuting $A_\ell$.

A graded map $f$ preserves filtrations if and only if $U_p'^{-1}fU_p$
preserves the descending weight filtration. The latter map is
lowering with degree-zero part $f$, so this is equivalent to
$U_p'^{-1}fU_p=f$. The uniqueness of the lifts gives $U_p\otimes U'_p$
on tensor products. Taking logarithms proves the tensor rule.
Finally Theorem~\ref{th:iso} realizes these data by integral
objects up to isogeny.
\end{proof}

There is no commutation condition between different primes in
\eqref{eq:operators}. Their coefficient fields are different. Even
if the maps are all rational, the data need not commute. For example
take one-dimensional spaces at weights $0,\mathbf e_p,\mathbf e_\ell$
and $\mathbf e_p+\mathbf e_\ell$. Give the two arrows along one
path from the highest weight to zero coefficient $1$, and the
other two coefficients $1$ and $2$. The two composites differ.
The endomorphisms $A_p,A_\ell$ still commute and
Theorem~\ref{th:iso} realizes the diagram up to isogeny.

\begin{corollary}\label{cor:extord}
Within the ordinary category, extensions of $\cL(d)$ by $\cL(e)$
up to isogeny have parameter space $\Q_p$ if $d/e=p^j$, $j\ge1$,
and are split otherwise.
\end{corollary}
\begin{proof}
Use the two graded lines. A nonsplit extension needs one nonzero
arrow from the quotient to the subline. Its degree determines both
$p$ and $j$, and its coefficient is arbitrary. For equal characters
the graded vector space itself splits and no lowering is possible.
\end{proof}

The assertion concerns extensions whose middle term is ordinary.
When the two weights agree, a nonsemisimple operator on the fibre
is excluded by \eqref{eq:ordinary}. The restriction is essential.

\subsection{The extension complex and the Witt character}\label{sec:complex}

The description by operators also specifies what can and cannot
be recovered from a Witt character. Use the abelian category of
Theorem~\ref{th:ordinary} with exactness on each graded rational
space. Kernels and cokernels are computed on the grading, because
extension to $\Q_p$ is exact. For objects $V,V'$ define the
two-term complex of rational vector spaces
\begin{align*}
 C^0(V,V')&=\bigoplus_\nu\Hom_\Q(V_\nu,V'_\nu),\\
 C^1(V,V')&=\bigoplus_{\nu,\,p\in S,\,j\ge1}
       \Hom_{\Q_p}\big((V_\nu)_{\Q_p},(V'_{\nu-j\mathbf e_p})_{\Q_p}\big),\\
 (\partial f)_{\nu,p,j}
       &=N'_{p,j}f_\nu-f_{\nu-j\mathbf e_p}N_{p,j}.
\end{align*}
The second sum is over the relevant multi-indices $\nu$, primes
$p\in S$ and $j\ge1$. The sum is finite after omitting zero terms,
although the local spaces generally have infinite rational dimension.

\begin{proposition}\label{prop:extcomplex}
The kernel and cokernel of $\partial$ give respectively $\Hom(V,V')$
and $\Ext^1(V,V')$ in the ordinary category. Higher Yoneda extensions
vanish. The rule
\begin{equation}\label{eq:K0}
 \mathcal W(V)=\prod_\nu(1-d_\nu z)^{\dim V_\nu},\qquad
                   d_\nu=\prod_{p\in S}p^{\nu_p},
\end{equation}
where $\mathcal W$ denotes the Witt character, gives an injective
ring homomorphism of its Grothendieck ring into $(\W(\Z),\star)$
with ordinary series multiplication as addition.
\end{proposition}
\begin{proof}
Split the underlying graded vector spaces of an extension. Its
off-diagonal operators are arbitrary entries in $C^1$ and a
change of splitting adds a coboundary. This proves the first
assertion and the Baer addition rule. A class on a graded
subobject in the first variable extends to the larger object,
since each off-diagonal map extends linearly over $\Q_p$ on its
source. Thus any splice of two short extensions is zero in
$\Ext^2$, by the Yoneda lifting criterion. Explicitly, in a splice
through $U\subset V_1$, pull the first extension back from an
extension of $V_1$. Its product with the second extension then
factors through the pushout of the second along $U\to V_1$,
which splits. Longer extensions are successive splices.

Filter $V$ by the sum of the weights at most $b$, increasing $b$.
Each operator strictly lowers that sum, so the quotients are direct
sums of graded lines with zero operators. Thus the dimensions
give the Grothendieck group freely on the weights, and tensor
product adds multi-indices. The Teichm\"uller rule for $\star$
proves multiplicativity in \eqref{eq:K0}. The parameters $d_\nu$
are distinct by unique factorization, so the finite products
with integral exponents are distinct as rational functions.
\end{proof}

Equivalently, writing $A=\prod_{p\in S}A_p$, the character is
$\det(1-zA)$ and its $m$-th ghost is $\operatorname{tr}(A^m)$.
For example $\cE_p$ and $\triv\oplus\cL(p)$ have identical
characters. Their difference as extensions is the nonzero class
in the cokernel above. These are extension groups of the ordinary
category, without a claim about a cohomology theory of an absolute
arithmetic curve.

\secmark{Pointed lattices and integral flags}{Integral flags}\label{sec:flags}

Let $E$ be free of finite rank over $\Z$, $v\in E$, and let $S$
be finite and nonempty. The flag constructions will use the
extensions of Section~\ref{sec:ext} with their subline and quotient
fixed. They have no automorphisms fixing both ends except the
identity, by Proposition~\ref{prop:hom}.

\subsection{An extension retaining a section}

Push out $\cE_p$ along $1\mapsto v$ into $E\otimes\triv$ for each
$p\in S$, then identify the copies of the latter via addition.
This gives a single extension
\begin{equation}\label{eq:J}
 0\longrightarrow E\otimes\triv\longrightarrow
 \cJ_S(E,v)\longrightarrow\bigoplus_{p\in S}\cL(p)
 \longrightarrow0 .
\end{equation}
One can also use different vectors $v_p\in E$ for the different
columns. We write $b_p$ for the vector at zero in the $p$-th
quotient, lifted by the simultaneous splitting on the fibre.
This splitting is unique by the distinct characters.

\begin{theorem}[Recovery of a pointed lattice]\label{th:pointed}
The assignment $(E,v)\mapsto\cJ_S(E,v)$ is fully faithful when
maps on the given quotient in \eqref{eq:J} are required to be
the identity. Its ordinary operators are
\begin{equation}\label{eq:star}
       N_{p,1}b_p=-c_p v,\qquad
       N_{p,1}|E=0,\qquad N_{p,1} b_\ell=0\quad(\ell\ne p).
\end{equation}
All higher operators vanish. Its invariant generic subspaces are
specified by $W\subset E_\Q$ and $I\subseteq S$, with
\[
           I\ne\varnothing\quad\Longrightarrow\quad v\in W .
\]
In module splittings obtained by pushout, the saturated submodule
is $(W\cap E)\otimes R$ together with the columns indexed by $I$.
For different vectors in the columns replace the implication
by $v_p\in W$ for every $p\in I$.
\end{theorem}
\begin{proof}
At $p$, the Frobenius on the column in question has upper entry
$X_p v$, and the other columns split locally, with their linear
actions of the other primes retained. This follows either from the
pushout or from the local data in Theorem~\ref{th:glue}. Formula
\eqref{eq:filstar} gives \eqref{eq:star}. An intertwiner over the
identity on the quotient induces a lattice map $f:E\to E'$.
Commutation with $N_{p,1}$ implies $f(v)=v'$. Conversely such a
map induces an intertwiner by pushout, unique by
Proposition~\ref{prop:hom}. This proves full faithfulness.
The graded invariant subspaces in Theorem~\ref{th:ordinary} are
exactly those described. In the indicated splittings the direct
sum of the respective lattice and columns is stable, since the
off-diagonal terms in each column are multiples of its vector.
It is a direct summand as an $R$-module and hence saturated.
\end{proof}

Let $g=\cont_E(v)$, the nonnegative generator of
$(\lambda(v):\lambda\in E^\vee)$. Set $v_p(0)=+\infty$ when
applied to the integer $g=0$. Define $\cJ_S^\circ(E,v)$ by taking
the inverse image of the sum of the lifted quotient lines in the
fibre at $h=0$. Its submodule is $hE\otimes R$, with $E$ here
viewed in a module splitting. The following formula involves
the chosen $p$-column alone, by pulling back along that summand.

\begin{corollary}[Integral measurement at the leg]\label{cor:value}
For $p\in S$, reduction in the elementary modification of the linearized
Frobenius modulo $\xi$ on the $p$-column gives the vector
\[
       r_p=\frac{c_p}{\zeta_p-1}v\quad\text{in }E\otimes\cO_C
\]
in the indicated frames. With the valuation of a vector defined
as the minimum of its coordinate valuations,
\begin{equation}\label{eq:recover}
            v_p(g)=v_p(r_p)-v_p(c_p)+\frac{1}{p-1}.
\end{equation}
The valuation is independent of integral bases and of the choice of
compatible roots. For $v\ne0$ this column is nonsplit as an
extension even over $\Ai(C)[1/p]$.
\end{corollary}
\begin{proof}
Apply \eqref{eq:boundary} and \eqref{eq:residue} to the pushout.
Both diagonal Frobenius maps vanish modulo $\xi$, so the induced
map from the pulled-back quotient into the submodule modulo $\xi$
is well-defined without choosing a lift. A change of generator can
only multiply the measured vector by a unit. The ideal of the
coordinates of $v$ is $g\Z_p$, and
$v_p(\zeta_p-1)=1/(p-1)$. This proves the formula and nonsplitting.
\end{proof}

\subsection{Recovering every quotient map}

Take a chain of saturated sublattices
$F_0\subseteq\cdots\subseteq F_b\subseteq E$, put
$E_i=E/F_i$, and let $v_i$ denote the image of $v$. All quotient
maps $E_i\to E_j$ for $i\le j$ induce commuting surjections of
\eqref{eq:J} and their elementary modifications. Their kernels on
\eqref{eq:J} are the trivial systems on $F_j/F_i$. Thus one
retains the entire diagram, including stages with $v_i=0$. If
$F_0=0$ the kernels recover the flag itself. This construction
uses no prior calculation of the contents $g_i$.

One may work with all finite nonempty $S$ at once. For $S\subset S'$
pull back the quotient in \eqref{eq:J} along the inclusion of its
$S$-summands to recover the earlier extension. This gives
compatibility without forming an infinite-rank vector bundle.
For one finite chain, the union of the supports of the nonzero
$g_i$ is finite, and a single sufficiently large $S$ suffices for
all nonzero finite orders. A zero section has infinite order in
\eqref{eq:recover} and is assigned no finite determinant divisor.

\begin{example}\label{ex:two}
In $E=\Z^2$ take $v=(2,6)$, $F_0=0$ and $F_1=\Z(1,0)$.
With $S=\{2,3\}$ the content goes from $2$ to $6$. At $3$ the
valuations of the modified vectors are $1/2$ and $3/2$.
At $2$ both are $2$. Formula \eqref{eq:recover} subtracts $1/2$
and $1$, respectively, so it recovers the jump at $3$ and the
absence of a jump at $2$. The map of the two systems is the
second-coordinate projection on their trivial parts. The two lines attached to the contents are
$\cL(2)$ and $\cL(6)$. There is no nonzero comparison-equivariant
map between them by Proposition~\ref{prop:hom}. The determinants
of the full pointed systems are both isomorphic to $\cL(6)$,
since the quotient in \eqref{eq:J} has the same two summands
in each system. They do not record the content jump.
\end{example}

\subsection{One object for an entire chain}\label{sec:single}

There is an alternative to retaining a diagram of objects. The
following integral construction puts all its arrows into one
object. It applies to arbitrary homomorphisms of free lattices
\begin{equation}\label{eq:chain}
 L_b\xrightarrow{d_b}L_{b-1}\xrightarrow{d_{b-1}}\cdots
           \xrightarrow{d_2}L_1\xrightarrow{d_1}L_0 .
\end{equation}
For a pointed flag begin with $\Z\xrightarrow{1\mapsto v} E$
and follow by the quotient maps, indexing from the right as in
\eqref{eq:chain}. No condition on consecutive composites is
required.

\begin{theorem}[Integral realization of a chain]\label{th:chain}
For any nonempty finite $S$ there is an object of $\cG_S$ with
framed fibre
\[
 V_\Z=\bigoplus_{\nu\in\NN^S,\ |\nu|\le b}L_{|\nu|}^{(\nu)} .
\]
The superscript denotes a copy. In the description of
Theorem~\ref{th:ordinary} its only operators are
\begin{equation}\label{eq:chainN}
 N_{p,1}|L_{|\nu|}^{(\nu)}
        =-c_p\,\nu_p\,d_{|\nu|}:
         L_{|\nu|}^{(\nu)}\longrightarrow L_{|\nu|-1}^{(\nu-\mathbf e_p)}
         \quad(\nu_p>0).
\end{equation}
They are zero for $\nu_p=0$. Consequently the integral arrows
are recovered by exact division. For a single prime the construction
is fully faithful on the category of chains of the fixed length.
\end{theorem}
\begin{proof}
Put $D_p=N_{p,1}/(-c_p)$ as in the proposed formula, defined
already on $V_\Z$. The $D_p$ commute, because lowering at distinct
primes applies the same two maps with the same product of
multiplicities in either order. For $r\le\nu_p$ one has on that copy
\[
       D_p^r/r!=\binom{\nu_p}{r}
                   d_{|\nu|-r+1}\cdots d_{|\nu|}.
\]
It vanishes for $r>\nu_p$. Thus $\exp(xD_p)$ is a polynomial
matrix over $\Z[x]$. Let $\Delta_p(t)$ act by $t^{\nu_p}$ on
each copy. The polynomial rule
\[
 \rho_p\begin{pmatrix}1&x\\0&t\end{pmatrix}
              =\Delta_p(t)\exp(xD_p)
\]
is multiplicative, since $D_p\Delta_p(t)=t\Delta_p(t)D_p$.
The rules for distinct $p$ commute. In global triangular bases of
$\cE_p$ reducing to the split frames write $C_s^{(p)}$ for their
comparison matrices. Then
\[
                  C_s=\prod_{p\in S}\rho_p(C_s^{(p)})
\]
is integral and satisfies \eqref{eq:cocycle}, including the
determinant condition by triangularity. The same polynomial rules
apply to changes of triangular basis fixing the generator of the subline and inducing the identity at the section. They give isomorphic framed systems.

At the prime $p$ all other extensions split locally in the
normalized basis, and their $p$-Frobenii are identity matrices.
Hence the local Frobenius matrix is
$\Delta_p(P_p)\exp(X_pD_p)$. On a vector $v$ of $p$-weight $j$,
the constant lift of $\exp(-c_pD_p)v$ has Frobenius divisible
by $P_p^j$ since the term lowered $r$ times has the factor
$P_p^{j-r}(X_p-c_p)^r$. Here $P_p$ divides $X_p-c_p$, also at $2$ where $h^2-4=(h-2)P_2$. This puts
$\exp(-c_pD_p)V_{p,\ge i}$ in $\Fil_p^i$ by \eqref{eq:Wachfil}.
The candidate dimensions sum over $i\ge1$ to the determinant
order, so all inclusions are equalities. This proves
\eqref{eq:chainN} without choosing any denominators in the
integral construction.

The copy $\nu=j\mathbf e_p$ alone suffices to read $d_j$ by
division by $-c_p j$. If $S=\{p\}$ a morphism on fibres is
graded and commutes with these arrows. Integrality makes it an
integral chain map. Conversely every integral chain map intertwines
the displayed polynomial matrices. Uniqueness follows from
Lemma~\ref{lem:normal}.
\end{proof}

For $b=1$ the construction with $L_1=\Z$ and $L_0=E$ is
\eqref{eq:J}. For general $b$ the separate arrows survive before
one takes determinants. The multiplicities $\nu_p$ in
\eqref{eq:chainN} are what make the divided powers integral.

\begin{corollary}[Reading every composite at a leg]\label{cor:single}
In the finite-support object of Theorem~\ref{th:chain} reduce the
linearized Frobenius at $p\in S$ modulo $\xi$. The result is a map
\[
 R^{\rm leg}_p: V_\Z\otimes\cO_C\longrightarrow
                   M\otimes_{R,q\mapsto\zeta_p}\cO_C
\]
since $\theta\varphi(q)=1$. On $L_a^{(\nu)}$ with $a=|\nu|$,
$j=\nu_p$, it is given, in the indicated local bases, by
\begin{equation}\label{eq:single}
            c_p^j\, d_{a-j+1}\cdots d_a
                  \quad\text{into }L_{a-j}^{(\nu-j\mathbf e_p)} .
\end{equation}
The empty composite is the identity. If $|S|\ge2$, all consecutive
composites can be read in this way at each $p\in S$.
\end{corollary}
\begin{proof}
The term in the Frobenius lowered $r$ times has coefficient
$P_p^{j-r}\binom jr X_p^r$. Exactly the term $r=j$ remains
modulo $P_p$. For a desired length $j\le a$ take
$\nu=j\mathbf e_p+(a-j)\mathbf e_\ell$ with any
$\ell\in S\setminus\{p\}$. This proves \eqref{eq:single}.
A change of integral target basis preserves the determinantal ideals
of the restriction to any specified source summand. Thus a minor
ideal of size $t$ of the composite is read with the known factor
$c_p^{jt}$.
\end{proof}

For the flag $0=F_0\subseteq\cdots\subseteq F_m$ of $E$, include
the initial arrow $\Z\to E$ in the count. Put $b=m+1$,
$L_b=\Z$ and $L_{b-1-i}=E/F_i$ for $0\le i\le m$.
Take $a=b$ and $j=i+1$. Assign the zero vector valuation
$+\infty$ also for a target of rank zero. Then
\[
 v_p(g_i)=v_p\big(R^{\rm leg}_p(1^{(\nu)})\big)-(i+1)v_p(c_p).
\]
A second prime may always be added. This reads all the local
contents for a fixed finite set directly on \emph{one} object
of $\cG_S$, with no elementary modification at the section.
The source summands are specified by the weight decomposition
of the framed fibre. Formula \eqref{eq:single} is not a statement
about the length of the unframed determinant.

\secmark{Integral diagrams and the eñe operations}{Diagrams and eñe operations}\label{sec:diagram}

The gluing theorem permits a variation of the chain construction.
There is an important difference between the global commuting
comparisons and the local lowering operators. Operators at distinct
primes are free to encode different paths.

\begin{theorem}[Realization of a grid]\label{th:grid}
Let $S$ be finite, and let $\nu$ range in a finite box
$\prod_{p\in S}\{0,\ldots,b_p\}$. Give a finite free lattice
$L_\nu$ at each vertex and an arbitrary homomorphism
\[
           d_{\nu,p}:L_\nu\longrightarrow L_{\nu-\mathbf e_p}
                                         \quad(\nu_p>0)
\]
on each descending edge. No equality around a square is required.
There is a fully faithful exact functor of these diagrams, with
vertexwise exact sequences, to $\cG_S$. Its ordinary operators are
$N_{p,1}|L_\nu=-c_p\nu_p d_{\nu,p}$ with all higher operators zero.
The integral fibre is the direct sum of the vertex lattices.
\end{theorem}
\begin{proof}
Give $L_\nu$ the scalar $A_p=p^{\nu_p}$ for each $p$. At $p$
fix all other coordinates and apply the one-prime construction
of Theorem~\ref{th:chain} along that string of vertices. Take
the direct sum over strings. Each $A_\ell$ with $\ell\ne p$ acts by
a constant $p$-unit on an entire string and therefore gives the
required lift in Definition~\ref{def:local}. Theorem~\ref{th:glue}
realizes these independent local systems over $R$. Formula
\eqref{eq:chainN} gives exactly the displayed operators. Only the
operators on the same string were used in constructing the local
Frobenius, which is why there is no square relation.

A morphism on the fibre is integral and graded, by the distinct
simultaneous characters. Commutation with the operators, followed
by cancellation of the nonzero integer $c_p\nu_p$, makes it a
diagram map. Conversely such a map acts on all strings by the
polynomial construction and descends uniquely. Exactness follows
by the direct sums on the fibres and the construction of
Theorem~\ref{th:glue}.
\end{proof}

\begin{corollary}[Two primes suffice]\label{cor:quiver}
Fix any two distinct primes. The category of representations
of any prescribed finite directed graph in finite free integral
lattices, allowing loops, parallel edges and prescribed relations,
has a fully faithful realization in $\cG_S$ for these two primes.
Weights at most two at the first prime and at most one at the
second suffice. Alternatively one can use only weights zero and
one at three primes.
\end{corollary}
\begin{proof}
First encode two endomorphisms $A,B$ of the same lattice $L$.
A $3$ by $2$ grid of vertices has seven edges. Place $L$ on every
vertex and identity arrows along a spanning tree of five edges.
Put $A,B$ on the two remaining edges in their prescribed directions.
An intertwiner must be the same map at every vertex, and precisely
the two endomorphism conditions remain. The three-dimensional
cube has eight vertices and twelve edges, so the same construction
works with its unused edges set to zero.

For a general finite graph subdivide every arrow by a distinct
new vertex carrying a copy of the source lattice. Use the identity
on the first half and the given map on the second half. Then no
ordered pair carries two arrows, even for original loops. On the
direct sum of the vertex lattices of the subdivided graph let $A$
be diagonal with distinct fixed integer labels on distinct vertices.
Let $B$ be the block matrix of all arrows, zero elsewhere.
An integral map commuting with the two labelled operators must be
block diagonal, since multiplication by the difference of two
distinct integers is injective on the groups of maps. Its equation
for $B$ is precisely commutation with every arrow. The identity
arrows force the copies to agree with the original maps.
This realizes the entire morphism set. Imposing relations merely
restricts the diagrams to be realized.
\end{proof}

\begin{addedcor}[One prime with a local parameter]\label{cor:oneprime}
The grid of Corollary~\ref{cor:quiver} has integral edge maps.
Allowing a fixed $p$-adic parameter in the local extension gives
a fully faithful exact realization of the same diagrams in
$\cG_{\{p\}}$ for any single prime $p$, with weights zero and one.
\end{addedcor}
\begin{proof}
Hensel's lemma at zero gives $\alpha\in p\Z_p$ with
$\alpha^3-\alpha=p$. The cubic is irreducible over $\Q$. A rational
root would be an integer $n$, whereas $6$ divides $n^3-n$ and
cannot divide $p$. Hence $1,\alpha,\alpha^2$ are independent
over $\Q$. For the pair $A,B$ on $L$ in the preceding proof put
\[
  D=1+\alpha A+\alpha^2B\in\Aut_{\Z_p}(L\otimes\Z_p).
\]
It is invertible since it reduces to the identity modulo $p$.
Take $E=L\oplus L$ with $A_p=\diag(1,p)$ in block notation.
On $E\otimes R_p$ take the local matrices
\[
  C_p=\begin{pmatrix}1&X_pD\\0&P_p\end{pmatrix},\qquad
  C_a=\begin{pmatrix}1&U_a z_aD\\0&U_a\end{pmatrix}
       \quad(a\in\Gamma_p).
\]
These are copies of \eqref{eq:localext} conjugated by
$\diag(D,1)$. Theorem~\ref{th:glue} applies with the indicated
identification of the fibre.

A morphism has integral fibre map $\diag(f_0,f_1)$ by the two
distinct eigenvalues of $A_p$. At $q=\zeta_p$ the source of the
linearized Frobenius is the fibre at $1$ after extension of
scalars, since $\zeta_p^p=1$. The fibre map must therefore carry
the kernel $\{(-c_pDv,v)\}$ into the corresponding kernel for $D'$.
Cancelling $c_p$ gives
\[
 f_0D=D'f_1
 \quad\Longleftrightarrow\quad
 \bigl(f_0=f_1=f,\quad fA=A'f,\quad fB=B'f\bigr),
\]
where $f=f_0$ and we compare coefficients over $\Q$.
Conversely $\diag(f,f)$ itself
intertwines all local matrices, and the lift is unique by
Lemma~\ref{lem:normal}. The graph construction and the two copies
of $L$ preserve vertexwise exactness on the fibre and on the
local modules. At fixed rank all these local Wach modules become
isomorphic on forgetting the identification with the common
integral fibre. The requirement that fibre maps come from the common
$\Z$-lattices recovers the arrows.
\end{proof}

This universality has a limitation. An artificial labelling by
vertices can store a large amount of linear algebra. A specific
arithmetic interpretation needs more than the existence of such
an encoding. For the chain in Theorem~\ref{th:chain}, the
measurements in \eqref{eq:single} give that additional information.

\subsection{The framed graph before taking content}

Here is a second way to make the distinction precise. Write
$A_N=\Z[Z]/(Z^{N+1})$ and let $F=1+f$ with $f\in ZA_N$.
The displacement of a graph in \cite[\S1]{FS} is
\begin{equation}\label{eq:disp}
           \partial_s(F)=F(Z^s)F(Z)^{-s}-1\pmod{Z^{N+1}} .
\end{equation}
One wants the content of its ordinary coefficient vector.
Divisibility in the additive group of Witt vectors can give a
different answer. For example $(1-Z)^p$ is divisible by $p$ in
that additive group. Its coefficient of $Z^p$ is a unit when $N\ge p$.

Let $E$ be free, $v\in E$, and let $P:E\to L$ be given in
integral bases by polynomials with integer coefficients of total
degree at most $b$. There is an integral map on tensor powers
\[
          \widetilde P:(\Z\oplus E)^{\otimes b}\longrightarrow L ,
          \qquad
          \widetilde P((1,v)^{\otimes b})=P(v).
\]
Choose an ordering for the variables in each monomial and use
the first coordinate for the remaining slots. Its restriction
to the permutation invariants is independent of these choices,
as each choice agrees on the orbit-sum basis. This uses no
division by $b!$.

\begin{proposition}[Polynomial evaluation at a leg]\label{prop:eval}
Use the pointed object $\cJ_S(\Z\oplus E,(1,v))$. In its $b$-th
tensor power apply the reduced Frobenius at $p\in S$ to
$b_p^{\otimes b}$, then apply $\widetilde P$ on the resulting
trivial part. The answer is
\[
                         c_p^b P(v)\quad\text{in }L\otimes\cO_C .
\]
Thus the $p$-order of the content of $P(v)$ is the measured
order minus $b\,v_p(c_p)$. The same statement applies to several
inputs by taking their direct sum.
\end{proposition}
\begin{proof}
The unmodified $p$-column at the leg sends $b_p$ to $c_p(1,v)$
by \eqref{eq:localext}. Both the linearized Frobenius and its
reduction commute with tensor product. Apply the integral map.
\end{proof}

In \eqref{eq:disp} one can take $b=N$ because
$(1+f)^{-s}=\sum_{j=0}^N\binom{-s}{j}f^j$ and every surviving
term of coefficient degree $a$ uses at most $a$ entries of $f$.
The same measurement works for truncated eñe multiplication.
Indeed factor a series successively as $\prod_{j\le N}(1-x_j Z^j)$.
Each $x_j$ is an integral polynomial in the preceding and current
coefficients. The product of two factors of indices $i,j$ is
\[
 (1-x Z^i)\star(1-y Z^j)=
        (1-x^{j/g}y^{i/g}Z^{ij/g})^g,\qquad g=\gcd(i,j),
\]
by ghosts over the torsion-free polynomial ring. Multiplying
these formulas gives integral coefficient polynomials, of degree
at most $2N$ in the two input lists together by weighted homogeneity.
Truncation of the outputs agrees at all levels. In this way the
graph and eñe equations can be evaluated before passing to the
ideals of their coefficients. The polynomial map acts on the
indicated fibre of a tensor power. We do not assert that a nonlinear
polynomial in the inputs is a linear morphism of comparison systems.

\begin{theorem}[Every truncation of the displacement]\label{th:trunc}
Suppose $F\in1+Z\Z[[Z]]$ has coefficient $-1$ at $Z$. For
$s>1$ and $N\ge1$ let $g_{N,s}$ be the positive generator of
the coefficient ideal of \eqref{eq:disp}. Then
\begin{equation}\label{eq:trunc}
 \boxed{\quad \log g_{N,s}=\log s-
     \sum_{\substack{d\mid s,\ d<s\\2\le d\le N}}\Lambda(d)
   =\Lambda(s)+
     \sum_{\substack{d\mid s\\N<d<s}}\Lambda(d) .\quad}
\end{equation}
Here $\Lambda$ is the von Mangoldt function. Each proper
prime-power divisor $p^j$ of $s$ removes exactly
$Z\cdot D_{p,j}=\log p$ when the truncation reaches it.
\end{theorem}
\begin{proof}
The coefficient of $Z$ is $s$, so consider only $p\mid s$.
Put $a=v_p(s)$ and
$j=\min(a,\lfloor\log_p N\rfloor)$, reducing $j$ to $a-1$ if
$s=p^a$ and $j=a$. We prove $v_p(g_{N,s})=a-j$.

For $1\le r\le p^a$ the formula
\[
  \binom{-s}r=(-1)^r\frac{s}{r}
                   \prod_{i=1}^{r-1}\frac{s+i}{i}
\]
has valuation $a-v_p(r)$, since $v_p(i)<a$ in the product.
The coefficient of $Z^{p^j}$ is unaffected by $F(Z^s)$ because
$p^j<s$. In the binomial expansion of $(1+f)^{-s}$ every
$r<p^j$, $r>0$, contributes a multiple of $p^{a-j+1}$ to this
coefficient. The term $r=p^j$ has valuation exactly $a-j$
since the leading coefficient of $f$ is $-1$. This gives the
upper bound. If $N<p^a$ the same expansion proves divisibility
of all the coefficients by $p^{a-j}$. For $N\ge p^a$ the only
remaining lower bound is when $s=p^a$, and then
$F(Z^{p^a})=F(Z)^{p^a}$ modulo $p$. Summation over the primes
gives \eqref{eq:trunc} by unique factorization. The geometric
interpretation follows from Proposition~\ref{prop:intersection}.
\end{proof}

For example, for $s=12$ the contents at $N=1,2,3,4$ are
$12,6,2,1$. For $s=8$ they are $8,4,4,2$. The remaining factor
at the end of the second list is the order of the final
prime-power intersection. The theorem evaluates all stages on
ordinary coefficients. The construction uses the frame to make that measurement.

\subsection{Euler exponents and the content of eñe powers}\label{sec:euler}

The linear coefficient in Theorem~\ref{th:trunc} fixes a
normalization. To see the effect of removing it, fix $N\ge1$
and $F\ne1$ in $1+ZA_N$. Use the coordinates
\[
 F=\prod_{n=1}^N(1-Z^n)^{b_n},\qquad
 x_n=\chi_n(F)=\sum_{d\mid n}d b_d,\qquad
 B_N(F)=\gcd_{n\le N}b_n,\quad G_N(F)=\gcd_{n\le N}x_n .
\]
The exponents $b_n$ are integers, obtained by matching the first
coefficient still undetermined at each step. These are exponents
of the fixed series $1-Z^n$. In the preceding factorization
$\prod(1-x_j Z^j)$ it was the argument in each factor that varied.
We take positive greatest common divisors and allow individual
entries to vanish.

\begin{theorem}[Prime displacement and iteration]\label{th:euler}
For every prime $p$, the ordinary coefficient content of
$\partial_p(F)$ satisfies
\[
                 v_p(g_{N,p})=1+v_p(B_N(F)).
\]
For every $m\ge1$ the $m$-fold eñe product satisfies
\[
 B_N(F)\,G_N(F)^{m-1}\ \mid\ B_N(F^{\star m})\
             \mid\ G_N(F)^m,\qquad
 \lim_{m\to\infty} B_N(F^{\star m})^{1/m}=G_N(F).
\]
\end{theorem}
\begin{proof}
Put $D=\partial_p(F)$. In $A_N$ the Frobenius congruence gives
$D\in pZA_N$. In $A_N\otimes\Q$ expansion of the logarithm gives
\[
 [Z^n]\frac1p\log(1+D)
   =\frac{x_n-\ind_{p\mid n}x_{n/p}}n
   =\sum_{\substack{d\mid n\\p\nmid n/d}}\frac d n b_d ,
\]
where a subscript $n/p$ contributes zero when $p\nmid n$.
The transformation on the right is triangular over $\Z_p$ with
unit diagonal. Hence the minimum valuation of its entries is
$v_p(B_N(F))$. In particular $D\ne0$. Let $a$ be the minimum
coefficient valuation of $D$. Every term $D^j/j$ has valuation
at least $ja-v_p(j)\ge a$. At the first degree attaining $a$ in
$D$, all terms with $j\ge2$ use only earlier coefficients, so
their valuations are strictly larger. This proves the first
formula, also at $2$.

Now put $y_n=\ind_{p\mid n}x_{n/p}$ with the same convention.
The triangular identity just proved reads
\[
 v_p(B_N(F))=\min_{1\le n\le N}
                 \{v_p(x_n-y_n)-v_p(n)\},
 \qquad v_p(0)=+\infty .
\]
The ghost rule replaces $(x_n,y_n)$ by $(x_n^m,y_n^m)$.
In $x_n^m-y_n^m$ the factor left after taking out $x_n-y_n$
is a sum of monomials of degree $m-1$ in multiples of $G_N(F)$.
This proves the first divisibility at every prime. Each ghost is
an integral combination of the exponents, so the second follows
from $\gcd_n x_n^m=G_N(F)^m$. Taking roots proves the limit.
\end{proof}

\smallhead{Two different primes}
Take $F=(1-Z^2)^3(1-Z^3)^2$ and $N\ge6$. Here $B_N=1$ and
$G_N=6$. The ordinary product expression for its eñe power is
\[
 F^{\star m}=(1-Z^2)^{3\cdot6^{m-1}}
             (1-Z^3)^{2\cdot6^{m-1}}
             (1-Z^6)^{(2^m-2)6^{m-1}} .
\]
Indeed the ghosts are $6$ on multiples of just one of $2,3$,
$12$ on their common multiples, and zero elsewhere. The third
factor records the mixed terms. The first two exponents already
force $B_N(F^{\star m})=6^{m-1}$ in view of the theorem.
For the normalization of Theorem~\ref{th:trunc}
both greatest common divisors are one. That theorem keeps the
additional information of the truncation level for composite
powers, used in the conductor interpretation of \cite[\S44]{AD}.

\secmark{Arakelov degree and the slope filtration}{Arakelov degree}\label{sec:HN}

Equip $M\in\cG$ with a Euclidean norm on $E_\R$. The degree used
here is the ordinary lattice degree plus the degree of the
finite modification divisor. For precision, subobjects for the
slope problem will be \emph{saturated invariant submodules}
\[
               X=M\cap W_K ,
\]
where $W_K$ is a comparison-invariant $K$-subspace. We write
$X_0=X/hX$ and denote by $W$ the corresponding rational space
in Corollary~\ref{cor:rigid}. A subscript $0$ means actual reduction,
without a second saturation in $E$.

\begin{lemma}\label{lem:sat}
The module $X$ is finite free, $X_0$ embeds in $E$ with span
$W$, and the induced comparisons make $X$ an object of $\cG$.
Its order at $p$ is $t_{N,p}(W)$.
\end{lemma}
\begin{proof}
The quotient $M/X$ is torsion-free, hence $X_0$ embeds in $E$.
It is a free $\Z$-module. Lift a basis to $X$. The lifts generate
by Nakayama since $h$ is in the Jacobson radical. A relation reduces
to zero coefficientwise modulo $h$, so divide by $h$ and repeat.
Separatedness proves independence. In the rational normalization
each lift has values in $W[[h]]$, and their specializations are
independent of the correct rank. This proves the assertion on
the span.

Every comparison preserves $X$ by saturation. At any height-one
prime $X$ is a direct summand, since a finite torsion-free module
over a discrete valuation ring is free. Its determinant vector
in $\bigwedge^{\rk X} M$ is therefore primitive. The necessity
argument of Theorem~\ref{th:admissible} shows that the determinant
of the restricted comparison at $p$ is a unit times
$P_p^{t_{N,p}(W)}$. Identity on the fibre off $S$ follows from
the injection at zero.
\end{proof}

\smallhead{The index at the section}
Theorem~\ref{th:admissible} determines which rational spaces descend.
For the degree we also need the lattice obtained by specializing the
descended submodule. Write $U=E\cap W$, $d=\rk X>0$ and choose a
generator $w$ of $\bigwedge^d U$. At a fixed prime $p$ set
\[
 e_p(X)=v_p([U:X_0]),\qquad k=t_{H,p}(W)=t_{N,p}(W),\qquad
 g=J^k(\textstyle\bigwedge^d H)w=\sum_{i\ge0}g_i h^i .
\]
Here $J=h/\log(1+h)$ and $H$ is the inverse normalization of $M$.
Thus $g$ can be computed from $M$ and $W$ before finding a basis of $X$.

\begin{addedthm}[Finite determination of the specialization index]\label{th:jetindex}
The jet through degree $k$ determines the index at $p$. More precisely,
\[
 \boxed{\quad e_p(X)=\min\{a\in\Z_{\ge0} \mid
      p^a g_i\in(\textstyle\bigwedge^d E)\otimes\Z_p
                    \text{ for }0\le i\le k\}.\quad}
\]
It suffices to test the multiples of $p-1$ in this interval.
For $k<p-1$ one has $e_p(X)=0$, and for $k=p-1$ one has
$e_p(X)\in\{0,1\}$. In all weights
\[
 \dim_{\F_p}\ker(X_0/pX_0\longrightarrow E/pE)
                       \le \left\lfloor\frac{k}{p-1}\right\rfloor .
\]

\end{addedthm}
\begin{proof}
\smallhead{Locating the largest denominator}
Let $w'$ be the determinant vector of a basis of $X$. It is primitive
by Lemma~\ref{lem:sat} and $w'(0)=\pm[U:X_0]w$. The scalar calculation
in the necessity part of Theorem~\ref{th:admissible} gives
\[
             w'=u\,p^{e_p(X)}g,\qquad u\in R_p^\times .
\]
In particular $G=p^{e_p(X)}g$ is integral and $\bar G$ is nonzero
modulo $p$. Let $r$ be the least exponent with nonzero coefficient
in $\bar G$. In \eqref{eq:norm} the factor $\alpha p^{-k}$ is a
$p$-adic unit. Modulo $p$ one has $\psi_p h=h^p$ and $P_p=h^{p-1}$.
The left side for $G$ has order at least $pr$ and the right side has
order $r+(p-1)k$. Thus $r\le k$. The coefficient $g_r$ already
requires the full power $p^{e_p(X)}$ to clear its denominators.

For every positive integer $a$ prime to $p$ and to the support of $M$,
\eqref{eq:gauge} and $\psi_a J=(\qint a/a)J$ give
\[
          (\textstyle\bigwedge^d C_a)\psi_a g=(\qint a/a)^k g .
\]
Apply this identity to $G$ and compare the terms of degree $r$
modulo $p$. Since $C_a(0)=1$, we obtain $a^r=1$ in $\F_p$.
All nonzero residues occur by the Chinese remainder theorem, so
$p-1$ divides $r$. This proves the jet formula with the reduced
set of tests. In particular $g_0=w$ suffices for $k<p-1$.

At degree $i>0$ the same identity expresses $(1-a^i)g_i$ as an
integral $p$-adic linear combination of the entries of earlier
coefficients. For $1\le i<p-1$ choose $a$ with $a^i\not\equiv1\bmod p$.
Induction gives integral coefficients through degree $p-2$. For
$i=p-1$ choose $a\equiv 1+p\bmod p^2$, still avoiding the support.
Then $v_p(1-a^{p-1})=1$, including for $p=2$. This proves the
assertion at the first possible defect.

\smallhead{Counting the lost directions}
Over $\F_p[[h]]$ the inclusion modulo $p$ is injective by saturation.
Choose Smith bases in which it sends $x_i$ to $h^{r_i}m_i$ for
$1\le i\le d$. Its maximal minors generate $(h^r)$, so
$\sum_i r_i=r$. Both comparisons at $a$ induce the identity
modulo $h$ in these bases. In the commutation relation for $x_i$,
compare the coefficient of $h^{r_i}m_i$. This gives
$a^{r_i}=1$ in $\F_p$, hence $p-1\mid r_i$ for each $i$.
The kernel on the section has dimension $\#\{i:r_i>0\}$, giving
the asserted bound.
\end{proof}

\begin{addedprop}[Individual weights]\label{prop:weightindices}
Let $\lambda_1\ge\cdots\ge\lambda_d$ be the weights of the induced
filtration on $W_{\Q_p}$, so $\#\{i:\lambda_i\ge b\}=
\dim(W_{\Q_p}\cap\Fil_p^b)$ for $b\ge1$. Order the Smith exponents
above decreasingly. Then
\[
             \sum_{i=1}^j r_i\le\sum_{i=1}^j\lambda_i
                     \qquad(1\le j\le d).
\]
In particular specialization is saturated at $p$ in every rank
when the largest weight is less than $p-1$.
\end{addedprop}
\begin{proof}
The filtration of $X$ maps into the induced filtration by
\eqref{eq:Wachfil}. Their total weights are both $k$, so they
agree. Write $C_{p,X}$ for the comparison matrix on $X$. Its
elementary divisor exponents at $P_p$ are the $\lambda_i$.
Indeed at a primitive $p$-th root the identity
$H_X=C_{p,X}\psi_p(H_X)A_{p,X}^{-1}$ has an invertible right
factor after $C_{p,X}$, and Proposition~\ref{prop:fil} gives the
exponents of $H_X$ there. The parameter $P_p$ has a simple zero
there, and divisibility of the minors over $R_p$ follows by
division by the distinguished polynomial as in \eqref{eq:Wachfil}.
Thus for $b=\sum_{i=1}^j\lambda_i$ the matrix
$P_p^b\bigwedge^j(C_{p,X}^{-1})$ is integral, since the determinant
of $C_{p,X}$ is a unit times $P_p^k$.

Let $D$ be the matrix of the inclusion modulo $p$ and write
$D_j=\bigwedge^j D$. Over $\F_p((h))$ the least pole bound of a
left inverse $L$ of $D_j$ is $c=\sum_{i=1}^j r_i$, directly from
the Smith bases. The least bound for $\psi_p D_j$ is therefore $pc$.
But $\bar C_p\psi_p D=D\bar C_{p,X}$ gives a left inverse
\[
       (\textstyle\bigwedge^j\bar C_{p,X}^{-1})\,L\,
                             (\textstyle\bigwedge^j\bar C_p)
\]
of $\psi_p D_j$ with pole bound $(p-1)b+c$ when $L$ attains $c$.
Hence $pc\le(p-1)b+c$, as required.
\end{proof}

The line of Section~\ref{sec:torsion} generated by $(p,u)^t$,
with $u=h^{p-1}$ times a unit, has $k=r_1=p-1$ and $e_p(X)=1$.
Direct sums of these inclusions attain the dimension bound in
arbitrarily large rank. In general the index contributes to the
covolume through
\[
                \log\vol(X_0)=\log\vol(U)+\sum_p e_p(X)\log p .
\]

Define, with $\vol$ taken in the real span and $\vol(0)=1$,
\begin{equation}\label{eq:degree}
 \delta(X)=\sum_p t_{N,p}(W)\log p-\log\vol(X_0),\qquad
 \mu(X)=\frac{\delta(X)}{\rk X}\quad(X\ne0).
\end{equation}
The first term also equals $\sum_p t_{H,p}(W)\log p$ by descent.
It is the sum of the lengths of the determinant modifications
weighted by $\log p$. A metrized $\cL(d)$ with frame length $D$
has degree $\log d-\log D$. A change of lattice by an additional
index must therefore be accounted for only once.

For $A\subseteq B$ among these submodules, define the rank and
degree of the interval $B/A$ by subtraction. This convention is
also meaningful when $B/A$ is torsion-free but fails to be locally
free over $R$. At the section its archimedean contribution is
$-\log\vol$ of the free image in the quotient metric plus the
logarithm of the order of the torsion in $B_0/A_0$. This follows
by inserting the saturation of $A_0$ in $B_0$ and factoring
covolumes. In a strict short exact sequence with induced metrics
there is no such torsion and degrees are additive.

\begin{theorem}[Intersection formula]\label{th:angle}
Let $X,Y$ be saturated invariant submodules,
$I=X\cap Y$, $Z'=(X+Y)^{\sat}$ and $C'=Z'/(X+Y)$.
Let $\sin\Theta$ be the product of the sines of the principal
angles between the real spans of $X_0$ and $Y_0$ after removing
their common subspace orthogonally. An empty product is one.
Put $\mathcal K=C'[h^\infty]$. Then
\begin{align}
 \delta(Z')+\delta(I)-\delta(X)-\delta(Y)
 &=\log\frac{|C'/h C'|}{|C'[h]|}-\log\sin\Theta\notag\\
 &=\log |(C'/\mathcal K)/h(C'/\mathcal K)|-\log\sin\Theta\ \ge0 .
 \label{eq:angle}
\end{align}
All orders of groups appearing here are finite.
\end{theorem}
\begin{proof}
The finite determinant terms cancel because dimensions and sums
and intersections are preserved on the rational fibre and determinant
is multiplicative in exact sequences. On reducing
$0\to I\to X\oplus Y\to X+Y\to0$, exactness is preserved since
$X+Y$ has no $h$-torsion. Reducing the inclusion into $Z'$ then gives
\[
  (X_0\cap Y_0)/I_0\simeq C'[h],\qquad
  Z'_0/(X_0+Y_0)\simeq C'/hC' .
\]
They are finite by the equality of rational spans. For two lattices
in rational subspaces the exterior volume identity is
\[
 \vol(X_0+Y_0)\,\vol(X_0\cap Y_0)
       =\vol(X_0)\,\vol(Y_0)\sin\Theta .
\]
Let $H$ be the common real subspace, $A=X_0\cap H$,
$B=Y_0\cap H$ and $\pi$ the orthogonal projection onto $H^\perp$.
The projected spaces meet trivially, so
$(X_0+Y_0)\cap H=A+B$. Factor the covolumes of $X_0,Y_0,X_0+Y_0$
along $H$ using $A,B,A+B$ respectively. The projected sum has
covolume $\vol(\pi X_0)\vol(\pi Y_0)\sin\Theta$ by the Gram
determinant. In $H$ one has
$\vol(A+B)\vol(A\cap B)=\vol(A)\vol(B)$ by
$(A+B)/A\simeq B/(A\cap B)$. Since $A\cap B=X_0\cap Y_0$,
this proves the identity.
Substitution of the two indices gives the first
equality of \eqref{eq:angle}.

Since $C'$ is noetherian, $\mathcal K$ is killed by some power of $h$.
Its filtration by kernels of successive powers has subquotients
embedding into the finite group $C'[h]$. Thus $\mathcal K$ is finite and
$|\mathcal K/h\mathcal K|=|\mathcal K[h]|$. The quotient $C'/\mathcal K$ has no $h$-torsion.
Reduction of its defining sequence gives the second equality
and the sign.
\end{proof}

\begin{definition}
An interval $B/A$ of positive rank is semistable if
$\mu(X/A)\le\mu(B/A)$ for every $A\subsetneq X\subseteq B$.
It is stable if the inequalities are strict for proper nonzero
subintervals of this form. Here and below a subobject is taken
in the ambient lattice of invariant subspaces described above.
\end{definition}

\begin{theorem}[Harder--Narasimhan filtration]\label{th:HN}
There is a unique chain of saturated invariant submodules
\[
  0=M_0\subsetneq M_1\subsetneq\cdots\subsetneq M_t=M
\]
with semistable successive intervals and strictly decreasing
slopes. Its polygon bounds every point $(\rk X,\delta(X))$
from above. The theorem remains valid when $\log p$ in
\eqref{eq:degree} is replaced by any prescribed real weights.
\end{theorem}
\begin{proof}
Only finitely many determinant terms occur. Indeed at each prime
the order is an integer between zero and $k_p$, by the induced
filtration and Theorem~\ref{th:admissible}. For bounded covolume
there are only finitely many possible $X_0$ of a fixed rank.
Their determinant vectors lie in a bounded part of an exterior
lattice, and a fixed vector determines the span and index.
The rational span alone determines the generic subspace when it
descends. Hence every nonempty interval of positive rank has a
maximal slope among its nonzero subobjects, attained with a largest
possible rank.

In the interval starting at zero, \eqref{eq:angle} shows that the
join of any two maximal-slope subobjects again has maximal slope.
Indeed the intersection has degree at most its rank times that
slope. It follows that the maximizing member of largest rank is
unique and contains every maximizer. The same proof works after
subtracting the degree at the lower end of an interval. Iterate
above the member just found. A subsequent slope at least as large
would contradict maximality of either the slope or the rank by
taking a weighted average. This constructs the required chain.

To see uniqueness for any chain with the stated properties, put
$X_i=X\cap M_i$. Apply \eqref{eq:angle} to $X_i,M_{i-1}$.
The increase $\delta(X_i)-\delta(X_{i-1})$ is bounded by the
degree of their join modulo $M_{i-1}$. Semistability bounds the
latter by $\mu(M_i/M_{i-1})$ times the rank increase.
Summing gives the polygon bound and shows that any object of
maximal slope lies in the first member. The same reasoning in
the successive intervals gives uniqueness. The determinant terms
are modular for any fixed weights and range over a finite set,
so the argument applies unchanged.
\end{proof}

\begin{proposition}[Ordered flags]\label{prop:ordered}
For the tensor metric,
\[
  \delta(M\otimes N)=\rk(N)\delta(M)+\rk(M)\delta(N).
\]
If $M,N$ admit full invariant flags of free direct summands with
line quotients in nonincreasing order of degree, their slope lists
are the corresponding line degrees, with multiplicities. The slope
list of their tensor product consists of all pairwise sums.
\end{proposition}
\begin{proof}
The first identity follows from the determinants of the comparison
and of the Gram matrix. For the flags use the intersection argument
in Theorem~\ref{th:HN}, grouping equal slopes. It gives semistability
of each group. For the tensor product order the pairs of indices by
decreasing sum, resolving ties by an order extending the componentwise
partial order. An initial set is downward closed. In adapted bases
the sum of the corresponding tensor submodules is a direct summand
and its next quotient is the tensor of the two line quotients.
Orthogonal splittings of the real flags give exactly the tensor
quotient metrics. The preceding argument applies.
\end{proof}

\subsection{Duality at the section}\label{sec:dual}

The finite degree in \eqref{eq:degree} can be absorbed into an
ordinary Euclidean lattice. Write $A=\prod_{p\in S}A_p$ and
\[
                     \Lambda(M)=A^{-1}E\subset E_\R .
\]
Then $\delta(M)=-\log\vol(\Lambda(M))$. For each $X$ the same
identity uses $A^{-1}X_0$ in its real span. The metric is always
the given one. In particular with the dual metric and contragredient
operators the corresponding dual lattice is
$A^t E^\vee=\Lambda(M)^\vee$.

\begin{proposition}[Duality of the polygon]\label{prop:dual}
Let $L$ be a metrized line in $\cG$ such that
$M'=M^\vee\otimes L$ is effective, using the dual tensor metric.
For example one may take $L=\det M$ with its induced metric
when $\rk M>0$. If $X$ is a saturated invariant submodule of $M$
and $Y\subset M'$ its saturated annihilator, then
\begin{equation}\label{eq:dual}
           \delta(Y)=\rk(Y)\delta(L)-\delta(M)+\delta(X).
\end{equation}
The slopes of $M'$ are obtained by reversing those of $M$ and
subtracting each from $\delta(L)$.
\end{proposition}
\begin{proof}
\smallhead{Annihilators}
Write $r=\rk M$, $d=\rk X$ and $e=r-d$. Over $K$ take
the usual annihilator with values in $L_K$, then intersect
with $M'$. Indeed the linearization of each comparison is
invertible over $K$, and the linearized image of $\psi_s^*X_K$
is all of $X_K$ by invariance and equality of dimensions.
The pairing of transformed vectors is the transform in $L_K$
of their pairing. It follows that the transformed annihilator
still annihilates $X_K$. Taking the double annihilator gives
back $X_K$ and saturation recovers $X$. This is an
inclusion-reversing bijection.

Let $W$ be the rational space of $X$ at the section and put
$U=E\cap W$. Since $Y$ annihilates $X$, its reduction annihilates
$X_0$ and hence $U$. By Lemma~\ref{lem:sat} the rank of $Y_0$
is $e$, so its saturation in $E^\vee\otimes L_0$ is
$U^\perp\otimes L_0$, where
$U^\perp=\{\lambda\in E^\vee:\lambda(U)=0\}$. This does
not by itself imply equality of the indices. We claim
\begin{equation}\label{eq:indices}
         [U:X_0]=[U^\perp\otimes L_0:Y_0].
\end{equation}

\smallhead{The two determinant vectors}
Fix generators $\eta$ of $\det M$ and $\ell$ of $L$.
There is an integral isomorphism
\[
 \kappa:\bigwedge^d M\longrightarrow\bigwedge^e M',
 \qquad
 \kappa(x)(v_1,\ldots,v_e)
     =\frac{x\wedge v_1\wedge\cdots\wedge v_e}{\eta}\,
                  \ell^{\otimes e}.
\]
It takes a wedge of basis vectors to the signed wedge of the
complementary dual vectors with the indicated twist. Let
$x,y$ be the wedges of bases of $X,Y$. Extending a basis of
$X_K$ to one of $M_K$ shows that $y=c\,\kappa(x)$ for some
$c\in K^\times$. At a height-one prime of $R$, both $X$
and $Y$ become direct summands, since their quotients are
torsion-free over a discrete valuation ring. Hence $x,y$
are primitive there. As $\kappa$ is an isomorphism there,
the valuation of $c$ is zero. This holds at every height-one
prime, so $c\in R^\times$ by factoriality of $R$ as in
Theorem~\ref{th:admissible}. In particular $c(0)=\pm1$.

Now extend a basis of $U$ to an integral basis of $E$, possible
since $U$ is saturated. In these bases $\kappa$ at zero sends
a generator of $\det U$ to a generator of
$\det(U^\perp\otimes L_0)$ up to sign. The multiples of these
generators represented by $x(0)$ and $y(0)$ have absolute
values equal to the respective indices in \eqref{eq:indices}.
The unit comparison proves the claim even when the reductions
are not saturated.

\smallhead{Degree and slopes}
The quotient metric identifies $U^\perp$ with the metric
dual of $E/U$. Thus $\vol(U^\perp)=\vol(U)/\vol(E)$.
Using \eqref{eq:indices} and denoting the rational span of
$Y_0$ by $W'$, we get
\begin{align*}
 \vol(Y_0)&=\vol(X_0)\,\vol(L_0)^e/\vol(E),\\
 t_{N,p}(W')&=e\,k_p(L)-k_p(M)+t_{N,p}(W).
\end{align*}
The second identity follows since on $W'$ the fibre map is the
inverse transpose of that on $E_\Q/W$, tensored with the one
on $L_0\otimes\Q$. Substitution gives \eqref{eq:dual}.

Write $Y_A$ for the annihilator of $A$. For $A\subsetneq B$,
subtraction gives
$\mu(Y_A/Y_B)=\delta(L)-\mu(B/A)$.
For $A\subseteq X\subsetneq B$, the subinterval $Y_X/Y_B$
corresponds to the quotient $B/X$. Semistability of $B/A$
is equivalent by additivity to
$\mu(B/X)\ge\mu(B/A)$ for all such $X$, precisely the
semistability condition for $Y_A/Y_B$. The reversed chain
of annihilators has strictly decreasing slopes, so uniqueness
in Theorem~\ref{th:HN} gives the assertion.
\end{proof}

For the Euclidean lattice just defined there is also a numerical
Riemann--Roch identity. Write
$\Theta(\Lambda)=\sum_{x\in\Lambda}\exp(-\pi\norm{x}^2)$
and identify the dual real space by the metric. Poisson summation
of the self-dual Gaussian gives
\[
            \log\Theta(\Lambda(M))-
            \log\Theta(\Lambda(M)^\vee)=\delta(M).
\]
This counts lattice vectors on the section. In general they are
not horizontal maps from $\triv$. The extension complex of
Section~\ref{sec:complex} and the lattice identity have different
domains.

\secmark{Tensor semistability and prescribed metrics}{Tensor semistability}\label{sec:tensor}

For a nonzero object, $\mu_{\max}$ and $\mu_{\min}$ denote the
first and last slope, respectively. In this section, write $V=E_\R$. Fix an auxiliary Euclidean
metric $\langle\, ,\,\rangle_*$ making one integral basis of $E$
orthonormal. The given metric can be written uniquely as
\[
                        \norm{x}=\norm{e^{-D}x}_*
\]
for a self-adjoint real operator $D$. Write $T$ for the sum over
$p\in S$ of the operators which act on each generalized eigenspace
of $A_p$ with eigenvalue $\lambda$ by $\log|\lambda|$. Conjugate
eigenvalues give the same number, so $T$ is real. Put
$T^{\rm s}=(T+T^*)/2$ with adjoint taken in the auxiliary metric.
For a linear operator $L$ let $L^{[m]}$ be the sum of its actions
in the $m$ separate factors, with identities elsewhere. Write
$\operatorname{tr}_W L=\operatorname{tr}(\Pi_W L|_W)$ for the
trace of the orthogonal compression to $W$ in the auxiliary metric.

If $M$ is ordinary, choose rational components $D_a$ of the
operators $N_{p,j}$ as follows. In a rational basis write
$N_{p,j}=\sum_a u_a D_a$, taking a $\Q$-basis $(u_a)$ of the space
spanned by its entries in $\Q_p$. Make this choice separately
for each $p,j$, using distinct labels. A rational subspace
invariant under $N_{p,j}$ after scalar extension is invariant under
each $D_a$, by linear independence after projection to the quotient.
The same is true with $N_{p,j}^{[m]}$ and $D_a^{[m]}$. Any real
linear combinations of the resulting $D_a$ can also be used below.
For a general $M$ we take the list empty.

\begin{theorem}[A tensor bound]\label{th:tensor}
For $M\ne0$, all nonnegative real $u_a'$ and all $m\ge1$,
\begin{equation}\label{eq:tensorbound}
 \frac{\mu_{\max}(M^{\otimes m})}{m}
 \ \le\
 \lambda_{\max}\left(D+T^{\rm s}+
                 \sum_a u_a'[D_a,D_a^*]\right).
\end{equation}
Here $[L,L^*]=LL^*-L^*L$. In particular the metric defined by
\begin{equation}\label{eq:balanced}
             D=c\,1-T^{\rm s}-\sum_a u_a'[D_a,D_a^*]
\end{equation}
makes all tensor powers semistable of slopes $mc$, for any
$c\in\R$.
\end{theorem}
\begin{proof}
Let $X$ be a saturated invariant submodule of $M^{\otimes m}$,
of rank $d$, and let $W$ be its real space at the section.
The finite term of $\delta(X)$ equals
$\operatorname{tr}_W (T^{\rm s})^{[m]}$. Indeed, on a tensor
product of generalized eigenspaces the eigenvalues multiply,
so $T^{[m]}$ is the sum of the analogous operators for
$A_p^{\otimes m}$. Each is scalar on a generalized eigenspace of
the corresponding tensor operator, even if several products give
the same eigenvalue. The trace on the invariant space is
$\sum_p\log|\det(A_p^{\otimes m}|W)|$, which gives the finite
term by Lemma~\ref{lem:sat}. Symmetrizing does not change the
compressed trace.

Take the exterior product $w$ of an integral basis of $X_0$.
Its auxiliary norm is at least one, since the word basis is
orthonormal and $w$ has integral coordinates. The logarithm of
the change of its norm is bounded below by
$-\operatorname{tr}_W D^{[m]}$. Indeed diagonalize $D^{[m]}$
orthogonally and expand the normalized exterior vector in the
induced orthonormal basis. If the squared coordinates are
$\omega_I$ and $\lambda_I$ are sums of the corresponding eigenvalues,
the logarithm is
\[
  \tfrac12\log\sum_I\omega_I e^{-2\lambda_I}
       \ \ge\ -\sum_I\omega_I\lambda_I
       \ =\ -\operatorname{tr}_W D^{[m]} .
\]
The last equality follows by differentiating the squared exterior
norm at zero in an orthonormal basis of $W$. Therefore
$\delta(X)\le \operatorname{tr}_W(D+T^{\rm s})^{[m]}$.

By Theorem~\ref{th:ordinary} each $D_a^{[m]}$ preserves $W$ when
present. If $L$ preserves $W$, writing its blocks in
$W\oplus W^\perp$ gives
\[
            \operatorname{tr}_W[L,L^*]
                       =\norm{\Pi_W L|_{W^\perp}}_{\rm HS}^2\ge0 ,
\]
where the norm is Hilbert--Schmidt. Operators in different tensor
factors commute, so
$[D_a^{[m]},(D_a^{[m]})^*]=[D_a,D_a^*]^{[m]}$.
Adding these nonnegative terms bounds $\delta(X)$ by the
compressed trace of the $m$-fold sum of the matrix in
\eqref{eq:tensorbound}. This is at most $dm$ times its largest
eigenvalue. For \eqref{eq:balanced}, the total slope on $M$ is
$c$ by taking traces, since each commutator has trace zero.
Use Proposition~\ref{prop:ordered} for the total slope on tensor
powers.
\end{proof}

The auxiliary integral basis is a choice for estimating a given
metric. Formula \eqref{eq:balanced} also constructs metrics, but a
bound for a metric prescribed by the application requires checking
it for that metric. In particular \eqref{eq:tensorbound} asserts
no general tensor semistability theorem for Euclidean lattices.

\subsection{An exact test for extensions of a single line}

Let $u$ generate a rank-one lattice $U$ and choose $v=g u$ with
$g\ne0$. Put $P=\cJ_S(U,v)$. Give the fibre its orthogonal
decomposition into $U_\R$ and the real spans of the $b_p$.
Write
\begin{equation}\label{eq:alphabeta}
 \alpha=-\log\norm u,\qquad
 \beta_p=\log p-\log\norm{b_p},\qquad
 \mu=\frac{\alpha+\sum_{p\in S}\beta_p}{1+|S|}.
\end{equation}

\begin{theorem}[Exact criterion]\label{th:star}
For $S$ finite and nonempty the following are equivalent.
\begin{enumerate}
\item $P$ is semistable.
\item $\beta_p\ge\mu$ for all $p\in S$.
\item Every tensor power of $P$ is semistable.
\end{enumerate}
The object $P$ is stable precisely when all the displayed inequalities
are strict. In particular if all $\beta_p=c$, the test for
semistability of every tensor power is the single inequality
$\alpha\le c$.
\end{theorem}
\begin{proof}
Every nonzero proper invariant subspace contains $U$ and omits at
least one column, by Theorem~\ref{th:pointed}. The degree is
$\alpha$ plus the sum of the retained $\beta_p$. Omitting one
column gives necessity and omitting any nonempty set gives
sufficiency, including strictness. In the auxiliary metric with
basis $(u,(b_p)_p)$ orthonormal, use the operators
$D_p:b_p\mapsto u$ vanishing on the other vectors. These are
nonzero scalar multiples of the operators in \eqref{eq:star}.
Their commutators are the projection onto $u$ minus that onto
$b_p$. The matrix $D+T^{\rm s}$ is diagonal with entries
$\alpha,(\beta_p)_p$. Taking $u'_p=\beta_p-\mu$ makes the
right hand matrix in \eqref{eq:tensorbound} exactly $\mu\,1$.
This proves the result.
\end{proof}

The result also determines the entire polygon for these examples.

\begin{corollary}\label{cor:polygon}
There is a unique real $\lambda$ such that
\begin{equation}\label{eq:pool}
                \lambda=\alpha+\sum_{p\in S}(\beta_p-\lambda)_+ .
\end{equation}
The slopes of $P$ are $\lambda$ with multiplicity
$1+\#\{p:\beta_p\ge\lambda\}$, followed by the remaining
$\beta_p$ in decreasing order. For $P^{\otimes m}$ take all
ordered $m$-fold sums of this list with multiplicities.
\end{corollary}
\begin{proof}
Subtract the right side of \eqref{eq:pool} from the left to get
a strictly increasing continuous function with opposite limits.
The subobject with columns $\beta_p\ge\lambda$ has slope
$\lambda$ and is semistable by Theorem~\ref{th:star}, or is a
single line. The rest are orthogonal line quotients. These are direct summands as modules by the column bases, so the
intervals identify with the slope problems in the free quotients.
The ordered filtration has the required polygon. In the tensor filtration
formed as in Proposition~\ref{prop:ordered}, each factor is a
tensor power of the first subobject tensored with a line. Tensoring
by a line leaves the invariant subspaces unchanged over the generic
field and gives the same saturated lattices in a free generator.
Hence it shifts slopes by its degree and preserves semistability.
Thus all factors are semistable and the slope lists add.
\end{proof}

\subsection{The polygon of a pointed lattice of arbitrary rank}\label{sec:allpointed}

We can compute the whole polygon before restricting to the line
of a section. For an object $M$ put
\[
  \Phi_M(x)=\max_X\{\delta(X)-x\rk X\}
           =\sum_j(\mu_j(M)-x)_+ ,
\]
where the maximum includes zero. The equality follows from
Theorem~\ref{th:HN}, since a supporting line of slope $x$ touches
the polygon at a vertex of the slope filtration. This function
determines the polygon, since the negative of its right derivative
counts the slopes strictly greater than $x$. For a Euclidean
lattice $E$ use the same notation on $E\otimes\triv$.

\begin{proposition}\label{prop:fullpointed}
Let $J$ be the extension \eqref{eq:J} with possibly different
vectors $v_p\in E$. Use the metric of $E$ and mutually orthogonal
columns perpendicular to $E$, with degrees $\beta_p$ as in
\eqref{eq:alphabeta}. For $I\subseteq S$ let $U_I$ be the
saturation of the span of the $v_p$ for $p\in I$ and give
$E/U_I$ its quotient metric. Then
\begin{equation}\label{eq:support}
 \Phi_J(x)=\max_{I\subseteq S}
 \left\{\delta(U_I)-x\rk U_I+
        \Phi_{E/U_I}(x)+\sum_{p\in I}(\beta_p-x)\right\}.
\end{equation}
In particular, suppose all vectors equal $v\ne0$, put
$U=E\cap\Q v$ and $\mu=\mu(J)$. The exact semistability test is
\begin{equation}\label{eq:fulltest}
 \mu_{\max}(E)\ \le\ \mu\ \le\
       \min\big\{\mu_{\min}(E/U),\ \min_{p\in S}\beta_p\big\},
\end{equation}
where $\mu_{\min}(0)=+\infty$.
\end{proposition}
\begin{proof}
Fix the columns retained by a subobject. By
Theorem~\ref{th:pointed} the remaining choice is a saturated
sublattice $W\subseteq E$ containing $U_I$. The quotient
$W/U_I$ ranges over all saturated sublattices of $E/U_I$.
Its induced metric agrees with the quotient metric from $W$.
Thus its contribution after maximizing is $\Phi_{E/U_I}(x)$,
and the fixed contributions are the other terms of
\eqref{eq:support}.

In the common vector case, $E$ is a subobject. Also every quotient
of $E/U$ and every individual column line is a quotient of $J$
with the indicated metric. Semistability therefore requires
\eqref{eq:fulltest}. Conversely a subobject without columns has
slope at most $\mu_{\max}(E)$. For a subobject retaining at least
one column, its lattice part contains $U$. Its quotient in $J$
has degree the sum of those of a quotient of $E/U$ and the
omitted columns, by orthogonality. Every nonzero such quotient
has slope at least $\mu$. Additivity proves the assertion.
\end{proof}

For example, one can prescribe a target slope $x$ by varying
only the column lengths. A semistable object of that slope exists
exactly when
\[
              \mu_{\max}(E)\le x\le\mu_{\min}(E/U).
\]
Indeed the common value
$\beta_p=x+(\rk E)(x-\mu(E))/|S|$ gives the required total slope
and is at least $x$. The interval can be empty. Take an orthogonal
basis of lengths $1$ and $2$ and let $v$ be the first basis vector.
Then $\mu_{\max}(E)=0$ while $\mu_{\min}(E/U)=-\log 2$.
Thus even with freely chosen column lengths the whole object
can fail to admit semistability, although the pointed extension
on $U$ admits the tensor criterion of Theorem~\ref{th:star}.

\begin{theorem}[Optimal column lengths]\label{th:optimal}
Let $J$ be as in Proposition~\ref{prop:fullpointed} with arbitrary
vectors $v_p$, and assume $S\ne\varnothing$. Keep the lattice
metric fixed, prescribe
the mean slope $x$ of $J$, and vary only the lengths of its
orthogonal columns. Write $\Psi_Q(x)=\sum_j(x-\mu_j(Q))_+$.
Then the least possible total excess of slopes over the mean is
\begin{equation}\label{eq:optimal}
           \min_{\mu(J)=x}\Phi_J(x)
                    =\max\{\Phi_E(x),\Psi_{E/U_S}(x)\}.
\end{equation}
In particular the possible semistable slopes are precisely
$[\mu_{\max}(E),\mu_{\min}(E/U_S)]$ for $E\ne0$, with the
interval understood to be empty if the lower end is larger.
When the columns span $E_\Q\ne0$ they permit every slope
$x\ge\mu_{\max}(E)$.
\end{theorem}
\begin{proof}
Put $K_x=x\rk E-\delta(E)$, $\gamma_p=\beta_p-x$.
The mean constraint is $\sum_p\gamma_p=K_x$. Define
\[
 R(I)=\min_{W\supseteq U_I}\big(x\rk W-\delta(W)\big)
     =x\rk U_I-\delta(U_I)-\Phi_{E/U_I}(x)
\]
over saturated sublattices of $E$. By \eqref{eq:support} we must
minimize $\max_I(\sum_{p\in I}\gamma_p-R(I))$.
At the empty and full sets these differences equal respectively
$A=\Phi_E(x)$ and $B=\Psi_{E/U_S}(x)$, using
$\Phi_Q(x)-\Psi_Q(x)=\delta(Q)-x\rk Q$.

The function $R$ is submodular. In fact, for minimizing lattices
at $I$ and $I'$ their intersection and saturated sum are candidates
at $I\cap I'$ and $I\cup I'$. Theorem~\ref{th:angle} gives
\[
              R(I)+R(I')\ge R(I\cap I')+R(I\cup I').
\]
Order $S$ arbitrarily and let $I_j$ be the first $j$ primes in
this order, with $p_j$ the new element. Set
\[
             \gamma_{p_j}=R(I_j)-R(I_{j-1})
                                   +\frac{B-A}{|S|}.
\]
The sum is $K_x$. For any $I$ the sum of the uncorrected increments
over $p_j\in I$ is at most $R(I)-R(\varnothing)$, since adding
$p_j$ to the smaller set $I\cap I_{j-1}$ gives at least the same
increment by submodularity. Hence
\[
           \sum_{p\in I}\gamma_p-R(I)
                    \le A+\frac{|I|}{|S|}(B-A)\le\max(A,B).
\]
Choose lengths $p\exp(-x-\gamma_p)$. This attains the lower bound.
Vanishing of both terms is equivalent to the stated slope interval.
\end{proof}

Averaging these degrees over all orders of $S$ gives a choice
independent of the order, since all bounding inequalities are
linear in the degrees. The obstruction in \eqref{eq:optimal}
has two sources. Subobjects already inside $E$ impose the first
term. Quotients left after killing all measured sections impose
the second. The calculation does not assume tensor semistability
in higher rank.

\subsection{Mixed tensor products of grids}\label{sec:mixedgrids}

Consider a nonzero grid of Theorem~\ref{th:grid}. Give its
integral fibre an orthogonal basis obtained by combining bases
of the vertex lattices. Suppose each edge matrix has at most
one nonzero entry in each row and each column. This includes
all grids of lines, in particular the extensions of
Theorem~\ref{th:star}. A vertex may have rank greater than one.

Draw one point $v$ for each basis vector $e_v$, and an arrow
$v\to u$ for each nonzero coefficient of $e_u$ in $N_{p,1}e_v$,
marked by $p$. Give a point of weight $\nu(v)$ the degree
\[
        d_v=\sum_p\nu_p(v)\log p-\log\norm{e_v}.
\]
Call a set closed if it contains the head of every arrow
whose tail it contains. Write $\overline d(A)$ for the mean
degree of a nonempty set $A$, and $\mu$ for the mean over
all points.

\begin{theorem}[Mixed tensor polygons]\label{th:mixedgrid}
A grid as above is semistable if and only if
$\overline d(A)\le\mu$ for every nonempty closed set $A$.
Strict inequalities on proper nonempty closed sets characterize
stability. To obtain the slopes take the largest closed set
of maximal mean, record its mean once for each of its points,
delete it and repeat on the remaining diagram.

For any finite nonempty list of such grids $M_i$, use the tensor
metric and allow different primes and different lengths in
different factors. The slopes of $\bigotimes_i M_i$ are
\[
             \sum_i\mu_{j_i}(M_i)
          \qquad (1\le j_i\le\rk M_i)
\]
with one occurrence for each tuple. The product is stable if
and only if each factor is stable. In particular for $w>0$
the slope polynomials satisfy
\[
 K_w(M)=\prod_j(1-e^{-\mu_j(M)/w}z),\qquad
 K_w\Big(\bigotimes_i M_i\Big)=\mathop{\star}\limits_i K_w(M_i).
\]
\end{theorem}

\begin{proof}
A closed set gives a subdiagram with free quotient, hence a
saturated submodule by exactness in Theorem~\ref{th:grid}.
Its degree is the sum of its point degrees. This gives
necessity. The difficulty with sufficiency is that several words
in the tensor basis can have the same weight. An invariant space
need only be preserved by the \emph{sum} of the lowering
operators for a given prime.

\smallhead{Balancing a factor}
Assume the closed set inequalities. Let $B$ have one column
$\mathbf e_u-\mathbf e_v$ for each arrow $a:v\to u$, in the
coordinate space of the points. There is a nonnegative vector
$f$ on the arrows with
\[
                         Bf=\mu\ind-d.
\]
Indeed, to test membership in the closed polyhedral cone
generated by the columns, it suffices by separation to pair
with vectors $y$ satisfying $y_u\ge y_v$ on each arrow.
Subtract the minimum of $y$, which leaves the pairing unchanged.
The resulting vector is a positive linear combination of
indicators of closed upper level sets, and the required
pairings are nonnegative.

Write $c_a$ for the nonzero entry of $N_{p,1}$ at the arrow $a$.
It is rational by Theorem~\ref{th:grid}. Use an auxiliary
orthogonal metric with lengths $e^{x_v}$ and denote its
adjoint by $*$. Put $s=B^t x$. The matrix
\[
              \sum_p [N_{p,1},N_{p,1}^*]
          =\diag\big(B(c_a^2e^{2s_a})_a\big)
\]
is diagonal since, for each fixed $p$, no two arrows have the
same head or the same tail. Only the
divergence $Bf$ matters. We show that the displayed diagonal
can approximate $Bf$ arbitrarily closely. For $\epsilon>0$ minimize
\[
         \sum_a\big(c_a^2e^{2s_a}-2 f_a s_a\big)
                                    +\epsilon\sum_v x_v^2 .
\]
Each summand in the first sum is bounded below, including when
$f_a=0$. Hence a minimizer exists and comparison with $x=0$
bounds $\epsilon\sum_v x_v^2$ uniformly. Differentiation gives
$B(c_a^2e^{2s_a})_a=Bf-\epsilon x$, proving the assertion as
$\epsilon\downarrow0$.

\smallhead{The tensor bound}
Assume each factor satisfies the closed set inequalities.
Use the product of the auxiliary metrics just constructed.
For a word $b=(v_i)_i$ put $d_b=\sum_i d_{v_i}$ and let
$D_0=\diag(d_b)$. Write $L_p$ for the sum of the $N_{p,1}$
acting in their respective factors, using zero at absent primes.
Operators on distinct factors commute with one another's
adjoints. Consequently
\[
            D_0+\sum_p[L_p,L_p^*]
                   =\Big(\sum_i\mu(M_i)\Big)1+o(1)
\]
entrywise on the diagonal, with all off-diagonal entries zero.

For a saturated invariant $X$ of rank $r>0$ let $W$ be its real
space at the section. Theorem~\ref{th:ordinary} and rationality
give $L_pW\subset W$. The compression argument of
Theorem~\ref{th:tensor} in the auxiliary metric now gives
\[
               \operatorname{tr}_W D_0
                       \le r\sum_i\mu(M_i)+o(1).
\]
This trace is a weighted mean of $\sum_{b\in I}d_b$ over the
nonzero Pl\"ucker coordinates $I$ of $W$, with weights the
normalized squares in the auxiliary orthonormal basis. This
follows by differentiating the exterior norm as in that theorem.
The support is independent of the auxiliary lengths. Taking
the minimum and then the limit gives a single $I$ with
$\sum_{b\in I}d_b\le r\sum_i\mu(M_i)$.

We return to the prescribed metric. The determinant vector
of $X_0$ has a nonzero integer coefficient at $I$, and hence
covolume at least $\prod_{b\in I}\norm{e_b}$, with strict
inequality if another coordinate occurs. By grading, every
nonzero coordinate has the same total weight, giving the
finite term of \eqref{eq:degree}. Thus
\[
                 \delta(X)\le \sum_{b\in I}d_b
                                 \le r\sum_i\mu(M_i).
\]
This proves semistability, also for one factor. The use of a
single coordinate avoids any lower bound on integral volumes
in the varying auxiliary metrics.

\smallhead{Equality}
Equality forces a coordinate space on a set $I$ of words.
Every arrow in a single position of a word leads to a distinct
word in the action of $L_p$. Thus $I$ is closed under each
individual arrow. Fixing all positions except $i$ gives
closed slices in factor $i$. Sum their mean inequalities,
weighted by their sizes, and then sum over $i$. Equality requires
equality on every nonempty slice. If all factors satisfy the
strict test, each nonempty slice is full, so $I$ is the whole
product. Conversely, a proper closed set violating strictness
in one factor gives a proper subobject of at least the mean
slope after tensoring with the remaining factors.

\smallhead{The filtration}
Unions of maximizing closed sets again maximize, by additivity
on unions and intersections. The largest maximizer is semistable
by the test just proved. In the remaining diagram the maximal
mean is strictly smaller, since a closed set there can be
adjoined to the deleted set. Exactness and orthogonality give
the corresponding free quotient with its prescribed lengths.
Iteration and Theorem~\ref{th:HN} give the asserted algorithm.

For a mixed product order the tuples of successive factors
of these filtrations by decreasing sum of slopes, as in
Proposition~\ref{prop:ordered}. Each successive quotient is
a tensor product of the corresponding semistable grids with
their tensor metric, hence semistable by the preceding argument.
These are filtrations by direct summands as modules. Indeed
one can split each filtration in a module basis, and the tuples
already included form a lower set in the product order. With
orthogonal splittings on the real fibres, the quotient metrics
are exactly the tensor metrics. Grouping equal slopes gives the claimed list. Multiplication
of the exponential parameters on linear factors is the eñe law.
\end{proof}

\secmark{A tensor polygon with an integral defect}{An integral defect}\label{sec:torsion}

The examples of Theorem~\ref{th:star} are already nonsplit over
$\Frac\Z[[h]]$. Here we compute a different example,
split over that field, in which the change in the integral lattice
at the section determines the stability interval.

Fix a prime $p$, set $k=p-1$ and let $\tau_s$ be the multipliers
of $\cL(p^k)$ in \eqref{eq:Bline}. Choose
$C\in1+h\Z[[h]]$ reducing modulo $p$ to the local unit
$B/J^k$ there, and set $u=h^k C$. Let
\[
 y(z)=\begin{pmatrix}1&0\\z&1\end{pmatrix},\qquad
 G=y(u/p),\qquad
 C_s=G\diag(\tau_s,1)(\psi_s G)^{-1}
   =\begin{pmatrix}\tau_s&0\\ (u\tau_s-\psi_s u)/p&1\end{pmatrix}.
\]
The lower entry is integral. Indeed, for $s=p^a b$ with $p\nmid b$,
\eqref{eq:localU} gives over $R_p$
\[
   \tau_s=b^{-k}\qint s^k\frac{\psi_s(B/J^k)}{B/J^k},
          \qquad b^k\equiv1\pmod p .
\] This proves $u\tau_s\equiv\psi_s u\bmod p$.
The resulting object $M$ is an extension of $\cL(p^k)$ by $\triv$.
The generic line spanned by $G e_1$ has saturated submodule
$R(p,u)$ in the sense of the column vector $(p,u)^t$.
It cannot split off integrally at $(p,h)$, and reduces to
$p\Z e_1$ on the section. The only possible generic splitting
of the quotient is this line, by Proposition~\ref{prop:hom}.
Thus the integral extension does not split.

Give the section the orthogonal lengths
$\norm{e_1}=p^{k-t}$ and $\norm{e_2}=1$, with $t\in\R$.

\begin{theorem}\label{th:integralpoly}
For each $m\ge1$ the tensor power $M^{\otimes m}$ is stable
precisely for $0<t<2$ and semistable precisely for $0\le t\le2$.
In the interior, every proper nonzero saturated invariant
submodule $X\subset M^{\otimes m}$ satisfies
\[
  m\,\rk(X)\mu(M)-\delta(X)
     \ \ge\ \tfrac12\min\{\log2,\,t\log p,\,(2-t)\log p\}.
\]
Outside this interval, for $0\le j\le m$, the slopes of
$M^{\otimes m}$ in units of $\log p$ have multiplicity
$\binom mj$ and are given by
\[
  \begin{array}{c|c}
       t<0 & tj\\
       t>2 & m+(t-2)j .
  \end{array}
\]
\end{theorem}
\begin{proof}
\smallhead{The index}
In the diagonal coordinates the generic invariant subspaces are
constant spaces $W=\bigoplus_j W_j$ graded by the number $j$ of
letters $e_1$ in a tensor word. Indeed Corollary~\ref{cor:rigid}
gives this assertion after rational normalization, and that
normalization is scalar on each weight space. All such $W$ occur
since $G$ is meromorphic over $K$. Write
$d=\dim W$, $J_0=\sum j\dim W_j$, and let $w$ be a primitive
integral determinant vector of $W$. Write the action on the
$d$-th exterior power of the tensor power as
\[
 \big(\textstyle\bigwedge^d y(z)^{\otimes m}\big)w
             =\sum_{b\ge0} z^b w_b,\qquad
 B_0=\max_{w_b\ne0}\{b-v_p(\cont(w_b))\}.
\]
The $w_b$ have distinct total weights $J_0-b$, and $w_0=w$.
In particular $B_0\ge0$. The vector
$p^{B_0}\sum_b (u/p)^b w_b$ is integral and primitive at every
height-one prime. Its top weight can only have a common prime
factor above $p$, and a maximizing term is nonzero modulo $p$
since $u$ is. The saturated submodule $X$ corresponding to $W$
also has a primitive determinant vector by Lemma~\ref{lem:sat}.
Their ratio is a unit, by factoriality. Evaluation at $h=0$ gives
\[
 [W\cap\Z^{2^m}:X_0]=p^{B_0},\qquad
 \delta(X)=(tJ_0-B_0)\log p-\log\norm{w}_* ,
\]
where the star denotes the standard word metric. For a single
coordinate word with $j$ upper letters the index is $p^j$.

\smallhead{A lower bound on $B_0$}
We claim $B_0\ge\max(0,2J_0-md)$. Work over $\F_p$ with the
polynomial representation on the same exterior space. Put
$n=2J_0-md$, the diagonal torus weight of $\bar w$ for
$\diag(z,z^{-1})$. Let
$x(z)=y(z)^t$ and
$\omega=\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)$.
The identity over the Laurent polynomial ring
\[
 y(z)=x(z^{-1})\diag(z^{-1},z)\,\omega\,x(z^{-1})
\]
holds in every representation. Write $x(s)\bar w=\sum_{i=0}^a s^i v_i$,
$v_a\ne0$, suppressing the representation symbols.
Here $v_i$ has weight $n+2i$, as seen by conjugation by the
diagonal torus with an indeterminate parameter. The displayed
identity gives
\[
                   y(z)\bar w=x(z^{-1})\sum_i z^{n+i}\omega v_i .
\]
The highest Laurent coefficient is $\omega v_a\ne0$. Thus the
polynomial has degree $n+a\ge\max(n,0)$ and the corresponding
$w_{n+a}$ is nonzero modulo $p$. This proves the claim without
a restriction on $m$ or the characteristic.

\smallhead{Slopes}
For $0\le t\le2$ the inequality
$tJ_0-\max(0,2J_0-md)\le tmd/2$ proves semistability since
$\norm{w}_*\ge1$. At $m=1$ the two proper nonzero generic subspaces have
degrees $0$ and $(t-1)\log p$. Thus the endpoints cannot give
strict stability and outside the interval even the first power
is unstable. The same obstruction persists for each $m$ by
tensoring the offending submodule with $M^{\otimes(m-1)}$.
This preserves saturation by freeness and adds $(m-1)\mu(M)$
to both slopes by Proposition~\ref{prop:ordered}.

\smallhead{A uniform gap in the interior}
Suppose $0<t<2$ and $0<d<2^m$. For $n=2J_0-md$ the gap is
\[
  dm\mu(M)-\delta(X)
     =(B_0-tn/2)\log p+\log\norm{w}_* .
\]
When $n<0$ the first term is at least $(t/2)\log p$, and when
$n>0$ it is at least $(1-t/2)\log p$. When $n=0$, a positive
$B_0$ suffices, as does a vector with at least two nonzero
coordinates, since then $\norm{w}_*\ge\sqrt2$.

It remains to exclude $n=B_0=0$ for a coordinate space.
Its words form a nonempty proper subset $A$ of the $m$-cube.
Since $B_0=0$, reduction modulo $p$ gives $y(z)\bar w=\bar w$
on the exterior space, as a polynomial identity. The coefficient
of $z$ replaces a single upper letter by a lower one. Each such
replacement leading outside $A$ contributes a distinct exterior
basis vector up to sign, since the missing word and the new word
recover that edge. Thus $A$ is closed under lowering, also at $2$.
There are $J_0$ downward edges from $A$, all internal, and
$md-J_0$ upward edges from $A$. Subtracting the internal edges
leaves $md-2J_0$ boundary edges. Connectedness of the cube makes
this number positive, contradicting $n=0$. This proves the gap.

For $t<0$ one maximizes the upper bound $tJ_0\log p$ at a fixed
rank by the words of smallest weight. These span a coordinate
subspace closed under changing $e_1$ to $e_2$. Its determinant
is fixed by $y(z)$, so $B_0=0$ and equality holds. For $t>2$
use the upper bound $((t-2)J_0+md)\log p$, maximized by the
largest weights. Such a set of words is closed under changing
$e_2$ to $e_1$, and $x(s)$ fixes its determinant over $\Z$.
The same matrix identity now gives degree $n$ with primitive
top coefficient, hence $B_0=n$. Ties at any one weight may be
ordered arbitrarily. We have attained the upper bounds by nested
subspaces at each rank. Their successive increments are the stated
slopes by Theorem~\ref{th:HN}.
\end{proof}

Replacing $X_0$ by its saturation on the fibre would set the
index contribution to zero. Already in rank two this would change
the interval of semistability. Thus the geometry at the closed
point $(p,h)$ has a measurable effect on slopes.

\subsection{Mixed products with a change of lattice}\label{sec:mixeddefect}

The preceding example and the grids admit a common tensor law.
When several factors are supported at one prime their changes
of lattice involve the \emph{same} unipotent parameter. We first
measure the index for this simultaneous action. Separating the
factors too early would miss cancellations in its exterior powers.

For example, take two identical factors of Theorem~\ref{th:integralpoly}.
Each of $e_1\otimes e_2$ and $e_2\otimes e_1$ spans a line of
index $p$ at the section. Yet
\[
                 e_1\otimes e_2-e_2\otimes e_1
\]
is fixed by $y(z)\otimes y(z)$. Its line has index one and
degree $t\log p-\tfrac12\log2$. In particular the term involving
$\log2$ in the gap estimate is attained whenever it is the minimum.

\begin{theorem}[Mixed tensor polygons with integral defects]\label{th:mixeddefect}
In Theorem~\ref{th:mixedgrid} one may also include any number of
factors of Theorem~\ref{th:integralpoly}, with arbitrary primes
$p_i$ and parameters $t_i$, allowing repeated primes. The slope
lists add in all combinations, the slope polynomials multiply
by the eñe product, and stability is equivalent to stability of
every factor.
\end{theorem}

\begin{proof}
Use $i$ to index only the rank-two factors of this section.
Call the vectors of the full tensor basis words. A point $v$
in a grid receives the slope $s_v$ of its step in the filtration
of Theorem~\ref{th:mixedgrid}. In factor $i$ let
\[
 a_i=\min(1,\max(0,t_i/2)),\qquad
 s_i(b)=\big(a_i+(t_i-2a_i)b\big)\log p_i ,
\]
where $b=1$ for $e_1$ and $b=0$ for $e_2$. Thus the pair
$s_i(0),s_i(1)$ is exactly the slope list of the factor.
For each word $v$ let $s(v)$ be the sum of its assigned slopes
and $D(v)$ the sum of $d_u-s_u$ over its grid letters $u$.
We shall bound the degree of any rank $r$ subobject by the
sum of the $r$ largest $s(v)$, with equality at the ends of
all groups of equal values. There are two issues. We must choose
a determinant coordinate that controls the contribution of the
grids, and the same coordinate must work at all finite places.

\smallhead{The index at one prime}
Take a saturated invariant $X$ of rank $r>0$, with rational
space $W$ and primitive integral determinant vector $w$ of
$W$. Each rank-two factor splits generically and has zero
lowering operators. By Theorem~\ref{th:ordinary}, $W$ is graded
by total weights and invariant under the sums $L_p$ of the
grid operators $N_{p,1}$. Write $F_p=\{i:p_i=p\}$. In the
exterior power of degree $r$ let $Y_A(z)$ act by $y(z)$ in
each position of $A\subseteq F_p$ and by the identity elsewhere
before taking the exterior power. Use the same convention for
other two by two matrices. We claim that
\[
 Y_{F_p}(z)w=\sum_b z^b w_b,\qquad
 v_p([E\cap W:X_0])=B_p:=
       \max_{w_b\ne0}\{b-v_p(\cont(w_b))\},
\]
where $E$ is the integral fibre of the product.
Here and below $v_p(0)=+\infty$.

By the gluing step of Theorem~\ref{th:glue}, we may compute
in the chosen local lifting bases. The transition from the
global basis is integral invertible over $R_p$ and is the identity
on the section. In these bases the inverse normalization of a
grid has the form
$\Delta_p(J^{-1})\exp(\lambda_p N_{p,1})$ for a common series
$\lambda_p\in h\Q_p[[h]]$. To see this, the inverse normalization
of \eqref{eq:localext} is of the form
$\left(\begin{smallmatrix}1&b_p(h)\\0&J^{-1}\end{smallmatrix}\right)$
by \eqref{eq:Tate} and uniqueness. Apply the polynomial rule
$\rho_p$ in Theorem~\ref{th:chain} on each string. This gives
$\lambda_p=-b_p(h)/c_p$ on all strings. For $i\in F_p$, put $k=p-1$ and
$A=B/J^k$ in the notation of \eqref{eq:Bline}. Its inverse
normalization is
\[
 y(u/p)\diag(B^{-1},1)
       =\diag(A^{-1},1)y\big(u/(pA)\big)\diag(J^{-k},1).
\]
Since $u/A\equiv h^k\bmod p$, a left change of integral basis
reducing to the identity at zero replaces this by
$y(h^k/p)\diag(J^{-k},1)$. Factors at other primes have
invertible integral normalization here. In the product the
exponential of $\lambda_p L_p$ and the scalar on each total
$p$-weight preserve $W$ over $\Q_p((h))$. Thus the determinant
line in local coordinates is spanned by $Y_{F_p}(h^k/p)w$.

Multiplication by $p^{B_p}$ gives a primitive integral vector.
Indeed the $w_b$ have distinct total $p$-weights, decreasing by
$kb$ from the weight of $w$, and a maximizing term survives
modulo $p$. The term $p^{B_p}w$ excludes every other common
height-one factor. The determinant vector from
Lemma~\ref{lem:sat} stays primitive over $R_p$ by flatness of
completion at $(p,h)$ and going down. Comparing at zero proves
the claim, with the trivial interpretation when $F_p$ is empty.

\smallhead{Choosing a coordinate}
For an $r$-element set $I$ of words write $w_I$ for the
corresponding Pl\"ucker coordinate, and $j_i(I)$ for the number
of upper letters in position $i$ among these words. Put
\[
 n_i(I)=2j_i(I)-r,\qquad
 \kappa(I)=\sum_i a_i n_i(I)\log p_i .
\]
Among the $I$ with $w_I\ne0$ minimizing $\kappa(I)$ we can choose
one satisfying
\[
                       \sum_{v\in I}D(v)\le0 .
\]
To prove this, use the balancing argument of
Theorem~\ref{th:mixedgrid} separately on each grid quotient
of the slope filtration, putting zero flow on arrows between
different steps. On the full grid the resulting divergence
is $(s_u-d_u)_u$, so the same minimization on \emph{all} arrows
gives auxiliary metrics with
\[
           \diag(D(v))+\sum_p[L_p,L_p^*]=o(1).
\]
Keep the rank-two letters orthonormal in this auxiliary metric.
For $0<q'<1$ rescale $e_1,e_2$ in factor $i$ by
$(q')^{a_i\log p_i},(q')^{-a_i\log p_i}$ respectively.
The rescaled space is still invariant under all $L_p$ since
these act on grid factors alone. Compression bounds the weighted
mean of $\sum_{v\in I}D(v)$ by $o(1)$. At fixed auxiliary metric,
letting $q'$ decrease to zero restricts the mean to the minimizers,
since the coordinates acquire the factors $(q')^{\kappa(I)}$.
Their minimum is independent of the metric. Passing to the
balancing limit proves the assertion.

\smallhead{Different lengths at the same prime}
Fix this $I$ and $p$. For $0<s<1$ take
$A=\{i\in F_p:a_i\ge s\}$, and write $n_A(I)=\sum_{i\in A}n_i(I)$.
We claim
\[
                      B_p+v_p(w_I)\ge n_A(I).
\]
Write $X_A$ for the action of $x$, $\Omega_A$ for that of
$\omega$, and $T_A(z)$ for that of $\diag(z,z^{-1})$.
The Laurent identity above gives
\[
 \Omega_A^{-1}X_A(-z^{-1})Y_{F_p}(z)w
       =T_A(z)X_A(z^{-1})Y_{F_p\setminus A}(z)w .
\]
On the left every coefficient at exponent $b$ has valuation at
least $b-B_p$, since the two prefactors have integral coefficients
in nonpositive powers. On the right the coefficient at exponent
$n_A(I)$ in coordinate $I$ is exactly $w_I$. Indeed, before
$T_A(z)$ we need the constant term. Any contribution other than
the identity raises a positive number of letters in $A$ and
lowers the same number outside $A$. All raised letters have
$a_i\ge s$, all lowered letters have $a_i<s$. Such a contribution
would start at a coordinate of strictly smaller $\kappa$, which
vanishes. This proves the claim. Integrating in $s$ gives
\[
                 \sum_{i\in F_p} a_i n_i(I)
                                 \le B_p+v_p(w_I).
\]

\smallhead{The polygon}
The prescribed exterior norm of $w$ is at least
$|w_I|\prod_{v\in I}\norm{e_v}$. The finite weight is the same
on every contributing coordinate. Using the index calculation
and $\log|w_I|=\sum_p v_p(w_I)\log p$, we obtain
\begin{align*}
 \delta(X)
 &\le \sum_{v\in I}\big(s(v)+D(v)\big)
      +\sum_i a_i n_i(I)\log p_i
      -\sum_p\big(B_p+v_p(w_I)\big)\log p\\
 &\le \sum_{v\in I}s(v).
\end{align*}
For the converse let $I$ now consist of all words with $s(v)$ at
least a given threshold, chosen so that $I$ is nonempty. Their span is graded and closed under grid arrows,
since the head of an arrow lies in the same or an earlier
filtration step and has assigned slope at least that of its tail. It therefore descends. For each grid position the
selected words, with other positions fixed, contain whole
filtration steps, so the sum of $D(v)$ vanishes. At $p$ put
$A=\{i\in F_p:t_i>2\}$. The chosen set is closed under raising
in $A$, lowering in $F_p\setminus A$ and both operations if
$0\le t_i\le2$. Thus the coordinate wedge $w$ is fixed by
$X_A$ and $Y_{F_p\setminus A}$, and the same Laurent identity
gives
\[
 Y_{F_p}(z)w=z^{n_A(I)}X_A(z^{-1})\Omega_A w .
\]
Its top coefficient is primitive, so $B_p=n_A(I)=
\sum_{i\in F_p}a_i n_i(I)$, since $n_i(I)=0$ on the positions
closed in both directions. All inequalities are equalities.
The nested thresholds give the claimed polygon by
Theorem~\ref{th:HN}, and hence the eñe law.

\smallhead{Stability}
Suppose every factor is stable. Then all $s(v)$ are equal
and $0<a_i<1$ for every rank-two factor. Equality of slopes
forces a single coordinate wedge by the exterior norm bound.
As in Theorem~\ref{th:mixedgrid}, each grid slice must be
empty or full. For each nonempty $F_p$ the integral in $s$
must be an equality. Since the threshold set is empty near
$1$ and full near $0$, we get $B_p=0$ and $n_{F_p}(I)=0$.
Hence $Y_{F_p}(z)$ fixes the wedge modulo $p$. Its linear
coefficient shows closure under each lowering individually,
since replacements of one word by a missing neighbour yield
distinct exterior coordinates with coefficient $\pm1$.
For a downward closed set, $-n_{F_p}(I)$ counts the missing
upward neighbours with multiplicity, by pairing the two
letters in each position. It vanishes, proving closure also
upwards. The nonempty set is therefore the whole basis.
Conversely, tensor a subobject violating strictness with the
remaining factors. It stays saturated since the remaining
modules are free, and degrees add in slope by
Proposition~\ref{prop:ordered}.
\end{proof}

\secmark{Spectral flags and the height inequality}{Spectral flags}\label{sec:application}

\subsection{The geometric degree at a cut}

Give $E$ a Euclidean metric. In the notation of
Section~\ref{sec:flags}, let $D_i=\norm{v_i}$ be the quotient
norm, i.e. the distance from $v$ to $(F_i)_\R$. Before $v_i$
vanishes, put $u_i=v_i/g_i$, $U_i=\Z u_i$. The subobject
$\cJ_S(U_i,v_i)\subset\cJ_S(E_i,v_i)$ has initial line degree
\begin{equation}\label{eq:alpha}
 \alpha_i=-\log\norm{u_i}=\log g_i-\log D_i .
\end{equation}
The same degree is realized by the positive line $\cL(g_i)$
with its frame given norm $D_i$, since its finite contribution is
$\sum_p v_p(g_i)\log p$. One may use the primitive section in
the trivial system or the original section with this modification.
Here $\cL(g_i)$ is the line of the content ideal. The determinant
of $\cJ_S(E_i,v_i)$ itself has profile $\ind_S$ independently of
the vector. Adding the finite contribution to the primitive degree would count
the content twice.

For $i\le j$ with $v_j\ne0$, one has $g_i\mid g_j$, and
$u_i\mapsto(g_j/g_i)u_j$. The maps of pointed extensions are
honest comparison maps. The determinant lines instead obey
\begin{equation}\label{eq:twist}
    \cL(g_i)\otimes\cL(g_j/g_i)\simeq\cL(g_j) .
\end{equation}
Give the second frame norm $D_j/D_i$ to make this isometric.
The arrows compose by the uniqueness of Theorem~\ref{th:lines}.
If $\theta_{ij}$ is the angle of the residual vector at $i$
with its further orthogonal projection, $\cos\theta_{ij}=D_j/D_i$.
Hence
\begin{equation}\label{eq:increment}
       \alpha_j-\alpha_i
        =\sum_p v_p(g_j/g_i)\log p-\log\cos\theta_{ij}\ \ge0 .
\end{equation}
For $S$ containing the prime divisors of $g_j$, both summands are determined by the diagram with its metrics and
the local measurements of Corollary~\ref{cor:value}.

\subsection{The finite diagrams attached to a tensor}

All logarithms are natural. Fix a finite set of sites $\Sigma$.
A tensor has one finite-dimensional based rational vector space
at each site. A tensor product groups factors at the same site.
For the cost calculation we use an evaluation $\cH$ of width
$w\ge0$ with the following properties. They are proved for the
geometric evaluation in Appendices~\ref{app:evaluations}--\ref{app:square}.
It is finite and nonnegative on nonzero rational tensors. It is additive on tensor products, invariant under permutations
of copies and nonzero rational scaling, and obeys the folding rule
\[
 \cH(\textstyle\sum_i Y_i)\le s_w(\cH(Y_i)),\qquad
 s_w(c_i)=w\log\sum_i e^{c_i/w}.
\]
At width zero use the maximum. At every width put
$\cH(0)=-\infty$ and omit zero terms in decompositions.

Take a nonzero integral tensor $T$ with $f$ entries, write
$h_0=\cH(T)$, $b=f^n$, $m=nb$, and use $T^m$ for a tensor power.
In the entry lattice of this power let $E_n$ be the invariants
under permutations of the $b$ blocks of length $n$.
Its Euclidean norm is the restriction of the full entry norm.
In particular an orbit sum has squared norm equal to the size
of the orbit. An orbit-sum
basis gives $\rk E_n=\binom{2b-1}{b}\le4^b$.
For $K_n=2$ or $K_n=\max(2,n^2)$ put $F_n(a)=E_n\cap L_n(a)$,
where $L_n(a)$ is the rational span of
\begin{equation}\label{eq:flag}
 [x^\nu]\Big(\sum_{i=1}^{k}x_iY_i\Big)^{\otimes b},
 \qquad k\le K_n,\quad |\nu|=b,\quad
          \sum_i\nu_i\cH(Y_i)\le ma.
\end{equation}
Here the $Y_i$ are nonzero rational tensors in the format of $T^n$.
This is a finite increasing chain of saturated lattices. Put
$v=T^m$, and form the diagrams of Section~\ref{sec:flags}.
All the maps can alternatively be stored in the single object
of Theorem~\ref{th:chain}.

Each coefficient in \eqref{eq:flag} is a sum of at most $K_n^b$
words. A basis of its span uses at most $4^b$ such coefficients.
Applying the folding rule twice gives
\[
        \cH(Y)\le m(a+\omega_n)\quad(Y\in L_n(a)),\qquad
                \omega_n=\frac{w\log(4K_n)}n .
\]
Thus at $a_n=h_0-n^{-1/3}$ the image of $v$ is nonzero for large
$n$, and the gap in spectral value is at least
$\Delta_n=m(n^{-1/3}-\omega_n)>0$.

\subsection{The local cost as a least slope}

For an integral $T$ define the local decomposition value at price
$\lambda>0$ by
\begin{equation}\label{eq:cost}
 P_{p,\lambda}(T)=\lim_{k\to\infty}\frac1k
  \inf_{T^k=\sum_i Y_i}s_w\big(\cH(Y_i)+\lambda\log\norm{Y_i}_p\big),
\end{equation}
with rational summands and the maximum entry norm at $p$.
For $w>0$ the unregularized cost of a list is $w\log\chi_1$
of the series in the introduction. Since tensoring two permissible
lists takes their eñe product, their costs add. Taking the infimum
therefore gives subadditivity in the tensor exponent. The same
holds with maxima for $w=0$. The finite lower bound in
Appendix~\ref{app:costs} then gives the limit. The definition
also applies to nonzero rational tensors by the same argument or
by clearing a common denominator and using the scalar law.

List the stages of the
enlarged flag before the image vanishes. For each stage $i$ let
$a_i$ be the supremum of the cuts realizing it and $g_i$ the
content of that image. Define the orthogonal sum
\[
        M_n^{\rm cost}=\bigoplus_i\cL(g_i),\qquad
                 \norm{\text{frame}_i}=e^{ma_i}.
\]
The real cut endpoints are extra labels on the chain. This metric records the cost of the cut, while
\eqref{eq:alpha} uses its Euclidean distance. For a fixed $p$
give the finite places weight zero except for $\lambda\log p$
at $p$ in \eqref{eq:degree}. Denote the resulting least slope by
$\mu_{\min}^{p,\lambda}$.

\begin{proposition}\label{prop:least}
With this metric and these weights,
\begin{equation}\label{eq:least}
 -\frac{\mu_{\min}^{p,\lambda}(M_n^{\rm cost})}{m}
     =\max_i\left\{a_i-\lambda\frac{v_p(g_i)\log p}{m}\right\},
 \qquad
 P_{p,\lambda}(T)=-\lim_{n\to\infty}
                    \frac{\mu_{\min}^{p,\lambda}(M_n^{\rm cost})}{m}.
\end{equation}
For $w>0$ let $K(M)=K_w(M)=\prod_i(1-e^{-\mu_i(M)/w}z)$ for the slope
list with multiplicities. On these orthogonal sums
$K(M\otimes N)=K(M)\star K(N)$, and each fixed positive ghost
recovers the second limit by taking $(w/mj)\log\chi_j$.
\end{proposition}
\begin{proof}
Order the lines by decreasing degree and apply
Proposition~\ref{prop:ordered}. This gives the first identity
including at excluded endpoints, since only a supremum is taken.
For a real cut $a$ with nonzero image write $g_n(a)$ for
its content. On stage $i$ this is $g_i$, so the maximum equals
the supremum of $a-\lambda v_p(g_n(a))\log p/m$ over such cuts.
Theorem~\ref{th:costtransform} gives the second equality.
Pairwise sums of slopes give pairwise
products of the exponential parameters, exactly the eñe law.
There are at most $4^b$ nonzero stages before vanishing. Hence
\[
 0\le \frac{w}{mj}\log\chi_j(K(M_n^{\rm cost}))
          +\frac{\mu_{\min}^{p,\lambda}(M_n^{\rm cost})}{m}
       \le\frac{w\log4}{nj}.
\]
This proves the assertion. The tensor identity is for the slope
objects. It does not assert that the flag of an arbitrary product
of two tensors is the product of their individual flags.
\end{proof}

\subsection{The prescribed metric and the labelled height estimate}

The following result identifies exactly the arithmetic input to the
semistability statement. It also gives a quantitative interpretation
when the inequality fails.

\begin{theorem}\label{th:height}
At a cut with nonzero image write $U=\Z u$, $v_i=g_i u$ and
$P=\cJ_S(U,v_i)$ for a nonempty finite set $S$ of primes.
Use the quotient metric on $U$ and give every
column $b_p$ length $p e^{-c}$, orthogonally to the other factors.
For every real $c$ the following three conditions are equivalent.
\begin{enumerate}
\item $\log g_i\le\log D_i+c$.
\item $P$ is semistable.
\item All tensor powers of $P$ are semistable.
\end{enumerate}
Writing $s=|S|$, one has the exact defect formula
\begin{equation}\label{eq:defect}
 \frac{\mu_{\max}(P^{\otimes k})}{k}-\mu(P)
       =\frac{s}{s+1}\big(\log g_i-\log D_i-c\big)_+
                  \qquad(k\ge1).
\end{equation}
\end{theorem}
\begin{proof}
All $\beta_p$ equal $c$. Apply Theorem~\ref{th:star} to
\eqref{eq:alpha}. For $\alpha_i>c$ the top slope is $\alpha_i$
and the other slopes are all $c$ by Corollary~\ref{cor:polygon}.
For $\alpha_i\le c$ the top slope equals the mean. Taking tensor
powers gives \eqref{eq:defect}.
\end{proof}

For the height application take $T=T_0D$ with $T_0$ nonzero
integral. The labels in $D$ are a finite product of binary
diagonals, each of the form
\[
              D_J=\sum_{i=0}^1\bigotimes_{x\in J}e_i,
                          \qquad\varnothing\ne J\subseteq\Sigma ,
\]
where $e_0,e_1$ are the standard basis vectors. Each factor has
its own registers, including when a subset occurs more than
once. The empty product is allowed. From here to the end of
the section fix a minimal homogeneous blocked evaluation
given by Lemma~\ref{tensor:ac:min}. Appendix~\ref{app:angle}
states the precise hypotheses used in passing to the height.
Use the Euclidean entry norm. Let
$B_0=\log\norm{T_0}$ and $d_0=\log\norm D$. For either flag at $a_n$ and all sufficiently large $n$, write $g_n$ for the content and $\vartheta_n$ for the angle
of $T^m$ to $L_n(a_n)$, using $\pi/2$ for the zero subspace. Then
\[
           \log D_i=m(B_0+d_0)+\log\sin\vartheta_n .
\]
Computing the content in the ambient entry lattice gives the same
integer. Indeed if $T^m=Y+gU$ with $Y$ in the invariant span
and $g\ne0$, then $U$ is invariant as well. The Euclidean
distance is also unchanged, as the subspace and vector both
lie in the real invariant space. For $w>0$ define $\rho_n$ by
$\HB(\rho_n)/\rho_n=\Delta_n/w$, where
$\HB(x)=-x\log x-(1-x)\log(1-x)$, with the endpoint values by
continuity. For $w=0$ set $\rho_n=0$. Put
\begin{equation}\label{eq:Rn}
 R_n=\frac{\rho_n mB_0+
          \tfrac12\HB(\min(\rho_n,\tfrac12))}{1-\rho_n}.
\end{equation}
Apply Theorem~\ref{th:relheight} to $X=T^m$ and $L=L_n(a_n)$.
The gap is at least $\Delta_n$. The unlabelled tensor has log
norm $mB_0$, and the $m$ copies of the labels have log norm
$md_0$. Thus \eqref{eq:relweak} gives
\begin{equation}\label{eq:input}
              \log g_n-\log D_i\le -m d_0+R_n .
\end{equation}
For $w>0$ the inequality $\HB(x)/x\le1-\log x$ gives
$\rho_n\le e^{1-\Delta_n/w}$. Eventually
$\Delta_n\ge mn^{-1/3}/2$ and $\rho_n<1/2$. Substituting
$\HB(\rho_n)=\rho_n\Delta_n/w$ shows that $R_n=o(1)$.
For $w=0$ the error is zero.

\begin{corollary}\label{cor:spectral}
For these labelled data and large $n$, $c=-md_0+R_n$ makes the pointed line
extensions semistable in every tensor power. With the uncorrected
choice $c=-md_0$ their maximal-slope excess per tensor factor is
at most $R_n$, uniformly in the finite set of primes. Moreover,
using $v_p(r_{p,n})$ from the elementary modification and any
finite $S$ containing the support of $g_n$, one has
\begin{equation}\label{eq:finalineq}
 \sum_{p\in S}\left(v_p(r_{p,n})-v_p(c_p)+\frac1{p-1}\right)\log p
             \le mB_0+\log\sin\vartheta_n+R_n .
\end{equation}
\end{corollary}
\begin{proof}
The first two assertions follow from Theorem~\ref{th:height}.
The sum equals $\log g_n$ by Corollary~\ref{cor:value}.
Substitute the expression for $\log D_i$ into \eqref{eq:input}.
\end{proof}

Divide \eqref{eq:finalineq} by $m$ and use
$\log\sin\vartheta_n\le0$. By Theorem~\ref{th:costlimit} we
obtain, for either flag,
\[
 \sum_p\lim_{\lambda\downarrow0}
         \frac{h_0-P_{p,\lambda}(T)}{\lambda}
                   =\lim_n\frac{\log g_n}{m}\le B_0 .
\]
The uniform bound \eqref{eq:costuniform} handles primes entering
the support as $n$ varies. The implications in
Theorem~\ref{th:height} go both ways. Choosing a metric to make
a given extension semistable would not prove the estimate for
the metric fixed by the labels.

\begin{example}[A necessary restriction]\label{ex:angle}
Take $v=(1,0)$ and $F=\Z(N,1)\subset\Z^2$ with the standard
Euclidean norm. Its quotient content is one since the pair
$v,(N,1)$ is a basis. Its distance is $1/\sqrt{1+N^2}$.
The degree of the primitive image is $\tfrac12\log(1+N^2)$
although every local content order is zero. With $c=0$ the
pointed extension is unstable for $N\ne0$. All the finite
descent conditions above hold. Thus control of the particular
subspaces in \eqref{eq:flag} is indispensable to the height
argument.
\end{example}

\subsection{Several tensors with the same spectral value}

Keep the same evaluation and labels. Fix $r$ pairwise
nonproportional integral tensors $T_i=T_{i,0}D$ of the same
format with common label registers and $\cH(T_i)=h_0$. At the
cut $a_n$ for either flag, take the saturation $\Lambda_n$ of
the span of the images $v_i$ of $T_i^m$ in the quotient, with the induced
metric. Here $\delta(F)=-\log\vol(F)$ is the Euclidean degree
in the real span of $F$. Theorem~\ref{th:relseveral} proves
that for large $n$ the rank is $r$ and for every rank-$j$
sublattice $F\ne0$,
\begin{equation}\label{eq:multi}
            \delta(F)/j\le -md_0+\tfrac12\log j+\epsilon_n,
              \qquad 0\le\epsilon_n\longrightarrow0 .
\end{equation}
Use $\Lambda_n$ as the trivial part of \eqref{eq:J}. Assign to
each column one $v_i$, using every $v_i$ at least once. This
requires $|S|\ge r$. The choice of primes is otherwise arbitrary.

\begin{corollary}\label{cor:multi}
For all sufficiently large $n$ there are column lengths giving a semistable
extension of slope $-md_0+\tfrac12\log r+\epsilon_n$. For mean
slope prescribed to be exactly $-md_0$, the column lengths can
be chosen so that \emph{every} slope $\lambda$ satisfies
\[
        \left|\frac{\lambda}{m}+d_0\right|
                 \le \frac{r}{m}
                       \left(\tfrac12\log r+\epsilon_n\right).
\]
The bound is uniform in the number of repeated columns.
\end{corollary}
\begin{proof}
The measured sections span $\Lambda_n\otimes\Q$. The quotient
term in \eqref{eq:optimal} vanishes. The first assertion follows
from the upper bound for $\mu_{\max}(\Lambda_n)$.
At $x=-md_0$ the minimal excess is exactly $\Phi_{\Lambda_n}(x)$,
at most $r(\tfrac12\log r+\epsilon_n)$. For an object of mean $x$
the sums of positive and negative deviations from $x$ agree in
absolute value. Thus each individual deviation is bounded by the
same number.
\end{proof}

The Euclidean metric on the spectral quotient is unchanged in this
construction. The added column lengths depend on that metric.
The arithmetic estimate \eqref{eq:multi} uses the spectral
gap and the control of the saturation index in
Appendix~\ref{app:angle}. The optimization of the full slope
polygon then uses only Theorem~\ref{th:optimal}.

\subsection{The total finite degree}\label{sec:finitevalue}

We collect the conclusions in a form that can be used without
choosing any of the auxiliary column lengths. In particular
the placement is fixed when computing a decomposition cost.
Adjoining new sites at which to decompose a tensor is a separate
operation.

\begin{theorem}[Labelled finite degree]\label{th:labelleddegree}
There exists a homogeneous geometric evaluation $\cH$ on rational
tensors in the Euclidean plane for which the following holds simultaneously
for all placements, tensors and prices.
On any finite placement $\Sigma$ of width $w=W(\Sigma)$, take
$T=T_0D$ with $T_0$ nonzero integral and $D$ any product of
independent binary diagonals as above. Write $h_0=\cH(T)$ and use
the cost \eqref{eq:cost}. Then
\begin{align}
 b_p(T)&=\lim_{\lambda\downarrow0}\frac{h_0-P_{p,\lambda}(T)}{\lambda}
       =\sup_{\lambda>0}\frac{h_0-P_{p,\lambda}(T)}{\lambda}\ge0,
       \label{eq:degreeprice}\\
 \sum_p b_p(T)&=\lim_{n\to\infty}\frac{\log g_n}{m}
                       \le\log\norm{T_0} .\label{eq:labelleddegree}
\end{align}
The content limit holds for either flag, with $m=n f^n$ as in
\eqref{eq:flag}. For every finite set $\cP$ and arbitrary prices
$\lambda_p>0$,
\begin{equation}\label{eq:independentprices}
 0\le\sum_{p\in\cP}\frac{\cH(T)-P_{p,\lambda_p}(T)}{\lambda_p}
                         \le\log\norm{T_0}.
\end{equation}
\end{theorem}
\begin{proof}
Choose the minimal homogeneous evaluation of Lemma~\ref{tensor:ac:min}.
Theorem~\ref{th:costlimit} proves the two equalities, including the
interchange of the limit and the prime sum. The degree bound follows
from Corollary~\ref{cor:spectral} by the calculation after its proof.
The one-term list gives $P_{p,\lambda}(T)\le h_0$ by integrality.
Now take the indicated prices in \eqref{eq:degreeprice}.
\end{proof}

The proof requires minimality of $\cH$ in the pointwise order.
It makes no assertion of uniqueness. In particular $P_{p,\lambda}(D)=\cH(D)$
for every product of labels, by taking the scalar base $1$.
For a positive integer $c$, scaling the decompositions in both
directions gives $b_p(cT)=b_p(T)+v_p(c)\log p$. Thus
\[
                  \sum_p\frac{b_p(T)}{\log p}[p]
\]
is an effective real divisor of finite degree, with the usual
change under integral scaling. No choice of a multiplicative
local evaluation is involved. Tensoring lists gives the inequality
$P_{p,\lambda}(TU)\le P_{p,\lambda}(T)+P_{p,\lambda}(U)$ on a
common placement. Equality for general products would require
an additional argument.

\subsection{Two sites and elementary divisors}\label{sec:matrixcost}

At two sites of distance $w>0$ the arithmetic estimate has a
direct determinant proof. Rational changes of basis carry a
matrix of rank $r$ to the $r$-term diagonal up to padding, so
$\cH(X)=w\log r$ for $X\ne0$.

\begin{proposition}[The matrix calculation]\label{tensor:loc:smith}
For a nonzero rational matrix $X$ let $p^{a_i}$ be its nonzero
Smith entries at $p$, up to units. Put
\[
 F_{p,t}(X)=\prod_i(1-p^{-ta_i/w}z).
\]
Then $F_{p,t}(X\otimes Y)=F_{p,t}(X)\star F_{p,t}(Y)$ for tensor products
and $\exp(P_{p,t}(X)/w)=\chi_1 F_{p,t}(X)$.
For a nonzero integral matrix $T$ of rank $r$ let $D_r(T)$ be
the positive gcd of its minors of order $r$. Then
\begin{equation}\label{tensor:loc:determinant}
 \sum_p b_p(T)=\frac{\log D_r(T)}r
           \le\log\frac{\|T\|_{\rm E}}{\sqrt r}.
\end{equation}
The sum is unchanged on adjoining any independent binary
diagonals supported on these two sites or on either one.
\end{proposition}

\begin{proof}
Move an entry of least valuation to the first position and
normalize its unit. It divides every other entry over
$\Z_{(p)}$ after clearing a common denominator. Clear its
row and column by integral operations and repeat. These
operations and their inverses preserve the maximum $p$-adic
norm. On the tensor product the diagonal entries multiply in
pairs, giving the asserted eñe law.

For $u>0$ let $N_X(u)=\#\{i:p^{-a_i}>u\}$. This is the least
rank of a rational matrix within $p$-adic distance $u$ of $X$.
Truncating the diagonal proves one direction. For the other,
divide the retained rows of the corresponding square submatrix
of an approximation by their diagonal entries. The result is
the identity modulo $p$ and hence invertible.
If $X=\sum_j Y_j$, the sum over $\|Y_j\|_p>u$ is such an
approximation, so
\[
 N_X(u)\le\sum_{\|Y_j\|_p>u}\operatorname{rank}Y_j.
\]
Integrating against $s u^{s-1}\,du$ with $s=t/w$ gives
\[
 \sum_i p^{-s a_i}\le
 \sum_j(\operatorname{rank}Y_j)\|Y_j\|_p^s.
\]
The right side is the first ghost of the decomposition. Equality
is attained by the rank-one terms of the Smith diagonal,
transported back to the original coordinates. The eñe law
makes the infimum multiplicative on powers, proving the formula
for $P_{p,t}$.

Now apply \eqref{eq:degreeprice} and differentiate at zero.
This gives $b_p(T)=(\log p)\sum_i a_i/r$.
Row and column operations preserve the ideal of minors by
multilinearity and invertibility. On the diagonal this gives
$v_p(D_r(T))=\sum_i a_i$. Summing proves the equality
in \eqref{tensor:loc:determinant}. If $\sigma_i$ are the nonzero real
singular values, Cauchy--Binet and the arithmetic-geometric
mean inequality give
\[
 D_r(T)^2\le\sum_{|I|=|J|=r}\det(T_{I,J})^2
       =\prod_i\sigma_i^2\le(\|T\|_{\rm E}^2/r)^r .
\]
Finally a two-site binary diagonal repeats each exponent twice,
and a singleton contributes a primitive vector. Both operations
preserve the average of the exponents.
\end{proof}

\secmark{Extension to all roots of unity}{The Habiro obstruction}\label{sec:hab}

The arithmetic diagonal considered above sees the prime-power
branches through $q=1$. A natural extension problem is to impose
the same integral comparisons on a ring detecting \emph{all} roots
of unity. We give an exact answer in the finite support category.
This is one specific extension problem. It is not a criterion for
the existence of an absolute arithmetic space.

Write
\[
  \cH_{\Z}=\varprojlim_N \Z[q]\Big/\Big(\prod_{j=1}^N(1-q^j)\Big)
\]
for the Habiro ring \cite{Hab}. The substitutions $q\mapsto q^s$
extend by continuity. There are Taylor maps at all roots of unity
$\zeta$ to $\Z[\zeta][[q-\zeta]]$, since each additional multiple
of the order supplies another vanishing factor. An integral lift
here means a finite projective module with everywhere defined
linearized comparisons satisfying the cocycle, whose Taylor
system at $1$ is isomorphic to the given one. We allow extra
zeros of the comparisons away from $1$. The hypothesis of
integrality is central. Compare the different question of
descending modified $q$-Hodge complexes in \cite{Wag}.

\begin{lemma}\label{lem:hablocal}
If $\zeta$ has order $\ell$ prime, then over
$\Z_\ell[\zeta][[q-\zeta]]$ the Taylor map at $\zeta$ agrees with
the one obtained by substituting $h=(\zeta-1)+(q-\zeta)$ in the
Taylor series at $1$.
\end{lemma}
\begin{proof}
Both maps are continuous into the $(\ell,q-\zeta)$-adic topology.
The substitution converges since $\zeta-1$ is topologically
nilpotent, and the defining ideals for the inverse limit vanish
to arbitrarily high order at $1$ and at $\zeta$. The maps agree
on the dense polynomial ring. The same reasoning in an idempotent
presentation identifies the two base changes of a finite projective
module and of its comparisons.
\end{proof}

\begin{theorem}[Integral obstruction]\label{th:Hab}
If an effective system has an integral lift, its determinant
orders $k_p$ are independent of $p$.
\begin{enumerate}
\item A positive line admits a lift exactly for a constant profile.
\item An object of $\cG$ admits a lift exactly when all $k_p=0$.
In this case it is integrally isomorphic to its constant system
at the section.
\end{enumerate}
\end{theorem}
\begin{proof}
Take determinants. Work with the resulting line bundle, choosing
local frames near $1$ and at a primitive $\ell$-th root $\zeta$.
The $\ell$-comparison from the fibre at $q^\ell$ to the one at
$q$ vanishes to order $k_\ell$ at $\zeta$, by
Lemma~\ref{lem:hablocal}. For $p\ne\ell$ choose $f\ge1$ with
$m=p^f\equiv1\bmod\ell$. The $m$-power map fixes both roots.
Let $a_m(1)$ and $a_m(\zeta)$ denote the multipliers of the
endomorphisms there. The latter is an algebraic integer, since it
is an endomorphism of an invertible $\Z[\zeta]$-module.
In the cocycle
\[
              C_m(q) C_\ell(q^m)=C_\ell(q) C_m(q^\ell)
\]
compare the leading terms at $\zeta$. The derivative of the
$m$-power map there is $m$, so
\[
             a_m(\zeta)m^{k_\ell}=a_m(1)=\pm p^{f k_p}.
\]
It follows that $k_p\ge k_\ell$. Interchange the primes.
The converse for lines is supplied by $\qint{s}^k$.

For $\cG$ one $k_p$ is zero, so all must vanish. Then every
$A_p$ is unimodular. In \eqref{eq:gauge} the linear operator
on the unknown $n$-th coefficient of $B$ is
$X\mapsto X A_p-p^n A_p X$. This is invertible modulo $p$
for $n\ge1$. Induction gives $B\in\GL_r(R_p)$ for all $p$,
hence $B\in\GL_r(R)$. The resulting constant matrices extend
over the Habiro ring.
\end{proof}

\begin{corollary}\label{cor:invert}
For $A=\Z[S^{-1}]$ with $S$ finite, perform the Taylor comparison
over $A[[h]]$ and take the Habiro completion of $A[q]$. A positive line over $\Z[[h]]$, after this base change, has a lift precisely when $k_p=k$ is constant for $p\notin S$.
\end{corollary}
\begin{proof}
The same two-prime test works outside $S$. Conversely use
\[
                  \qint{s}^k
              \prod_{\ell\in S}\ell^{v_\ell(s)(k_\ell-k)}.
\]
The gauge $B/J^k$ is a unit over $A[[h]]$ by
\eqref{eq:Bline}. This is a coefficientwise extension of scalars
followed by completion.
\end{proof}

\subsection{The obstruction on individual weights}

A constant determinant can mask incompatible summands. A stronger
test follows by keeping the elementary divisors in the same
calculation.

\begin{proposition}\label{prop:habhigher}
For an integral lift and any simultaneous eigenvector at the
section over $\overline{\Q}$, let $\alpha_p$ be its eigenvalue
for $A_p$. There is an integer $b\ge0$, depending on the vector,
such that $\alpha_p/p^b$ is an algebraic unit for every $p$.
Consequently a finite direct sum of positive lines has an integral
lift, even allowing a lift mixing the summands, if and only if
each individual profile is constant.
\end{proposition}
\begin{proof}
Work at a primitive $\ell$-th root in the parameter
$z=\log(q/\zeta)$ over $\Q(\zeta)$. In formal bases write the
$\ell$-comparison as $U(z)D(z)V(z)$, where $U,V$ are invertible
and $D=\diag(z^{b_i})$ with $b_i$ nondecreasing. All $b_i$
are finite by Lemma~\ref{lem:hablocal}. With $m=p^f$ as above
the matrix cocycle becomes
\[
       P(z)D(mz)=D(z)Q(z),\quad
       P=U(z)^{-1} C_m(q) U(mz),\quad
       Q=V(z) C_m(q^\ell)V(mz)^{-1}.
\]
Hence $P(0)$ is upper block triangular and $Q(0)$ lower block
triangular, grouped by the $b_i$. On the block of exponent $b$,
$Q_{bb}(0)=m^b P_{bb}(0)$. The determinant of $P(0)$ is a unit
by the proof of Theorem~\ref{th:Hab}. Its eigenvalues are
algebraic integers since $C_m(\zeta)$ preserves a projective
integral lattice. They are therefore all algebraic units.

For a fixed simultaneous eigenvector $v$, the vector $V(0)v$
is an eigenvector of $Q(0)$ with eigenvalue $\alpha_p^f$.
Its first nonzero block has an exponent $b$ independent of
$p\ne\ell$, since $V(0)$ was chosen using $\ell$ alone. The block
identity gives $\alpha_p^f/p^{fb}$ an algebraic unit. This is
equivalent to $\alpha_p/p^b$ being an algebraic unit. Using a third prime to
compare different $\ell$ gives a single $b$ for all primes.
For direct sums use the individual eigenvectors and the explicit
lifts of the constant profiles.
\end{proof}

For instance the profiles $\ind_{\{2\}}$ and $1-\ind_{\{2\}}$
have constant sum and the same unordered pair of weights at
every prime. Their direct sum still fails the test. Even the whole
list of elementary divisors, if recorded separately at each prime,
can lose the required compatibility.

\subsection{Rational and algebraic comparisons}\label{sec:transc}

Theorem~\ref{th:Hab} concerns integrality at every root. There is
a second obstruction, even if additional poles away from the formal
chart are allowed. It depends only on the power series at $1$.

\begin{theorem}[Algebraicity of a determinant]\label{th:transc}
For an effective system the following conditions are equivalent.
\begin{enumerate}
\item In some integral basis, $\det C_s$ is algebraic over
$\Q(q)$ for at least one integer $s>1$.
\item The profile $(k_\ell)_\ell$ is constant.
\item In a common integral basis every $\det C_s$ belongs to $\Z[q]$.
\end{enumerate}
In particular, for an object of $\cG$ with nonzero determinant
divisor, every $\det C_s$ with $s>1$ is transcendental over $\Q(q)$
in every integral basis, even for $s$ prime to the divisor.
\end{theorem}

We first give the elementary argument when the determinant in
part 1 is rational. For algebraic determinants we use cyclotomic Hilbert
irreducibility to find a conjugate of valuation zero for a
long product of consecutive values. Conditioning on this
event affects only a bounded number of further terms in the
orbit. The proof of the theorem will
be completed in Section~\ref{sec:conjugates}.

\smallhead{The orbit identity}
Put $f(q)=\det C_s$. For $\ell\nmid s$ and a primitive $\ell^j$-th
root $\zeta$, evaluate the series in $\overline{\Q}_\ell$, where
$|\zeta-1|_\ell<1$. Let $d\ge1$ satisfy $m=s^d\equiv1\bmod\ell^j$.
The determinant of the $\ell^j$-comparison is a unit times
$\qint{\ell^j}^{k_\ell}$ by iteration, so has order $k_\ell$ at
$\zeta$. As in Theorem~\ref{th:Hab}, comparing leading coefficients
in the cocycle for $m$ and $\ell^j$ gives
\begin{equation}\label{eq:orbit}
  \prod_{i=0}^{d-1} f(\zeta^{s^i})
    =\det C_m(\zeta)=\frac{(\det A_s)^d}{m^{k_\ell}}
    =\pm\prod_{p\mid s}p^{d v_p(s)(k_p-k_\ell)} .
\end{equation}
This holds at every primitive root of that order, in the same
$\ell$-adic branch. For algebraic $f$, away from finitely many
orders these values are algebraic numbers since they satisfy the
specialized polynomial. We can then view the equality in
$\overline{\Q}$ by fixing an embedding into $\overline{\Q}_\ell$.
This procedure uses no evaluation of a general integral series at
a prime-to-$p$ root in the $p$-adic topology.

\smallhead{The rational case}
Fix $p\mid s$. The series $f$ is nonzero modulo $p$.
Indeed each prime comparison determinant is a unit times a power
of a monic polynomial and the substitutions are injective modulo
$p$, as $q^a-1$ has positive finite $h$-order there.
If $f=A(q)/B(q)$ is rational, take the polynomials over
$\Z_{(p)}$, scaling so that at least one is nonzero modulo $p$.
Both have nonzero reduction by the equality $A=Bf$ in
$\Z_{(p)}[[h]]$.

At any place over $p$ the reduction of $\zeta$ has order $\ell^j$.
Neither reduced polynomial vanishes at any such root for large
$j$, since each has only finitely many roots. Thus every factor on
the left of \eqref{eq:orbit} has valuation zero. This gives
$k_p=k_\ell$ for all $p\mid s$ and all $\ell\nmid s$, proving
constancy. Conversely, for a constant profile use
Theorem~\ref{th:lines} on the determinant after removing its
sign character. A determinant basis change by a unit is realized
by multiplying one basis vector by that unit in positive rank.
This gives part 3, which implies part 1.

\smallhead{Specialization of algebraic series}
Write $\Q^{\rm cyc}=\Q(\mu_\infty)$. We use Zannier's
cyclotomic irreducibility theorem \cite[definition on p.~2 and
Theorem~2.1 on p.~6]{Zan} with ground number field $\Q$.
For a finite cover $\pi:Y\to\mathbb G_m^r$ of degree $D$
defined over $\Q^{\rm cyc}$ the pullback hypothesis is
\[
  \mathbb G_m^r\times_{[a],\pi}Y\ \text{is geometrically
  irreducible for every }a\ge1,\qquad
  [a](x_1,\ldots,x_r)=(x_1^a,\ldots,x_r^a).
\]
Under this hypothesis there is a finite union of translates of
proper subtori by torsion points outside which every torsion
point has irreducible fibre over $\Q^{\rm cyc}$, with each lift
generating an extension of degree $D$. We apply this on the
finite \'etale locus, where the $D$ geometric points therefore
form one Galois orbit. In dimension one the exceptional set
is finite. The three applications below concern a single
algebraic function, the product of two covers with independent
variables, and a restriction of that product to a monomial
curve. The last application needs a separate pullback check.

\begin{lemma}\label{lem:pb}
For $u\in K=\Frac\Z[[q-1]]$ algebraic over $\Q(q)$, the normalization
of $\mathbb G_m$ in $\Q(q,u)$ has the pullback property.
In particular, at every root of unity of sufficiently large order
the roots of the specialized minimal polynomial are conjugate
over $\Q^{\rm cyc}$.
\end{lemma}
\begin{proof}
The field $\Q(q,u)\subset\Q((h))$ has no new algebraic constants.
Indeed after extending constants to $\overline{\Q}$, any root of
a constant polynomial in the Laurent series field is constant.
The cover is therefore geometrically integral. Over $\overline{\Q}$
the extension adjoining an $n$-th root of $q$ is cyclic. A
nontrivial intersection with $\overline{\Q}(q,u)$ would put a
$b$-th root of $q$ in that field for some $b>1$ dividing $n$.
Its expression would use only a number field $H$ of constants.
Choose a prime $\mathfrak p$ of $H$ dividing $b$.
Since $u\in K$ the root would lie in
$\Frac(\cO_{H,\mathfrak p}[[h]])$ and, being integral,
in the regular local ring $\cO_{H,\mathfrak p}[[h]]$ itself.
But its expansion is $\eta(1+h/b+\cdots)$ with $\eta^b=1$,
and $\eta/b$ is not integral at $\mathfrak p$.

Thus the cyclic extension and the geometric function field
are linearly disjoint. The generic power pullback is integral,
and every component dominates the base since the power map is
finite \'etale. This proves the pullback hypothesis.
Off a finite set one can clear denominators, make the minimal
polynomial monic and invert its discriminant. The resulting
finite \'etale algebra over this open subset of the torus is
normal and has the prescribed function field. Its fibre points
are exactly the distinct specialized roots. The dimension-one
case of \cite[Theorem~2.1]{Zan} proves the assertion.
\end{proof}

\subsection{Independence along a power orbit}\label{sec:orbit}

Fix $b>1$ an integer and work over the field
\[
           L=\bigcup_{m\ge1}\overline{\Q}(q^{1/m})
\]
with compatible roots, using the expansions with constant term one
at $q=1$. Let $\sigma$ be an automorphism of an
algebraic closure extending $q^a\mapsto q^{ba}$ for $a\in\Q$,
fixing $\overline{\Q}$. For a finite Galois extension $F_0/L$
put $F_i=\sigma^i F_0$, $i\in\Z$, and let $F_I$ denote the
compositum of the $F_i$ for $i$ in an interval $I$.

\begin{lemma}\label{lem:tail}
There is a constant $c\ge1$ depending only on $F_0$ and $\sigma$
such that $F_0$ is linearly disjoint over $L$ from $F_{[c,\infty)}$,
and also from $F_{(-\infty,-c]}$.
\end{lemma}
\begin{proof}
Put $D_n=[F_{[1,n]}:L]$, $D_0=1$. The integers $D_{n+1}/D_n$
do not increase. Indeed the degree contributed by $F_{n+1}$
can only increase if we omit $F_1$ from the preceding fields,
and shifting all indices by one preserves degrees. Thus for
large $n$ we have $D_n=A e^n$ for a constant $A$ and a positive
integer $e$.

For $m$ sufficiently large and any $n\ge1$, Galois theory gives
\[
 [F_{[1,n]}\cap F_{[n+1,n+m]}:L]
       =D_nD_m/D_{n+m}=D_n/e^n .
\]
This stays bounded independently of $n$ and the same bound holds
as $m\to\infty$. Consequently
$F_{\rm tail}=\bigcap_{j\ge1}F_{[j,\infty)}$ is finite over $L$.
Indeed $F_{\rm tail}$ is the increasing union of its intersections with
$F_{[1,n]}$, each bounded in degree by the preceding calculation.
Also $\sigma F_{\rm tail}=F_{\rm tail}$.

Every such finite invariant extension is trivial. To see this,
choose a primitive element $\alpha$ of $F_{\rm tail}/L$ and descend its
minimal polynomial to a polynomial $P(t,Y)$ over $\overline{\Q}(t)$
where $t=q^{1/a}$ for some $a$. Write
$\sigma\alpha=\sum_i c_i\alpha^i$ with $c_i\in L$ and choose
$w=t^{1/m}$ so all $c_i\in\overline{\Q}(w)$. The polynomials
$P(w^m,Y)$ and $P(w^{mb},Y)$ are irreducible over $L$, and hence
over $\overline{\Q}(w)$. Consequently
\[
  \overline{\Q}(w,\sigma\alpha)=\overline{\Q}(w,\alpha)
\]
by inclusion and equality of degrees. If the normalized cover
defined by $P(t,Y)$ has $\nu$ geometric branch points in
$\mathbb G_m$, the two covers over $w$ have $m\nu$ and $mb\nu$,
since the power maps are \'etale there. Equality gives $\nu=0$.

A connected cover in characteristic zero ramified only over
zero and infinity is a power cover over $\overline{\Q}$.
Indeed Riemann--Hurwitz on the smooth compactification forces
genus zero and a single point over each of zero and infinity.
In a coordinate with those two points at zero and infinity the
map is a constant times a power. It splits over $L$, proving
$F_{\rm tail}=L$. Now $F_0\cap F_{[j,\infty)}$ decreases to $L$ and
stabilizes by finiteness. Galois theory gives linear disjointness.
For the past use the same argument with the indices reversed.
The resulting invariant field is again fixed as a field by
$\sigma$, so the branch argument is identical.
\end{proof}

\begin{lemma}\label{lem:avoid}
Suppose $b$ is not a perfect power. For a finite list of elements
of $\Q^\times$ outside $\{\pm b^j:j\in\Z\}$, there are arbitrarily
large primes $\ell$ at which none of them reduces into the subgroup
generated by $b$ and $-1$ in $\F_\ell^\times$.
\end{lemma}
\begin{proof}
For each listed $r$ the vectors of finite valuations of $r$ and
$b$ are linearly independent over $\Q$. In fact the valuation
vector of $b$ is primitive, so a proportionality factor would be
an integer. Choose an odd prime $t$ larger than the list size and
dividing none of a chosen list of nonzero $2$-by-$2$ minors, one for each pair. The class of
each $r$ then lies outside the span of $b$ modulo $t$-th powers.
This persists over $H=\Q(\mu_t)$ by taking the norm, since
$[H:\Q]=t-1$.

By Kummer theory \cite[Theorem~5.30]{MiF}, in the extension of $H$
adjoining the $t$-th roots of $b$ and all $r$ there is an
automorphism fixing $b^{1/t}$ and moving every $r^{1/t}$.
Indeed in the annihilator of the class of $b$ the forbidden
conditions are fewer than $t$ proper hyperplanes over $\F_t$.
Apply Chebotarev \cite[Chapter V, Theorem 3.23]{MiC} to this
conjugacy class in the extension, which is Galois over $\Q$.
The conditions are invariant under conjugacy, since the
automorphism fixes $\mu_t$ and hence fixes either all or none
of the roots of each binomial. Excluding finitely many primes
gives $\ell\equiv1\bmod t$ with $b$ a $t$-th power and none of
the $r$ a $t$-th power modulo $\ell$. As $t$ is odd, this also
excludes the negatives of powers of $b$.
\end{proof}

\subsection{Conjugates of a product of consecutive values}\label{sec:conjugates}

\begin{proof}[Completion of the proof of Theorem~\ref{th:transc}]
Assume now that $f=\det C_s$ is algebraic. Fix $p\mid s$ and
write $s=b^e$ with $b>1$ not a perfect power. Put
\[
       g(q)=f(q)f(q^{-1}),\qquad
       u_n(q)=\prod_{i=0}^{n-1}g(q^{b^i}).
\]
These are algebraic series in $\Z[[h]]$, nonzero modulo $p$.
Indeed $q\mapsto q^{-1}$ acts by an integral automorphism at the
section and positive power substitutions are injective modulo $p$.
The symmetry of $g$ will remove a possible sign in a congruence
between exponents.

\smallhead{A deterministic sum}
Take a primitive $\ell^j$-th root $\zeta$ as in \eqref{eq:orbit},
with $\ell\nmid s$ and $\ell^j$ sufficiently large. Write $D$ for
the order of $b$ modulo $\ell^j$ and $d$ for its order modulo the
subgroup $\{\pm1\}$. In the $\ell$-adic branch let
$g_i=g(\zeta^{b^i})$, so $g_{i+d}=g_i$. Choose a common finite
Galois extension of $\Q^{\rm cyc}$ containing the values of $f$
on the orbit and its inverse, and a place over $p$ with $v_p(p)=1$.
For a uniformly distributed automorphism $\tau$ of this extension
over $\Q^{\rm cyc}$ put
\[
                     X_i=v_p(\tau g_i).
\]
The full $b$-orbit of length $D$ partitions into cycles for $s=b^e$,
as does its inverse. Each cycle has length $D/\gcd(D,e)$.
Apply \eqref{eq:orbit} with this exponent on each cycle, take
the valuation after $\tau$, and divide by $D/d$ to account for
the repetition of the symmetric values. We obtain the exact
identity
\begin{equation}\label{eq:deterministic}
         \sum_{i=0}^{d-1}X_i
               =2d\,v_p(s)(k_p-k_\ell)
\end{equation}
for every $\tau$. The two orbits may coincide. They are counted
with multiplicity in the product defining $g$.

\smallhead{The distribution of one valuation}
Clear denominators in the minimal polynomial of $g$ over $\Q(q)$.
At roots of unity of sufficiently large order prime to $p$, the
valuation of every nonzero polynomial coefficient in $q$ equals
the minimum valuation of its coefficients in $\Q$. Indeed, after
scaling by a power of $p$, reduction gives a nonzero polynomial
with only finitely many roots, whereas the order is preserved
by reduction. Thus the Newton polygon in the dependent variable
is fixed. By Lemma~\ref{lem:pb}, each $g_i$ has all roots of this
specialized polynomial as equally likely conjugates. The multiset
of valuations is therefore independent of $\ell,j,i$ once $\ell^j$
is large. Write $\Delta$ for their mean and $M$ for a bound on
their absolute values. Taking expectations gives
\begin{equation}\label{eq:mean}
                    \Delta=2v_p(s)(k_p-k_\ell)
                  \qquad(\ell\nmid s).
\end{equation}
This includes every small $\ell\nmid s$, by taking $j$ large
first for that $\ell$.

\smallhead{A conjugate of valuation zero}
Fix $n\ge1$. From now on take $j=1$ and $\ell$ sufficiently large
depending on $n$, so in particular $d>n$. The event
\[
     \mathcal E_n=\left\{\sum_{i=0}^{n-1}X_i=0\right\}
            =\{v_p(\tau u_n(\zeta))=0\}
\]
has positive probability. In fact, clear denominators in the
minimal polynomial of $u_n$ and scale so that all coefficients
are $p$-integral with at least one $p$-unit. At least two distinct
degrees in the dependent variable survive modulo $p$. Otherwise
evaluation at the nonzero reduction of $u_n$ would give a single
nonzero term in $\F_p[[h]]$, an impossibility. For sufficiently
large $\ell$ these two degrees still have valuation zero after
specialization, all others having nonnegative valuation. The
Newton polygon has a horizontal side, hence there is a root of
valuation zero. Lemma~\ref{lem:pb} for $u_n$ gives the assertion.

\smallhead{Which indices can be dependent?}
Take $F_0$ in Lemma~\ref{lem:tail} to be the splitting field
over $L$ of the minimal polynomial of $g$ over $\Q(q)$, and
let $c$ be the resulting constant. It is independent of $n$.
We claim that one can choose arbitrarily large primes $\ell$
so that each $X_a$ outside the interval
\begin{equation}\label{eq:window}
                [-c,n-1+c]\pmod d
\end{equation}
is independent of $\mathcal E_n$. We need this independence for
each $a$ separately.

Let $Y_n$ and $Y_g$ be the normalizations of the two tori in
the fields defined by $u_n(x)$ and $g(y)$, respectively. On the
two-dimensional torus consider the cover
\[
          Y_n\times_{\Q}Y_g\longrightarrow\mathbb G_m^2 .
\]
Every simultaneous power pullback is the product over $\Q$ of
the corresponding two power pullbacks. These are geometrically
integral by Lemma~\ref{lem:pb}, and a product over an algebraically
closed field of two integral varieties is integral. This verifies
the hypothesis of \cite[Theorem~2.1]{Zan} in dimension two.
On the product of the two good open subsets of Lemma~\ref{lem:pb}
the fibre is the Cartesian product of the two sets of specialized
roots. Both coordinates of $(\zeta,\zeta^{b^a})$ have order
$\ell$, so these open conditions hold simultaneously for all
$a$ once $\ell$ is large.

Whenever the fibre is a single Galois orbit, the pair
$(\tau u_n(\zeta),\tau g_a)$ is uniform on that Cartesian
product. Indeed each image of the initial pair is obtained by
the same number of automorphisms, the order of its stabilizer.
The finite Galois extension used to sample $\tau$ contains the
initial pair and hence its full orbit. Thus the coordinates are
independent, as are $X_a$ and the event $\mathcal E_n$.

By \cite[Theorem~2.1]{Zan} the exceptional torsion points lie
on finitely many proper torsion cosets, each contained in some
$x^u y^v=\omega$ with $(u,v)\ne(0,0)$ and $\omega$ torsion.
Indeed a proper subtorus is annihilated by a nonzero character.
The left side at our pair belongs to $\mu_\ell$. For $\ell$
larger than the orders of the finitely many $\omega$ this forces
$\omega=1$. Excluding also the prime divisors of the nonzero
exponents leaves only $uv\ne0$ and $b^a\equiv-u/v\bmod\ell$. Apply
Lemma~\ref{lem:avoid} to the finite list of these ratios outside
$\{\pm b^r:r\in\Z\}$. For the resulting primes the only possible
exceptions have $a\equiv r\bmod d$ for a finite set of fixed
integers $r$, depending on $n$.

\smallhead{Removing the distant exceptions}
Consider any such $r$ outside the ordinary integer interval
$[-c,n-1+c]$ and let $m=\max(0,-r)$. Pull the two covers back to
the same parameter by
\[
               x=t^{b^m},\qquad y=t^{b^{m+r}} .
\]
We check the pullback property anew on this curve. Identify
$t$ with the variable of $L$, so $L$ is the union of the fields
$\overline{\Q}(t^{1/k})$. The two defining polynomials, with
the displayed inputs, remain irreducible over each such field.
Indeed in the variable $t^{1/k}$ the exponents are $kb^m$
and $kb^{m+r}$, both positive integers, so
Lemma~\ref{lem:pb} applies. A factorization over $L$ would
already occur at a finite stage. Thus the two degrees over
$L$ are unchanged. The splitting fields over $L$ are
contained respectively in
\[
                         F_{[m,m+n-1]},\qquad F_{m+r}.
\]
Indeed the polynomial of $g(t^{b^i})$ is obtained by applying
$\sigma^i$ to the coefficients of the polynomial of $g$.
Every conjugate of $u_n(t^{b^m})$ is a product of conjugates
of the factors, by extending the embedding to an algebraic
closure. For $r>n-1+c$, subtracting $m+r$ from all indices
puts the first interval in $(-\infty,-c]$. For $r<-c$ the same shift
puts the interval in $[c,\infty)$. In both cases shifting by
$\sigma^{-(m+r)}$ and applying Lemma~\ref{lem:tail} gives
linear disjointness from $F_{m+r}$.

The tensor product of the two generic algebras therefore
becomes a field over $L$. It is a field after base change to
each $\overline{\Q}(t^{1/k})$ as well, since zero divisors
would persist over $L$. In particular the generic product
over $\Q(t)$ is a field. Normalize the parameter torus over
$\Q$ in this field. After extending the constants to
$\overline{\Q}$, the generic algebra for each power pullback
is a field by the same calculation. Thus this normalization
satisfies the pullback hypothesis. On the common \'etale open the original fibre
product is already normal and agrees with the normalization,
so its fibres still parametrize pairs of roots.

Apply \cite[Theorem~2.1]{Zan} in dimension one to this
normalization, omitting the finite complement of that open.
As $(b,\ell)=1$, there is a unique $t\in\mu_\ell$ with
$t^{b^m}=\zeta$, and it has order $\ell$. The second coordinate
is $\zeta^{b^a}$ or its inverse, since $a\equiv r\bmod d$. In either case its value of
$g$ in the chosen branch is exactly $g_a$. Thus we obtain the
required independent coordinates for this index too. Only finitely
many fixed $r$ occur for each $n$, so the exceptional points
for these curve specializations are all avoided by increasing
$\ell$ within the set furnished by Lemma~\ref{lem:avoid}.
This proves the claim.

\smallhead{Conclusion}
Take $d>n+2c$, possible since any fixed bound on $d$ restricts
$\ell$ to the prime divisors of finitely many $b^i\pm1$ with
$i\ge1$. Condition \eqref{eq:deterministic} on $\mathcal E_n$.
The total stays $d\Delta$, the first $n$ terms now sum to zero,
and outside those terms at most $2c$ conditional means can differ
from $\Delta$. It follows that
\[
                      n|\Delta|\le 2c(M+|\Delta|).
\]
The constants are independent of $n$ and for each $n$ we can
choose a suitable $\ell$. Thus $\Delta=0$. Equation~\eqref{eq:mean}
gives $k_\ell=k_p$ for all $\ell\nmid s$. Repeating for every
$p\mid s$ proves the theorem.
\end{proof}

\begin{corollary}[Meromorphic changes of basis]\label{cor:meromorphic}
In part 1 of Theorem~\ref{th:transc} one may allow any basis
over $K=\Frac R$. In particular, if the profile is nonconstant,
even a single comparison with $s>1$ cannot be obtained in such
a basis from a matrix of algebraic functions of $q$.
\end{corollary}
\begin{proof}
A change of basis replaces $f$ by
\[
                    f'=f\,\frac{\psi_s a}{a},\qquad a\in K^\times,
\]
where $a$ is the determinant of the change. We verify the three
inputs used above.

First, the numerator and denominator of $a$ are nonzero at all
but finitely many primitive prime-power roots, evaluated in the
corresponding local fields. Indeed a series vanishing at a
primitive $\ell^j$-th root belongs to the height-one prime
$(\Phi_{\ell^j}(q))$ by Proposition~\ref{prop:intersection},
and a nonzero element of $R$ has finitely many prime factors.
At all remaining orders the extra factors telescope around
every cycle in \eqref{eq:orbit}. Thus the identity holds for
$f'$ as well.

Second, in the discrete valuation ring $R_{(p)}$ obtained by
localizing at the height-one prime $(p)$, the element $f'$ is
a unit. Substitution $\psi_s$ preserves this valuation, since
it fixes $p$ and is injective modulo $p$. The same applies to
inversion of $q$. Therefore the analogues of $g$ and $u_n$
reduce to nonzero elements of the residue field $\F_p((h))$.
The reduction of a minimal equation still cannot consist of
a single nonzero term when evaluated in this field. This gives
the same horizontal side of the Newton polygon.

Finally Lemma~\ref{lem:pb} already applies to algebraic elements
of $K$. All specializations used in the argument lie outside the
finite exceptional orders just removed. The proof with $f'$
therefore gives the same conclusion.
\end{proof}

\begin{corollary}[Algebraic changes of basis]\label{cor:algclosure}
Fix $s>1$ and any field embedding
$\sigma:\overline K\to\overline K$ extending $\psi_s$ on $K$.
For an effective system, the determinant of the $\sigma$-semilinear
comparison is algebraic over $\Q(q)$ in some basis over $\overline K$
if and only if the profile is constant.
\end{corollary}
\begin{proof}
Write $f=\det C_s$ in an integral basis. Suppose
$g=f\,\sigma(a)/a$ is algebraic over $\Q(q)$, where
$a\in\overline K^\times$ is the determinant of the change of basis.
The degrees $d_i=[K(\sigma^i a):K]$ are nonincreasing, since applying
$\sigma$ to the coefficients of the minimal polynomial of $\sigma^i a$
gives a polynomial over $K$ vanishing at $\sigma^{i+1}a$.
Choose $N\ge0$ with $d_N=d_{N+1}=d$ and put $x=\sigma^N a$.
Equality of degrees makes the transported polynomial minimal, so
\[
 A=\mathrm N_{K(x)/K}(x)
 \qquad\text{satisfies}\qquad
 \mathrm N_{K(\sigma x)/K}(\sigma x)=\sigma A .
\]
Taking the norm from $E=K(x,\sigma x)$ gives
\[
 \mathrm N_{E/K}(\sigma^N g)
     =\left((\sigma^N f)^d\,\frac{\sigma A}{A}\right)^{[E:K]/d}.
\]
The left side is algebraic over $\Q(q)$, since $\sigma^N g$ is
algebraic over $\Q(q^{s^N})$ and every $K$-embedding fixes $\Q(q)$.
Put $B=\prod_{i=0}^{N-1}\sigma^i f\in K^\times$. Then
$\sigma^N f=f\,\sigma(B)/B$, so
\[
                 f^d\,\frac{\psi_s(B^d A)}{B^d A}
\]
is algebraic over $\Q(q)$. Apply Corollary~\ref{cor:meromorphic}
to the $d$-th tensor power of the determinant line. Its profile
$(d k_p)_p$ is constant, hence so is $(k_p)_p$. The converse
already holds in an integral basis by Theorem~\ref{th:transc}.
\end{proof}

For a geometric application, suppose a vector bundle and one
comparison come from an algebraic neighbourhood of the identity
of $\mathbb G_{m,\Z}$, compatibly with the formal system. A generic
basis over $\Q(q)$ would give a basis over $K$ with rational
comparison matrix. More generally the same obstruction applies
to a generically finite algebraic chart whose function field
embeds into $\overline K$ compatibly with an extension of the power
substitution as in Corollary~\ref{cor:algclosure}.
Consequently these algebraizations cannot carry a nonconstant
profile. The obstruction is consistent with the elementary local
matrices of Sections~\ref{sec:line} and~\ref{sec:ext}, since each
uses a basis over just one $R_p$. It leaves open the choice of
an absolute base and the problem of obtaining the metric and
the height estimate from that geometry.

\secmark{Integral lifts and logarithmic connections}{Integral lifts and connections}\label{sec:Rees}

We now determine which effective systems occur by Taylor expansion of
an integral Habiro lift. We allow arbitrary support. The key is to
transport the target lattice of each prime comparison back to the
section. When these lattices agree, enlarging the original module at
the section removes all the modifications at once.

Write $\mathsf T_s=C_s\psi_s$ and $M_0=M\otimes_R\Q[[h]]$. A logarithmic
connection with bounded denominators means
\[
  \nabla=d+\Omega,\qquad \Omega=A(h)\frac{dh}{h},\qquad
  A(h)\in M_r(R\otimes_\Z\Q).
\]
Here $d$ is the continuous relative differential in $h$. Horizontality
means $dC_s+\Omega C_s=C_s\psi_s^*\Omega$ for every $s$. The bounded
denominators ensure that the connection is regular at every nontrivial
$p$-power root in the open $p$-adic disc.

\begin{theorem}[Integral Rees classification]\label{th:Rees}
For an effective system $M$ the following are equivalent.
\begin{enumerate}
\item $M$ has an integral lift to $\cH_\Z$.
\item $M$ is the completion at $q=1$ of a free $\Z[q]$-module with
polynomial comparisons satisfying the cocycle.
\item There is a finite free $\Z$-module $D$ with an action $s\mapsto U_s$
of the multiplicative monoid of positive integers by automorphisms
preserving an increasing flag of saturated subgroups
$0=F_{-1}\subseteq F_0\subseteq\cdots\subseteq F_b=D$, such that
$M$ is isomorphic to the Rees module
\begin{equation}\label{eq:Reesform}
     \sum_{i=0}^b h^i F_i R\ \subseteq\ D[[h]],
     \qquad \mathsf T_s=U_s\psi_s\ \text{on }D[[h]] .
\end{equation}
\item $M$ admits a horizontal logarithmic connection with bounded
denominators.
\item For every prime $p$, primitive $p$-th root $\zeta$ in
$\overline{\Q}_p$ and $m>1$ with $m\equiv1\bmod p$, all eigenvalues
of $C_m(\zeta)$ are algebraic units.
\end{enumerate}
The connection in part~4 is unique and integral. The construction in
part~3 is a tensor equivalence onto the full subcategory of systems
admitting a lift, with filtration-preserving intertwiners as maps
on the filtered lattices.
\end{theorem}

\begin{proof}
\smallhead{The direct implications}
Split the flag over $\Z$, giving weights $w_i$ to the basis vectors
$e_i$ according to their first appearance. In the basis $h^{w_i}e_i$
the $(i,j)$ entry of $C_s$ is
$(U_s)_{ij} h^{w_j-w_i}\qint{s}^{w_j}$ for $w_j\ge w_i$ and zero
otherwise. The constant connection on $D[[h]]$ has matrix
$\diag(w_i)\,dh/h$ in this basis. This proves $3\Rightarrow2,4$,
and extension of scalars gives $2\Rightarrow1$.

For $1\Rightarrow5$ put $k_p=k$ by Theorem~\ref{th:Hab}.
The determinant calculation there applies to every such $m$ and
gives $\det C_m(\zeta)=m^{-k}\det A_m=\pm1$.
By Lemma~\ref{lem:hablocal} the matrix $C_m(\zeta)$ represents the
endomorphism at the fixed root after extension to the local field.
Its eigenvalues are algebraic integers by the integral lift, hence
algebraic units.

\smallhead{The lattice at a root}
Set $L=\Q_p(\zeta)$, $z=q-\zeta$, $M_L=M\otimes_R L[[h]]$.
The substitution $h\mapsto q^p-1$ identifies $L[[h]]$ with
$L[[z]]$ since its linear coefficient is $p\zeta^{p-1}\ne0$.
In a basis of $M$ form
\begin{equation}\label{eq:Reeslattice}
 B_p=\{x\in M_L[1/h]\mid C_p(q)x(q^p-1)\in L[[z]]^r\}.
\end{equation}
The determinant has order $k_p$ at $\zeta$, since $P_p$ has a simple
zero and the unit factor remains a unit. Thus
$M_L\subseteq B_p\subseteq h^{-k_p}M_L$ and
$\dim_L(B_p/M_L)=k_p$. For $b\ge k_p$ put
$V_b=h^{-b}M_0/M_0$. Inside $V_b\otimes_\Q L$ we have a subspace
$B_p/M_L$ which is a quotient of $B_p/h^b B_p$. The complementary
quotient $h^{-b}M_L/B_p$ embeds into $h^{-b}B_p/B_p$.

\smallhead{Descent using the stabilizers}
Assume part~5. For $m$ as there, $\mathsf T_m$ preserves $B_p$ and acts
on $B_p/hB_p$ by $C_m(\zeta)$ in the identification
\eqref{eq:Reeslattice}. Indeed this follows by substituting the
cocycle $C_p(q)C_m(q^p)=C_m(q)C_p(q^m)$ and using $\zeta^m=\zeta$.
On $h^jB_p/h^{j+1}B_p$ the eigenvalues are $m^j u$ with $u$ an
algebraic unit. These are algebraic integers exactly for $j\ge0$.
By the preceding subquotient descriptions, $B_p/M_L$ is therefore
the sum of the generalized eigenspaces of $\mathsf T_m$ on $V_b\otimes_\Q L$
with algebraic integer eigenvalues. The sum is defined over $\Q$
by Galois invariance and is preserved by every $\mathsf T_s$ by commutation.

For two primes $p,\ell$ choose $m>1$ congruent to $1$ modulo both,
and $b=\max(k_p,k_\ell)$. The same rational subspace of $V_b$
gives both lattices modulo the original one. Taking its inverse
image in $h^{-b}M_0$ gives a single lattice $B$ over $\Q[[h]]$,
stable under all $\mathsf T_s$. Indeed stability under multiplication by $h$
can be checked after extension of scalars. This comparison also
works for two choices of the root. Consequently all $k_p$ agree,
say with $k$, and every $B_p$ is obtained from $B$ by extension
to $L[[h]]$.

\smallhead{Descent using the connection}
Assume instead part~4. Write $t=\log(1+h)$ and
$\Delta=t\nabla_{\partial/\partial t}$ on $M_0[1/h]$.
This operator preserves $h^j M_0$ for every integer $j$ and commutes
with $\mathsf T_s$ since $\psi_s t=st$. In \eqref{eq:Reeslattice} the target
connection is regular at $\zeta$ and the map defining the lattice is
horizontal. Thus $\nabla$ is regular on $B_p$ in the parameter $t$,
which becomes $\log(q^p)$ at $\zeta$. It follows that $\Delta$ acts
by $j$ on $h^jB_p/h^{j+1}B_p$. Now $B_p/M_L$ is the sum of the
generalized eigenspaces of $\Delta$ for $0,\ldots,b-1$ on
$V_b\otimes_\Q L$, since the other quotient has only negative
eigenvalues. The same comparison for two primes gives $B$ and $k$
as above. Regularity of $\nabla$ on $B$ follows by scalar extension.

\smallhead{The integral lattice and its poles}
In either case set
\[
             N=M[1/h]\cap B\ \subset M_0[1/h] .
\]
Then $M\subseteq N\subseteq h^{-k}M$ and $N/M$ is the intersection
of $B/M_0$ with $h^{-k}M/M$ in $V_k$. In particular $N/M$ is
$\Z$-free and spans $B/M_0$ over $\Q$. Also $N/hN$ is torsion-free.
Indeed if $x\in N$ and $0\ne a\in\Z$ satisfy $ax\in hN$, then
$x/h\in M[1/h]$ and $a(x/h)\in B$, so $x/h\in N$.
Lifts of a $\Z$-basis of $N/hN$ generate $N$ by Nakayama's lemma.
Any relation can be divided repeatedly by $h$, so they form a basis.
It follows that $N\otimes_R\Q[[h]]=B$ and
$\det N=h^{-k}\det M$ as fractional lines. For the latter equality
use the length $k$ at $(h)$ and equality at every other height-one
prime of the normal ring $R$.

For $x\in N$ the only possible denominators of $\mathsf T_p x$ in $M$
come from $\psi_p(h^k)=h^kP_p^k$. The vector $h^k P_p^k \mathsf T_p x$
belongs to $M$ and vanishes to order at least $k$ at $\zeta$ by
\eqref{eq:Reeslattice}. Each entry is divisible by $P_p^k$ in $R$.
Indeed the kernel of evaluation at $\zeta$ is $(P_p)$ by
Proposition~\ref{prop:intersection}, and division by $P_p$ lowers
the vanishing order by one. Thus $\mathsf T_p x\in M[1/h]$, and stability
of $B$ gives $\mathsf T_p x\in N$. In the determinant line the factor
$\psi_p(h^{-k})/h^{-k}=P_p^{-k}$ cancels the modification.
All linearized comparisons on $N$ are therefore isomorphisms.

\smallhead{Recovering the flag}
Put $D=N/hN$ and $U_s=\mathsf T_s\bmod h$. In a lifting basis write
$C_s^N$ for the comparison matrices. For any prime $p$ solve
$H C_p^N=U_p\psi_p H$, $H(0)=1$, over $\Q[[h]]$. At degree $j>0$
the operator $X\mapsto XU_p-p^j U_p X$ is invertible modulo $p$,
so there is a unique solution, integral over $R_p$. In this basis
all comparisons are constant, since a first nonconstant coefficient
of a comparison commuting with $U_p\psi_p$ lies in the same kernel.
Uniqueness therefore gives the same $H$ for all $p$, hence an
integral identification $N=D[[h]]$ with $\mathsf T_s=U_s\psi_s$.

Now $h^k N\subseteq M$. On $B/h^kB$ the operator $\mathsf T_2$ in degree
$j$ of $t=\log(1+h)$ is $2^j U_2$. Distinct degrees have disjoint
spectra since the eigenvalues of $U_2$ are algebraic units. Thus
$M_0/h^k B=\bigoplus_{0\le j<k}t^j F_{j,\Q}$ for rational subspaces
of $D_\Q$ stable under all $U_s$. Multiplication by $t$ makes
these subspaces increasing. As $t=h+O(h^2)$ we may replace $t$ by
$h$ throughout this sum. Intersecting with $N/h^k N$ recovers
$M/h^k N$ since $N/M$ is torsion-free. This proves part~3 with
$F_j=D\cap F_{j,\Q}$ for $j<k$ and $F_k=D$.

\smallhead{Uniqueness and maps}
The lattice $B$ is intrinsic by \eqref{eq:Reeslattice}.
In the normalized basis any connection in part~4 is regular on
$B$. Its difference from $d$ has the form $\sum_{j\ge0}X_j t^j\,dt$,
where $X_j U_2=2^{j+1}U_2 X_j$ by horizontality. Disjointness of
the spectra forces every $X_j$ to vanish, proving uniqueness and
integrality on $M$ by the split basis formula.

A map between two Rees systems has a matrix over $R[1/h]$ in the
ambient bases. In its Laurent expansion in $t$ each coefficient
satisfies $X_j U_2=2^j U'_2 X_j$. Only $j=0$ survives, so the map
is constant and integral since $R[1/h]\cap\Q=\Z$. It carries one
Rees module into the other precisely when it preserves the flags.
Finally the split bases identify tensor product with the convolution
flag $\sum_{i+j=n}F_i\otimes F'_j$ in degree $n$, extending each
flag constantly beyond its last step.
\end{proof}

\begin{example}
Let $D=\Z e_0\oplus\Z e_1$, $F_0=\Z e_0$, $F_1=D$ and
$\varepsilon_s=(-1)^{v_2(s)}$. Take $U_s e_0=e_0$ and
$U_s e_1=\varepsilon_s e_1+(1-\varepsilon_s)e_0/2$.
In the basis $e_0,h e_1$ one obtains
\[
       C_s=\begin{pmatrix}
          1&(1-\varepsilon_s)(q^s-1)/2\\
          0&\varepsilon_s\qint{s}
       \end{pmatrix}.
\]
The fibre at the section splits equivariantly. A splitting of the
extension itself would give an invariant complement to $\Z e_0$ in
$D$. Its generator projecting to $e_1$ modulo $F_0$ would have to
be $e_1-e_0/2$. Thus the extension splits after inverting $2$ and
fails to split integrally.
\end{example}

\secmark{Real dilations and the twistor line}{Real dilations}\label{sec:real}

The integer powers act by dilations in the coordinate $t=\log q$.
We ask when the comparisons themselves admit the same continuous
parameter. This is an extra condition on the formal model. It differs
from the existence of the analytic representatives of
Proposition~\ref{prop:arch}, where the parameter is still discrete.

For an effective system write $\mathsf T_n=C_n\psi_n$, $M_0=M\otimes_R\Q[[t]]$
and $J_a=M/h^{a+1}M$. A \emph{real interpolation} is an action of the
multiplicative group $\R_{>0}$ on $M\otimes_R\R[[t]]$ extending the $\mathsf T_n$,
semilinear over $\psi_x(t)=xt$ and continuous on every $J_a\otimes\R$.
It is unique if it exists, since the positive rationals are dense.

\begin{theorem}[Integral rigidity of real dilations]\label{th:real}
For a nonzero effective system, with arbitrary support, the following
conditions are equivalent.
\begin{enumerate}
\item There is a real interpolation.
\item The fibre $E_\Q$ has a grading $\bigoplus_{w\ge0} E_w$ by integers
with $A_n|_{E_w}=n^w$ for every $n$. If $d$ is the difference of the
largest and smallest occurring weights, every $\mathsf T_p$ is semisimple on
$J_d\otimes\Q$.
\item Over $R$ the system is a direct sum of tensor powers
$\cT^{\otimes w}$, $w\ge0$, of the uniform Tate line $\cT=(h)$.
\end{enumerate}
In particular the only systems in $\cG$ admitting real interpolation
are the trivial ones.
\end{theorem}

\begin{proof}
\smallhead{Integral jets}
Assume the first condition. On any fixed real jet the continuous
one-parameter group has the form $\mathsf T_x=\exp((\log x)L)$. For an integer
$k>\norm L$ in an operator norm the derivative
\[
 \frac{d^k}{dx^k}\mathsf T_x=x^{-k}\mathsf T_x L(L-I)\cdots(L-(k-1)I)
\]
tends to zero as $x\to\infty$. Integrating over a unit cube gives the
same limit for the $k$-th forward differences at integers. These are
integral matrices in a basis of $J_a$, so they eventually vanish.
Newton interpolation gives $\mathsf T_n=P(n)$ on a tail for a rational matrix
polynomial $P$. The equality $P(xy)=P(x)P(y)$ holds identically by
evaluation at all pairs of sufficiently large integers. Thus $P(1)=I$
by invertibility on the tail, and comparison of monomials gives
pairwise orthogonal idempotents as coefficients. Multiplying by $\mathsf T_m$
with $m$ large gives $\mathsf T_n=P(n)$ for every $n$. This proves the second
condition.

\smallhead{Homogeneous lifts}
Conversely, on the layer $h^aM/h^{a+1}M$ the eigenvalues of $\mathsf T_p$ are
$p^{w+a}$. Thus the commuting semisimple operators of the second
condition split simultaneously over $\Q$ on $J_d\otimes\Q$. Lift a
homogeneous fibre basis to simultaneous eigenvectors there. At order
$a>d$ the spectrum of $\mathsf T_2$ on the new layer is disjoint from its
spectrum on the fibre. Hence every chosen eigenvector lifts uniquely
with its $\mathsf T_2$-eigenvalue, by inverting $\mathsf T_2-2^w I$ on that layer.
Commutation and uniqueness preserve all the other eigenvalue equations.
In an integral basis of $M$ the limit gives
\begin{equation}\label{eq:realH}
 H\in\GL_r(\Q[[h]]),\qquad C_n\psi_n H=H D_n,\qquad
 D_n=\diag(n^{w_1},\ldots,n^{w_r}).
\end{equation}
In particular $k_p=\sum_i w_i=:k$ for every $p$ by evaluation at zero.

\smallhead{The lattice at a root}
To pass from this formal basis to the integral statement, fix a prime
$p$. For column $i$ of $H$ the recursion in degree $a>w_i$ has
coefficient $p^{w_i}I-p^a A_p$, whose inverse has $p$-adic norm at most
$p^{w_i}$. The right side uses integral combinations of earlier
coefficients. This gives a positive radius by a geometric bound.
As in Lemma~\ref{lem:convergence}, iteration of
$H=C_p\psi_p H D_p^{-1}$ extends $H$ to $|h|_p<1$, and $\det H$ has
order $k$ at each primitive $p^j$-th root $\zeta$, $j\ge1$.

Write $L=\Q_p(\zeta)$ and $z=\log(q/\zeta)$, so locally $t=z$.
For the standard coordinate vectors $e_i$ we claim
\begin{equation}\label{eq:reallattice}
 \Lambda_\zeta:=\{v\in L((z))^r:H(q)v\in L[[z]]^r\}
       =\bigoplus_i z^{-w_i} L[[z]] e_i .
\end{equation}
Both lattices contain $L[[z]]^r$ with quotient of length $k$.
Choose $m>1$ congruent to $1$ modulo $p^j$. As $C_m$ is invertible
over $R_p$, \eqref{eq:realH} makes $\Lambda_\zeta$ stable under
$v(z)\mapsto D_m v(mz)$. On the finite space of principal parts
$z^{-k}L[[z]]^r/L[[z]]^r$ the monomial $z^b e_i$ has eigenvalue
$m^{b+w_i}$. If the inclusion from left to right in
\eqref{eq:reallattice} failed, projection to some eigenspace with
$\lambda=b+w_i<0$ would therefore give
\[
          0\ne \sum_i c_i z^{\lambda-w_i} e_i\in\Lambda_\zeta .
\]
Here we have discarded regular terms, which belong to the lattice.

Consider the meromorphic column $f=H\sum_i c_i t^{\lambda-w_i}e_i$
on the open $p$-adic disc. It is regular at $\zeta$ and satisfies
$C_n\psi_n f=n^\lambda f$, with substitution fixing the coefficients.
Thus it is regular at every root of the same order, by prime-to-$p$
powers, and at every nontrivial $p$-power root, since $C_p$ is
invertible at the higher levels. Indeed, the power maps are locally
\'etale there, so regularity passes in both directions. These roots
and $1$ exhaust the zeros of $t$. Taking $a$ large gives a nonzero
analytic column $g=h^a f$ with $C_p\psi_p g=p^\lambda P_p^a g$.
The Gauss norm for $p^{-1/(p-1)}<\rho<1$ now satisfies
\[
        p^{-\lambda}\rho^{(p-1)a}|g|_\rho
           \le |g|_{\rho^p}\le |g|_\rho .
\]
This contradicts $\lambda<0$ as $\rho$ tends to one. The claimed
inclusion follows, and the lengths give equality.

\smallhead{Integral splitting}
By \eqref{eq:reallattice} the matrix $H\diag(t^{-w_i})$ is regular
and invertible at $\zeta$. It is fixed by $C_m\psi_m$ by
\eqref{eq:realH}. Evaluating at the fixed point gives $C_m(\zeta)=I$.
In particular the root criterion of Theorem~\ref{th:Rees} applies.
Write the resulting Rees lattice as
$M=\sum_{i=0}^b h^i F_i R\subset D[[h]]$ with operators $U_n\psi_n$.
The constants $D_\Q$ embed equivariantly in
$t^{-b}M_0/tM_0$, since $F_b=D$ and $tM_0\subset tD_\Q[[t]]$.
By \eqref{eq:realH}, $\mathsf T_n$ on this quotient is diagonalizable with
eigenvalues $n^{w_i+j}$ for $-b\le j\le0$. For $n>1$ only $1$ among
these numbers can be an algebraic unit. Since $U_n$ is an integral
automorphism, it follows that $U_n=I$. Splitting the saturated flag
over $\Z$ proves the third condition.

Conversely, on the summand of weight $w$ use the comparison
$((q^x-1)/h)^w$ for $x>0$, expanded at $h=0$. The cocycle follows
by cancellation and the jet coefficients are polynomial in $x$.
This proves the equivalence. In $\cG$ the identity action on the
fibre away from a finite set forces every weight to be zero.
\end{proof}

\begin{example}[Sharpness of the jet order]\label{ex:real}
Fix a prime $\ell$ and an integer $d>0$. The matrices
\[
 C_n=\begin{pmatrix}
 1 & v_\ell(n)(q^n-1)^d\\
 0 & \qint n^d
 \end{pmatrix}
\]
satisfy the cocycle by additivity of $v_\ell$ on products. The fibre
weights are $0,d$, and all lower jets agree with the split system.
On the span of $h^d e_1,e_2$ in $J_d$ the operator $\mathsf T_\ell$ acts by
$\ell^d$ times a nontrivial unipotent shear. Hence even polynomial
comparisons with uniform determinant need not interpolate.
\end{example}

\smallhead{An intrinsic modification at infinity}
For an interpolable system form
\[
 V=(M_0[1/t])^{\mathsf T_n=1\ \forall n},\qquad
 \Fil^i V=\{v\in V:t^{-i}v\in M_0\}.
\]
In the Rees description $V=D_\Q$, since a Laurent series in $t$
fixed by $\psi_2$ is constant. In particular $D=V\cap M[1/h]$
inside $M_0[1/t]$. With $F_j=0$ for $j<0$ and $F_j=D$ for $j>b$,
\[
 \Fil^i V=F_{-i}\otimes\Q,\qquad
 M_0=\sum_i t^{-i}(\Fil^i V)[[t]],\qquad E_\Q\simeq\gr_{\Fil} V .
\]
These identities follow in a basis splitting the flag. The last map
from the graded space sends a class of $v$ to $t^{-i}v$ modulo $tM_0$.

We spell out the modification, using the Rees construction
in the proof of \cite[Proposition~6.1]{SchP}. The real twistor
line is the descent of $\mathbb P^1_\C$ by the involution
$\sigma(z)=-1/\bar z$. Use coordinates $z$ at zero and
$u=1/z$ at infinity. On the two affine charts take the
submodules of $V_\C[z,z^{-1}]$ given by
\[
 \mathcal L_0=\sum_i z^{-i}(\Fil^i V_\C)[z],\qquad
 \mathcal L_\infty=\sum_i u^{-i}\overline{\Fil^i V_\C}[u].
\]
Here the bar is conjugation for $V_\R$. A basis adapted to the
filtration makes each module free, and after inverting its
coordinate each is the whole Laurent module. Glue by the
identity there. Completing at zero with $t=z$ recovers the
displayed lattice over $\C$.

On Laurent sections the conjugate-linear map
$v z^j\mapsto\bar v\,(-u)^j$ interchanges the two lattices
and squares to the identity. It thus gives descent of the
bundle and of its identification with the trivial bundle
away from the conjugate pair. The complex multiplicative
group acts on the base by $z\mapsto az$, trivially on the
constant fibre over the overlap. Both lattices are preserved,
since each is generated by homogeneous sections. Conjugation
by $\sigma$ takes this action to that of $\bar a^{-1}$,
so the action descends to the real torus $\mathrm U(1)$.

A morphism preserves $V$ and $\Fil^\bullet$ by their
definitions, hence acts on both lattices. On a tensor product
the filtration in degree $i$ is the sum of
$\Fil^j V\otimes\Fil^{i-j}V'$ over $j$, by
Theorem~\ref{th:Rees}. Multiplication of powers of the chart
coordinate therefore identifies the tensor lattice with the
lattice of the product, as can also be checked in adapted bases.
These maps respect gluing and descent.

For a real basis vector of weight $w$ in a splitting of the
flag, the chart generators are $z^w$ and $u^w$ times the
constant vector. This gives
$\OO_{\mathbb P^1_\C}(-w[0]-w[\infty])$ of degree $-2w$.
Both filtrations on that line have their single jump at
$-w$, giving Hodge type $(-w,-w)$. For different weights
the resulting bundle has distinct slopes. The pure Hodge
interpretation applies separately to its equal-weight pieces.
The construction of the bundle uses no splitting and supplies
no polarization or Euclidean metric.

\secmark{A cyclotomic cover and its arithmetic intersections}{The cyclotomic cover}\label{sec:cover}

The rigidity results suggest separating the space on which powers
act from the closed subscheme along which we complete. Here is a
choice with simultaneous Frobenius lifts and a nonzero arithmetic
cotangent complex on the closed subscheme. It is defined over $\Z$.

Let $P=\Z[\Q]$ be the group ring of the additive rationals. Write
$T^a$ for its basis, $T=T^1$, and put
\[
  e(a)=\exp(2\pi i a),\qquad \zeta_n=e(1/n),\qquad
  \cB=\Z[\mu_\infty],\qquad
  \theta:P\twoheadrightarrow \cB,\quad T^a\longmapsto e(a).
\]
Write $I=\ker\theta$, $X=\Sp P$ and
$Y=\Sp \cB\hookrightarrow X$. The ring $P$ is the filtered union
of $P_n=\Z[T^{1/n},T^{-1/n}]$ ordered by divisibility. Put
$f_n=\Phi_n(T^{1/n})$. Then
\begin{equation}\label{eq:cycI}
   I=\bigcup_n f_nP,\qquad
   f_n\mid f_m\ \text{in }P\quad\text{if }m\mid n .
\end{equation}
Indeed at level $n$ the kernel is the cyclotomic ideal $(f_n)$.
The subscheme $T=1$ has ring $\Z[\Q/\Z]$, with the power
endomorphisms of the integral Bost--Connes system. The cyclotomic
quotient is familiar in that setting \cite[\S\S3,8]{CC}. Retaining
$T$ before taking that quotient gives a normal direction.

For $s\in\Q^\times$ put $\psi_s T^a=T^{sa}$. All these maps are
automorphisms on $X$ and $\psi_p$ lifts absolute Frobenius modulo
$p$. They generally move $Y$. The complex map
$T^a\mapsto\exp(2\pi i a z)$ intertwines these maps with
$z\mapsto sz$ and sends $d\log T$ to $2\pi i\,dz$. At $z=1$
it gives the chosen embedding of $\cB$. The inverse image of the
equations of $Y$ on this complex line consists of $1$ and $-1$.
Indeed $T=1$ forces $z\in\Z$, and the primitive root equations
force $z$ to be prime to every prime.

\begin{theorem}[Power intersections]\label{th:powerintersection}
For $s>1$ an integer, let $Y_s$ be cut out by $\psi_s I$.
The derived intersection $Y\cap^{\mathbf L}_X Y_s$ is classical.
Its coordinate ring, viewed over $Y$, is
\begin{equation}\label{eq:BCinter}
        \cB\otimes^{\mathbf L}_{P}P/\psi_s I\simeq
   \begin{cases} \cB/p\cB & s=p^a,\ a\ge1,\\
                  0 & s\text{ has at least two distinct prime factors}.
   \end{cases}
\end{equation}
Its arithmetic degree normalized by the degree of the cyclotomic
field at finite level is $\Lambda(s)$. For positive rational $s\ne1$
the intersection is nonempty precisely for $s=p^a$ with
$a\in\Z\setminus\{0\}$, when its abstract ring is again $\cB/p\cB$. For negative exponents this identification interchanges the two projections.
\end{theorem}
\begin{proof}
The ideal $I$ is flat by \eqref{eq:cycI}. Tensor the resulting
two-term flat resolution for $Y_s$ with $\cB$. On the stage indexed
by $n$ the map is multiplication by
$\Phi_n(e(s/n))$. For integral $s>1$, take a cofinal set of
$n$ divisible by a fixed prime dividing $s$. These values are
nonzero because the roots have order strictly smaller than $n$.
Since $\cB$ is a domain and filtered colimits are exact, the map
on the colimit is injective.

If $s=p^a$, the image is contained in $p\cB$ by reduction of
$\psi_s$ to iterated Frobenius, and contains $p$ by taking $n=p$.
With two distinct prime divisors it contains both. For $s=u/v$
in lowest terms with $v>1$, the equation $T-1$ evaluated under
$\theta\psi_s$ gives a primitive $v$-th root minus one, a unit
unless $v$ is a prime power. If $v$ is a power of $p$ and $u>1$,
choose $\ell\mid u$ prime. The equation $f_\ell$ evaluates to
$\Phi_\ell(e(u/(v\ell)))$, a unit at every prime above $p$
since the argument reduces to $1$. Thus the ideal is the unit
ideal. The case $u=1$ follows by interchanging the two factors
and applying $\psi_v$. No higher Tor arises, since already
$\theta\psi_s(T-1)\ne0$ when $v>1$ and $f_n$ divides $T-1$.

For clarity, the reduction of the intersection to finite levels
uses the cofinal set of $n$ divisible by every prime in $s$.
There the finite equation $\Phi_n(\zeta_n^s)$ generates the same
ideal. Indeed $\psi_s(f_n)$ divides each $\psi_s(f_p)$ for
$p\mid s$, whose value is $p$. In the prime-power case the
reverse inclusion again follows by reduction modulo $p$.
At levels coprime to $s$ the finite equation would vanish.
For $\cB_n=\Z[\zeta_n]$ the group $\cB_n/p\cB_n$ has order
$p^{\phi(n)}$. Hence the logarithm of its order divided by
$[\Q(\zeta_n):\Q]$ is $\log p$ at every level. The zero module
has degree zero. This defines the normalization in the statement
without assigning a finite cardinality to $\cB/p\cB$.
\end{proof}

Denote this normalized intersection by $i(s)$ for integral $s>1$.
The content identity of Theorem~\ref{th:trunc} now reads
\[
          \log g_{N,s}=i(s)+
                    \sum_{\substack{d\mid s\\ N<d<s}}i(d).
\]
In particular the terminal content has a description on one
ambient space involving just $Y$ and its translate. This also
gives $\sum_{s>1}i(s)s^{-z}=-\zeta'(z)/\zeta(z)$ for $\Re z>1$.
It does not give analytic estimates in a larger half-plane.

\pdfbookmark[2]{The two projections and their degrees}{ordereddegrees}
\smallhead{The two projections and their degrees}
For the comparison with the Frobenius flow it matters on which
branch the intersection is measured. Write
\[
    \theta_s=\theta\psi_s,\qquad
    Y(s)=V(\ker\theta_s)=V(\psi_{1/s} I)=Y_{1/s}
                      \qquad(s\in\Q_{>0}^\times).
\]
Here $Y_s$ uses pullback of the ideal, while $Y(s)$ uses the
evaluation label of \cite[\S3]{Flow}. Let $d(s\mid t)$ denote
the normalized degree of the overlap on $Y(s)$, using its own
identification with $\Sp\cB$ by $\theta_s$. For $s/t=p^j$, $j>0$,
we claim
\[
 \boxed{\quad d(s\mid t)=\log p,\qquad
 d(t\mid s)=p^{-j}\log p,\qquad
 \log\frac{d(s\mid t)}{d(t\mid s)}=\log(s/t).\quad}
\]

Indeed, rescale both labels to reduce to $(p^j,1)$. The image of
$I$ by $\theta_{p^j}$ is $p\cB$ by the theorem. Thus the overlap
ring is $\cB/p\cB$. The map to this ring from the other copy
of $\cB$ is $b\mapsto b^{p^j}\bmod p$, since
$\theta_{p^j}(x)\equiv\theta(x)^{p^j}\bmod p$ for $x\in P$.
It is surjective by taking roots of the cyclotomic generators.
Its kernel is
\[
  \{b\in\cB:b^{p^j}\in p\cB\}
              =(\zeta_{p^{j+1}}-1)^{p-1}\cB .
\]
To see this, the $p^j$-th power of the displayed generator is
$p$ times a unit by total ramification in the prime-power
cyclotomic field. Divide $b$ by the generator and use integral
closedness in the common finite cyclotomic field. At every finite
level containing this generator, additivity of the logarithmic
index shows that its normalized degree is $(\log p)/p^j$.
This proves all three assertions.

For instance $p^j=4$ gives the same abstract overlap viewed with
degrees $\log 2$ and $(\log 2)/4$. Their logarithmic ratio is
$2\log 2$. The ordered pair retains the iterate even though the
von Mangoldt value alone is the same at $2$ and $4$. In
\cite[\S4]{Trace} the corresponding calculation on the resolved
divisors gives the two weights and the signed return time.

\subsection{The conormal and the first infinitesimal class}\label{sec:conormal}

Put $K_{\rm cyc}=\cB\otimes\Q=\Q(\mu_\infty)$. We use cohomological
degrees $-1,0$ for a two-term cotangent complex.

\begin{theorem}\label{th:conormal}
In the coordinate $d\log T$ the conormal map identifies
\begin{equation}\label{eq:Dcyc}
 I/I^2\simeq \mathfrak D
    :=\sum_p\frac{1}{\zeta_p-1}\cB\ \subset\ K_{\rm cyc}.
\end{equation}
The arithmetic cotangent complex is
\begin{equation}\label{eq:cotcyc}
 L_{\cB/\Z}\simeq [\mathfrak D\hookrightarrow K_{\rm cyc}] .
\end{equation}
Thus $\Omega^1_{\cB/\Z}=K_{\rm cyc}/\mathfrak D$.
The module $\mathfrak D$ is flat of rank one and is not finitely
generated. The self-intersection has
$\operatorname{Tor}_1^P(\cB,\cB)=\mathfrak D$ and higher Tor zero.
\end{theorem}
\begin{proof}
At finite level the conormal sequence of the hypersurface
$\cB_n=P_n/(f_n)$ computes the cotangent complex. In the common
coordinate $d\log T$, the coefficient of $df_n$ at $Y$ is
\[
             \alpha_n=\zeta_n\Phi_n'(\zeta_n)/n .
\]
It is nonzero. Any element of $I$ is $f_n g$ for some $n$ and
$g\in P$. If its derivative vanishes on $Y$, then
$\alpha_n\theta(g)=0$, whence $g\in I$. Thus the conormal embeds,
with image the union of $\alpha_n \cB$. The differentials of the
Laurent rings have colimit $P\otimes\Q\,d\log T$, since
$d\log T^{1/n}=d\log T/n$ in this colimit. Passing to the
filtered colimit of the hypersurface complexes gives
\eqref{eq:cotcyc} with that conormal. Equivalently use transitivity
for $\Z\to P\to \cB$ and the filtered colimit of the principal
quotients of $P$. The rings $\cB_m$ for $n\mid m$ are flat over
the Dedekind domain $\cB_n$. These are the standard colimit and
regular immersion formulas for the cotangent complex \cite{Stacks}.

For each prime $p$, $\alpha_p=1/(\zeta_p-1)$. Localize over
$\Z_{(p)}$. For $m=p^r n$ with $r\ge1$ and $p\nmid n$, put
$X_m=T^{1/m}$. Then
\begin{equation}\label{eq:localfactor}
      f_p=\Phi_{p^r}(X_m^n)
            =\prod_{d\mid n}\Phi_{p^r d}(X_m)= f_m g_m .
\end{equation}
The value $\theta(g_m)$ is a unit over $\Z_{(p)}$.
Indeed modulo $p$ these factors become powers of the pairwise
coprime $\Phi_d$, and the factor for $d=n$ vanishes at the
specialized point. Differentiating gives
$\alpha_p=\alpha_m\theta(g_m)$. Such $m$ are cofinal.
The localized image therefore equals
$(\zeta_p-1)^{-1}(\cB\otimes\Z_{(p)})$.
This proves \eqref{eq:Dcyc} by localization over $\Z$.
Any finite set in $K_{\rm cyc}$ is integral outside finitely
many primes, whereas $\alpha_p$ has valuation $-1/(p-1)$ over
$p$. Flatness follows from the filtered union of free fractional
ideals, and the Tor claim from the flat resolution used above.
\end{proof}

There is an actual square-zero extension of rings
\begin{equation}\label{eq:ksext}
         0\longrightarrow\mathfrak D\longrightarrow P/I^2
                 \longrightarrow \cB\longrightarrow0 .
\end{equation}
Its class in $\Ext^1_{\cB}(L_{\cB/\Z},\mathfrak D)$ is represented
by the projection of \eqref{eq:cotcyc} onto $\mathfrak D[1]$,
using the convention that the conormal map represents the class.
This follows by lifting the presentation to $P/I^2$, which induces
the identity on the conormal. The class is nonzero. Indeed
$\Hom_{\cB}(K_{\rm cyc},\mathfrak D)=0$ by the lower valuation bound
at any one prime. Thus the transitivity sequence injects
$\operatorname{End}_{\cB}(\mathfrak D)$ into this extension group.
The identity survives. This is a deformation class on the
cyclotomic cover. Its descent is a separate question.

\begin{theorem}[Obstruction to cyclotomic descent]\label{th:Gfail}
Let $G=\Gal(K_{\rm cyc}/\Q)=\widehat\Z^\times$. An element $u\in G$
acts on $\cB$ by $\sigma_u(\zeta_n)=\zeta_n^{u\bmod n}$.
It lifts to an automorphism of the ring $P/I^2$ inducing
$\sigma_u$ on $\cB$ if and only if $u=1$ or $u=-1$.
\end{theorem}
\begin{proof}
There is an embedding
\[
  P/I^2\ \longrightarrow\ K_{\rm cyc}[\eta]/\eta^2,\qquad
                   T^a\longmapsto e(a)(1+a\eta).
\]
Its injectivity follows from the conormal calculation. It becomes
an isomorphism over $\Q$, since the quotient and the kernel each
become $K_{\rm cyc}$. Any lift on this rational ring must act by
$\sigma_u$ on the constant field, as derivations of algebraic
extensions in characteristic zero vanish. It sends $\eta$ to
$c\eta$ for a single $c\in K_{\rm cyc}^\times$.

For an integer $a_n$ representing $u\bmod n$, compare the image
of $T^{1/n}$ with $T^{a_n/n}$. Their difference is in the
conormal, so
\begin{equation}\label{eq:Gob}
                  (c-a_n)/n\ \in\ \mathfrak D
                  \qquad(n\ge1).
\end{equation}
Take $n=p^j$. At every place above $p$ this gives
$v_p(c-a_{p^j})\ge j-1/(p-1)$. Thus $c$ equals the same scalar
$u_p\in\Z_p^\times$ in every $p$-adic embedding, where here $u_p$
denotes the $p$-component of the profinite unit. All conjugates of
$c$ in a finite cyclotomic field therefore coincide, so $c\in\Q$.
As $c$ is a unit at every finite prime, $c=\pm1$, and the equality
of components gives the assertion. Both signs lift via $T^a\mapsto
T^{\pm a}$.
\end{proof}

The obstruction already occurs at first order, before imposing
any Frobenius or metric. In particular a lift to the full
$I$-adic completion preserving the ideal of $Y$ and its first
infinitesimal neighbourhood would encounter the same obstruction.

\secmark{Fontaine rings as completions of one chart}{Fontaine rings}\label{sec:periodrings}

Write $\widehat{\cB}_p=\lim_i \cB/p^i\cB$. The hat distinguishes
this ring from the finite level $\cB_p=\Z[\zeta_p]$. No place of
$K_{\rm cyc}$ over $p$ has been chosen. In particular
$\widehat{\cB}_p$ retains the different components of the finite
prime-to-$p$ cyclotomic algebras.

\begin{theorem}\label{th:chart}
For every prime $p$, $\widehat{\cB}_p$ is integral perfectoid. There
is a canonical isomorphism of topological rings
\begin{equation}\label{eq:chart}
 \cA_p:=\lim_n P/(p,I)^n
     \ \simeq\ W(\widehat{\cB}_p^\flat)=\Ai(\widehat{\cB}_p),
 \qquad T^a\longmapsto
     [\, (e(a/p^r)\bmod p)_{r\ge0}\,] .
\end{equation}
Here $W$ denotes $p$-typical Witt vectors and brackets denote the
Teichmüller lift. The topology on the right is $(p,\xi_p)$-adic,
where $\xi_p=f_p=\Phi_p(T^{1/p})$. The specialization is
Fontaine's $\theta_p$ and $I\cA_p=\ker\theta_p=(\xi_p)$.
The extension of $\psi_p$ is Witt Frobenius $\ph$.
\end{theorem}
\begin{proof}
Invert in $P$ all $g_m$ of \eqref{eq:localfactor}, for $p\mid m$,
and call the result $S$. They are units modulo $(p,I)$, so
this changes none of the quotients defining $\cA_p$. By cofinality
$IS=(f_p)$. The $p$-completion of $S/(f_p)$ is $\widehat{\cB}_p$,
since the images of the inverted elements are units modulo every
$p^i$. Put $d=f_p$. Both $p$ and $d$ are regular in $S$, and
each is regular modulo the other. Indeed $S/d$ is a localization
of $\cB$, and $S/p$ is a localization of the perfect domain
$\F_p[\Q]$.

We justify completion here since $P$ is not Noetherian. Each of the
two elements is regular modulo every power of the other by successive
cancellation. For a regular element $x$ on a ring $U$, its completion
at $x$ is $x$-torsion free with quotient by $x^k$ equal to $U/x^k$.
This follows by cancelling $x^k$ in representatives modulo $x^{k+j}$.
Now write
\[
    \cA_p=\lim_j F_j,\qquad F_j=\lim_i S/(p^i,d^j).
\]
The $F_j$ are $p$-torsion free with the expected quotients.
The transitions in $j$ are onto, since the kernels at finite
$p$-level are the images of $d^jS$ and map onto one another as
$i$ decreases. Taking limits in the sequences for multiplication
by $p^i$ gives
$\cA_p/p^i=\lim_j S/(p^i,d^j)$, and $\cA_p$ is $p$-complete
and $p$-torsion free. Interchanging $d$ and $p$ gives $d$ regular,
$d$-completeness and $\cA_p/d=\widehat{\cB}_p$. These formulas also
identify the mixed topology.

Put $E_0=\cA_p/p$ and $\delta=d\bmod p$. Frobenius is bijective
on $S/p$ and carries the ideals $(\delta^j)$ to a cofinal system
$(\delta^{pj})$. Thus $E_0$ is perfect. Since
$\widehat{\cB}_p/p=E_0/\delta$, we obtain
\[
 \widehat{\cB}_p^\flat=\lim_F E_0/\delta
         \ \simeq\ \lim_r E_0/(\delta^{p^r})=E_0.
\]
The map from right to left takes $x$ to $(F^{-r}x\bmod\delta)_r$.
By the strict $p$-ring theorem \cite[Theorem 3.2.4]{Ked}, $\cA_p=W(E_0)$.
The compatible roots $T^{a/p^r}$ identify $T^a$ with the
Teichmüller element in \eqref{eq:chart}. For any $x\in E_0$
and lifts $y_r$ of $F^{-r}x$, the lift $[x]$ is the $p$-adic
limit of $y_r^{p^r}$. Specialization therefore sends $[x]$ to
$x^\sharp$. This identifies $\theta_p$ on the whole ring.
Frobenius on $\widehat{\cB}_p/p$ is surjective, the kernel of
$\theta_p$ is principal and $\pi=\zeta_{p^2}-1$ satisfies
$p\in\pi^p\widehat{\cB}_p$ since $p$ is a unit times
$\pi^{p(p-1)}$. These are the perfectoid conditions
\cite[Definition 3.5 and Example 3.16]{BMS}, also at $2$.
Finally $\psi_p$ is continuous since it lifts Frobenius modulo $p$,
and its action on the displayed generators is that of $\ph$.
\end{proof}

There is an important restriction. If $\ell\ne p$ divides a
positive integer $s$, then $\theta\psi_s(f_\ell)=\ell$ is a
$p$-unit. Hence $\psi_s$ does not extend continuously to this
same chart. The global powers move the centre. The unit actions
on the local chart constructed below are different maps.

\begin{corollary}\label{cor:concomp}
With derived $p$-completion on complexes and ordinary completion
on modules, there are natural identifications
\[
 (L_{\cB/\Z})^\wedge_p
 \simeq (L_{\widehat{\cB}_p/\Z_p})^\wedge_p
 \simeq \widehat{\mathfrak D}_p[1]
 \simeq \big((\xi_p)/(\xi_p^2)\big)[1].
\]
The class of $T-1$ is $(\zeta_p-1)[\xi_p]$. Under the shifted
convention of \cite[Definition 8.2]{BMS}, apply $\ph$ to use
$\widetilde\xi_p=\ph(\xi_p)=\Phi_p(T)$ with residue map
$\widetilde\theta_p=\theta_p\ph^{-1}$.
\end{corollary}
\begin{proof}
Both $\cB$ and $\widehat{\cB}_p$ are flat over their respective bases
and have identical reductions modulo $p^i$. Cotangent base change
identifies the complexes after every such reduction. In
\eqref{eq:cotcyc} the rational term disappears and the flat
conormal gives its ordinary completion in degree $-1$.
By \eqref{eq:localfactor} the element $\alpha_p$ generates
$\widehat{\mathfrak D}_p$ freely and maps to $[\xi_p]$.
Now use $T-1=(T^{1/p}-1)\xi_p$.
\end{proof}

\subsection{Integral reconstruction at every order}

The original formal neighbourhood can be recovered inside its
rational jets by testing integrality on the Fontaine charts.
For $m\ge1$ put $U_m=P/I^m$. There are isomorphisms
\begin{equation}\label{eq:reconstruct}
 U_m\otimes\Q\simeq K_{\rm cyc}[z]/z^m,\qquad
 \widehat{(U_m)}_p\simeq\cA_p/(\xi_p^m).
\end{equation}
The first sends $T^a$ to $e(a)\exp(az)$, with the exponential
truncated. Indeed $I^j/I^{j+1}\simeq\mathfrak D^{\otimes_{\cB} j}$
for $j\ge1$. Multiplication is onto, and the leading coefficient
map sends $(f_n)^j g$ to $\alpha_n^j\theta(g)$. These elements
exhaust the quotient by directedness, and the tensor of the
fractional ideals injects into their product by flatness.
Thus each graded piece is torsion free and rationally one copy of
$K_{\rm cyc}$. This proves the first assertion and torsion freeness
of $U_m$. For the second, localize as in Theorem~\ref{th:chart}.
The inverted elements are units modulo $(p^i,I^m)$ and the
double completion calculation applies.

Consequently $U_m$ consists precisely of the rational jets whose
images in every $(\cA_p/\xi_p^m)[1/p]$ belong to $\cA_p/\xi_p^m$.
Indeed write such a jet as $b/N$, $b\in U_m$. For each $p\mid N$
reduce the integrality test modulo $p^{v_p(N)}$. It gives
$b\in p^{v_p(N)}U_m$, hence $b\in NU_m$. This argument rationalizes
at each finite order. It makes no interchange of rationalization
and the inverse limit in $m$.

\secmark{Completing the normal directions at finite places}{Adelic thickening}\label{sec:adelic}

There is a universal first-order interpretation of the replacement
of the conormal by its finite completions. All completions of
modules below are ordinary inverse limits.
\begin{theorem}\label{th:deform}
For every $\cB$-module $M$ torsion free over $\Z$,
\begin{equation}\label{eq:deform}
 \Ext^1_{\cB}(L_{\cB/\Z},M)
   \simeq\prod_p\Hom_{\widehat{\cB}_p}
           (\widehat{\mathfrak D}_p,\widehat M_p).
\end{equation}
All other Ext groups in nonnegative degrees vanish. Under this
identification \eqref{eq:ksext} gives the local identities.
\end{theorem}
\begin{proof}
By \eqref{eq:cotcyc} we may use the torsion module
$K_{\rm cyc}/\mathfrak D$. It is the direct sum of its primary
parts. The $p$-primary part is the colimit of
$\mathfrak D/p^n\mathfrak D$ via multiplication by $p$, sending
$d\bmod p^n$ to $d/p^n\bmod\mathfrak D$. Each of these modules
is free of rank one over $\cB/p^n$ with generator $\alpha_p$, by
localization. Its Hom into $M$ is zero and its only nonzero
possible Ext is in degree one, equal to $M/p^n M$ in this basis
by the resolution with differential $p^n$. The transition is
reduction, since the chain map lifting multiplication by $p$ is
the identity in degree $-1$. There is no derived limit term by
surjectivity. Equivalently, apply Hom to the usual presentation
of the sequential colimit by two direct sums. Taking products
over the primes gives \eqref{eq:deform}. Pulling back the extension
$\mathfrak D\to K_{\rm cyc}\to K_{\rm cyc}/\mathfrak D$ to the
generator $\alpha_p/p^n$ gives $\alpha_p\bmod p^n$.
This verifies the final assertion with our class convention.
\end{proof}

Define an ordinary ring and ideal
\begin{equation}\label{eq:C}
  \mathcal C=\cB\times_{\prod_p\widehat{\cB}_p}\prod_p\cA_p,\qquad
  J=\ker(\mathcal C\to \cB)=\prod_p\xi_p\cA_p .
\end{equation}
Here the maps are diagonal completion and $\prod_p\theta_p$.
The residues must come from a single cyclotomic integer.
The higher coefficients are allowed to vary independently.

\begin{theorem}\label{th:adelic}
The ring $\mathcal C$ is complete and separated for the powers
of $J$, and its $p$-adic completion equals $\cA_p$. For $j\ge1$
there are natural identifications
\[
  J^j=\prod_p\xi_p^j\cA_p,\qquad
  J^j/J^{j+1}\simeq\prod_p
     \widehat{\mathfrak D}_p^{\otimes_{\widehat{\cB}_p}j}.
\]
The extension $\mathcal C/J^2\to \cB$ is the pushout of
\eqref{eq:ksext} along diagonal completion of $\mathfrak D$.
It is universal among square-zero extensions with coefficient
module $M$ torsion free over $\Z$ and $M\simeq\prod_p\widehat M_p$
via its completion map. Every $\sigma_u$ has a unique lift to
$\mathcal C$ preserving the quotient. On the $p$-component of the
$j$-th graded piece this lift acts in fractional coordinates by
\begin{equation}\label{eq:twistaction}
                   x\longmapsto u_p^j\sigma_u(x).
\end{equation}
\end{theorem}

\begin{proof}
Every tuple in the proposed $J^j$ factors as $j-1$ copies of
$(\xi_p)_p$ times an element of $J$. This proves the formula
without asserting that $J$ is principal. The graded pieces follow
from Corollary~\ref{cor:concomp}. Completeness follows by taking
the fibre product in \eqref{eq:C} with each $\cA_p$ replaced
successively by $\cA_p/(\xi_p^j)$, then passing to the limit.
For the $p$-completion compare the exact sequences with kernels
$J$ and $\xi_p\cA_p$ and quotients $\cB$ and $\widehat{\cB}_p$.
Reduction modulo $p^n$ is exact since the quotients are torsion
free. On the left all components except $p$ disappear and on
the right $\cB/p^n=\widehat{\cB}_p/p^n$. Thus the middle map is an
isomorphism modulo every $p^n$.

The map $P\to\mathcal C$ given by specialization and completion
induces a map of square-zero extensions over $\cB$ with the asserted
map on kernels. This proves the pushout statement. For $M$ as in
the theorem, every $\cB$-map from $J/J^2$ into $M$ is given by its
component maps, by reducing modulo every $p^n$. Conversely these
maps assemble by completeness. Thus \eqref{eq:deform} gives exactly
one coefficient map inducing any specified extension class.
The isomorphism of extensions fixing the ends is also unique
since $\operatorname{Der}_{\Z}(\cB,M)=0$.

Functoriality of tilting and Witt vectors gives a lift of $\sigma_u$
on each chart, and hence on \eqref{eq:C}. Conversely a lift
induces an automorphism on each intrinsic $p$-completion. Its
reduction on $\cA_p/p=\lim_F\widehat{\cB}_p/p$ is forced, since
each coordinate is obtained by applying inverse Frobenius and
then reducing by $\theta_p$. The strict $p$-ring theorem forces
the whole local lift. The injection of $\mathcal C$ into the
product of the charts proves uniqueness.

In the $p$-chart the action on $T$ is $T\mapsto T^{u_p}$ by
the binomial series in $T-1$. Indeed take positive integers tending
to $u_p$ in $\Z_p$. Their powers of $T$ converge by the binomial
formula in the mixed topology, as do the powers of $T^{1/p^r}$
since these roots are $1$ modulo the radical of $(p,\xi_p)$.
Their limits form compatible $p$-power roots. Reduction and
specialization give the sequence
$(\sigma_u(e(1/p^r))\bmod p)_r$, so the limit is the required
Teichmüller lift. Thus $[T-1]$ in the conormal is multiplied by
$u_p$. It has fractional coordinate $1=(\zeta_p-1)\alpha_p$.
Cancelling the regular scalar $\sigma_u(\zeta_p-1)$ determines
the action on the generator $\alpha_p$, which proves
\eqref{eq:twistaction} by taking powers.
\end{proof}

The module $J/J^2$ is not an invertible $\cB$-module. The ring
$\cB$ is countable and this product is uncountable. In particular
the extra symmetry cannot be obtained by a change of basis of
the original conormal. The group action is on a ramified cover.
It does not by itself give descent along the full relation
$Y\times_{\Sp\Z}Y$.

\secmark{Fixed rings of the infinitesimal neighbourhoods}{Fixed rings}\label{sec:orders}

Let $H$ be an open subgroup of $G$, put $F=K_{\rm cyc}^H$ and
write $U_p\subset G$ for the subgroup with all components away
from $p$ equal to $1$. Write $\cO_F$ for the ring of integers
of $F$. Thus $\cB^H=\cO_F$. We first compute the fixed rings at
finite order, then ask which integers of $F$ lift to every order.

\begin{theorem}\label{th:orders}
For $n\ge1$, reduction to $\cB$ identifies $(\mathcal C/J^n)^H$
with an order $R_n(H)$ in $F$. If $F\subseteq\Q(\zeta_m)$, then
\[
  \Z+m^{n-1}\cO_F\ \subseteq\ R_n(H)\ \subseteq\ \cO_F .
\]
For $F=\Q(\zeta_p)$ with $p$ prime and $p>n$, the least
positive integer $D$ such that $D\cO_F\subseteq R_n(H)$ is
$p^{n-1}$.
For every $b\in R_n(H)$ and $u\in U_p$ one has
\begin{equation}\label{eq:fixednorm}
     p^n\ \mid\ N_{F/\Q}(b-\sigma_u b).
\end{equation}
In particular
\[
 (\mathcal C/J^n)^G=\Z,\qquad
 \mathcal C^H=\bigcap_{n\ge1}R_n(H)=\Z .
\]
\end{theorem}

We isolate the vanishing that makes reduction injective. It applies
also after inverting $p$ on an individual graded piece.

\begin{addedlemma}[Twisted invariants]\label{lem:twistedinv}
For every $j\in\Z\setminus\{0\}$ a vector $x\in\widehat{\cB}_p[1/p]$
satisfying
\[
                 u_p^j\sigma_u(x)=x\qquad(u\in H)
\]
is zero.
\end{addedlemma}
\begin{proof}
We give an integral trace argument. It suffices to treat
$x\in\widehat{\cB}_p$ after multiplication by a power of $p$.
For $r\ge1$ put
$\cB_{p,r}'=\Z[\mu_{p^r},\mu_d:(d,p)=1]$.
For $a\ge r$ project $\cB_{p,a}'$ to $\cB_{p,r}'$ by averaging the
$p^{a-r}$ substitutions from $U_p$ with $p$-components
$1+p^r i$, $0\le i<p^{a-r}$. This average is taken first in
$K_{\rm cyc}$. On $\zeta_{p^a}^k$ times a root of order prime
to $p$ the average multiplies the monomial by
\[
         \frac1{p^{a-r}}\sum_{i=0}^{p^{a-r}-1}\zeta_{p^{a-r}}^{ki}
           =\ind_{p^{a-r}\mid k}.
\]
It is therefore integral, has the specified image and is compatible
as $a$ increases. These projections on $\cB$ commute with $G$ and
preserve every $p^i\cB$. They extend to projections $E_r$ on
$\widehat{\cB}_p$ with $E_r x\to x$, since each element of $\cB$ is
eventually fixed and $\cB$ is dense. For each $r$ choose $N\ge r$
large enough that the element of $U_p$ with $u_p=1+p^N$ belongs
to $H$. It fixes the image of $E_r$ pointwise. Hence
$((1+p^N)^j-1)E_r x=0$. The scalar is nonzero and
$\widehat{\cB}_p$ is $p$-torsion free. This proves the vanishing,
including at $p=2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:orders}]
By \eqref{eq:twistaction} the action at $p$ on $J^j/J^{j+1}$
for $j\ge1$ has precisely this form.
Thus each such quotient has zero $H$-invariants by
Lemma~\ref{lem:twistedinv}. Applying this
successively shows that the reduction
$(\mathcal C/J^n)^H\to\cO_F$ is injective. Its image is stable under
$G$ since $G$ is abelian.

\smallhead{Integral multiples of lifts}
Write $A_{p,n}=\cA_p/\xi_p^n$. In $A_{p,n}[1/p]$ the unique
$m$-th root of unity above $\zeta_m^a$ is
\[
        T^{a/m}\sum_{k=0}^{n-1}\binom{-a/m}{k}(T-1)^k .
\]
Indeed $T-1=(T^{1/p}-1)\xi_p$, so taking the $m$-th power gives
one by the truncated binomial identity. Uniqueness follows from
the invertible derivative modulo the nilpotent ideal.
For $a=1$ the other cyclotomic factors of $X^m-1$ are units at
this lift, since they are coprime to $\Phi_m$ over $\Q$. Thus
the lifts give a ring map $s_{p,n}$ from $\Q(\zeta_m)$,
equivariant by uniqueness. The rings $A_{p,n}$ are $p$-torsion
free by their filtration with quotients $\widehat{\cB}_p$. We obtain
an explicit test
\[
 R_n(H)=\{b\in\cO_F:s_{p,n}(b)\in A_{p,n}\text{ for every }p\}.
\]
Indeed a fixed lift of $b$ satisfies its minimal polynomial by
injectivity of reduction on invariants. Separability gives uniqueness
of each local lift after inverting $p$. Conversely the integral
local lifts are $H$-fixed and have common residue $b$, so they
give an element of $\mathcal C/J^n$.

Put $N=n-1$. Clearing denominators in the coefficients alone
gives $\Z+m^N N!\,\cO_F\subseteq R_n(H)$, since
$\cO_F\subseteq\Z[\zeta_m]$. We can remove the factorial by
using the powers of $T-1$. For $p\nmid m$ all the coefficients
already belong to $\Z_p$ by continuity of binomial polynomials
on $\Z_p$. For $p\mid m$ put $y=T^{1/p}-1$. Then
\[
        T-1=y\xi_p,\qquad
        \xi_p=\Phi_p(1+y)\equiv y^{p-1}\pmod p .
\]
For $0\le k\le N$, put $d=v_p(k!)=\sum_{i\ge1}\lfloor k/p^i\rfloor
\le k/(p-1)$. Thus $y^k\in(p,\xi_p)^d$ and
\[
 m^{N-k}(T-1)^k\in p^{N-k}\xi_p^k(p,\xi_p)^d
                   \ \subseteq\ (p^d,\xi_p^{N+1}).
\]
Indeed a term with $i$ additional factors of $\xi_p$ vanishes
modulo $\xi_p^{N+1}$ if $i>N-k$, and otherwise contains
$p^{N-k+d-i}$. This clears the denominator $k!$ in
\[
 m^N\binom{-a/m}{k}(T-1)^k
    =\frac{m^{N-k}(T-1)^k}{k!}\prod_{i=0}^{k-1}(-a-im)
\]
in $A_{p,n}$. By linearity $m^N s_{p,n}(b)$ is integral for
every $b\in\Z[\zeta_m]$. The local test applied to $b\in\cO_F$
now gives the desired inclusion.

For sharpness take $m=p>n\ge2$ and $F=\Q(\zeta_p)$. In
$p^N s_{p,n}(\zeta_p)$ every term with $k<N$ is divisible
by $p$, since $N!$ is a $p$-unit. The last term is a unit
times $y^N\xi_p^N$. In the top graded piece modulo $p$ its
coefficient is a unit times $(\zeta_p-1)^N$, which is nonzero
in $\cB/p$ since $N<p-1$ and
\[
 \F_p[Y]/(Y^{p-1})\simeq\Z[\zeta_p]/p\hookrightarrow\cB/p,
       \qquad Y\longmapsto\zeta_p-1 .
\]
The injection follows from $\cB\cap\Q(\zeta_p)=\Z[\zeta_p]$.
The graded pieces are $p$-torsion free, so this term survives
in $A_{p,n}/p$. Thus $p^{N-1}\zeta_p$ has no fixed lift.
The integers $D$ with $D\cO_F\subseteq R_n(H)$ form an ideal
containing $p^N$ but excluding $p^{N-1}$. This proves minimality,
and $n=1$ is immediate.

\smallhead{A norm bound}
Choose a reduction $\cB\to\overline{\F}_p$ at any place over $p$.
The composite
$\widehat{\cB}_p^\flat\to\widehat{\cB}_p/p=\cB/p\to\overline{\F}_p$
using the zeroth coordinate is unchanged under $U_p$, since
$p$-power roots reduce to one and roots of order prime to $p$
are fixed. Passing to Witt vectors sends $T^{1/p}$ to $1$ and
$\xi_p$ to $p$. Projection at $p$ thus gives a ring map
\[
      \mathcal C/J^n\longrightarrow W(\overline{\F}_p)/p^n
\]
unchanged under $U_p$. It kills the difference of the unique
fixed lifts of $b$ and $\sigma_u b$. The product of all the
$F/\Q$-conjugates of that difference is the integer
$N_{F/\Q}(b-\sigma_u b)$ in $\mathcal C/J^n$, by injectivity
of reduction on $H$-invariants. The target has characteristic
$p^n$, proving \eqref{eq:fixednorm}.

An element in every $R_n(H)$ is therefore fixed by all $U_p$.
These subgroups generate a dense subgroup of $G$, so such an
element belongs to $\Z$. Integers lift to every order, and
$\bigcap_n J^n=0$ by separatedness of the local rings. This
proves the assertions on the full ring. For $H=G$ the inclusion
in $\cO_F=\Z$ already suffices at each finite order.
\end{proof}

For instance, take $F=\Q(\zeta_p)$ with $p$ odd and choose
$u\in U_p$ acting nontrivially on $\zeta_p$. The absolute norm
of $\zeta_p-\sigma_u\zeta_p$ is $p$, so $\zeta_p$ has no fixed
lift even to order two, while $p\zeta_p$ does. More generally
every $b\in R_n(H)\setminus\Z$ satisfies
\[
    \max_{\tau:F\hookrightarrow\C}|\tau(b)|
            \ \ge\ 2^{n/[F:\Q]-1} .
\]
Indeed some $U_p$ moves $b$, and each conjugate of the corresponding
difference is bounded by twice this maximum.

\begin{corollary}\label{cor:countabledescent}
For $j\ge1$ the line $J^j/J^{j+1}$ over $\prod_p\widehat{\cB}_p$
admits no $H$-equivariant descent to a line over $\cO_F$.
Even a countably generated $\cB$-module with an arbitrary semilinear
$H$-action cannot give this line by equivariant scalar extension.
\end{corollary}
\begin{proof}
Every vector with countable $H$-orbit has open stabilizer.
Indeed the action on the product of the fractional ideals is
continuous for the product of the $p$-adic topologies, by density
of $\cB$ in each completion and continuity of the characters.
A closed subgroup of countable index in the compact group $H$
is open by the Baire category theorem. Applying the trace argument
to this open subgroup shows that the vector is zero. Since $\cB$
is countable, the canonical images of all elements of the proposed
module would therefore vanish. They must generate the line after
extension of scalars, which is impossible.
\end{proof}
\subsection{A finite test and the differential obstruction}

One can compute each order without working in any infinite
coefficient ring. Suppose $F\subseteq\Q(\zeta_m)$ as above and
$b\in\cO_F$. Write $H_{b,n}(X)$ for the unique polynomial of
degree less than $n\phi(m)$ satisfying
\[
  H_{b,n}(X)\equiv \sigma_a b\pmod{(X-\zeta_m^a)^n}
      \qquad(a\in(\Z/m)^\times),
\]
where $\sigma_a$ acts on $\Q(\zeta_m)$. Its coefficients are
rational by uniqueness and Galois invariance.

\begin{proposition}\label{prop:hermite}
One has
\[
 b\in R_n(H)\quad\Longleftrightarrow\quad H_{b,n}(X)\in\Z[X].
\]
In particular
\[
 R_2(H)=\ker\bigl(d:\cO_F\to\Omega^1_{\cB/\Z}\bigr),\qquad
 R_2(H)=\Z+p\Z[\zeta_p]\quad\text{if } F=\Q(\zeta_p).
\]
\end{proposition}
\begin{proof}
Put $V=\Z[X]/\Phi_m(X)^n$ and map $X$ to $T^{1/m}$ in $U_n$.
In the rational Taylor coordinates \eqref{eq:reconstruct},
$H_{b,n}(T^{1/m})$ is the constant $b$. Its image in each
$A_{p,n}[1/p]$ is therefore $s_{p,n}(b)$, by the unique lifting
of separable elements. If the polynomial is integral this proves
membership.

Conversely, for $p\mid m$ the map
\[
        V\otimes\Z_p\longrightarrow A_{p,n}
\]
is injective modulo $p$ and so detects integrality after inverting
$p$. Indeed filter by $\Phi_m$ and $\xi_p$ respectively. On graded
pieces the maps are the inclusion $\cB_m/p\hookrightarrow \cB/p$
times units by \eqref{eq:localfactor}. The inclusion follows
since $\cB_m$ is integrally closed in its field and $\cB$ consists
of algebraic integers. The filtrations commute with reduction
because their graded pieces are $p$-torsion free. Thus the rational
class of $H_{b,n}$ is integral over $\Z_p$ in this lattice.
For $p\nmid m$ the roots are pairwise distinct modulo $p$ at
every place, so the interpolation is integral by the Chinese
remainder theorem over the unramified splitting ring. Since
$\Phi_m^n$ is monic, this proves integrality coefficient by
coefficient at all primes.

At order two take any $f\in P$ lifting $b$. Its first Taylor
coefficient modulo $\mathfrak D$ represents $db$ by
\eqref{eq:cotcyc}. It can be cancelled by adding an element of
$I$ exactly when $db=0$. By \eqref{eq:reconstruct} and the local
test of Theorem~\ref{th:orders} this is precisely membership
in $R_2(H)$. For $m=p$ write $b=f_0(\zeta_p-1)$ with
$f_0\in\Z[X]$ of degree at most $p-2$. The coefficient to test is
$\zeta_p f_0'(\zeta_p-1)/p$. At $p$ its membership in $\mathfrak D$
requires $f_0'(\zeta_p-1)$ to be divisible by $(\zeta_p-1)^{p-2}$.
Modulo $p$ the powers of $\zeta_p-1$ up to degree $p-2$ form a
basis, so the condition is that every nonconstant coefficient of $f_0$
is divisible by $p$. There is no condition away from $p$. This
also covers $p=2$.
\end{proof}

\secmark{Independent Frobenius maps at all primes}{Independent Frobenius maps}\label{sec:allplaces}

There is a way to glue the local modifications without requiring
the Frobenius at one prime to act on the lattices at the others.
We globalize the unit actions. The key finiteness property now
holds separately at each order in $h$.

For $a=u/v\in\Q^\times$ in lowest terms put
$R(a)=\Z[1/(uv)][[h]]$. The substitution $\psi_a(q)=q^a$ is an
automorphism over this ring with inverse $\psi_{1/a}$. Indeed the
binomial coefficients of both exponents are integral at every prime
outside $uv$, by $p$-adic approximation.

\begin{definition}
An object of $\cU$ is a finite free $R$-module $M$ with the following
operators, written in a basis.
\begin{enumerate}
\item Over $R(a)$ there is an operator $G_a\psi_a$ for each
$a\in\Q^\times$, with $G_a\in\GL_r(R(a))$, $G_a(0)=1$ and
$G_{ab}=G_a\psi_a(G_b)$ after inverting the primes occurring in
the numerators and denominators of $a,b$ and completing in $h$.
\item On $M\otimes_R R_p$ there is an operator
$\varphi_p=C_p\psi_p$ for each prime $p$, with
$(\det C_p)=(P_p^{k_p})$, $k_p\ge0$. It commutes with $G_a\psi_a$
whenever $v_p(a)=0$.
\end{enumerate}
Write $E=M/hM$, $E_{\Z_p}=E\otimes\Z_p$ and
$A_p=C_p(0)\in\operatorname{End}_{\Z_p}(E_{\Z_p})$.
There is no relation between different $A_p$.

Let $\cA_{\rm loc}$ consist of a finite free lattice $E$ over $\Z$
and, for every prime $p$, the data of
Definition~\ref{def:local}(2) with fibre identified with $E_{\Z_p}$.
Here $A_p$ is simply the local reduction, with no prescribed global
lift. Maps in $\cU$ are $R$-linear intertwiners. In $\cA_{\rm loc}$
they are local intertwiners inducing a common map of lattices.
Exactness is tested on $M$, respectively on $E$ and all $N_p$.
\end{definition}

\begin{theorem}\label{th:allplaces}
Restriction and continuous extension of the unit actions give an
exact tensor equivalence
\[
                        \cU\simeq\cA_{\rm loc}.
\]
There is no bound on the support or the sizes of the $k_p$.
\end{theorem}
\begin{proof}
Over $\Q[[h]]$ solve $B G_2=\psi_2 B$, $B(0)=1$, dividing by
$2^j-1$ in degree $j>0$. Commutation makes $B G_a(\psi_a B)^{-1}$
constant, hence the identity. At each $p$ the lattice
$\Lambda_p=B R_p^r\subset E_{\Q_p}[[h]]$ is therefore stable under
substitution by rational $p$-units. It is closed in the coefficientwise
$p$-adic topology, since $B$ and its inverse are continuous there.
Density gives the unique extension to $\Gamma_p$. In a lattice
basis this action is continuous modulo every $(p,h)^m$, since only
finitely many coefficients occur. It still commutes with $\varphi_p$.
In these coordinates $\varphi_p=A_p\psi_p$, by commutation with
substitution by any integer $a>1$ prime to $p$.

Conversely choose bases lifting one basis of $E$. Locally normalize
the $\Gamma_p$-action to pure substitution by a matrix $B_p$ with
$B_p(0)=1$, as in Theorem~\ref{th:glue}. Namely, writing the action
as $G_{p,a}\psi_a$, solve $B_pG_{p,a}=\psi_a B_p$ over $\Q_p[[h]]$
for one integer $a>1$ prime to $p$. Commutation and the constant
terms give the equation for every unit, so $B_p$ is independent of
the choice. The lattice is $\Lambda_p=B_p R_p^r$ and Frobenius
becomes $A_p\psi_p$.

Fix $n\ge1$. For $p>n+1$ take $a$ generating $\F_p^\times$ modulo
$p$. All divisors $a^j-1$ for $1\le j\le n$ are $p$-units. Thus
$B_p$ and $B_p^{-1}$ are integral through degree $n$ at all such
primes, independently of the local heights. We can now choose
$B=1+\sum_{j\ge1} b_j h^j$ with rational matrix coefficients and
$B_p^{-1}B\in\GL_r(R_p)$ for all $p$.
Indeed in degree $n$ the prescribed residue of $b_n$ modulo $\Z_p$
vanishes for $p>n+1$ unless $p$ divides a denominator of an
earlier coefficient. Apply \eqref{eq:approx} entrywise.

In the resulting basis put
\[
          G_a=B^{-1}\psi_a B,\qquad
          C_p=B^{-1}A_p\psi_p B .
\]
The first matrix is rational coefficientwise and integral at each
$p$ with $v_p(a)=0$, so belongs to $\GL_r(R(a))$. The second
recovers the specified local Frobenius by the integral change of
basis $B_p^{-1}B$. The required relations hold in normalized
coordinates. Two patchings differ by a basis change over $R$.

A map in normalized coordinates is a constant map $f$ of the common
fibres, by commutation with substitution. It must intertwine each
$A_p$ and carry $\Lambda_p$ into $\Lambda'_p$. These conditions
suffice since $(B')^{-1}fB$ is then integral at every prime.
This proves full faithfulness.

\smallhead{Tensor product}
For two objects $M,M'$ the tensor of their normalizing matrices
satisfies the normalization equation for $G_2\otimes G'_2$ and has
constant term one. By uniqueness it is the normalizer of the tensor
product. The same calculation works for the local normalizers.
The resulting local lattice is precisely the image of
$\Lambda_p\otimes_{R_p}\Lambda'_p$ under the natural multiplication
of series, since the columns of $B_p\otimes B'_p$ are a basis of
that image and are independent over $\Q_p[[h]]$. The action on
this lattice is the tensor action, first on rational units and
then by continuity. The Frobenius matrix is $C_p\otimes C'_p$,
with determinant exponent $\rk(M')k_p(M)+\rk(M)k_p(M')$.
These comparisons are just the base change maps for tensor
products on underlying modules. They therefore respect the unit,
symmetry and associativity constraints, regardless of the choices
in the rational patching.

\smallhead{Exactness}
Use the exact structures of the definition. As for
Definition~\ref{def:global}, pullbacks of admissible surjections
and pushouts of admissible injections are split on underlying
modules. On the local side these operations commute with passing
to the identified fibres because of these splittings. On both
sides block triangularity gives the determinant condition, and
the trivial unit action on the fibre is inherited by the resulting
pullback or pushout. The corresponding kernel and cokernel
arguments for composites are identical at each prime.

A short exact sequence of the underlying free $R$-modules splits,
so remains exact on the fibre and after every local base change.
For the converse take a complex $M'\xrightarrow{i} M
\xrightarrow{d} M''$ exact as a short sequence modulo $h$.
Choose bases on $M'$ and $M''$ and lift a section of $\bar d$
to an $R$-linear map $s:M''\to M$. The maps
\[
  (i,s):M'\oplus M''\longrightarrow M,\qquad
                   ds:M''\longrightarrow M''
\]
are square matrices invertible modulo $h$, hence invertible
over $R$ by the constant term criterion. Replacing $s$ by
$s(ds)^{-1}$ makes $d$ the projection in this decomposition,
since $di=0$. Thus the sequence is split on underlying modules.
Full faithfulness ensures the complex condition when lifting a
sequence from the local side. In particular this proves reflection
of exactness without a uniform bound on the local modifications.
\end{proof}

\smallhead{The image of simultaneous comparisons}
For finite $S$ there is a fully faithful exact tensor functor
$\cG_S\to\cU$ retaining each local Frobenius and taking
$G_a=B^{-1}\psi_a B$ with $B$ from Lemma~\ref{lem:normal}.
Its essential image consists exactly of the objects satisfying both
of the following conditions.
\begin{enumerate}
\item The reductions come from commuting endomorphisms $A_p$ of
$E$ with $|\det A_p|=p^{k_p}$ and $A_p=1$ off $S$.
\item In normalized coordinates $A_\ell\Lambda_p=\Lambda_p$
for distinct $p,\ell\in S$.
\end{enumerate}
Indeed Theorem~\ref{th:glue} gives the normalized unit actions and
both conditions. Conversely the second condition supplies precisely
the linear automorphisms in Definition~\ref{def:local}(3).
Off $S$ the normalized lattice is standard, since $B C_p=\psi_p B$
has unit divisors $p^j-1$ at $p$. Theorem~\ref{th:glue} therefore
recovers the object, with all maps since constant intertwiners already
respect the additional automorphisms. Exactness is detected on the
same underlying modules. The image need not be closed under extensions
in $\cU$. For instance take $G_a=1$ and the constant Frobenius matrix
$\left(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\right)$ at every
prime in an extension of $\triv$ by itself.

\begin{example}[One modification at every prime]
Write $\cT_{\rm loc}$ for the uniform Tate line in $\cU$, with
$G_a=\qint a/a$ and $C_p=P_p$. Take $E=\Z e_0\oplus\Z e_1$ and at
every $p$ use the local extension \eqref{eq:localext}, with
$X_p,c_p$ from \eqref{eq:x}. The common inclusion of $e_0$ and
projection onto $e_1$ give by Theorem~\ref{th:allplaces} a sequence
\[
       0\longrightarrow\triv\longrightarrow M
        \longrightarrow\cT_{\rm loc}\longrightarrow0 .
\]
It splits on the fibre, where $A_p=\diag(1,p)$ for all $p$.
It remains nonsplit after tensoring morphisms with $\Q$, since a
splitting would give one over $\Frac R_p$ at each $p$, contrary
to Theorem~\ref{th:ext}.

There is an obstruction independent of the infinite support.
By \eqref{eq:filstar} the first filtration step at $p$ is
$\Q_p(e_1-c_p e_0)$. For $\ell\ne p$ the operator $A_\ell$ sends
its generator to $\ell e_1-c_p e_0$, outside this line.
Thus no linear lift commuting with $\varphi_p$ exists even over
$R_p[1/p]$, by \eqref{eq:Wachfil}. In fact any simultaneous
comparison over $\psi_\ell$ commuting with $\varphi_p$ and reducing
to $A_\ell$ would give just such a lift on composing with the inverse
of the local unit action of $\ell$. This obstruction persists under
isogenies respecting the common rational fibre.
\end{example}

\secmark{A fully faithful realization on the thickening}{Realization and descent}\label{sec:realization}

Let $\cB$ be the cyclotomic integer ring of
Section~\ref{sec:cover}. We now relate the all-prime category to the ring
\eqref{eq:C}. There are two issues. First one must identify
the correct leg for each Frobenius. Then one must exclude new
morphisms in the much larger coefficient rings.

\smallhead{The local prismatic meaning}
In \cite[\S1.6, Remark 3.1 and Theorem 5.5]{AbP} take
$F=\Q_p$, relative dimension zero and the identity framing
of $\Z_p$. Then $A_F=\Z_p[[\mu]]$, $\mu=h$, $[p]_q=P_p$,
and the group acting on this prism is $\Gamma_p$. Evaluation
of analytic prismatic $F$-crystals on the absolute prismatic
site of $\Spf\Z_p$ at $(R_p,(P_p))$ is an equivalence with
the Wach modules of \cite[Definition 4.1]{AbP}.

Our local modules are exactly the effective objects there.
Indeed $(p,h)$ and $(h,p)$ are regular sequences on a free
module, the action is trivial modulo $h$, and the linearized
Frobenius is integral and invertible after inverting $P_p$
by the adjugate formula. Conversely the evaluated modules
are finite free and the action is continuous by
\cite[Remarks 4.2--4.3]{AbP}. For an effective object the
determinant generates a power of $(P_p)$ since $R_p$ is
factorial and $P_p$ is prime. For maps between such objects,
Frobenius compatibility after inverting $P_p$ implies integral
compatibility by torsion freeness.

At $p=2$ the arithmetic group is
$\{\pm1\}\times(1+4\Z_2)$ and $P_2=h+2$. The comparison
uses the separate descent for this group in
\cite[Propositions 4.25 and 4.30, \S5.2.4 and Proposition 5.31]{AbP}.
It does not require dividing by the order of the sign group.
Thus one may specify the local objects at every prime by these
crystals with identifications of their evaluated fibres modulo
$h$ with $E_{\Z_p}$. The common lattice is additional data.
The realization and descent arguments below use only the
module description.

\begin{definition}
Let $\mathcal V$ consist of finite free $\mathcal C$-modules $L$
with a semilinear $G$-action continuous on each $\cA_p$-base
change for the mixed topology, and for each $p$ a $G$-equivariant
Frobenius over $\ph$ on $L\otimes_{\mathcal C}\cA_p$ with
linearized determinant ideal $(\ph(\xi_p)^{k_p})$, $k_p\ge0$.
Morphisms are linear maps respecting the actions and all these
local Frobenius operators. Use the exact sequences that are
exact on underlying modules.
\end{definition}

\begin{theorem}\label{th:fully}
Substitution $q=T$ gives a fully faithful exact tensor functor
\[
           \cU\ \longrightarrow\ \mathcal V,\qquad
           M\longmapsto M\otimes_{R}\mathcal C .
\]
The residue of the image is $E\otimes \cB$ with its natural action.
After inverse Frobenius pullback on each chart and choice of a
place over $p$, its local modification is \eqref{eq:untilt}.
\end{theorem}

\smallhead{Construction}
The map $R\to\mathcal C$ exists since $T-1\in J$. On each
$\cA_p$ the map extends to $R_p$ by mixed completeness.
For $u\in G$ combine $\gamma_{u_p}$ on $N_p$ with the Witt action
of $\sigma_u$ on $\cA_p$. They agree on the base by the binomial
formula in the proof of Theorem~\ref{th:adelic}. Modulo $\xi_p$
the unit matrix is the identity as $T$ specializes to $1$.
Consequently these actions and the natural action on $E\otimes \cB$
glue by the fibre product, as seen in a free basis. Continuity
on each chart follows from that of $\Gamma_p$ and the Witt action.
For the latter, modulo $p$ the tilt action is continuous by
its inverse limit description. Teichmüller lifting is continuous
for the mixed topologies by the formula with $p^r$-th powers
in Theorem~\ref{th:chart}, whose error is divisible by $p^{r+1}$
when lifting a fixed residue. Now use finite Witt expansions
modulo $p^i$. The local
linearizations have determinant ideal generated by
$\Phi_p(T)^{k_p}=\ph(\xi_p)^{k_p}$. Pullback along $\ph^{-1}$
sends $T$ to $T^{1/p}$, so after mapping to $\Ai(C)$ the
comparison is exactly the one of Section~\ref{sec:local}.
The canonical tensor identifications on scalar extensions respect
the chart actions and Frobenius by their definition on simple
tensors, and agree on the residue. An underlying split exact
sequence over $R$ stays split after tensoring with $\mathcal C$.
This proves tensor compatibility and exactness of the construction.

\smallhead{The two specializations}
After choosing a place over $p$ compatible with the roots in
Section~\ref{sec:local}, let $\iota$ be the chart substitution into
$\Ai(C)$ and put $\iota_-=\ph^{-1}\circ\iota$. The following
table keeps track of the leg and of reduction by Fontaine's map.
\[
 \begin{array}{c|c|c|c}
   & q & P_p & \theta(\text{image of }q)\\ \hline
   \iota & T=[\epsilon] & \ph(\xi) & 1\\
   \iota_- & T^{1/p}=[\epsilon^{1/p}] & \xi &\zeta_p
 \end{array}
\]
Indeed $\xi=\Phi_p(T^{1/p})$ in the chosen chart and
$\ph$ acts by $T\mapsto T^p$. The first row allows gluing at
the common residue $h=0$. The second gives exactly
\eqref{eq:untilt}, where the modification is supported at
$\ker\theta$. Inverse Frobenius changes the coefficient map
before specialization, so the two rows have different residues.

\subsection{Elimination of fractional exponents}

Fix $p$, let $H_p=\ker(G\to\Z_p^\times)$ and put $t=T-1$ on this
chart. Write $D_0=\F_p[t^{1/p^\infty}]^\wedge_{(t)}$, the
completion of the union of the polynomial rings. Elements have
only finitely many exponents below any given bound.

\begin{lemma}\label{lem:chartinvariants}
There is a natural inclusion $R_p\hookrightarrow\cA_p$ sending
$h$ to $t$, and
\[
               (\cA_p/p)^{H_p}=D_0 .
\]
In this formula Frobenius on the right is raising to the $p$-th power.
\end{lemma}

\begin{proof}
Let $O=\Z[\mu_m:(m,p)=1]$. We claim
\begin{equation}\label{eq:splitE}
     \cA_p/p \simeq
       \big((O/p)[t^{1/p^\infty}]\big)^\wedge_{(t)} .
\end{equation}
For $p\nmid m$ let $\rho_m$ be the unique $m$-th root of $1+t$
congruent to $1$ modulo $t$, obtained by successive lifting.
The ring on the left is $t$-adically complete, since
$\xi_p\bmod p=(t^{1/p})^{p-1}$ there. Send $\zeta_m$ to
$T^{1/m}/\rho_m$. These are compatible roots of unity and satisfy
$\Phi_m=0$, since after reduction by $\xi_p$ they are primitive
and all the other factors are units by separability modulo $p$.
This defines the map from right to left with
$t^{1/p^r}\mapsto T^{1/p^r}-1$. In the reverse direction
send $T^{1/p^r}$ to $1+t^{1/p^r}$ and
$T^{1/m}$ to $\zeta_m\rho_m$. These two compatible characters
on $\Z[1/p]$ and $\Z_{(p)}$ agree on $\Z$, hence define the
map on $\F_p[\Q]$. Every $f_n$ maps to a topologically nilpotent
element. Indeed its argument reduces at $t^{1/p^r}=0$ for all
$r$ to a primitive root of the prime-to-$p$ part of $n$.
More precisely, for $p\mid n$ the factorization
\eqref{eq:localfactor} has $g_n$ mapping to a unit by this
same evaluation, so the entire image of $I$ lies in
$((t^{1/p})^{p-1})$. This proves continuity and the formulas
are inverse by unique lifting.

The subgroup $H_p$ fixes the variables and acts on the coefficients
as on $O/p$, by uniqueness of the prime-to-$p$ roots with specified
residues. Here one may reduce by $\xi_p$ to specify those residues.
Since $H_p$ surjects onto $(\Z/m)^\times$ for $p\nmid m$,
we can use at each finite level
$(\Z[\zeta_m]/p)^{(\Z/m)^\times}=\F_p$ for $p\nmid m$,
as seen after scalar extension to $\overline{\F}_p$ by transitivity
on the primitive roots. The assertion follows coefficient by
coefficient. The map from $R_p$ is injective modulo $p$ by
\eqref{eq:splitE}, hence injective by $p$-torsion freeness and
separatedness.
\end{proof}

\begin{lemma}\label{lem:elim}
Suppose $U,V$ are square matrices over $R_p$ with determinants
units times powers of $P_p$. If a rectangular matrix $X$ over
$\cA_p$ is fixed entrywise by $H_p$ and satisfies
\[
                        X U=V\ph(X),
\]
then $X$ has entries in $R_p$.
\end{lemma}
\begin{proof}
We first record a characteristic $p$ observation. Suppose a vector
$y$ over $D_0$ satisfies, after inverting $t$,
\[
   y=D F(y)+c,\qquad
   D\in M_d(\F_p((t))),\quad c\in\F_p((t))^d .
\]
Then $y\in\F_p[[t]]^d$. Choose $b\ge0$ bounding the pole orders of
$D$ and truncate $y$ to a vector $y_0$ with error of order
$>b/(p-1)$. The truncation lies in
$\F_p[t^{1/p^r}]^d$ for some $r$. Iterate $y_{i+1}=D F(y_i)+c$.
The order of the error increases from $v$ to at least $pv-b$,
so the iterates converge to $y$. At step $i$ the exponents have denominators dividing
$p^{\max(r-i,0)}$. For $i\ge r$ the iterates all lie in
$\F_p((t))^d$, a complete subspace. This proves the observation.

By Lemma~\ref{lem:chartinvariants} the reduction of $X$ lies in
$D_0$. Since $\bar U$ is invertible over $\F_p((t))$, right
multiplication by $\bar U^{-1}$ gives the observation with
$c=0$ on matrix entries. Lift this integral reduction to $R_p$.
Inductively, if $X=X_i+p^i Y$ with $X_i$ over $R_p$, then $Y$
is fixed by $H_p$ and
\[
 YU=V\ph(Y)+(V\ph(X_i)-X_iU)/p^i .
\]
The last summand is over $R_p$ because $R_p\to\cA_p$ is injective
modulo every $p^i$. Apply the inhomogeneous observation to
$\bar Y$. This gives the next digit. Completeness proves the lemma.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{th:fully}]
A morphism of the realizations reduces over $\cB$ to a matrix with
entries in $\cB^G=\Z$, hence to a map $f$ of the common fibres.
On the $p$-chart its matrix satisfies Lemma~\ref{lem:elim}, since
$H_p$ acts trivially on the Wach bases. Thus it is defined over
$R_p$, where it intertwines Frobenius and the full $\Gamma_p$
by injectivity and the surjectivity $G\to\Gamma_p$. Its value
at $h=0$ is $f\otimes\Z_p$, by applying $\theta_p$.
Theorem~\ref{th:allplaces} gives a unique global map realizing
all these maps. Equality can be checked in the product of the
charts since $\mathcal C$ injects into it. This proves full
faithfulness.
\end{proof}

\subsection{Which objects come from the unit actions?}

Put $k'=O/p$ as in Lemma~\ref{lem:chartinvariants} and
\[
        S_p=W(k')[[t]]\subset\cA_p,\qquad t=T-1 .
\]
The coefficient inclusion comes from \eqref{eq:splitE} by Witt
functoriality. The variable is the indicated lift. Both $\ph$ and
$G$ preserve $S_p$. The reduction of the inclusion modulo $p$
is injective and remains injective modulo $t^m$ on the reduced
rings, by the expansion in fractional powers. It follows that
$S_p/(p^i,t^m)\to\cA_p/(p^i,t^m)$ is injective for every $i,m$.
Indeed $t$ is regular modulo $p$ on both rings, so $p$ is regular
modulo $t^m$ by cancellation. Use induction on $i$.
As $(p,t)$ and $(p,\xi_p)$ define the same topology on $\cA_p$,
this also identifies the induced topology on $S_p$.
The group $H_p$ fixes $t$ and $S_p^{H_p}=R_p$ by Witt expansion.

\begin{theorem}[Essential image]\label{th:essential}
An object $L$ of $\mathcal V$ belongs to the image of
Theorem~\ref{th:fully} up to isomorphism if and only if the
following conditions hold.
\begin{enumerate}
\item Its residue $L/JL$ admits a $G$-invariant $\cB$-basis.
\item At each $p$ this basis lifts over $\cA_p$ to a basis in
which the Frobenius matrix $U$ is over $S_p$ and
$\det U$ generates $(\Phi_p(T)^{k_p})$ in $S_p$.
\end{enumerate}
There is no additional condition on the entries of the matrices
of the $G$-action in these bases.
\end{theorem}
\begin{proof}
Necessity follows by taking a global basis of $M$. For sufficiency
let $X_g$ be the semilinear action matrix for $g\in G$ in the
specified local basis. We have
\[
                    X_g\,g(U)=U\ph(X_g).
\]
The proof of Lemma~\ref{lem:elim} over $k'$ shows $X_g$ is over
$S_p$, without using any invariance. Indeed modulo $p$ its entries
are fractional series over $k'$ by \eqref{eq:splitE}, with only
finitely many terms below a fixed bound. The determinant of $g(U)$
reduces to a power of $t$ times a unit. The iteration proving the
lemma still works over $k'((t))$, since the order of a product is
at least the sum of orders and Frobenius multiplies orders by $p$.
The integral-exponent subring is closed. Lifting digits works by
injectivity modulo $p^i$. Apply this also to $g^{-1}$ for
invertibility. The induced topology gives continuity in $S_p$.
Specialization at $\theta_p$ is evaluation at $t=0$ on this ring,
followed by the injection $W(k')\hookrightarrow\widehat{\cB}_p$.
This injection follows by reducing modulo $p$, where it is
$O/p\hookrightarrow \cB/p$, and using separatedness. Hence
$X_g\equiv1\bmod t$.

\smallhead{The additive descent calculation}
We show that $H^1_{\rm cont}(H_p,W(k'))=0$, with the $p$-adic
topology on the additive coefficient group. First let $z$ be a
continuous cocycle with values in the discrete ring $k'$. Its
image is finite by compactness, and its fibres are clopen.
They are thus unions of cosets of one open subgroup. Enlarging
a prime-to-$p$ integer $m$ by divisibility, we may assume that
all values belong to $D_m=\Z[\zeta_m]/p$ and that $z$ is constant
on the cosets of the kernel of $H_p\to G_m=(\Z/m)^\times$.
The action on $D_m$ factors through this same quotient, which
therefore carries the cocycle.

There exists $a\in D_m$ with $\sum_{g\in G_m}g(a)=1$.
Indeed over $\overline{\F}_p$ the algebra is the product
indexed by primitive $m$-th roots, a simply transitive $G_m$-set.
The group trace of one coordinate idempotent is the constant
one. Solvability of this linear system descends to $\F_p$ by
faithful flatness, even when $p\mid |G_m|$. Put
$b=\sum_{g\in G_m} z_g g(a)$. For $u\in G_m$ the cocycle law gives
\[
 u(b)=\sum_{g\in G_m}(z_{ug}-z_u)\,(ug)(a)=b-z_u .
\]
This proves the assertion modulo $p$.

Given a continuous $W(k')$-valued cocycle $z^{(0)}$, lift the
solution for its reduction to $b_0\in W(k')$. Recursively set
\[
 z^{(i+1)}_g=\frac{z^{(i)}_g-b_i+g(b_i)}p
\]
after solving for $b_i$ modulo $p$. These are continuous
cocycles, since $W(k')$ is $p$-torsion free and division by $p$
on $pW(k')$ is continuous. The sum $b=\sum_{i\ge0}p^ib_i$
converges and $z^{(0)}_g-b+g(b)$ belongs to every $p^iW(k')$.
This gives the required vanishing. No single finite cyclotomic
level is needed for all the Witt digits.

\smallhead{The invariant basis}
Set $D_0'=1$. Suppose that the basis change $D_{j-1}'$ has
made $X_g^{(j-1)}=(D_{j-1}')^{-1}X_g g(D_{j-1}')$ congruent
to the identity modulo $t^j$ for every $g\in H_p$. This holds
at $j=1$ by the residue calculation. Because $H_p$ fixes $t$,
the coefficient $z_g$ of $t^j$ in $X_g^{(j-1)}$ satisfies
$z_{gu}=z_g+g(z_u)$ for $g,u\in H_p$. It is continuous for
the $p$-adic topology by the mixed topology on $S_p$.
Apply the additive calculation entrywise to write
$z_g=b_j-g(b_j)$ and set
\[
             D_j'=D_{j-1}'(1+t^j b_j).
\]
The coefficient of $t^j$ after this change is
$z_g-b_j+g(b_j)=0$, since $2j\ge j+1$. Every factor is
invertible, and for each $m$ both $D_j'$ and its inverse
are constant modulo $t^m$ once $j\ge m-1$. Completeness of
$W(k')[[t]]$ gives mutually inverse limits $D', (D')^{-1}$
congruent to one modulo $t$. This convergence is also convergence
in the mixed topology. For each fixed $g$ the action carries
$(t^m)$ into itself, as does $\ph$. Thus we may pass to the
limit in the basis change formulas
\[
        X'_g=(D')^{-1}X_g g(D'),\qquad U'=(D')^{-1}U\ph(D').
\]
They give $X'_g=1$ on $H_p$ and preserve the determinant ideal
and the prescribed residue.

For $u\in H_p$, the Frobenius equation now gives $u(U')=U'$,
and $u(X'_g)=X'_{ug}=X'_{gu}=X'_g$ by commutativity of $G$.
These matrices therefore lie over $S_p^{H_p}=R_p$.
The action factors through $\Gamma_p$, continuously since
$G\to\Gamma_p$ is a quotient map and $R_p$ has the induced
mixed topology. The element $\Phi_p(T)$ is regular on $S_p$,
as its reduction modulo $p$ is $t^{p-1}$ and $S_p$ is
$p$-adically separated and $p$-torsion free. Thus the unit
$\det U'/\Phi_p(T)^{k_p}$ is invariant by cancellation, as
is its inverse. This gives exactly the local determinant
condition over $R_p$.

Take the $\Z$-span of the invariant residue basis as the common
lattice. Theorem~\ref{th:allplaces} supplies $M$. The maps on
the charts and the map on the residue agree over every
$\widehat{\cB}_p$ by the choice of bases. In free bases apply the
fibre product \eqref{eq:C} to the entries of these maps and
to those of their inverses. This gives the required isomorphism
over $\mathcal C$ respecting all actions.
\end{proof}

\smallhead{A sign with no invariant residue basis}
The first condition can fail already in rank one. On
$\mathcal C e$ use $\ph(e)=e$ at every prime and
$g(e)=\chi(g)e$, where $\chi$ is the nontrivial sign character
of $(\Z/3)^\times$ inflated to $G$. No unit of $\cB$ can furnish
an invariant basis. An element of $U_3$ acting nontrivially on
$\zeta_3$ acts trivially after reduction at a place above $3$,
whereas its sign is $-1$. A unit cannot reduce to its own
negative in characteristic $3$.

\smallhead{An invariant residue basis need not lift as required}
Replace the preceding character by the nontrivial character
$\chi_4$ of $(\Z/4)^\times$, again keeping $\ph(e)=e$ everywhere.
This defines an object of $\mathcal V$ since Frobenius fixes the
signs. Now $\zeta_4 e$ is an invariant $\cB$-basis on the residue,
as $g(\zeta_4)=\chi_4(g)\zeta_4$.

To test a lift at $2$, use a second specialization. In
\eqref{eq:splitE} set every $t^{1/2^r}$ equal to zero and take
Witt vectors. By Theorem~\ref{th:chart} this gives
\[
       r_2:\cA_2=W(\cA_2/2)\longrightarrow W(k'),\qquad
       r_2(T)=1 .
\]
This differs from $\theta_2$, which sends $T^{1/4}$ to $\zeta_4$,
whereas $r_2(T^{1/4})=1$. The map $r_2$ is invariant under $U_2$.
Indeed this group fixes the odd order roots of unity and preserves
the kernel of evaluation modulo $2$, since substitution
$T\mapsto T^{u_2}$ sends each $T^{1/2^r}-1$ to a series in
$T^{1/2^r}-1$ with zero constant term. Witt functoriality gives
the assertion, with trivial action on $W(k')$.

For an object in the image of Theorem~\ref{th:fully}, specialization
by $r_2$ gives trivial $U_2$-action because the Wach action is
trivial modulo $h=T-1$. On the line just constructed this action
is still $\chi_4$, which is nontrivial over the $2$-torsion-free
ring $W(k')$. Thus condition~1 of Theorem~\ref{th:essential} holds
and condition~2 fails for every invariant residue basis.

\clearpage
\subsection{The real parameter and the scope of the construction}

\smallhead{Interpolating on a fixed disc}
For $\cU$ the rational unit action has a real interpolation with
identity on the fibre. Writing $B_0$ for the normalizing
matrix of Theorem~\ref{th:allplaces}, it is
$G_x=B_0^{-1}\psi_x B_0$ for $x>0$, polynomial on every jet.
The rounding argument of Proposition~\ref{prop:arch} gives
holomorphic representatives near $q=1$ using the branch of
$\log q$ there. A metric on $E_\R$ supplies isometric transport
for this action. This is compatible with Theorem~\ref{th:real}
because the independent Frobenius maps are not required to be
values of this interpolation. In particular it works for the
nonsplit extension at the end of Section~\ref{sec:allplaces}.

\smallhead{Moving the norm}
There is a second way to introduce time. Keep the underlying
group $\Z[1/p]$ and vary the length of $1$ in its real span,
writing $\norm{x}_t=e^t|x|$. Every automorphism of this additive
group is multiplication by a unit $\pm p^n$. Thus two such
metrized groups are isometric exactly when their parameters
differ by a multiple of $\log p$. The point of the space of
norms moves on
\[
                       \R/(\log p)\Z .
\]
This is the elementary period in the Picard description of
Connes and Consani \cite[\S7]{CCJ}. Compare the moving base
of \cite[\S20]{Flow} and the interpretation in
\cite[\S4]{Trace}. Rescaling the norm changes the point of
the base, whereas Theorem~\ref{th:real} asks for a real action
extending the given integral comparisons on a fixed module.
The two requirements therefore have different consequences.

\smallhead{Descent of the normal direction}
The question in \cite{SchS} concerns an absolute base with its
own differentials and an arithmetic Kodaira--Spencer map.
One can now separate three features of the proposed geometry.
On $X$ all powers act and the translates of $Y$ recover the
prime-power intersections. Along $Y$ there is an explicit
infinitesimal class and its localizations are the untilt
conormals. On $\mathcal C$ there is a simultaneous Galois action
and the realizations remember all morphisms. Theorem~\ref{th:Gfail}
and Corollary~\ref{cor:countabledescent} explain the obstruction
to obtaining these features together by ordinary descent of a
normal line.

The distinction can be seen already at first order. Keep the
same residue ring in the two extensions
\[
\begin{array}{ccccccccc}
 0&\to&\mathfrak D&\to&P/I^2&\to&\cB&\to&0\\
 &&\downarrow&&\downarrow&&\Vert\\
 0&\to&\prod_p\widehat{\mathfrak D}_p&\to&
       \mathcal C/J^2&\to&\cB&\to&0 .
\end{array}
\]
The lower row is the pushout of the upper row by completion
of the kernel (Theorem~\ref{th:adelic}). Only the two signs lift
in the upper row. Every cyclotomic automorphism lifts in the
lower one. This is what changes when the different normal
directions are completed separately.

Both extensions are measured by $L_{\cB/\Z}$, whereas
$L_{\Z/\Z}=0$. Which part of this infinitesimal structure descends
from an intrinsic arithmetic base? The comparison in \cite{AD} concerns
two descent relations on the centre. In \cite{Flow,Trace} we
study the obstruction for the marked divisors and the effect
of modifying their ambient space. Theorem~\ref{th:essential}
here specifies exactly which objects occur on our thickening.
The common fibre and its metric remain part of the input.

For infinite support even the sum of the
positive local degrees can diverge. The finite degree arguments
of Sections~\ref{sec:HN}--\ref{sec:application} cannot be applied
to such an object without a separate convergence theorem.

\clearpage
\appendix
\secmark{Local costs and the limit over all primes}{Local costs and the prime sum}\label{app:costs}

We prove the two assertions on limits used in
Section~\ref{sec:application}. The transform uses the enlarged
flag. Its right derivative at zero can be read on either flag.
The distinction is important because two inputs suffice for
the second calculation. Throughout this appendix only the elementary
properties of $\cH$ stated at the start of the tensor construction
are needed.

\subsection{Integral coordinates on the flag}

Keep $b=f^n$, $m=nb$, $v=T^m$ and
$F_n(a)=E_n\cap L_n(a)$. Write $g_n(a)$ for the content of
$v$ modulo $F_n(a)$, with value zero for a zero image. Put
\[
 b_{p,n}(a)=m^{-1}v_p(g_n(a))\log p
                     \qquad\text{if }g_n(a)>0 .
\]
In a basis of orbit sums an invariant tensor has as coordinates
its entries on orbit representatives. Consequently every integral
linear form on $E_n$ has $p$-adic operator norm at most one for
the maximum entry norm. Saturation gives
\begin{equation}\label{eq:costann}
 g_n(a)\Z=\{\,\ell(v):\ell\in E_n^\vee,\ \ell(F_n(a))=0\,\}.
\end{equation}
Indeed, extend a basis of $F_n(a)$ to a basis of $E_n$. The
values in question generate exactly the ideal of the remaining
coordinates of $v$.

Let $r_{p,\lambda}(X)$ denote the unregularized infimum
in \eqref{eq:cost} for $X$ itself. Tensoring two lists adds
their costs, so the limit there equals
$\inf_{l\ge1}r_{p,\lambda}(T^l)/l$. It is finite since
\[
 \lambda\log\norm T_p\le P_{p,\lambda}(T)
                       \le h_0+\lambda\log\norm T_p\le h_0 .
\]
For the lower bound use the ultrametric inequality and
nonnegativity of $\cH$ on nonzero summands. For the upper
bound use the one-term list and integrality of $T$.

\begin{theorem}\label{th:costtransform}
For the enlarged flag $K_n=\max(2,n^2)$ put
\[
 A_n(\lambda)=\sup_{a:\,g_n(a)>0}
                         \{a-\lambda b_{p,n}(a)\},\qquad \lambda\ge0 .
\]
Then $A_n(\lambda)\to P_{p,\lambda}(T)$ for each prime and
each price, where $P_{p,0}(T)=h_0$. This limit is convex in
$\lambda$ on the closed half-line.
\end{theorem}
\begin{proof}
Fix $\lambda>0$ and abbreviate $P=P_{p,\lambda}(T)$.

\smallhead{From a local list to all cuts}
Take a decomposition $T^n=\sum_i Y_i$ of cost at most
$n(P+\varepsilon_n)$, where $\varepsilon_n>0$ tends to zero.
Drop zero terms. Sort the list by
$t=-\log\norm{Y_i}_p\in(\log p)\Z$.
Individual costs imply $t\ge-n(P+\varepsilon_n)/\lambda$.
Negative values are allowed. Choose $C>0$ with
$P+\lambda C>h_0$. Combine all groups with $t\ge Cn$
into one tail assigned $t=Cn$. There are $O(n)$ groups for
the fixed prime and price. Their nonzero sums $Z_t$ satisfy
\begin{equation}\label{eq:costbins}
 \log\norm{Z_t}_p\le-t,\qquad
 \cH(Z_t)\le n(P+\varepsilon_n)+\lambda t+w\log 2 .
\end{equation}
For an ordinary group, folding at the common norm gives the
second inequality even without the final $w\log2$. For the
tail, first fold all the earlier original terms together.
Removing their norm charges costs at most $\lambda Cn$.
Subtract this single sum from $T^n$ and use the two-term
folding bound. The ultrametric inequality applies to the
original tail itself.

For large $n$ the number of groups is at most $K_n$.
In the multidegree expansion of $(\sum_t Z_t)^{\otimes b}$,
a coefficient with $\sum_t\nu_t\cH(Z_t)\le ma$ is killed
by every form in \eqref{eq:costann}, extended rationally.
For each remaining coefficient,
\[
 \lambda\sum_t\nu_t t>
             m(a-P-\varepsilon_n-w\log 2/n).
\]
Its maximum entry norm at $p$ is at most
$\exp(-\sum_t\nu_t t)$ by the ultrametric inequality on
the words. Each coefficient is invariant under the block
permutations, even if its individual words are not.
Applying \eqref{eq:costann} gives
$A_n(\lambda)\le P+\varepsilon_n+w\log2/n$.

\smallhead{From the integral chain to one list}
Choose a single integral basis $(e_j)$ of $E_n$ adapted to
the entire chain. Extend bases through successive free
quotients. The chain reaches $E_n$ since pure $b$th powers
span the invariant space over $\Q$ by polarization. Write
$v=\sum_j c_j e_j$ and omit zero coefficients. Put
$\tau_j=\inf\{a:e_j\in L_n(a)\}$. The folding estimate
of Section~\ref{sec:application}, applied from above, gives
$\cH(c_j e_j)\le m(\tau_j+\omega_n)$.
For $a<\tau_j$ the coordinate $c_j$ survives in the quotient
basis, hence $g_n(a)>0$ divides $c_j$. Therefore
\[
 \frac{\cH(c_j e_j)+\lambda\log\norm{c_j e_j}_p}{m}
 \le \tau_j+\omega_n-\lambda b_{p,n}(a)
 \le A_n(\lambda)+\omega_n+\tau_j-a .
\]
Let $a$ increase to $\tau_j$ and fold at most $4^b$ terms.
This gives
$P\le r_{p,\lambda}(T^m)/m\le A_n(\lambda)+\omega_n+w\log4/n$.
This basis was chosen independently of the prime and price.

At $\lambda=0$ the folding estimate excludes $v$ whenever
$a<h_0-\omega_n$, while the one-input choice $T^n$ includes
it for $a\ge h_0$. Thus $h_0-\omega_n\le A_n(0)\le h_0$.
Each $A_n$ is a supremum of affine functions on the same
half-line. Pointwise convergence preserves the convexity
inequality.
\end{proof}

\subsection{The end of either flag}

Let $a_n=h_0-n^{-1/3}$, $\delta_n=n^{-1/3}-\omega_n$ and
$g_n=g_n(a_n)$. For large $n$, $\delta_n>0$ and $g_n>0$.
Write $b_{p,n}=b_{p,n}(a_n)$ and
$s_p(\lambda)=(h_0-P_{p,\lambda}(T))/\lambda$.

\begin{theorem}\label{th:costlimit}
For both flags, in the extended nonnegative reals,
\begin{align}
  b_p(T):=\lim_n b_{p,n}
    &=\lim_{\lambda\downarrow0}s_p(\lambda)
                            =\sup_{\lambda>0}s_p(\lambda),\label{eq:costder}\\
  \lim_n\frac{\log g_n}{m}
    &=\sum_p b_p(T)
     =\sup_{\substack{\mathcal P\ {\rm finite}\\\lambda>0}}
                         \sum_{p\in\mathcal P}s_p(\lambda).
                          \label{eq:costsum}
\end{align}
If the sum is finite, then $\sum_p|b_{p,n}-b_p(T)|\to0$.
\end{theorem}
\begin{proof}
Theorem~\ref{th:costtransform} shows that $s_p(\lambda)$
is nonincreasing by comparison of chords from zero. It is
nonnegative by integrality. This step uses the enlarged flag
only to prove a property of the cost itself.

\smallhead{A saving implies divisibility}
Fix $\lambda>0$ and $0<\beta<s_p(\lambda)$. Choose $\eta>0$
so that $P_{p,\lambda}(T)+\lambda\beta+2\eta<h_0$.
For all large $n$ use a list for $T^n$ of cost at most
$n(P_{p,\lambda}(T)+\eta)$. Let $Z$ be the sum of terms
with $\log\norm{Y_i}_p>-n\beta$. The remainder $U=T^n-Z$
has norm at most $e^{-n\beta}$ at $p$. In particular $Z$
is integral at $p$. Folding the selected terms and then the
difference gives
\[
            \cH(Z)\le n(h_0-\eta),\qquad
            \cH(U)\le nh_0+w\log2 .
\]
In $(Z+U)^{\otimes b}$ the coefficient with $j$ copies of
$U$ belongs to $L_n(a_n)$ whenever
\[
         j\le(1-\xi_n)b,\qquad
         \xi_n=(n^{-1/3}+w\log2/n)/\eta .
\]
Indeed its assigned cost is at most
$mh_0-(b-j)n\eta+bw\log2\le ma_n$. Zero terms may simply be
omitted. Each remaining coefficient has norm at most
$e^{-(1-\xi_n)m\beta}$ at $p$. Both flags permit two inputs,
so \eqref{eq:costann} gives
$\liminf_n b_{p,n}\ge\sup_{\lambda>0}s_p(\lambda)$.

\smallhead{Divisibility implies a saving}
Lift the image of $v$ divided by $g_n$ to $U_n\in E_n$.
Then $v=Y_n+g_nU_n$, where $Y_n\in F_n(a_n)$ and
\[
  \cH(Y_n)\le m(h_0-\delta_n),\qquad
  \cH(g_nU_n)\le mh_0+w\log2 .
\]
Use the two integral summands in \eqref{eq:cost}. With
$c=2w\log2$ this gives
\[
        s_p(\lambda)\ge
        \min\{\delta_n/\lambda,b_{p,n}\}-\frac{c}{m\lambda}.
\]
Taking $\lambda=\delta_n/b_{p,n}$ for $b_{p,n}>0$, and
using nonnegativity otherwise, yields
\begin{equation}\label{eq:costuniform}
 \left(1-\frac{c}{m\delta_n}\right)b_{p,n}
                         \le\sup_{\lambda>0}s_p(\lambda).
\end{equation}
Since $m\delta_n\to\infty$, this proves \eqref{eq:costder}.

\smallhead{The order of summation}
Unique factorization gives $\log g_n/m=\sum_p b_{p,n}$.
Finite partial sums give the lower limit in \eqref{eq:costsum},
also when the series diverges. For a finite sum of limits,
\eqref{eq:costuniform} dominates the entire sequence, for all
large $n$, by the summable family $2b_p(T)$. Dominated
convergence proves the upper limit and the assertion in
$\ell^1$. Finally take a common $\lambda$ tending to zero
on each finite set. This proves the last equality.
\end{proof}

\clearpage
\secmark{Heights of a labelled line and a saturated span}{Labelled heights}\label{app:angle}

We prove \eqref{eq:input} and \eqref{eq:multi}. An integral
congruence controls the finite places. Orthogonal projection
measures the cost at the real place. Since the projection can have
denominators, it need not be an integral approximation. The proof
combines the two approximations before applying the bound for a
single modulus.

\subsection{The spectral hypotheses}

Use a finite placement $\Sigma$ of sites in the Euclidean plane,
grouping all registers at coincident sites. For a finite set $J$
write
\[
  W(J)=\int_{S^1}\max_{x\in J} u\cdot x\,d\mu(u),
       \qquad d\mu=d\varphi/2,\qquad w=W(\Sigma).
\]
Here $\varphi$ is the angle in radians. Thus $W$ of two points
is their distance. Use a single evaluation $\cH$ on the whole
plane, chosen by Lemma~\ref{tensor:ac:min}. Its minimality
means that any blocked spectral evaluation on the plane
bounded above pointwise by $\cH$ equals $\cH$. We keep this
choice when we enlarge or translate a placement.
Besides the rules of Section~\ref{sec:application}, we use
translation invariance, monotonicity under rational linear maps
at the individual sites, and the value $W(J)\log 2$ for a binary
diagonal on $J$. Tensor products at different translates are
evaluated on the union of their sites, adjoining trivial
registers when needed. The two further inputs are
Lemma~\ref{tensor:sq:unlabelled} and the information-set bound
\eqref{tensor:sq:information}. We state the precise form of the first
input to clarify how it is used. If $U$ is fixed, nonzero and
integral, $U^l\equiv Y_l\bmod M_l$ with $Y_l$ integral, and
$l\cH(U)-\cH(Y_l)\to+\infty$, then
\[
             \limsup_l l^{-1}\log M_l\le\log\norm U .
\]
Here $M_l$ is any positive integer and the powers may run through
a subsequence. We allow $Y_l=0$, with $\cH(0)=-\infty$.
The modulus may vary with the power.

\begin{lemma}[One integral congruence]\label{lem:congruence}
Let $U\ne0$ and $Z$ be integral tensors of the same format on a
placement of width $W$, with $U-Z$ entrywise divisible by a
positive integer $M'$. Suppose $\cH(Z)\le\cH(U)-d'$ for some
$d'>0$. For $W>0$ let $0<\sigma<1$ solve
$W\HB(\sigma)=\sigma d'$, and put $\sigma=0$ for $W=0$. Then
\begin{equation}\label{eq:congruence}
             (1-\sigma)\log M'\le\log\norm U .
\end{equation}
\end{lemma}
\begin{proof}
The conclusion is immediate if $M'=1$. Otherwise fix
$\sigma<t<1$ and expand $U^l=(Z+(U-Z))^{\otimes l}$.
Let $Y_l$ be the sum of the words having at least $tl$ copies
of $Z$. In the omitted words more than $(1-t)l$ factors are
divisible by $M'$. Hence $U^l-Y_l$ is divisible entrywise by
$(M')^{\lfloor(1-t)l\rfloor}$.

To estimate $\cH(Y_l)$, expand $U-Z$ again in every retained word.
Collect terms having $Z$ in the same positions and $U$ elsewhere.
Their common tensor occurs with a single integral coefficient.
Its size is immaterial by invariance under nonzero rational
scaling, and zero coefficients may be dropped. For exactly $j$
positions there are at most $\binom lj$ terms, each of value at
most $l\cH(U)-jd'$. Fold first at fixed $j$, using
$\binom lj\le\exp(l\HB(j/l))$, then over the at most $l+1$
choices of $j$. This gives
\[
 \cH(Y_l)\le l\cH(U)
      +l\max_{t\le x\le1}\{W\HB(x)-xd'\}+W\log(l+1).
\]
The maximum is strictly negative. Indeed $\HB(x)/x$ decreases
from infinity to zero on $(0,1]$, with derivative
$\log(1-x)/x^2$ in the interior. This also proves uniqueness of
$\sigma$ for $W>0$. At width zero the maximum is $-td'$.

Consequently $l\cH(U)-\cH(Y_l)\to+\infty$. The tensors
$Y_l$ are integral, so Lemma~\ref{tensor:sq:unlabelled} applies with
$M_l=(M')^{\lfloor(1-t)l\rfloor}$. This gives
$(1-t)\log M'\le\log\norm U$. Let $t$ decrease to $\sigma$.

\end{proof}

\subsection{The quotient line}

Write $X=X_0D\ne0$ with $X_0$ integral and $D$ a product of
independent binary diagonals as in Section~\ref{sec:application}.
In the entry lattice $A$ take a rational subspace $L\subset A_\Q$
with
\begin{equation}\label{eq:relgap}
     \cH(Z)\le H_*-\Delta\quad(Z\in L),\qquad
                H_*=\cH(X),\quad\Delta>0 .
\end{equation}
Put $M=\log\norm{X_0}$ and $d=\log\norm D$. For the image
$\bar X$ in $A/(A\cap L)$ let $g$ be its positive content
and $K_X=\Z(\bar X/g)$. With the quotient metric and the
angle $\alpha$ to $L_\R$, taken to be $\pi/2$ if $L=0$,
\begin{equation}\label{eq:relline}
 \degh K_X=-\log\norm{\bar X/g}
                 =\log g-M-d-\log\sin\alpha .
\end{equation}
We use $\degh$ for minus log covolume. Let $\rho$ be the threshold
of Lemma~\ref{lem:congruence} for width $w$ and gap $\Delta$.
Thus $\HB(\rho)/\rho=\Delta/w$ when $w>0$, and $\rho=0$ when
$w=0$. For $0\le t<1$, $0\le z<1$
define the one-sided entropy cost
\[
 \mathcal I_t(z)=
 \begin{cases}
 t\log(t/z)+(1-t)\log((1-t)/(1-z)),& t<z,\\
 0,&z\le t ,
 \end{cases}
\]
using continuity at $t=0$.

\begin{theorem}[Relative height]\label{th:relheight}
With $z=\cos^2\alpha$ one has
\begin{align}
  (1-\rho)\log g+\tfrac12\mathcal I_\rho(z)&\le M,
                                                \label{eq:relstrong}\\
  \degh K_X+d&\le
   R_\rho(M):=\frac{\rho M+\tfrac12\HB(\min(\rho,1/2))}{1-\rho}.
                                                \label{eq:relweak}
\end{align}
\end{theorem}

We first deduce \eqref{eq:relweak} from \eqref{eq:relstrong}.
In fact
\[
 -\tfrac12\mathcal I_\rho(z)
 =\max_{0\le t\le\rho}
 \left(\tfrac12\HB(t)+t\log\cos\alpha+(1-t)\log\sin\alpha\right).
\]
We use $0\log 0=0$. At $z=0$ only $t=0$ contributes. Otherwise the unconstrained
maximum occurs at $t=z$. The right side is at most
$\tfrac12\HB(\min(\rho,1/2))+(1-\rho)\log\sin\alpha$.
Use \eqref{eq:relline} to conclude. If $w=0$ all registers
are at one site, so all nonzero values are zero by local
restriction in both directions. Then $L=0$ and $g$ divides
every entry of $X_0$. This proves both inequalities in this case.

\subsection{A second moment on the label registers}

We need control of arbitrary error vectors under the parity
construction of \cite[Lemma A.11]{ACH}, also used in
\cite[Appendix B.6]{FS}. To this end we
randomize both the right sides and the signs of its checks.

\begin{lemma}[A second moment for shared labels]\label{lem:parity}
For $X=X_0D$ as in \eqref{eq:relgap} there are lists of $N$
translates and random integral local maps $\Pi$ on their product,
for arbitrarily large $N$, with the following properties. For every
realization the image of the translated product $X^{[N]}$ satisfies
\[
 \cH(\Pi X^{[N]})=NH_*,\qquad
 \log\norm{\Pi X^{[N]}}=N(M+\gamma_N),
 \qquad 0\le\gamma_N\longrightarrow0 .
\]
For every real vector $W$ in the input format,
\begin{equation}\label{eq:relisometry}
      \mathbb E\norm{\Pi W}^2=e^{-2Nd+2N\gamma_N}\norm W^2 .
\end{equation}
The placement and output format are independent of the random choices.
\end{lemma}

\begin{proof}
With no labels take identities, so assume there are labels. Let $s$ be the number of distinct label sites. Send the coordinate vectors
$e_x$ of $\Z^s$ to the corresponding sites $x$ by a linear map
$\ell$. Take translates $\ell(a)$ for $a\in F=\{1,\ldots,R\}^s$,
so $N=R^s$. Keep all registers distinct at coincident images.

\smallhead{One label}
For a diagonal on $J\subseteq\Sigma$ the bit $b_a$ occurs at $a+e_x$
for $x\in J$ in lattice coordinates. At each
$y\in G=\bigcup_{x\in J}(F+e_x)$ use a parity check on one bit
of each kind $x\in J$. The bit is in the input slot $(y-e_x,x)$
when $y-e_x\in F$. Otherwise supply an external output register
at $\ell(y)$. The local matrix entry is the indicator that the
sum of all the bits is $\sigma_y$ in $\F_2$, multiplied by a sign
$(-1)^{\sum \xi_{a,x}b_{a,x}}$ over the internal slots of that
check. All $\sigma_y$ and all $\xi_{a,x}$ are independent fair
bits. On a general basis vector $b_{a,x}$ denotes the bit of that
individual slot. On the diagonal input these bits agree for fixed $a$.

For a generic unit direction $u$ let $x_+$ maximize $u\cdot x$
over $J$. Regard the bit of kind $x_+$ at each check as determined
by all others. Process checks in decreasing $u\cdot\ell(y)$.
Every internal input of kind $x\ne x_+$ was already determined at
$y-e_x+e_{x_+}$, strictly higher in the order. Every internal bit
is determined exactly once. Arbitrary external input bits therefore
extend uniquely, with affine linear dependence, to all other bits.
Their number is
\[
                  k_J=(|J|-1)(|G|-N)=O(R^{s-1}).
\]
For zero right sides and trivial signs the output is the tensor
of a binary linear code $C$ of dimension $k_J$, with every nonzero
entry equal to one. In general its support is a translate of $C$.
The internal signs restrict to a character on the external free bits
times a constant sign. External bit flips and diagonal sign maps are
invertible local isometries. Consequently the output always has
norm $2^{k_J/2}$ and the same value as the code tensor.

\smallhead{Geometric value}
For the unsigned code use the information-set bound
\eqref{tensor:sq:information}. If the code coordinates have sites $y_j$
and $I(u)$ is a set of $k_J$ coordinates determining the
word freely, constant on each of finitely many sectors, then
\[
 \cH\left(\sum_{c\in C}\bigotimes_j e_{c_j}\right)
   \ge(\log 2)\int_{S^1}\sum_{j\in I(u)}u\cdot y_j\,d\mu(u).
\]
In our code the external inputs form $I(u)$ by the
triangular solution above. Only the finitely many directions
where the maximum on $J$ changes can affect this set.
Write $h_J(u)=\max_{x\in J}u\cdot x$. Subtracting the
internal inputs from all inputs gives
\begin{align*}
 \sum_{j\in I(u)}u\cdot y_j
 &=(|J|-1)\sum_{y\in G}u\cdot\ell(y)
      -\sum_{a\in F}\sum_{x\ne x_+,\,x\in J}u\cdot(\ell(a)+x)\\
 &=Nh_J(u)+u\cdot v_J
\end{align*}
for a vector $v_J$ independent of $u$. Its linear term integrates
to zero. This proves the lower bound $NW(J)\log2$ and the local
maps give the reverse inequality. For $|J|=1$ the result is the
scalar of modulus one and the same conclusion holds.

\smallhead{Second moment}
For a fixed input basis vector there are $|J|(|G|-N)$ external
slots. For each assignment to them the probability that every
check holds is $2^{-|G|}$. Hence the expected squared norm of
the corresponding column is
\[
              2^{|J|(|G|-N)-|G|}=2^{-N+k_J}.
\]
Different input columns have expected inner product zero because
some internal bit differs and its independent sign has mean zero.
This uses a sign per \emph{incidence}, even for slots constrained
to agree on the target. Leave the $X_0$ registers unchanged and
take independent maps for all labels. Columns differing on the
untouched registers are orthogonal. Multiplying the factors proves
\eqref{eq:relisometry}, with
$\gamma_N=(\log2)\sum_J k_J/(2N)$, counting each label separately.
Additivity and translation invariance give the claimed target
value and the computed code norms give the claimed norm.
\end{proof}

\subsection{Amplifying the spectral gap}
\begin{proof}[Proof of Theorem~\ref{th:relheight}]
Assume $w>0$. By saturation and orthogonal projection respectively
write
\[
 X=Z_0+E_0=Z_\infty+E_\infty,\qquad
 Z_i\in L,\quad Z_0\in A,\quad E_0\in g A,\quad
 E_\infty\perp L_\R .
\]
The projection is rational since the metric and the subspace are
rational. Put $z=\norm{Z_\infty}^2/\norm X^2=\cos^2\alpha<1$.
Fix $\rho<\delta<1$. Choose a list of $N$ translates from
Lemma~\ref{lem:parity} and repeat that list independently $k$
times. Thus $q=Nk$ copies occur. Let $\Pi_k$ be the product of
the $k$ maps and denote the output on the translated product by
$V_k$. Its placement is fixed as $k$ varies. We have
\[
                \cH(V_k)=qH_*,\qquad \log\norm{V_k}=q(M+\gamma_N).
\]
For $i=0,\infty$, expand all copies as $Z_i+E_i$. Let $Y_i$ be the sum
of the terms with at least $\delta q$ factors $Z_i$ before applying
the map, and $F_i$ the remaining sum.

\smallhead{Cost of the large-count sum}
Re-expand $E_i=X-Z_i$ in $Y_i$. The result is a sum of words in
$X,Z_i$ with at least $\delta q$ occurrences of $Z_i$. Here
the coefficients are scalars and are invariant under permutations
of the $k$ copies at any one translate. With the counts
$j_1,\ldots,j_N$ fixed at the translates, the corresponding sum
is a scalar times the product of the $N$ coefficient tensors
\[
                [\xi^{j_b}](X+\xi Z_i)^{\otimes k}
                      \qquad (1\le b\le N)
\]
in their respective placements. At translate $b$ folding gives
cost at most $kH_*-j_b\Delta+w\log\binom{k}{j_b}$ by
\eqref{eq:relgap}. Fold the at most $(k+1)^N$ profiles on the
entire placement, of fixed width $W_N$. By concavity of entropy,
with $t=(\sum_b j_b)/q$,
\begin{equation}\label{eq:relhigh}
 \cH(\Pi_k Y_i)
 \le qH_*+q\max_{\delta\le t\le1}\{w\HB(t)-t\Delta\}
                +W_N N\log(k+1).
\end{equation}
The maximum is strictly negative by the defining equation for $\rho$. This order of
folding uses $w$ in the leading term, even if $W_N$ is very large.

\smallhead{The two remainders}
In every word of $F_0$ more than $(1-\delta)q$ factors
are divisible by $g$. Thus the integral vector $\Pi_k F_0$
is divisible by
$g_q=g^{\lfloor(1-\delta)q\rfloor}$. At infinity the words in the
original expansion are orthogonal before the map. Therefore
\[
  \norm{F_\infty}^2=\norm X^{2q}
       \sum_{j<\delta q}\binom qj z^j(1-z)^{q-j}
       \le \norm X^{2q}(q+1)e^{-q\mathcal I_\delta(z)}.
\]
For $\delta<z$ use $\binom qj\le e^{q\HB(j/q)}$ and the decrease
of the relative entropy on $[0,z]$. For $\delta\ge z$ the sum
is at most one. By \eqref{eq:relisometry} the mean Gram matrix of
each map is a scalar times the identity, so the factors multiply
also on arbitrary vectors across independent batches. Choose a
realization for which
\begin{equation}\label{eq:relreal}
 \frac1q\log\norm{\Pi_k F_\infty}
        \le M+\gamma_N-\tfrac12\mathcal I_\delta(z)
                         +\frac{\log(q+1)}{2q}.
\end{equation}
All other estimates hold for every realization.

\smallhead{Clearing the denominator}
Fix $N,\delta$. We have shown that for some $\kappa>0$
and all large $k$ both $\cH(\Pi_k Y_i)$ are at most
$qH_*-\kappa q$, while $\cH(V_k)=qH_*$. The two splittings give the exact relation
\[
       F_\infty-(Y_0-Y_\infty)=F_0
\]
before the map. Choose an integer $D_*>0$ clearing the
denominators of $Z_\infty,E_\infty$ in the original
decomposition of the single tensor $X$. It follows that
\[
 U=D_*^q\Pi_k F_\infty,\qquad
 Z=D_*^q\Pi_k(Y_0-Y_\infty),\qquad
 M'=D_*^q g_q
\]
are integral data with
$U-Z=D_*^q\Pi_k F_0\in M' A_{\rm out}$, where $A_{\rm out}$
is the output lattice. In particular every prime of the
denominator is included, with no coprimality assumption.

Since $V_k=\Pi_k Y_\infty+\Pi_k F_\infty$, folding gives
$U\ne0$ and $\cH(U)\ge qH_*-W_N\log2$ for all large $k$.
Also $\cH(Z)\le qH_*-\kappa q+W_N\log2$. Apply
Lemma~\ref{lem:congruence} with $d'=\kappa q-2W_N\log2$.
The inner tensor power $l$ in that lemma tends to infinity
for \emph{fixed} $q$, so the set of primes there is fixed.
Write $\sigma_q$ for the threshold in that lemma. For $W_N>0$,
the inequality $\HB(x)/x\le1-\log x$ gives
$\sigma_q\le\exp(1-d'/W_N)$. At width zero $\sigma_q=0$.
Since $W_N$ is fixed and $\log M'=O(q)$, the loss
$\sigma_q\log M'$ tends to zero as $k$ grows. We obtain
\[
 q\log D_*+\log g_q-o(1)
      \le q\log D_*+\log\norm{\Pi_k F_\infty}.
\]
Cancel the denominator terms, divide by $q$ and apply
\eqref{eq:relreal}. Letting $k\to\infty$ yields
\[
 (1-\delta)\log g\le M+\gamma_N-\tfrac12\mathcal I_\delta(z).
\]
Now let $N$ grow through the lists in Lemma~\ref{lem:parity}
and then let $\delta$ decrease to $\rho$. Continuity gives
\eqref{eq:relstrong} and finishes the proof.
\end{proof}

\smallhead{The two flags}
Use $X=T^m$, with $m$ copies of the original labels and
$L=L_n(a_n)$ in the full entry space. The gap is
$\Delta_n$ by the folding calculation in Section~\ref{sec:application}.
The quotient content and distance agree with those in $E_n$.
Equation~\eqref{eq:relweak} gives exactly \eqref{eq:input}.

\subsection{Several sections at the same spectral value}\label{sec:relseveral}
To bound the maximal slope in higher rank we must control
saturation. Even linearly independent integral sections can
generate a sublattice of large index.

\begin{theorem}[A maximal slope estimate]\label{th:relseveral}
Fix pairwise nonproportional integral tensors
$T_i=T_{i,0}D$ of the same format, $1\le i\le r$, with the same
independent label registers and $\cH(T_i)=h_0$. Form either flag of
Section~\ref{sec:application} at $a_n=h_0-n^{-1/3}$ and
write $L_n=L_n(a_n)$. In the quotient
$E_n/(E_n\cap L_n)$ let $\Lambda_n$ be the saturation of the
span of the images of $T_i^m$, with the induced metric. Put
$B_*=\max_i\log\norm{T_{i,0}}$ and $d_0=\log\norm D$.
For large $n$ the lattice $\Lambda_n$ has rank $r$.
There are numbers $\epsilon_n\ge0$ tending to zero such that
\begin{align}
  \log\norm u &\ge md_0-\epsilon_n
            &&(0\ne u\in\Lambda_n), \label{eq:relsystole}\\
  \frac{\degh F}{j}&\le -md_0+\tfrac12\log j+\epsilon_n
            &&(0\ne F\subset\Lambda_n,\ \operatorname{rk}F=j).
            \label{eq:relslopes}
\end{align}
Here $\degh F$ is minus the log covolume in its real span. In
particular the maximal slope, divided by $m$, has limsup at most
$-d_0$.
\end{theorem}

\begin{proof}
Write $Sx=\sum_i x_i\overline{T_i^m}$ for the section map over $\R$
and $X(a)=\sum_i a_i T_i^m$ for $0\ne a\in\Z^r$.
Choose $i$ with $a_i\ne0$. For every $j\ne i$ a linear combination
of two coordinate functionals kills $T_j$ and is nonzero on $T_i$,
by a nonzero two-row minor of the pair of entry vectors. Use one
such functional on a different copy for each $j\ne i$. Expanding
the contractions gives at most $2^{r-1}$ local contractions, since
every coordinate functional is a product over sites. Their sum
is a nonzero multiple of $T_i^{m-r+1}$. Hence
\[
  \cH(X(a))\ge mh_0-C_r,\qquad C_r=(r-1)(h_0+w\log2).
\]
By the folding estimate for the flag every such $X(a)$ has gap at least
$\Delta_n-C_r>0$ above $L_n$. This proves independence over $\Q$
and hence over $\R$, since all columns are rational.

Apply Theorem~\ref{th:relheight} to $X(a)$ and $L_n$, with $\sigma_n$
defined by $\HB(\sigma_n)/\sigma_n=(\Delta_n-C_r)/w$
for $w>0$ and by $\sigma_n=0$ for $w=0$. All lifts share the
factor $D^m$ up to local permutations. Let $g(a)$ be the quotient
content of $X(a)$. This is unchanged in the full entry lattice,
since any integral vector whose nonzero multiple is invariant
is itself invariant. Put $M_a=m B_*+\log(r\norm{a}_{\max})$.
Equations \eqref{eq:relstrong} and \eqref{eq:relweak} give
\begin{equation}\label{eq:relcoef}
 (1-\sigma_n)\log g(a)\le M_a,\qquad
 \log\frac{\norm{Sa}}{g(a)}
       \ge md_0-R_{\sigma_n}(M_a).
\end{equation}
The error is uniformly $o(1)$ if $\log\norm a_{\max}=O(m)$.
We verify this size condition for representatives of the shortest
vectors, using two elementary counting arguments.

\smallhead{The index}
Put $I=[\Lambda_n:S\Z^r]$. The lattice $S^{-1}\Lambda_n$
contains $\Z^r$ with index $I$ and lies in $I^{-1}\Z^r$.
For $I>1$ take the $I$ representatives in $[0,1)^r$ and subdivide
each axis into $\lceil I^{1/r}\rceil-1$ equal intervals. Two
points share a box. Their difference is $a/I$ with $a$ nonzero
integral and $\norm a_{\max}\le 2I^{1-1/r}$. Thus $I\mid g(a)$.
The first inequality of \eqref{eq:relcoef} gives
\[
              (1/r-\sigma_n)\log I\le m B_*+\log(2r).
\]
This holds also for $I=1$, and implies $\log I=O(m)$.

\smallhead{Real coefficients of short vectors}
Suppose $0<\norm{Sx}\le e^{md_0}$ with $Sx\in\Lambda_n$.
Write $t=\norm x_{\max}>0$, $y=x/t$, and
$Q=\lceil 4r e^{mB_*}\rceil$. By placing the fractional parts of
$0,y,\ldots,Q^r y$ in $Q^r$ equal boxes in the unit cube, find
$1\le k\le Q^r$ and an integral $a$ with
$\norm{ky-a}_{\max}\le1/Q$. Since $\norm y_{\max}=1$, we have
$a\ne0$ and $\norm a_{\max}\le Q^r+1$. If $t>4Q^r$, then
\[
 \norm{Sa}\le(k/t)\norm{Sx}+\frac{r}{Q}e^{m(B_*+d_0)}
        \le \tfrac12 e^{md_0}.
\]
This contradicts \eqref{eq:relcoef} for all large $n$ since $g(a)\ge1$.
Thus $t\le4Q^r$. Now $a'=Ix$ is integral with
$\norm{a'}_{\max}\le4IQ^r$ and $I\mid g(a')$. Applying the
second inequality of \eqref{eq:relcoef} to $a'$ proves
\eqref{eq:relsystole} with the uniform error
$\epsilon_n=R_{\sigma_n}(mB_*+\log(4rIQ^r))=o(1)$.

Finally an open cube of side $e^{md_0-\epsilon_n}/\sqrt j$
in orthonormal coordinates in the span of $F$ maps injectively
into that span modulo $F$, by \eqref{eq:relsystole}. Comparing its
volume with the covolume gives \eqref{eq:relslopes}.
\end{proof}

This proves \eqref{eq:multi}. The theorem controls all sublattices of this saturated span.
It gives an absolute upper bound on their slopes. Semistability
would compare them with the average slope of $\Lambda_n$, which
may be smaller.

\clearpage
\secmark{Tensor evaluations and the eñe product}{Tensor evaluations}\label{app:evaluations}

We construct the evaluation used in Section~\ref{sec:application}.
The argument has three stages. Here we develop the comparison
of finite tensors and the metric it gives their sites.
Appendix~\ref{app:metric} proves the geometric properties needed
for a plane. Appendix~\ref{app:modular} proves that a plane
exists for a comparison over $\Q$ that controls two errors.
Appendix~\ref{app:square} then chooses a minimal evaluation for
a second comparison and proves the single-modulus estimate.

We recall the notation $\tte{x}=1-xz$ of
Section~\ref{sec:base}. In the tensor arguments $TU$ and $T^n$
denote the tensor product and tensor power, with registers grouped
at each site. A site is sometimes called a party. A wire is a
two-site diagonal. Its length will measure the cost of moving
one binary index between the two sites.

Put $O=(0,0)$, $D=(1,0)$ and $P=(s,r)$.
For a finite set or polytope $S$ in the plane write
\[
 h_S(P)=\max_{x\in S}x\cdot P,\qquad W(S)=\int_{\mathbb S^1}h_S\,d\mu,
 \qquad d\mu=\tfrac12\,d\theta.
\]
Thus $W(\{x,y\})=|x-y|$. A placed tensor has a point for each leg, with
legs at a common point grouped by tensor product. A local map acts at one
point. A direct sum on $S$ requires all legs in $S$ and uses disjoint
blocks at every point of $S$, adjoining trivial legs first. A shared diagonal of size $r$ on $S$
is the direct sum of $r$ scalar units there.

\subsection{Evaluations and their normalization}\label{tensor:sec:found}
We give the precise form of the tensor results used here. Norms at finite
places extend $|p|_p=p^{-1}$ and are maximum norms on arrays. At infinity
we use the Euclidean norm $\|\cdot\|_{\rm E}$. We use natural logarithms except in Appendix~\ref{app:modular}.
The word integral at $p$ means that the norm is at most one.
On a maximum-norm space a matrix is a contraction precisely when
its entries are integral, by testing basis vectors and using the
ultrametric inequality.
The Gaussian normalization of width in \cite[Section A1]{ACH} is
$\sqrt{2\pi}\,\mathbb E h_S(g)=W(S)$, since the mean radius of a standard
two-dimensional Gaussian $g$ is $\sqrt{\pi/2}$.

The terms \emph{evaluation} and \emph{tensor functional} will
be used interchangeably. The domain includes all finite placements in the plane over a
fixed coefficient field. A geometric evaluation $Q$ adds under tensor products, is nonincreasing
under local linear maps, and scales linearly under positive dilations
of the placement. At a nonarchimedean place $v$, a local evaluation of
parameter $\lambda>0$ also adds under tensor products. Its
monotonicity is required for integral local maps, and it has the scalar rule
$Q(cT)=Q(T)+\lambda\log |c|_v$ for $c\ne0$ in place of the dilation rule.
Both take $-\infty$ at zero, zero at the scalar unit, are finite on
nonzero tensors, and obey, for $w=W(S)>0$,
\begin{equation}\label{tensor:eq:soft}
  e^{Q(T\oplus_S U)/w}=e^{Q(T)/w}+e^{Q(U)/w}.
\end{equation}
For $w=0$ take the maximum. These rules allow grouping legs at a
point, adding trivial legs and relabeling indices.

\subsection{Finite tensor comparison}\label{tensor:sp:finite}
We prove the finite spectral facts used in the argument. We follow
the separation method of \cite[Section 2]{Geom}, with a direct
descent argument for arbitrary field extensions.

Fix a field $k$ and a finite party set $J$ with $|J|\ge2$. Each party
has a finite-dimensional vector space over $k$. Write $U\ge V$ if a
product of linear maps, one per party, takes $U$ to $V$. Identify
mutually restricting tensors. The resulting set $\mathcal T$ is a
commutative semiring with addition by full direct sum on $J$ and
multiplication by tensor product, grouping at each party. These
operations respect restriction by taking block sums and tensor
products of the maps. The integer $m$ represents the full diagonal
of size $m$. For a chosen basis it is
$\sum_{i=1}^m\bigotimes_{v\in J}e_i^{(v)}$. The product of two
diagonals carries the pair of their labels, the direct sum carries
a choice of either label, and a restriction applies one linear map
at each site. These three operations will be used throughout. Every nonzero tensor $U$ satisfies
\[
                        1\le U\le r(U)
\]
for a finite integer $r(U)$. A nonzero entry gives the first
restriction. A decomposition into $r(U)$ pure tensors gives the
second by sending the diagonal basis to the corresponding factors.
An ordinary sum in a fixed tensor format is a restriction of a full
direct sum by folding every block to its target.

A \emph{spectral point} $F$ preserves $0,1$, both semiring operations
and the order, with values in $\R_{\ge0}$. These points form a compact
space for pointwise convergence, since their defining conditions are
closed in the product of the intervals $[0,r(U)]$, with $r(0)=0$.
Here and below product compactness can be seen by extending any family
of closed sets with the finite intersection property to an ultrafilter
and taking its limit in each compact coordinate. The spectrum is
nonempty. A flattening rank across any nontrivial bipartition is a
spectral point, by the rank formulas for block diagonal matrices and
Kronecker products.

\begin{lemma}[Separation]\label{tensor:sp:cone}
Form the additive group completion of $\mathcal T$ and invert the
images of all nonzero tensors, obtaining a rational algebra $A$.
Let $P$ consist of finite sums of $(U-V)/S$ with $U\ge V$ and
$S\ne0$. If $z\in A$ is positive under every spectral point, then
$z\in P$.
\end{lemma}
\begin{proof}
A flattening rank sends each denominator to a positive integer.
Thus the localization is defined and $-1\notin P$. All spectral
points extend as algebra homomorphisms since $F(S)\ge1$.
Write $x\le_P y$ for $y-x\in P$. The cone is stable under
multiplication by tensor fractions $T/S$. In particular,
\[
                     0\le_P T/S\le_P T\le_P r(T).
\]
Every element is a difference of two tensor fractions, hence admits
integer lower and upper bounds.

Suppose $z\notin P$. The larger rational cone
$P'=P-\Q_{\ge0}z$ still excludes $-1$, since $-1=p-cz$ would
force $c>0$ and $z=(1+p)/c\in P$. Extend the identity on the
rational constants to a rational-linear functional nonnegative on
$P'$ with values in $\R$. Indeed, to adjoin a direction $h$ to the
current domain $D$, choose its value in the interval
\[
 \left[\sup_{\substack{d\in D\\d\le_{P'}h}}\ell(d),\
       \inf_{\substack{d\in D\\h\le_{P'}d}}\ell(d)\right].
\]
The bounds and positivity on $D$ make this possible. Dividing a
constraint on $d+ch$ by $|c|$ for $c\ne0$ verifies the extension.
A maximal extension is therefore defined on $A$ and has $\ell(z)\le0$.

The rational-linear functionals normalized at $1$ and nonnegative
on $P$ form a compact convex set by the integer bounds. Take an
extreme point $\ell$ minimizing the value at $z$. To obtain it,
first minimize on $z$, then minimize each remaining coordinate in
a well-order, intersecting nested compact faces at limit stages.
The resulting face is a singleton. In particular $\ell(z)\le0$.

For $S\ne0$ put $u=S/(1+S)$, $v=1/(1+S)$. Both are at least
$1/(1+r(S))$ in the cone order, and both preserve $P$ by
multiplication. The two functionals
\[
     h\longmapsto\ell(uh)/\ell(u),\qquad
     h\longmapsto\ell(vh)/\ell(v)
\]
have convex combination $\ell$ with positive weights $\ell(u)$ and
$\ell(v)$. They therefore coincide with $\ell$. As $u=vS$,
$\ell(v)\ell(Sh)=\ell(u)\ell(h)$, giving
$\ell(Sh)=\ell(S)\ell(h)$. The same identity determines the values
on fractions. Thus $\ell$ extends a spectral point, contradicting
strict positivity at $z$.
\end{proof}

\begin{lemma}[Strict comparison]\label{tensor:sp:strict}
For nonzero tensors $U,L$, suppose $F(U)>F(L)$ throughout the
spectrum. Then for some integer $C\ge1$,
\[
                       C U^{j}\ge L^{j}\qquad(j\ge1).
\]
\end{lemma}
\begin{proof}
Choose an integer $b\ge1$ with $bF(U)>(b+1)F(L)$ everywhere, by
compactness. Apply Lemma~\ref{tensor:sp:cone} to $bU-(b+1)L$. Taking a
common denominator, then multiplying by a further nonzero tensor
if needed to undo equality in the localization, gives
\[
                  bDU-(b+1)DL=R-R'
\]
in the group completion, where $D\ne0$ and $R\ge R'$. By definition
of group completion, for some $V$ one has
$bDU+R'+V=(b+1)DL+R+V$ in the semiring. Thus
$bDU+M\ge(b+1)DL+M$ with $M=R'+V$. Take $a$ with $aDU\ge M$.
Use the last restriction $a$ times, retaining $M$ each time, to get
\[
 a(b+1)DU\ \ge\ abDU+M\ \ge\ a(b+1)DL+M\ \ge\ a(b+1)DL .
\]
Writing $D'=a(b+1)D$ gives $D'U\ge D'L$. Apply this restriction
successively to the $j$ copies of $U$, keeping $D'$, and use
$1\le D'\le C$ for a fixed integer $C$.
\end{proof}

\subsection{Widths, selection and metric limits}\label{tensor:sp:widths}\label{tensor:sec:select}
Let $\Delta_B(r)$ be the $r$-term diagonal on a nonempty
$B\subset J$, with trivial legs elsewhere. Write $E_{xy}(r)$ for a
two-party diagonal and put $L_F=\log F$ on nonzero tensors.

\begin{lemma}[Direct sums on a subset]\label{tensor:sp:binomial}
Let $Q$ be finite on nonzero tensors, additive on tensor products
and monotone under coordinate inclusions, projections and permutations.
Suppose ordinary sums of $r$ terms cost at most the largest log value
plus $W\log r$, and $Q(\Delta_B(r))=\sigma\log r$ for $\sigma\ge0$.
Then $Q(X\oplus_B Y)$ for nonzero $X,Y$ supported on $B$ is given by
\eqref{tensor:eq:soft} at width $\sigma$, with the maximum at zero width.
\end{lemma}
\begin{proof}
In the $m$th power collect words containing $j$ copies of $X$.
After local permutations the corresponding block is
$X^jY^{m-j}\Delta_B(\binom mj)$. Projection onto each block and
addition of the $m+1$ embedded blocks bound $mQ(X\oplus_B Y)$
between the largest block value and that value plus $W\log(m+1)$.
At $\sigma=0$ the largest is $m\max(Q(X),Q(Y))$. Otherwise put
$x=e^{Q(X)/\sigma}$, $y=e^{Q(Y)/\sigma}$ and $P=\tte{x}\tte{y}$.
The eñe binomial expansion reads
\begin{equation}\label{tensor:eq:binomial-ghost}
 P^{\star m}=\prod_{j=0}^m\tte{x^j y^{m-j}}^{\binom mj},
 \qquad \g n(P^{\star m})=(x^n+y^n)^m .
\end{equation}
At $n=1$ the term indexed by $j$ contributes
$\exp(Q(X^jY^{m-j}\Delta_B(\binom mj))/\sigma)$.
Thus the largest block value lies within $\sigma\log(m+1)$ of
$m\sigma\log(x+y)$. Divide by $m$ and pass to the limit.
\end{proof}

\begin{lemma}\label{tensor:sp:scale}
Put $w_F(B)=L_F(\Delta_B(2))/\log2$. Then
$F(\Delta_B(r))=r^{w_F(B)}$ for $r\ge1$. On tensors supported on
$B$ the functional $L_F$ is zero on nonzero tensors if $w_F(B)=0$.
Otherwise $\exp(L_F/w_F(B))$ is a spectral point for $B$.
The distance $d(x,y)=w_F(\{x,y\})$ is a pseudometric, and for
any spanning tree $\mathcal T_B$ on $B$,
\[
 \operatorname{diam}(B)\le w_F(B)
          \le\sum_{xy\in\mathcal T_B}d(x,y).
\]
\end{lemma}
\begin{proof}
Diagonal sizes multiply under tensor products and their values are
monotone in size. Bound $r^n$ between consecutive powers of $2$
and take $n$th roots. The zero-width case follows by bounding a
tensor by a diagonal on $B$. The ordinary sum bound holds for $L_F$ with $W=1$ by folding,
so Lemma~\ref{tensor:sp:binomial} gives the direct-sum rule on $B$.
Zero summands can be deleted by projection and restored by inclusion.

A diagonal restricts to any nonempty subset by applying the all-ones
covector at the deleted parties. Wires on a spanning tree produce
the full diagonal there by requiring all incident labels to agree
at each vertex and keeping the common label. This proves both
bounds and the triangle inequality. If several indices are grouped
at one site, direct sums before grouping give extra zero blocks
from unmatched labels. Local projection and inclusion remove and
restore these blocks.
\end{proof}

\smallhead{One eñe product for exact values and equal distances}
For nonzero $X,Y$ supported on $B$, write
\[
 A_F(X,Y)=L_F(X\oplus_B Y)-L_F(\Delta_B(2))
                           -\tfrac12(L_F(X)+L_F(Y)).
\]
For $\sigma=w_F(B)>0$ take $x,y,P$ of \eqref{tensor:eq:binomial-ghost}
with $Q=L_F$. Center both factors in the same eñe product,
\[
 \tte{(xy)^{-1/2}}\star P=R\,R^{\star(-1)},\qquad R=\tte{\sqrt{x/y}} .
\]
The subset rule and the ghost laws give
\begin{equation}\label{tensor:eq:mtest}
 A_F(X^n,Y^n)=\sigma\log\frac{\g n(R\,R^{\star(-1)})}{2}
 =\sigma\log\frac{(x/y)^{n/2}+(y/x)^{n/2}}2 .
\end{equation}
Juxtaposition inside the ghost means ordinary multiplication of series.
At $n=1$ the arithmetic-geometric mean inequality gives $A_F\ge0$,
with equality precisely when $F(X)=F(Y)$. At large $n$, bounding
the mean by the larger term and half that term gives
\begin{equation}\label{tensor:eq:mabs}
 0\le |L_F(X)-L_F(Y)|-\frac2n A_F(X^n,Y^n)
                    \le \frac{2\sigma\log2}{n}.
\end{equation}
Both conclusions hold at $\sigma=0$, since all log values then vanish.

\begin{lemma}[Selection]\label{tensor:lem:mselect}
Take a nonempty compact family $\mathcal K$ of spectral points on $J$.
Prescribe upper and lower bounds on log values of nonzero tensors,
using both for an exact value. Suppose some lower bound is positive.
For products $U,L$ of upper and lower entries respectively, assume
\[
  F(U)>F(L)\quad(F\in\mathcal K)
  \quad\Longrightarrow\quad
  \text{upper sum}\ \ge\ \text{lower sum}.
\]
Allow repetitions and empty products. For the entire spectrum,
Lemma~\ref{tensor:sp:strict} shows it suffices to check this conclusion
whenever $L^j\le C U^j$ for all $j\ge1$ with $C$ fixed.

A test is a finite linear combination of $L_F(X)$ with nonnegative
coefficients on upper entries, nonpositive on lower entries, and
prescribed sum zero. Given any family of tests nonnegative on
$\mathcal K$ and one test $D$ of arbitrary sign, some $F\in\mathcal K$
annuls the family and has $D(F)\le0$.

Moreover, on each subset $B$ with all values $H$ prescribed exactly and
positive width $w=H(\Delta_B(2))/\log2$, we may simultaneously require
\begin{equation}\label{tensor:eq:mscale}
                L_F(X)=w_F(B)H(X)/w .
\end{equation}
Here $H/w$ is a log spectral point on $B$. The tensors of $B$ may
also be taken over a subfield.
\end{lemma}
\begin{proof}
No test is strictly positive on $\mathcal K$. Otherwise subtract
a small positive multiple of a log value with positive lower bound.
Compactness preserves strict positivity, and the prescribed sum
becomes negative. Approximate the coefficients by rationals of the
same signs and clear denominators. The positive and negative parts give products $U,L$ with $F(U)>F(L)$
on $\mathcal K$ but upper sum below lower sum, a contradiction.

The same exclusion holds for uniform limits of tests. To enforce
\eqref{tensor:eq:mscale}, use \eqref{tensor:eq:mabs} on $X^a,\Delta_B(2)^b$
and divide by $a$, with integers $a>0$, $b\ge0$. Letting $n$
tend to infinity and then $b/a$ to $H(X)/(w\log2)$ gives
\[
                 |L_F(X)-w_F(B)H(X)/w|
\]
uniformly, since $w_F(B)\le1$. The same expressions evaluated at $H$
tend to zero. At each step subtract their prescribed value times
$L_F(\Delta_B(2))/(w\log2)$ to obtain tests with the same limit.
All these constructions use only tensors over the given field of $B$.

In particular, this construction is valid when the selected point
collapses the entire subset to width zero. To preserve the original
scale in an extension one must also force the old width to remain
positive. We will do so in the midpoint criterion.

For any finite sum $P$ of the required nonnegative tests or limits,
$D+jP$ is nonpositive somewhere for each $j$. Compactness as
$j\to\infty$ gives a point with $P=0$ and $D\le0$. The finite
intersection property proves simultaneous selection.
\end{proof}

\begin{lemma}[Field change and closure]\label{tensor:sp:field}
For any extension $K/k$, each spectral point over $k$ extends to
one over $K$ on the same party set. Over an algebraically closed
field, a bound $F(U)\le B$ on a set of tensors of fixed format
persists on its Zariski closure.
\end{lemma}
\begin{proof}
First suppose $U,V$ are defined over $k$ and $U\ge_K V$. Let
$a_1,\ldots,a_r$ be the finitely many entries of the local maps.
In the $n$th power restriction the map at each party has entries in
the $k$-span of the degree-$n$ monomials in these entries, of
dimension $d_n\le(n+1)^r$. Expand each such map in a basis of this
span. Apply a $k$-linear functional $K\to k$ preserving $1$ to the
resulting identity. Its left side, the image of $U^n$, becomes a
sum of at most $d_n^{|J|}$ scalar multiples of restrictions over $k$,
and its right side remains $V^n$. Thus $F(V)^n\le d_n^{|J|}F(U)^n$
for every spectral point over $k$. Taking roots proves $F(V)\le F(U)$.

Apply Lemma~\ref{tensor:lem:mselect} over $K$ with all old values
$\log F$ prescribed exactly on $J$ over $k$, and $D=0$.
Indeed $L^j\le_K C U^j$ gives $F(L)^j\le CF(U)^j$ by descent,
so taking roots gives the product hypothesis. Both full widths
are one, so \eqref{tensor:eq:mscale} gives the extension.

For the closure statement, every linear form vanishing on the
$n$th powers of the given set vanishes on the $n$th powers of its
closure, by polynomiality. In ambient dimension $D$ these powers
span a space of dimension at most $\binom{n+D-1}{D-1}$, by monomial
expansion. Expressing each power on the closure in this span and
folding the sum bounds its value by $\binom{n+D-1}{D-1}B^n$.
Take $n$th roots and let $n$ tend to infinity. In particular a
family of local images with a regular specialization in one
parameter gives a valid restriction inequality at that specialization.
\end{proof}

A \emph{spectral space} carries compatible log values $H$ on all
finite placements over the same field. On each finite set $B$ of
positive diameter they are a positive multiple of a log spectral
point. Compatibility means that adjoining trivial legs changes
nothing. Its width $w(B)=H(\Delta_B(2))/\log2$ is the multiplier,
and pair widths give its metric. Nonzero tensors at one site have
value zero. When $H=c L_F$ all distances and widths above are
multiplied by $c$. Moving an index of dimension $r$ from $x$ to
$y$ by contracting with a wire, then reversing the roles, gives
\begin{equation}\label{tensor:sp:travel}
 |H(T;x_1,\ldots,x_l)-H(T;y_1,\ldots,y_l)|
 \le\sum_{i=1}^l d(x_i,y_i)\log\dim T_i
\end{equation}
for a nonzero tensor with leg spaces $T_i$. In particular sites at
zero distance may be merged using representatives. The preceding
lemma gives the normalized direct sums on the quotient.

\begin{lemma}\label{tensor:sp:limit}
Completions and pointed metric ultralimits of spectral spaces over
one field carry the corresponding limiting values. Each space
may first have all distances and log values scaled by the same
positive factor.
\end{lemma}
\begin{proof}
For completion, approximate each placement by Cauchy sequences and
apply \eqref{tensor:sp:travel}. For an ultralimit use sequences of sites
at bounded distance from the chosen basepoints, with distance
given by the ultralimit of distances, identifying zero distances.
Moving all indices to the basepoint bounds each fixed nonzero
tensor value, and \eqref{tensor:sp:travel} makes its limit independent of
representatives. On a finite set with positive limiting diameter
the tree and diameter bounds keep the normalizing widths bounded
and bounded away from zero along the ultrafilter. Divide the log
values by those widths, exponentiate, and pass to the limit in
each spectral point identity and inequality. Grouping and trivial
legs are respected by the same estimate. This also proves the
claim for completion, using ordinary limits.
\end{proof}

\subsection{Joint motion and folding}
The following arguments give the steps of \cite{OAI}, Sections 4.3--4.5,
for any evaluations with the stated rules.
A diagonal of size $r$ costs $W(S)\log r$ by \eqref{tensor:eq:soft}. A wire
is the diagonal for two points. Contracting a wire with a leg moves
that leg. Applying this in both directions, and folding a direct sum
by integral maps, gives respectively
\begin{align}
 |Q(T;x)-Q(T;y)|&\le\sum_i |x_i-y_i|\log\dim T_i ,\label{tensor:eq:move}\\
 Q(\textstyle\sum_i T_i)&\le w\log\sum_i\exp(Q(T_i)/w)
                     \le\max_i Q(T_i)+w\log\#\{i\}.\label{tensor:eq:fold}
\end{align}
Here $T_i$ in the first line denotes the $i$th leg space and the
second line uses the union of the placements. At coincidence
a geometric evaluation vanishes, and a local one equals
$\lambda\log\|T\|_v$. Extract an entry of largest norm and use
the array divided by it as an integral column for the converse.

\begin{lemma}\label{tensor:lem:motion}
For a fixed nonzero tensor, both evaluations are jointly convex in
all positions and invariant under common translation.
\end{lemma}
\begin{proof}
We recall the exterior power argument of \cite[Section 3]{Geom},
including the integral maps. For one leg of dimension $r>1$ moving
between endpoints at distance $d>0$, denote the endpoint values by
$p_0,p_1$. In $n$ copies the grouped leg has dimension $Q_0=r^n$.
Put $R_j=[Z^j](1+Z)^{Q_0}$. On exterior degree $l$, creation $L_i$
and contraction $D_j$ give $D_jL_i+L_iD_j=\delta_{ij}I$ over every
field. If the slices are $U_j$, split the slices of the tensor times
the $R_l$-wire between endpoints into
$\sum_j U_j\otimes D_jL_i$ and $\sum_j U_j\otimes L_iD_j$.
Orient the auxiliary wire from endpoint zero to endpoint one.
The free index $i$ is at the midpoint. For the first part a wire
of size $R_l$ reaches the midpoint from endpoint zero. Creation
$L_i$ changes the degree there to $l+1$, and the second half-wire
of size $R_{l+1}$ goes to endpoint one, where contraction uses
the input index $j$. For the other part contract at endpoint zero
and send degree $l-1$ to the midpoint, then degree $l$ to endpoint
one. The other tensor legs stay fixed. All maps have entries
$0,\pm1$.
After subtracting $d\log R_l$ and dividing by $n$ the bounds are
\[
 p_1+\frac d{2n}\log(R_{l+1}/R_l),\qquad
 p_0+\frac d{2n}\log(R_{l-1}/R_l).
\]
Make $(d/n)\log(R_{l\pm1}/R_l)=\pm c+o(1)$ for any
$|c|\le d\log r$. Use $l=\lfloor Q_0^{1-c/(d\log r)}\rfloor$
for $c>0$, the complementary degree for $c<0$ and a middle degree
for zero, by adjacent binomial ratios. With $c=p_0-p_1$ both bounds
tend to the average. Equation \eqref{tensor:eq:fold} costs only $O(1/n)$.

Induct on the number of moving legs. Separate the first leg from the
rest and write $p_{ij}$ for the four endpoint choices, the second
index moving all remaining legs together. Successive midpoint bounds
give
\[
 p_{\rm mid}\le (p_{00}+p_{11})/2+\theta G,\quad
 G=p_{01}+p_{10}-p_{00}-p_{11},\quad \theta=1/4 .
\]
For $G>0$ repeat the exterior decomposition on the first leg with
$c=(p_{00}-p_{10}+p_{01}-p_{11})/2$. For either piece normalize its value by subtracting
$d\log R_l$ and dividing by $n$. Keep the two auxiliary endpoint
legs fixed and move the free leg and the remaining original legs.
The four normalized endpoint bounds are at most $p_{ij}$, since
both maps can then be applied at the free leg using the original
$R_l$-wire. The first piece at $01$ can also be formed from $11$
by crossing the entire distance with degree $l+1$, giving
$p_{11}+c+o(1)=p_{01}-G/2+o(1)$. The second piece at $10$ similarly
costs at most $p_{00}-c+o(1)=p_{10}-G/2+o(1)$. Apply the current universal bound to each nonzero piece. Its
weights on $00,11$ are $1/2-\theta$ and those on $01,10$ are
$\theta$, all nonnegative and summing to one. Thus the same
bound applies after normalization and each piece saves
$\theta G/2+o(1)$. Fold and pass to the limit, using the fixed
finite set of positions to bound the folding cost independently
of $n$.
For $G\le0$ the replacement of $\theta$ by $\theta/2$ is automatic.
Iteration gives the joint midpoint inequality. Continuity follows
from \eqref{tensor:eq:move}. Translation along any line gives a bounded
convex function by moving every leg to the first, hence a constant.
\end{proof}

\subsection{Revealing values by interpolation}\label{tensor:sec:reveal}
A classical index is a basis label on each summand of a tensor.
A signal is available where the index determines it. A redundant
copy at that point is reversible by local maps, using the map sending
all new basis elements to $1$ to forget the copy.

\begin{lemma}[Reveal]\label{tensor:lem:reveal}
If a label with $d$ values is available on a nonempty finite set $B$,
adjoining it at all points of $C\supset B$ increases a geometric
evaluation by at most
\[
                        (W(C)-W(B))\log d .
\]
This holds also for the logarithm of a spectral point on a fixed
finite set, with $W$ the induced width.
\end{lemma}
\begin{proof}
We give the scalar interpolation explicitly. Write $T'$ for the enlarged tensor. Put $D_0=d^n$,
$M=(1+|C|)D_0$. With $\Delta_B(r)$ denoting the shared diagonal,
we exhibit
\[
 T^{\otimes n}\otimes\Delta_C(M)
    \rightsquigarrow (T')^{\otimes n}\otimes\Delta_B(D_0).
\]
Here the arrow denotes a specialization of local images.
Fix the finite union of the sites involved. At positive width,
divide by that width and exponentiate to get a spectral point.
Lemma~\ref{tensor:sp:field} extends it to the algebraic closure and
allows the specialization there. At zero width all relevant
nonzero tensors have value zero. Encode the old word by a scalar $x$
in a $D_0$-point grid, the large diagonal by $y$ in an $M$-point grid.
Use $v(z)=(1,z,\ldots,z^{D_0-1})$. At $B$ except for one point take
$v(y-\lambda x)$, and at $C\setminus B$ take $v(y/\lambda)$.
At the exceptional point send $y$ to $\sum_u l_y(u+\lambda x)e_u$,
where $l_y$ is the Lagrange polynomial of the large grid and $u$
ranges over the small one. This substitutes $y=u+\lambda x$ in
each coordinate product since its degree is $<M$. Setting
$\lambda^{-1}=0$ gives $v(u)$ and $v(x)$ respectively. Invert the
Vandermonde matrices. Apply monotonicity on the closure, divide by
$n$ and pass to the limit. The cost of the fixed factor $1+|C|$
disappears. For a spectral point the diagonal formula follows by
comparing powers of diagonals with powers of binary ones.
\end{proof}
Consequently a label available at all vertices of a Euclidean
polytope can be copied anywhere in it at zero extra cost. For
intersecting finite sets $A,C$, start with a binary diagonal on $A$
and reveal its label from $A\cap C$ to $C$. Deleting the redundant
copies gives a diagonal on $A\cup C$. Thus
\[
           W(A\cup C)-W(A)\le W(C)-W(A\cap C).
\]
This holds as well for the widths induced by a spectral point. These are the reveal estimates of
\cite[Appendix A]{ATG} and \cite[Proposition 5.2]{Geom} in the form
used by \cite[Lemma 6.1]{OAI}.

\smallhead{A calculation with three sites}
Take sites $x,y,z$ and let $A=\{x,y\}$, $C=\{y,z\}$. By
forgetting a leg, the width of the triple is at least the largest
of the three distances. The preceding inequality gives
\[
 \max\{d(x,y),d(y,z),d(x,z)\}\le W(\{x,y,z\})
                               \le d(x,y)+d(y,z).
\]
If $y$ lies on the segment from $x$ to $z$, both bounds are
$d(x,z)$. In particular a label with $d$ values at $x$ and $z$
can be supplied at $y$ without changing the value of the tensor.
For the reverse inequality simply forget the new copy. This
conclusion applies even if the remaining registers of the tensor
contain information correlated with the label.

For the vertices of an equilateral triangle of side one, the same
two estimates give only $1\le W\le2$. In a Euclidean plane the
answer is $3/2$, as we shall prove in Lemma~\ref{tensor:gm:width}.
Hence adding the third vertex to a label already present at the
first two costs at most $\tfrac12\log d$. The bound is exact when
the tensor is the diagonal on those first two vertices. Indeed
the enlarged tensor is then a diagonal on all three vertices,
with value $\tfrac32\log d$.

This example distinguishes two questions needed for the height
argument. Given a Euclidean region in a spectral space, what
is the price of an index shared by a finite set of its points?
Appendix~\ref{app:metric} answers this question. Does the
arithmetic comparison admit a spectral space containing such a
region? This is the existence problem of Appendix~\ref{app:modular}.

\clearpage
\secmark{Metric extension, curvature and planar width}{Metric extension and width}\label{app:metric}

The distances between pairs of sites are read from two-site
diagonals. To compare a full placement we also need the value
of a diagonal shared by all its sites. The conclusion of this
appendix is that on a Euclidean plane the pair distances
determine this additional value. Along the way we prove a
midpoint criterion for extending a placement and the squared
distance inequality used in the construction of the plane.

\subsection{Inserting midpoints by a direct sum}\label{tensor:gm:middle}
We derive the metric properties of \cite[Sections 3--5]{Geom}
needed for a spectral plane. The distance here is the price
of a binary wire divided by $\log 2$. At this stage no coordinates
in a Euclidean space are assumed. We use the notation of Section~\ref{tensor:sp:widths}
and write $W(Z\mid B)=W(B\cup Z)-W(B)$ for a width increment,
allowing points for singletons and commas for unions. Each increment
decreases as the nonempty base grows by Lemma~\ref{tensor:lem:reveal}.

\smallhead{A midpoint criterion}
Take a finite spectral space $B$ of width $w>0$ with log values
$H$, distinct $a,b\in B$, and $l=d(a,b)$. At a new party $p$ put
\[
 X=E_{ap}(2),\qquad Y=E_{pb}(2),\qquad
 Z=X\oplus_{B\cup\{p\}}Y,\qquad P=\Delta_B(2)^2 E_{ab}(2).
\]
For a nonempty compact family $\mathcal K$ on $B\cup\{p\}$ it suffices
for midpoint insertion to verify, for all nonzero $L,U$ on $B$ and
integers $k\ge0$,
\begin{equation}\label{tensor:eq:midcond}
 \big[F(L)<F(UZ^k)\text{ for all }F\in\mathcal K\big]
 \ \Longrightarrow\ 2H(L)\le 2H(U)+kH(P).
\end{equation}
Indeed, prescribe all old values exactly and give $Z$ the upper
bound $H(P)/2=(w+l/2)\log2$. This is precisely the product hypothesis
of Lemma~\ref{tensor:lem:mselect}. Take the test
\[
 \begin{aligned}
 D(F)&=L_F(Z)-\tfrac12L_F(P)\\
     &=A_F(X,Y)+\big(1-w_F(B)\big)\log2\\
     &\hspace{12mm}+\tfrac12\big(d_F(a,p)+d_F(p,b)-d_F(a,b)\big)\log2 .
 \end{aligned}
\]
Here $A_F$ uses the full set of width one. All terms are nonnegative
by \eqref{tensor:eq:mtest} and Lemma~\ref{tensor:sp:scale}. Selection gives $D(F)\le0$,
so all vanish. The first gives equal distances, the second preserves
the old values by \eqref{tensor:eq:mscale} after multiplying $L_F$ by $w$,
and the last makes the two distances add to $l$ in this scale.

\smallhead{Eliminating the new party}
For any integer $r\ge0$, applying an arbitrary covector at $p$ to $Z^{2r}$
gives a restriction on $B$ of
\begin{equation}\label{tensor:eq:midreplace}
                 P^r=\Delta_B(2)^{2r}E_{ab}(2)^r .
\end{equation}
Indeed the diagonal labels the $2^{2r}$ words in $X,Y$.
A word with $i$ copies of $X$ leaves a $2^i$ by $2^{2r-i}$ matrix
of covector entries between $a$ and $b$. Its smaller dimension
is at most $2^r$. Keep that many indices of the wire, copy the
smaller index unchanged and apply the matrix or its transpose at
the other end. Each party puts its output in the indicated word
block. The maps use only zeros, ones and covector entries, a fact
we will use again in Lemma~\ref{tensor:mp:geodesic}.

\begin{lemma}\label{tensor:gm:extension}
Every spectral space admits a complete geodesic spectral extension
retaining all old values. In it the log value of any fixed nonzero
tensor is convex when its legs follow simultaneous constant-speed
geodesics. Geodesics are unique.
\end{lemma}
\begin{proof}
For the full spectrum the premise of \eqref{tensor:eq:midcond} gives
$L^{2j}\le C U^{2j}Z^{2kj}$ by Lemma~\ref{tensor:sp:strict}.
The target at $p$ is one-dimensional. The covector there
restricts to a separate covector on each of the $C$ supply blocks.
Apply \eqref{tensor:eq:midreplace} in each block to the entire power
$Z^{2kj}$ with $r=kj$. The old parties can condition their maps on
the common block label. This gives $L^{2j}\le C U^{2j}P^{kj}$
on $B$, even when the covectors do not factor over copies of $Z$. Applying $H$ and dividing by $j$ leaves an extra
$w\log C/j$ tending to zero. This proves \eqref{tensor:eq:midcond}.

Starting with any finite space, insert successively the finitely many
midpoints of pairs present at the start of a stage. The union over
countably many stages has midpoints for all pairs. For an arbitrary
nonempty old space take a pointed ultralimit of these unions over
all finite old subsets containing a fixed basepoint, with an
ultrafilter containing every tail. All old values survive by
Lemma~\ref{tensor:sp:limit}. Any two bounded sequences have a bounded
sequence of midpoints by the triangle inequality.

The midpoint part of Lemma~\ref{tensor:lem:motion} applies to any choice of
metric midpoints here. Its exterior-algebra argument uses
only folding on a fixed finite set, the endpoint and half-distance
wire prices and the ability to keep ancillary legs fixed. In particular
for any midpoints $m,m'$ of $x,y$ and $x',y'$ the binary wire gives
\[
 d(m,m')\le\big(d(x,x')+d(y,y')\big)/2 .
\]
In this argument a new midpoint may coincide with an old site.
When this happens, identify sites of zero distance by
\eqref{tensor:sp:travel}. All old values still agree. The displayed
inequality gives uniqueness of midpoints and continuity of the
midpoint operation, which therefore extends to the completion,
which carries the limiting prices by Lemma~\ref{tensor:sp:limit}. Iterating
the midpoint map gives constant-speed dyadic subdivisions. Their
distances have the prescribed values by the triangle inequality
between the original endpoints. Completeness extends these to
geodesics. Uniqueness and joint convexity follow first at dyadic
times and then at every time by continuity.
\end{proof}

\subsection{An integral identity for two crossing cuts}\label{tensor:gm:cross}
The next argument uses the exterior-algebra construction behind the
shifted crossing theorem of \cite[Theorem 4.1]{Geom}. We use a single
Laurent variable and take the residue of a scalar matrix coefficient.
Write $X_+,X_-,Y_+,Y_-$ for four abstract legs. A rank across a cut is
the matrix rank with the indicated pair as row indices and the
complement as column indices.

\begin{lemma}\label{tensor:gm:shift}
Given $t,u>0$, set $S=t^2+u^2$ and let $|\eta|<S$. For arbitrarily
large integers $n$ there are sizes $d_X,d_Y$ with
$\log d_X=nt+o(n)$ and $\log d_Y=nu+o(n)$ such that
\[
 E_{X_+X_-}(d_X)\otimes E_{Y_+Y_-}(d_Y)=T_++T_- .
\]
The rank of $T_\pm$ across $X_+Y_\pm$ versus $X_-Y_\mp$ is at
most $\exp(n\sqrt{S\pm\eta}+o(n))$. The construction works over
every field.
\end{lemma}
\begin{proof}
Use the integral exterior algebra with basis $e_I$ indexed by finite
subsets $I\subset\Z_{\ge0}$, in increasing order. Give it the grading
$h(I)=\sum_{j\in I}(j+1/2)$. Write $c_j$ for left multiplication by
$e_j$ and $a_j$ for deletion of $e_j$ with its exterior sign.
Operators of either kind anticommute among themselves, and
$a_i c_j+c_j a_i=\ind_{i=j}$. For $i\ge0$ use
\[
 B_i(z)=\sum_{j\ge0}\left[
 \binom ji c_j z^{j-i}+
 \binom{-1-j}{i}a_j z^{-1-j-i}\right].
\]
In each term of the product of $B_i(z)$ for $i\in I$ in increasing
order, move the $c$'s ahead of the $a$'s with permutation signs only,
discarding the contraction terms. Denote the resulting operator by
$V_I(z)$. Between two fixed states $\beta,\alpha$ its matrix entry
is an integer times $z^{h(\alpha)-h(\beta)-h(I)}$, or zero. Indeed
deletions can only come from $\beta$ and creations only from $\alpha$.
The stated exponent follows by adding the individual changes of
grading.

\smallhead{The two expansions}
Take nonempty $I,J$ of the same cardinality $m$, and put
$l=h(I)+h(J)-1\in\Z_{\ge0}$. For fixed $\alpha,\beta$, consider the
two scalar entries
\[
 \big(V_I(z)V_J(1)\big)_{\alpha\beta},
 \qquad (-1)^m\big(V_J(1)V_I(z)\big)_{\alpha\beta}.
\]
They are Laurent series at $\infty$ and at $0$, respectively.
Each coefficient is a finite sum since the exponent fixes the
intermediate grading. They expand the same rational function $R(z)$
with possible poles only at $0,1,\infty$. At $1$ the pole order is
at most $l+1$, and the coefficient of $(z-1)^{-l-1}$ is
\begin{equation}\label{tensor:gm:res}
 \ind_{\alpha=\beta} C_{IJ},\qquad
 C_{IJ}=(-1)^{\binom m2+\sum_{i\in I}i}
               \det\left[\binom{i+j}{i}\right]_{i\in I,j\in J}.
\end{equation}

To verify these assertions, first use only modes $0,\ldots,M$.
Commute deletions past creations in the two products, now retaining
all contractions. Each contraction pairs one field from each block.
For the first product the scalar for $i\in I,j\in J$ as $M$ increases
is the expansion at infinity of
\[
 [x^i y^j]\frac1{z+x-1-y}
   =\frac{(-1)^i\binom{i+j}{i}}{(z-1)^{i+j+1}} .
\]
Indeed the geometric series has terms
$(z+x)^{-1-r}(1+y)^r$ for $r\ge0$. For the reversed product the
denominator is negated and the expansion is at zero. For any partial
matching, the sign from moving the paired operators together is
the permutation sign of listing the ordered pairs first and the
remaining operators in their original order. Switching the two
blocks contributes $(-1)^{m^2}=(-1)^m$ after the unmatched normal
product is put in the same order. Reversing each pair contributes
one more minus sign, cancelled by the negated denominator. This
proves agreement as rational functions. The unmatched normal
product has Laurent polynomial entries. Coefficients stabilize
as $M$ grows since, in a product of contraction series, the mode
indices are nonnegative and their sum is fixed at each power of $z$.
Each incomplete matching omits at least one half-unit of grading
from each side. Only complete matchings give order $l+1$. The
interleaving sign for the two lists is $(-1)^{\binom m2}$ and the
partners run through all permutations with their signs. This gives
\eqref{tensor:gm:res}.

\smallhead{Cut ranks from one coefficient}
Write $D(H)$ for the number of states of grading at most $H$, zero
when $H<0$. Use $h(\alpha),h(\beta)\le E$ and $h(I),h(J)\le H$.
Choose $m\ge1$ maximizing the number of nonempty states of this
cardinality up to $H$. For any integer $s$, the coefficient of
$z^{-s-1}$ at infinity minus the coefficient at zero in
$(z-1)^l R(z)$ is $\ind_{\alpha=\beta} C_{IJ}$. Indeed after removing
this multiple of $1/(z-1)$ a Laurent polynomial remains.

Group by $h(I),h(J)$ and by the power $z^a$, $0\le a\le l$, in the
multiplier. An intermediate state $\sigma$ in the first product
must have
\[
 h(\sigma)=h(\alpha)-h(I)+a+s+1\le E+H+s .
\]
Its two matrix entries separate $(I,\alpha)$ from $(J,\beta)$.
For the reversed product
\[
 h(\sigma)=h(\beta)+h(I)-a-s-1\le E+H-s ,
\]
and the separated pairs are $(I,\beta)$ and $(J,\alpha)$.
The exponent condition in each case lies on the side containing
$I$. Extend each block by zero. The number of choices of the two
gradings and $a$ is polynomial in $1+H$, so the respective ranks
are bounded by $(1+H)^{O(1)}D(E+H\pm s)$.

The matrix $C$ on our chosen $m$-subsets is invertible over $\Z$.
Apart from row signs it is $P_m P_m^{\mathsf T}$ with
$P_m(I,K)=\det[\binom ik]_{i\in I,k\in K}$. In fact
$\binom{i+j}{i}=\sum_k\binom ik\binom jk$, and Cauchy--Binet omits
no nonzero term on restricting $h(K)\le H$. A nonzero minor requires
the increasing list $K$ to be bounded coordinatewise by $I$, by
triangularity. Consequently $P_m$ is unit triangular in lexicographic
order. Acting by $C^{-1}$ at $I$ produces a pair of identity wires
without increasing the ranks, even after reduction to any field.

\smallhead{The grading count}
Let $A=\int_0^\infty\log(1+e^{-v})\,\dd v$. For $\lambda\downarrow0$,
Riemann sums give
\[
 \log Z(\lambda)=\log\sum_I e^{-\lambda h(I)}
   =\sum_{j\ge0}\log(1+e^{-\lambda(j+1/2)})\sim A/\lambda .
\]
Under the probability weights $e^{-\lambda h(I)}/Z(\lambda)$,
put $X=\lambda^2 h(I)$. For fixed $r<1$,
$\lambda\log\mathbb E e^{rX/\lambda}\to Ar/(1-r)$.
Using small positive and negative $r$ in the exponential Markov
bounds gives $X\to A$ in probability. For fixed $0<\epsilon<A$ put
$\lambda=\sqrt{(A+\epsilon)/H}$. Counting the states with
$|X-A|\le\epsilon$ gives
\[
 D(H)\ge (1-o(1))Z(\lambda)e^{(A-\epsilon)/\lambda}.
\]
The reverse exponential bound $D(H)\le Z(\lambda)e^{\lambda H}$
and then $\epsilon\downarrow0$ give $\log D(H)\sim2\sqrt{AH}$.
The maximum cardinality layer chosen above has this same logarithmic
asymptotic, since there are at most $2H$ nonempty layers.

Take $H=n^2t^2/(4A)$, $E=n^2u^2/(4A)$ and
$s=\lfloor n^2\eta/(4A)\rfloor$. With the chosen layer as the first
wire and all states up to $E$ as the second, the claimed estimates
follow.
\end{proof}

\subsection{From crossing to squared distances}\label{tensor:gm:metric}
\begin{lemma}\label{tensor:gm:norm}
If a nonempty open subset of a real normed plane embeds isometrically
in a spectral space, its norm is Euclidean.
\end{lemma}
\begin{proof}
Any prescribed finite list can be translated and contracted into that
open set, with the prices then divided by the contraction ratio.
At smooth unit vectors $x,y$ denote the derivatives of the norm by
$f,g$. For $t,u>0$ put $S=t^2+u^2$, $A_\pm=\|tf\pm ug\|_*$, using
the dual norm. We claim $A_+^2+A_-^2\le2S$. If it fails, choose
$\eta$ with
\[
           S-A_-^2<\eta<A_+^2-S,\qquad |\eta|<S ,
\]
which is possible since $A_\pm^2\le(t+u)^2\le2S$.
Take unit vectors $z_\pm$ maximizing $(tf\pm ug)(z_\pm)$.

Use the terminals $x,-x,y,-y$ in Lemma~\ref{tensor:gm:shift}. For the cut
of sign $\sigma=\pm1$ place the two factors of a rank factorization
at $\epsilon z_\sigma$ and $-\epsilon z_\sigma$, serving the pair
$x,\sigma y$ and its opposite pair. A wire of the cut rank joins
these sites, and a wire of each external dimension joins its site
to its terminal. Contracting the factor matrices there creates the
summand by local maps. Dividing the resulting log bound by $2n$
and taking the upper limit in $n$ gives at most
\[
 t\|x-\epsilon z_\sigma\|+u\|\sigma y-\epsilon z_\sigma\|
                  +\epsilon\sqrt{S+\sigma\eta}
 =t+u-\epsilon(A_\sigma-\sqrt{S+\sigma\eta})+o(\epsilon).
\]
Choose a single small $\epsilon>0$ so that both bounds are below
$t+u$. The sites and their total width are now fixed. Folding two
summands costs at most this width times $\log 2$, contradicting the
limiting log price $t+u$ of the two wires after the same division.

For completeness, the smooth directions are dense. In each affine
coordinate chart of directions the norm restricts to a convex
function of one variable, whose left and right slopes differ at
most countably often. Homogeneity gives differentiability of the
norm along the remaining directions. The closed convex hull of
the derivatives at smooth unit vectors is the whole dual unit ball.
Indeed, for each unit $v$ take smooth $v_i\to v$ with derivatives
$f_i$. Since $\|f_i\|_*=f_i(v_i)=1$, we have $f_i(v)\to1$. Thus
the two closed convex sets have the same support function.
Convexity in $(f,g)$ now extends the claim to all $f,g$ in that
ball. Taking $t,u$ equal to the respective norms of any two dual
vectors gives the upper parallelogram inequality. Applying it to
their sum and difference gives the reverse. Polarization yields
an inner product on the dual and hence also a Euclidean primal
norm. Indeed the polarized form
$(\|v+w\|_*^2-\|v-w\|_*^2)/4$ satisfies the midpoint identity in
each variable by the parallelogram equality and is continuous and
zero at zero, hence bilinear.
\end{proof}

Write $[x,y]_s$ for the point at fraction $s$ on the geodesic.
For the rest of the geometric argument we work after the extension
of Lemma~\ref{tensor:gm:extension}. In particular
\begin{equation}\label{tensor:gm:buse}
 d([x,y]_s,[x',y']_s)\le (1-s)d(x,x')+s d(y,y').
\end{equation}
This holds also in a pointed ultralimit of such spaces, by taking
segments of representatives. Distances between simultaneous
geodesics remain convex by the midpoint argument of
Lemma~\ref{tensor:gm:extension}, which also forces uniqueness.

\begin{lemma}[Sectors and curvature]\label{tensor:gm:curvature}
Take two constant-speed segments $a,b$ starting at $p$ and parametrized
on $[0,1]$. In a pointed ultralimit at $p$ with distances and log
values multiplied by $1/\delta$, $\delta\downarrow0$, the rays
represented by $a(\delta r),b(\delta r)$ span a Euclidean sector,
possibly degenerate. In the original space,
\begin{equation}\label{tensor:gm:cn}
 d(z,[x,y]_s)^2\le
 (1-s)d(z,x)^2+s d(z,y)^2-s(1-s)d(x,y)^2\qquad(0\le s\le1).
\end{equation}
\end{lemma}
\begin{proof}
The ratio $d(a(r),b(r))/r$ is nondecreasing by \eqref{tensor:gm:buse}.
Thus the limiting rays $\alpha,\beta$ have
$d(\alpha(r),\beta(r))=cr$ for a constant $c\ge0$. Use the
parametrization
\[
 \Phi(u,v)=[\alpha(u+v),\beta(u+v)]_{v/(u+v)}
 \quad(u,v\ge0,\ u+v>0),\qquad \Phi(0,0)=p .
\]
This continuous map carries affine interpolation to geodesic
interpolation. In fact at the affine interpolation $(u,v)$ of two
parameter pairs, the interpolation of the two images is within $cv$
of $\alpha(u+v)$ and within $cu$ of $\beta(u+v)$ by
\eqref{tensor:gm:buse}. The two distances must sum to $c(u+v)$, proving
the claim by uniqueness.

The induced distances on the quadrant come from a seminorm. For
interior $P$ let $N_P(v)$ be the speed on a small segment
$P+hv$. If $Q=(1-s)P+sR$ is a second interior point with $s<1$
and $R$ interior, interpolating $P+hv/(1-s)$ and $P$ with $R$ gives
$N_Q(v)\le N_P(v)$ by \eqref{tensor:gm:buse}. Such $R$ exists by extending
the segment a little past $Q$. Interchange $P,Q$ to see that the speed
is independent of the base. It is absolutely homogeneous, and taking
a triangle of small displacements gives subadditivity. The segment
property gives the distance formula, also on the boundary by continuity.
In rank two Lemma~\ref{tensor:gm:norm} makes this a Euclidean norm. Lower
ranks give a line or a point. This proves the sector assertion.

Blow up at the midpoint $p$ of $x,y$ using the three segments to
$x,y,z$. Let $a=d(p,x)=d(p,y)$ and $b=d(p,z)$. In the limiting
space, the distances squared from the point at parameter one on the
third ray to the points at parameter $r$ on the two opposite rays
are
\[
                    b^2+a^2r^2-2c_\pm r
\]
for constants $c_\pm$ by the sector assertion. As a function of the
signed parameter on the line these expressions are convex together,
by \eqref{tensor:gm:buse} followed by squaring. Thus the left derivative
$2c_-$ at zero is at most the right derivative $-2c_+$. At $r=1$
the sum is therefore at least $2b^2+2a^2$. The original distances
are at least the limiting ones by monotonicity of the ratios.
This is \eqref{tensor:gm:cn} at the midpoint. For general $s$ the midpoint
case applied on every subsegment makes
$d(z,[x,y]_s)^2-s^2d(x,y)^2$ midpoint convex and continuous, so
convex. The resulting chord bound is \eqref{tensor:gm:cn}.
\end{proof}

\subsection{Width on a planar region}\label{tensor:gm:widths}
\begin{lemma}\label{tensor:gm:width}
For a finite nonempty set $B$ in a convex Euclidean region of a
geodesic spectral space, its width equals
\[
 W(B)=\frac12\operatorname{per}(\conv B)
     =\frac12\int_0^{2\pi} h_B(\cos\theta,\sin\theta)\,\dd\theta .
\]
A segment is counted twice in the perimeter and a point has perimeter
zero.
\end{lemma}
\begin{proof}
Appending a leg of a shared diagonal anywhere on a segment between
two existing legs is free. The log price is convex in the new
position and has the old value at each endpoint, while dropping
the leg gives the opposite inequality. Iteration makes the width
a function of the convex hull.

For a triangle, place a wire of size $n$ on each edge. At the three
vertices the incident indices are $(i,j),(j,k),(k,i)$ with
$0\le i,j,k<n$. Use a Laurent parameter and assign integer powers
locally so that their sum is
\[
                        (i+j+k-n+1)^2 .
\]
Every monomial depends on at most two of the three indices, so
this is possible. Specializing at zero retains exactly the
$n(n+1)/2$ triples with $i+j+k=n-1$. Each incident pair determines
the triple, giving a diagonal after local relabeling.
Lemma~\ref{tensor:sp:field} and division by $\log n$ as $n\to\infty$ give
the triangular upper bound. Triangulate a polygon from one vertex.
Joining triangles in order and using submodularity from
Lemma~\ref{tensor:lem:reveal} subtracts at least the length of each common
edge. This gives the semiperimeter upper bound.

For the converse, take a polygon $K$ with interior, using an interior
point as origin. For each fixed planar polygon or segment $P$, set
\[
                      w_0(P)=\lim_{\delta\downarrow0}
                                  W(\delta P)/\delta .
\]
The configurations are in the region for small $\delta$. Joint
convexity from collapse makes the quotient nondecreasing in $\delta$,
so the limit exists, and $w_0(K)\le W(K)$. These widths are homogeneous,
monotone, submodular on intersecting finite configurations and agree
with lengths on segments. They are translation invariant since the
value along a line of translations is convex and bounded by a fixed
spanning tree. Further,
$w_0(P+Q)\le w_0(P)+w_0(Q)$ for Minkowski sums. Indeed, index legs by
all vertex pairs $(p_i,q_j)$, interpolate from placement $p_i$ to
$q_j$ at the midpoint, and apply homogeneity. Repeated placements
do not affect a diagonal.

Adding a segment $[0,v]$ in fact adds exactly $|v|$. To see the lower
bound, let $B$ be the vertex set of $P$. The union of the translates
$B+jv$, $0\le j\le m$, contains a pair distance $m|v|$ apart.
At step $j$ adjoin the configuration
$(B+(j-1)v)\cup(B+jv)$ to the previous union. Its convex hull is
a translate of $P+[0,v]$, and the overlap contains $B+(j-1)v$.
Submodularity gives
\[
 m|v|\le w_0(P)+m\big(w_0(P+[0,v])-w_0(P)\big).
\]
Divide by $m$ and let $m$ grow.

Let $e_i$ be the cyclically oriented edges of $K$. For every unit
$u$ the two boundary chains between extrema of the projection have
monotone projections. Therefore
\[
 h_K(u)+h_K(-u)=\tfrac12\sum_i|e_i\cdot u|
                      =\sum_i(e_i\cdot u)_+ .
\]
Thus $K+(-K)=\sum_i[0,e_i]$ by equality of support functions.
It follows that
\[
 \operatorname{per}(K)=w_0(K+(-K))\le w_0(K)+w_0(-K)
                                  \le\operatorname{per}(K).
\]
Each term in the middle must attain its semiperimeter upper bound.
This proves the lower bound for $W(K)$. Integrating the projection
identity proves the integral formula, which holds also for segments
by direct integration.
\end{proof}

\clearpage
\secmark{Existence of a modular Euclidean plane}{The modular plane}\label{app:modular}
This appendix proves the $d=2$ assertion of
\cite[Theorem 5.8]{ATG}. The starting line comes from an ordinary
matrix rank. If a plane were absent, every modular distance array
would be realized in a tree. We use this obstruction to reduce a
network while retaining all but a small-rank term and two errors
of controlled size. Applying that reduction to a fixed program
with its program bits left open will contradict a determinant bound.

We give the proof of Theorem~\ref{tensor:mp:flat} in this appendix.
Theorem~\ref{tensor:mp:accelerate} states the reduction. Its proof uses
Lemma~\ref{tensor:mp:compressor} for the internal wires,
Lemma~\ref{tensor:mp:speed} to verify short computations,
Lemma~\ref{tensor:mp:routing} to replace long permutations and
Lemma~\ref{tensor:mp:descent} to iterate the savings.
Section~\ref{tensor:mp:controller} makes the final substitution. The
auxiliary letters $h,T,E,p,q$ in this appendix denote parameters
local to the construction.

\subsection{The modular tensor order}\label{tensor:mp:pre}
Until the construction of the modular plane is complete, all
logarithms, including logarithmic prices, are binary. For a log
value $H_{\rm nat}$ in natural units, the binary value is
$H_{\rm nat}/\log_{\rm e}2$. The width, computed by dividing the
price of a binary diagonal by the logarithm of two in the same
units, is unchanged. A binary wire now costs its length. We use the comparison of \cite[Definition 5.1 and Lemmas 5.2--5.4]{ATG}, with a
direct spectral argument and a midpoint test adapted to this order.

\smallhead{Two errors}
Choose bases and integral representatives of tensors over $\Q$
on the same finite set of at least two parties. Scalar rescaling by
a nonzero rational is allowed in choosing representatives. A dyadic
number has height at most $h$ if both its absolute value and its
reduced denominator are at most $2^h$.
Write $X\le_MY$ if, for every $\epsilon>0$ and positive
integer $c$, at all sufficiently large $n$ we can write
\begin{equation}\label{tensor:mp:def}
 \begin{gathered}
 X^{\otimes n}=Z_n+G_n+L_n,\qquad
 (G_n)_i\in 2^{cn}\Z,\qquad |(L_n)_i|\le 2^{-cn},\\
 Z_n=\left(\bigotimes_v A_{v,n}\right)
                 \left(\bigoplus_{j=1}^{r_n}Y^{\otimes n}\right),
 \qquad r_n\le 2^{\epsilon n}.
 \end{gathered}
\end{equation}
All $A_{v,n}$ are dyadic of entry heights $O_{X,Y,c,\epsilon}(n)$.
The subscripts $i$ range over entries. Either error can be nonzero
at any entry. A \emph{modular spectral point} is a spectral point
over $\Q$ monotone also for \eqref{tensor:mp:def}.

\begin{lemma}[Modular comparison]\label{tensor:mp:order}
This is a semiring preorder extending rational restriction.
Grouping parties and adjoining trivial parties preserve it.
Its spectral points form a compact set containing all nontrivial
flattening ranks, and
\[
 X\le_MY\quad\Longleftrightarrow\quad
      F(X)\le F(Y)\quad\text{for every modular spectral point }F .
\]
\end{lemma}

\begin{proof}
A useful bound is that any one output entry in \eqref{tensor:mp:def}
uses at most $2^{C n}$ input entries, with absolute amplification
at most $2^{C n}$ and common denominator dividing $2^{C n}$,
for some constant $C$. Indeed the number of parties is fixed
and all dimensions are at most exponential. Products contain
a bounded number of dyadic map entries, and all denominators
are powers of two. This also shows that an exact rational
restriction suffices. Take its tensor powers and round the entries
of each local map to $C'n$ fractional bits. Before rounding all
entries have magnitude at most $2^{O(n)}$. Expanding the change
of each product bounds the total discrepancy by $2^{O(n)-C'n}$,
so $C'$ can be chosen to meet the low error bound with $G_n=0$.

For transitivity, first fix a test of $X\le_MY$ at rates
$\epsilon/2,c+1$ and let $C$ be its preceding bound. Into every
supply copy substitute a test of $Y\le_MU$ at rates
$\epsilon/2,c+C+2$, rounding the rate up if necessary. The first
maps multiply the second low error by at most $2^{Cn}$ and lose
at most $Cn$ powers of two in its high error. The composed maps
remain dyadic of height $O(n)$ by the same denominator and size
bounds. The numbers of direct copies multiply. This proves
transitivity and independence of the representatives, including
the use of fixed dyadic representatives instead of integral ones.
Tensoring with a fixed integral tensor preserves the comparison
by increasing the initial accuracy to absorb its exponential
entry bound. Upon grouping parties, use the product maps on
the matched copy blocks. A new trivial party folds the copy
labels by the all-ones covector.

\smallhead{Flattenings}
Suppose across some cut the ranks of $X,Y$ are $r>s$. Fix
$2^\epsilon s<r$ and an invertible integral $r$-row square
submatrix $A$ of the first flattening. Restrict the comparison
to the corresponding tensor-power submatrix of size $D=r^n$.
After moving the high error to the left we get an integer matrix
\[
          M=A^{\otimes n}+2^{cn}N=Z+L
\]
where $N$ is integral, $\operatorname{rank}Z\le (2^\epsilon s)^n$
and $|L_{ij}|\le 2^{-cn}$. Take $c>1+\log r$ also larger
than the exponent of two in $\det A$. Since the denominators of
$(A^{-1})^{\otimes n}$ divide $|\det A|^n$, its product with $M$
reduces to the identity modulo two in the ring of rationals
with odd denominator. Hence $|\det M|\ge1$.

Expand the columns of $Z+L$ by multilinearity. Any surviving
term uses at most $o(D)$ columns of $Z$. Their norms are at
most $2^{O(n)}$ by the height bound for this fixed $c$, whereas
each column of $L$ has norm at most $\sqrt D\,2^{-cn}\le 2^{-n}$.
The product-of-column-norms bound, obtained by orthogonalizing
the columns, now gives
\[
       |\det M|\le 2^D\,2^{O(n)o(D)}2^{-n(D-o(D))}=o(1).
\]
This contradiction proves monotonicity of the ranks, including
the exclusion of zero supply for a nonzero target. Grouping to a
single party thus also preserves the comparison with the usual
one-party order.

\smallhead{Full direct sums}
Suppose $X\le_M Y$ and fix $U$ on the same party set.
We may normalize the summands independently, since rescaling
one block of a direct sum is a rational change of basis at one
party. Take integral representatives, with $Y$ nonzero and its
entries relatively prime. A fixed number $R$ of copies of $Y$
gives $X$ by integral local maps.
Indeed coordinate projections select individual entries and a
Bézout combination gives the unit. Use one such construction per
coordinate of $X$, multiplying by that entry and mapping to the
desired basis vector. In $(Y\oplus U)^n$ the word blocks are
locally distinguishable. Within a word with $j$ occurrences of
$Y$, if $j\le\theta n$ use the exact integral construction on
$R^j$ copies. Choose $\theta>0$ so that $\theta\log R<\epsilon$.
For $j>\theta n$ use the test at power $j$ with copy rate
$\epsilon$ and a fixed accuracy large enough to give the prescribed
rate $c$ at power $n$, even after multiplying by the entries of
$U^{n-j}$. The maps are block diagonal across the words, so the
same copies serve all words and the errors are on disjoint blocks.
This proves $X\oplus U\le_MY\oplus U$. The zero case follows
from the flattening argument. All claims about the preorder now
hold. Its spectrum is cut out of the compact ordinary spectrum by
closed inequalities.

\smallhead{Absorbing copy factors}
The proofs of Lemmas~\ref{tensor:sp:cone} and~\ref{tensor:sp:strict} apply with
the new preorder. Their only order properties are compatibility
with both operations, the bounds by the unit and a diagonal,
and a monotone flattening rank. Suppose now the spectral
inequalities hold and $X,Y$ are nonzero. For any positive integer
$b$, the full double $2Y^b$ strictly dominates $X^b$ spectrally.
Thus for a constant $C_b$ and every $j\ge1$ we have
\[
             X^{bj}\le_M C_b 2^j Y^{bj}.
\]
Given $\epsilon,c$, choose $b$ large and then $j$ large so that
$\log(C_b 2^j)<\epsilon bj/3$. Fix $s_0=bj$ and write
$n=s_0 v+r$, $0\le r<s_0$. Apply this modular comparison at
power $v$, with copy rate $\epsilon s_0/3$ and accuracy rate
$(c+1)s_0$. Tensor with the exact integral construction of $X^r$
from at most $R^r$ copies of $Y^r$. The total multiplicity
is at most $2^{2\epsilon s_0 v/3}R^r\le 2^{\epsilon n}$ for
large $n$. The residual factors are fixed in size and integral,
so both errors have the required rates and all map heights are
$O(n)$. This gives \eqref{tensor:mp:def}. Zero tensors are covered by
the rank argument or the zero restriction.
\end{proof}

We will also use an even integer radix $D$. Suppose the same
test works with the scales $D^{cn},D^{-cn}$ and entries in
$\Z[1/D]$ whose magnitudes are at most $D^{O(n)}$ and whose
denominators divide $D^{O(n)}$. Then $X\le_MY$.
Indeed take rate $c+1$ and round the resulting maps to binary
fractional places as above, retaining the original high error.
That error is divisible by $2^{cn}$ and the new rounding error
is at most $2^{-(c+1)n}$ for sufficiently many $O(n)$ places.

\subsection{Inserting a modular midpoint}
A \emph{modular spectral space} has compatible logarithmic values
as in Section~\ref{tensor:sp:widths} over $\Q$, with every normalized point
modular. In binary units the normalization on $B$ has width
$H(\Delta_B(2))$. Lemmas~\ref{tensor:sp:scale} and~\ref{tensor:sp:limit} apply
with this additional condition. In fact adjoining trivial parties
preserves the comparison, so restriction to a subset retains
modular monotonicity. Merging coincident sites is compatible with
it by grouping and \eqref{tensor:sp:travel}. All modular inequalities
survive limits at positive limiting width, and at zero width
nonzero tensors have zero log value.

\begin{lemma}\label{tensor:mp:geodesic}
Every finite modular spectral space has a complete geodesic
modular extension preserving all old values. In particular there
is a modular spectral line.
\end{lemma}
\begin{proof}
Apply the midpoint criterion \eqref{tensor:eq:midcond} with $\mathcal K$
the modular points on the enlarged set. The criterion is unchanged
in binary units. Lemma~\ref{tensor:mp:order} gives $L^2\le_M U^2Z^{2k}$
under its premise. We claim
\[
                    L^2\le_M U^2P^k \quad\text{on }B .
\]
In each copy of a test at power $n$ the map at $p$ is a covector.
Use \eqref{tensor:eq:midreplace} with $r=kn$ and tensor the resulting maps
with the identities on $U^{2n}$ before applying the old maps.
The composed maps remain dyadic of height $O(n)$, since each entry
sums at most exponentially many products of boundedly many entries
of height $O(n)$, with a common power-of-two denominator of height
$O(n)$. This reproduces the same approximant with identical errors
and copy count. Applying $H$ proves \eqref{tensor:eq:midcond}.

The finite-stage construction and completion in Lemma~\ref{tensor:gm:extension}
now apply verbatim, preserving modularity.
Starting with
the two-point flattening rank gives a unit segment. Dilate about
its midpoint by factors tending to infinity and take a pointed
ultralimit. The limiting segment coordinates exhaust a real line,
whose restricted prices are modular as required.
\end{proof}

\subsection{The planar case and the rank obstruction}\label{tensor:mp:goal}
\begin{theorem}[Modular plane]\label{tensor:mp:flat}
There is a modular spectral space isometric to the Euclidean plane.
\end{theorem}
We argue by contradiction
until the end of this appendix, following the finite
compression argument of \cite[Part III]{ATG} with one rail direction.
In the absence of a modular plane, every finite modular distance
array is realized in a real tree. To see this, apply Lemmas~\ref{tensor:mp:geodesic} and~\ref{tensor:gm:curvature}.
If a triangle is not a tripod, remove the maximal common
initial subsegments at its three vertices. The intersection
of two incident sides is a closed initial segment by uniqueness
of geodesics. If two such segments on the same side met, their
common point would belong to all three sides and the triangle
would be a tripod. Thus the remaining sides form a triangle
meeting only at its corners. At an interior point $p$ of one side $xy$, take a pointed
limit along dilations tending to infinity. By Lemma~\ref{tensor:gm:curvature}
the rays towards $x$ and the third vertex $z$ span a Euclidean
sector, and likewise for $y,z$. If either sector has interior, take a disk about an interior
point, dilate by factors tending to infinity and take a pointed
ultralimit. Every fixed Euclidean ball about the center then fits
in the dilated disk. Their compatible inclusions give an entire
plane with modular prices by Lemma~\ref{tensor:sp:limit} and the closure
of the modular inequalities. If both sectors are collinear,
parametrize the three rays by arc length. Two collinear rays
from the same point either coincide or are opposite. The rays
to $x,y$ are opposite, so the ray to $z$ is opposite to at least
one of them, say the ray to $x$.
By convexity $d([p,x]_t,[p,z]_t)/t$ is nondecreasing. Its limit
as $t\downarrow0$ already equals $d(p,x)+d(p,z)$. Thus $xz$
contains $p$ by uniqueness, a contradiction. Hence every triangle
is a tripod, which is the defining property of a real tree here.

This information will compress a calculation reproducing an
identity matrix. We first record the obstruction.
\begin{lemma}\label{tensor:mp:rank}
For positive integers $E\to\infty$ put $r=2^E$ and let $B$
be a nonnegative integer, allowed to depend on $E$. If
\[
 I_r=Z+G+L,\qquad Z\in2^{-B}\Z,\quad G\in 2^{4E}\Z,\quad
 |L|\le 2^{-4E}
\]
entrywise, with $B\le E^{1+o(1)}$, then
$\log\operatorname{rank}Z\ge E-o(E)$.
\end{lemma}
\begin{proof}
The operator norm of $L$ is at most $2^{-3E}$. Thus $I-L$ has
nonzero determinant of absolute value at most $(1+2^{-3E})^r$.
In the determinant expansion of $Z+G$ at most
$R=\operatorname{rank} Z$ rows in a nonvanishing term come from
$Z$, so the determinant is a multiple of $2^{4E(r-R)-BR}$.
The two bounds give $R\ge r(4E-o(1))/(4E+B)$, as required.
\end{proof}
\subsection{The parameters of the compression argument}
A trivalent program is a contraction of tensors of arity at most
three with binary indices and entries $0,1,-1$. Its open indices
are called pins. For fixed pins the value is the signed count of
internal bit assignments with nonzero weight. A deterministic
Boolean circuit has such a realization, using a local truth table
for each gate and trees of copies. Every valid computation has
one internal assignment. Guess bits are summed freely, rejection
has weight zero and an emitted negative sign has weight $-1$.
Fix unused bits to zero. A dyadic sum of such contractions uses
a descriptor to select settings and an integer exponent $j$
multiplying a term by $2^j$.

Take $h$ tending to infinity through powers of two. Put
\[
 V=2^h,\quad T=2^{(\log h)^4},\quad H=h^K,\quad P=V/h^A,
 \qquad e=TP,\qquad p=P/64,\qquad E=Tp .
\]
Here $K,A$ are fixed positive integers. An elementary factor has
size at most $V$ and $P$ pins. Mark $p$ disjoint pairs of its pins
as rails. Each pair will eventually carry an identity between a
row and a column. Use $T$ independent copies, with joint tensor $R$.
Thus $e=64E=2^{h+o(h)}$. In a replicated program a base vertex
stands for $H$ identical instructions on lanes indexed by binary
strings of length $\log H$. A base edge pairs the lanes at its two
ends by a fixed exclusive-or displacement. The table may depend on
the lane if computable in $h^{O(1)}$ time from the lane and an
$O(h)$-bit base record. We call such polynomial costs \emph{basic}
when the exponent is independent of $K,A$ and of the fixed
precision constants. Thresholds for $h$ and multiplicative constants
may depend on them. Program size counts all lanes and incidences.
We use the same terminology for a varying power-of-two lane count.

\begin{theorem}[Acceleration if the plane is absent]\label{tensor:mp:accelerate}
For $\epsilon>0$, all sufficiently large fixed $K$, each fixed
$A\ge1$ and all large $h$, $R$ admits a replacement $\widehat R$
on its pins with the following properties.
\begin{enumerate}
\item For every fixing of the nonrail pins,
$R-\widehat R=C+G+L$, where $C$ is a dyadic matrix with
denominators at most $2^{eh^{O(1)}}$ and
$2\log\operatorname{rank}C\le(2-d_*)E$ for a fixed $d_*>0$.
The zero matrix is allowed. Entrywise
$G\in2^{1000E}\Z$ and $|L|\le2^{-1000E}$.
\item $\widehat R$ is a dyadic sum over valid descriptors $\theta$
with $|j(\theta)|\le V^3$. One fixed trivalent program of size
at most $eh^\epsilon$ runs at the settings for $\theta$, using $H$
replicas with identical tables and grouping corresponding pins
in bundles across each $H$ factors. Descriptors, settings with
padding, and Boolean circuits for validity, exponent and settings
have size $V^{o(1)}$. The circuits and the program may depend on
the elementary factor.
\end{enumerate}
\end{theorem}
Here $2\log\operatorname{rank}$ is exactly the log value on the
two points $-1,1$. We first establish the finite substitutions
used to prove this theorem.

The role of the two error terms is worth emphasizing.  In a
contraction a large integral multiple of a power of two can be
multiplied by a dyadic denominator.  An error small in absolute
value can be repeated over many internal assignments.  We therefore
first bound the number of paths, then choose the accuracy at the
real place, and only then choose the divisibility.  At a replacement
step both estimates are made on the full sum with the current
outer scalars included.

\smallhead{Checking a computation}
A bounded signed computation on a random-access machine uses fixed
length words for instructions, addresses, guesses, clocks and
arithmetic. Each step reads or writes a bounded number of words
and may guess a word or change the sign. Include program fetches.
To verify $N$ accesses guess the trace, enforce each transition
and give each access a record with address, timestamp and before
and after words. Reads preserve the word. Sort lexicographically
by address and then time, verify initial contents on the first
record at each address and require successive words to match.
Inactive steps have unique padding. These checks yield one valid
trace per accepting computation. For $w$-bit words supporting the
timestamps the bit cost is $N\operatorname{poly}(w)$, plus input
and output checks, by bitonic sorting as explained below.
The next two lemmas give the substitutions of
\cite[Lemma 5.10 and Corollary 5.11]{ATG} with separate bounds
on the two errors.
\begin{lemma}[Wire substitutions]\label{tensor:mp:templates}
Let $X,Y_1,\ldots,Y_t$ be fixed products of binary wires on the
same parties with $F(X)\le\max_i F(Y_i)$ at every modular point.
There is an integer $M$ depending only on these products such that
for $0<\delta\le1$ and positive integers $c_L,c_H$ the following
holds at every sufficiently large integer $m$.
Write $X^m=Z+G+L$ with the following terms.
\begin{itemize}
\item $Z$ is a sum of at most $2^{\delta m}$ local images of
products of at most $m$ alternatives $Y_i$. The maps have entries
$0,\pm1$, and each image carries a scalar $2^l$ with
$-(c_L+M)m\le l<c_Hm$.
\item Entrywise $G\in2^{c_Hm}\Z$ and $|L|\le2^{-c_Lm}$.
Each is a sum of at most $2^{Mm}$ pure tensors with entries
$0,\pm1$ in the factors, times scalar powers of two. For $G$
the exponents lie in $[c_Hm,(c_H+M)m]$, for $L$ in
$[-(c_L+M)m,-c_Lm]$.
\end{itemize}
\end{lemma}
\begin{proof}
By Lemma~\ref{tensor:mp:order}, $X^b\le_M\bigoplus_i Y_i^b$ for any $b$.
Take $b$ large with $\log(2t)/b<\delta$. Use this comparison at
power $k=\lfloor m/b\rfloor$ with copy rate one and both accuracies
at least $(1+\max(c_L,c_H))m$ bits after allowing for the bounded
remainder. Indeed the accuracy rate in \eqref{tensor:mp:def} may be any
fixed integer greater than $b(1+\max(c_L,c_H))$. The $2^k$
allowed copies with $t^k$ word blocks each involve $bk\le m$
supply factors per block. Express the residual $X^{m-bk}$
as a bounded sum of coordinate tensors. Expanding each
local map by signed binary places gives only polynomially many
additional choices per word, since the maps have linear height
and their number is fixed. Before the scalar each resulting entry
is bounded by $2^{M_0m}$, counting all assignments to supply wires.
Choose $M>\max(M_0+3,\log D_X+2)$, where $D_X$ counts all entries of
$X$. Move exponents $\ge c_Hm$ into $G$ and those $<-(c_L+M)m$
into $L$. The latter add at most $2^{(\delta+M_0-c_L-M)m}$ per
entry. The remaining $Z$ has denominator at most $2^{(c_L+M)m}$,
hence so does $L$. Also $|G|\le2^{(c_H+M)m}$. Reexpand each error
entry in binary, using at most $D_X^m(Mm+1)$ coordinate terms.
\end{proof}

\begin{lemma}[Precision for a simultaneous substitution]\label{tensor:mp:digits}
In a dyadic sum of integral contractions choose occurrences of
$X_i^{m_i}$ as above from a fixed finite list. Suppose
$\sum_i m_i\le bU$ per term and that on cutting all chosen wires
the sum of absolute path weights per entry, over settings and cut
indices but without the powers $2^j$, is at most $2^{bU}$.
Let $U\ge1$, $1\le z\le bU$ integral. Discard outer exponents outside
$[-z-(b+2)U,z)$. In the substitutions allow at most $\delta U$
total width in high corrections and separately in low corrections.
Here widths are $m_i$ or $q_i m_i$ for fixed positive weights
on the list. With sufficiently high fixed accuracies the error
is a multiple of $2^z$ plus an error of magnitude at most $2^{-z}$
per entry. Surviving exponents are $O(U)$ in magnitude.
\end{lemma}
\begin{proof}
Outer truncation costs a multiple of $2^z$ and at most $2^{-z-1}$
absolutely. First group by the set of low corrections, leaving the
other factors as $Z_i+G_i=X_i^{m_i}-L_i$, of magnitude at most two.
Set $q_*=\max(\{1\}\cup\{q_i\})$, using weight one for
unweighted occurrences. There are at most $bU$ occurrences,
and an excessive low set has $\sum_{i\text{ low}}m_i>\delta U/q_*$.
Thus the discarded entries before contraction are
at most $2^{2bU-c_L\delta U/q_*}$ including the number of sets.
After the outside paths and scalars the logarithm of this bound is
at most $3bU+z-c_L\delta U/q_*\le -z-1$ when
$c_L\delta/q_*\ge5b+1$. Only now expand the surviving factors
$Z_i+G_i$. For a term with excessive high corrections the
exponent of divisibility, allowing for every denominator and the
smallest retained outer exponent, is at least
\[
  c_H\delta U/q_*-(c_L+M)bU-z-(b+2)U\ \ge\ z
\]
when $c_H\delta/q_*\ge(c_L+M)b+3b+2$. Here $M$ is the largest
constant for the finite list. Summation over any number of
integral paths preserves divisibility. The last assertion follows
by summing the individual exponent bounds.
\end{proof}

\subsection{Compression of the internal wires}\label{tensor:mp:compression}
Here and in the remaining construction the term \emph{setting}
includes all discrete choices for a summand. We separate choices
whose descriptions can be processed globally from longer lists
which must be checked by the computation itself.

Group disjoint components into $V^{o(1)}$ graph blocks. Block $i$
has $s_i\ge V^{.9}$ base vertices of valence at most four, $H$ lanes,
$S_i=Hs_i$, $F_i\le4S_i$ open bits and tensor $N_i$.
The initial tables have entries in $\{0,1,-1\}$ and the lane
translations and table descriptions are as above. We may pad
by isolated scalar vertices. Put
\[
 S=\sum S_i\le V^{1.2},\qquad \beta=.05,\qquad
 U_0=2^{\lfloor\beta\log h\rfloor},\qquad Q=H/U_0 .
\]
An open base leg consists of $U_0$ intervals of $Q$ consecutive
lane bits. A task is a signed computation on $O(\log h)$-bit words,
reading its header, open intervals and messages. A message is a bit
string shared with another task, summed in the contraction. Its
two ends are called ports. A common dictionary of $V^{o(1)}$ bits
allows ternary lookups on keys up to $h^{.8}$ bits, at one step
per key bit.

\begin{lemma}[Compression]\label{tensor:mp:compressor}
There are $0<a<.001$ and $C_S\in\Z_{>0}$ such that, for sufficiently
large fixed $K$, the following holds. Set
\[
 X_0=C_SS,\quad X_*=2^{-N}X_0,\quad
 1\le N\le a\log h,\qquad h\le z\le c_zX_*,
\]
with integers $N,z$ and fixed $c_z$. Allow $V^{o(1)}$ exterior bits
$\eta$, integer exponents $|j(\eta)|\le V^4$ and linear maps
$\mathcal L_\eta$ summing at most $2^{o(X_*)}$ signed entries per
output. One can replace
\[
 \sum_\eta 2^{j(\eta)}\mathcal L_\eta(\bigotimes_i N_i)
 \quad\text{by}\quad
 \sum_{\eta,\xi,(\tau_i)} 2^{j'}\mathcal L_\eta(\bigotimes_i N'_i)
\]
where $N'_i$ is a task network with the original open arguments.
The sum uses settings passing the public checks below.
\begin{enumerate}
\item Errors per entry belong to $2^z\Z+[-2^{-z},2^{-z}]$.
The new exponents obey $|j'|\le Sh$ and there are at most
$2^{X_*+o(X_*)}$ surviving signed paths per entry over all settings.
\item Message lengths $W_i$, counting each shared bit once, satisfy
$\sum W_i\le X_*+Sh^{-.01}$ and $W_i\le S_i h^{O(1)}$.
Intervals at the same vertex with the same interval number go to
one task intact. Work bounds are $Hh^{O(1)}$ per task and
$S_i h^{O(1)}$ per block, improved for common tables on each base's
replicas to
\[
              (F_i+W_i+S_i h^{-.04})(\log h)^{O(1)}
\]
per block. Polynomial overheads, header lengths and numbers of
ports per task are basic.
\item Given $j(\eta)$, the global report $\xi$ determines $j'$, all
$W_i$ and their global checks in $V^{o(1)}$ bits and work. Block $i$
uses $s_i h^{O(1)}$ bits and work with basic overhead for fixed data,
local reports $\tau_i$, their checks and plans specifying headers,
connections, message lengths, interval assignments, orders and
work limits. Resource bounds hold on passing the applicable public
checks even when tasks reject. Procedures are uniform with
$V^{o(1)}$ common advice depending on parameters and sizes.
\end{enumerate}
\end{lemma}

\begin{proof}
We first prove the width bound, followed by accuracy and then the
implementation. Constants called structural may depend on fixed
graphs, degrees and chosen strict margins but are independent of
accuracy, the fixed template size $m$ and the growing parameters.

\smallhead{From distances to widths}
For demand edges with rational masses $p_e>0$ put
$\|b\|_p^2=\sum b_e^2/p_e$. Use masses $q_e$ for a connected
supply graph on the same vertices. Suppose on every modular
distance array
\[
                  \sum p_ed_e^2\le J\sum q_ed_e^2.
\]
For fixed $J'>J$ a substitution of integral demand widths $b$
gives supply widths $w$ in each retained term satisfying
\begin{equation}\label{tensor:mp:energy}
       \|w\|_q^2\le J'\|b\|_p^2+O(m^2+f^2),\qquad
       0\le f\le m+\|b\|_p ,
\end{equation}
where $f$ is the total corrected template width.
Indeed choose $\sqrt J<\lambda<\lambda'<\sqrt{J'}$. Round
nonnegative $p$-unit vectors up on a fixed rational grid so that
the rounded $v$ still satisfy
$\sqrt J\|v\|_p\le\lambda-2\epsilon$ for a fixed $\epsilon>0$.
With $t=(\sum q_ed_e^2)^{1/2}$ the demand value $v\cdot d$ is at
most $(\lambda-2\epsilon)t$. A finite rational $\epsilon$-net of
the positive $q$-ball of radius $\lambda$ contains a supply $u$
with $u\cdot d\ge(\lambda-\epsilon)t$, by the dual norm formula.
Clear all denominators by $\mathfrak d$. For $m$ a large fixed
multiple of $\mathfrak d$, Lemma~\ref{tensor:mp:templates} at power
$m/\mathfrak d$ gives the demand $mv$ with ordinary supply norm at
most $\lambda m$ per term. The ordinary terms and two correction
flags can be indexed in $s$ bits with
$\lambda+(s/m)\|\mathbf1\|_q\le\lambda'$, by choosing the
copy rate small. A corrected choice uses no supply except its
selector and $O(m)$ further bits for its coordinate term.

Use $\lceil\|b\|_p/m\rceil$ copies of the rounded direction, fixing
surplus demand bits to zero at both ends. For $b=0$ use nothing.
For each occurrence report the histogram of choices, distinguishing
all coordinate terms. This fixes exponents, widths, and $f$ counting
$m$ for each correction. Carry the entire ordered selector record
on every supply edge followed by that edge's data. Require equality
of all incident records, validity and the specified histogram locally.
Connectivity gives precisely one witness per order, and the histogram
fixes how many extra bits to read. The scalar is taken once outside.
Thus $\|w\|_q\le\lambda'(\|b\|_p+m)+O(f)$, proving
\eqref{tensor:mp:energy} by the strict margin. For widths polynomial in $h$
each histogram has $O(\log h)$ bits as there are fixed finitely many
types. Computing widths and tests, including rational squared
comparisons for grid choices, uses $(\log h)^{O(1)}$ bit operations.

All template choices here use the fixed \emph{relative} masses.
If demand and supply masses are both multiplied by $p_0$, the
templates and correction counts remain unchanged. The two
energies and the additive error in \eqref{tensor:mp:energy} are all
divided by $p_0$. This distinction keeps the list of templates
independent of the growing graph.
\smallhead{A step decreasing energy}
Use a directed loopless base multigraph with $d$ numbered slots
in each direction per base, $d$ a power of two. A position is a
base and a current lane. At $n$ positions use mass $p_0=1/(nd)$
per actual arc of width $b_e$. Over the entire disjoint union put
\[
 Y^2=nd\sum b_e^2,\qquad
 \ell(x)=m+\sum_{e\ni x} b_e .
\]
Exclude open bits and bits already set aside. Write $M_1$ for
the largest base mean of $\ell$ over lanes, and $M_2$ for the
root mean square over positions.

Use the six vertices $A,B,C,D,M,N$ of \cite[Lemma 12.2]{Geom},
with demands $AB,CD$ of relative masses $1/3,1$ and supply groups
\[
 (AC,AM,CM,DN),\quad (BC,BN,CN,DM)
 \qquad\text{each of masses }\quad
 \tfrac{16}{31}(\tfrac12,\tfrac14,\tfrac56,1).
\]
Here $J=31/16$ works. Write $UV$ for a distance. If $U,V$ divide
$CM,CN$ one third of the way from $C$, the squared geodesic
inequality gives
$\frac12 AC^2+\frac14 AM^2\ge\frac34 AU^2+\frac16 CM^2$,
and similarly for $B,V,N$. Thus $J$ times the supply sum of
weighted squares is at least
\[
 \tfrac34(AU^2+BV^2)+CM^2+CN^2+DM^2+DN^2
 \ \ge\ \tfrac34(AU^2+BV^2)+CD^2+MN^2,
\]
by taking the midpoint of $MN$. Now $AB\le AU+BV+MN/3$ and
$4/3+4/3+1/9<3$, proving the claim by Cauchy--Schwarz.

Here are the placements, including the slot counts needed to repeat
the step \cite[Lemma 13.2]{Geom}. Greedily color the base graph
with $2d+1$ colors. Use lane coordinates $(U,i,j,g)$ with one bit
in $U$ per color, $i$ an outgoing slot, $j$ a binary tag of fixed
order $J_0$ and $g$ the remaining lane. Put
$K_d=2^{2d+1}d$ and $Q_d=3K_d/4$. Call the position thick if its
own color bit is one. On each base arc with source $j,g$ fixed,
the endpoint colors use independent bits despite displacement,
so each pair of types occurs $K_d/4$ times and the tests are
independent of the slot coordinate. Merge thick positions at each
$(x,j,g)$, with new base $(x,j)$, to give $n'=n/K_d$ positions.
The thick--thick fields form the bundle $AB$ on that arc.
For every other field choose a thin end as $C$, taking the source
for a thin--thin field, and use the other end as $D$.

Assign each thin position $(x,U,i,j,g)$ to the bundle starting
at $(x,j+\phi_x,g)$ on outgoing arc $i$. Its entire table follows
this assignment, including when it plays $D$ elsewhere. Per bundle
there are $Q_d$ fields $CD$, since the $d$ outgoing slots contribute
$d K_d/(2d)$ and the incoming thick sources contribute $d K_d/(4d)$.
To separate roles, let $L_x$ consist of zero and the outgoing tag
displacements. For either orientation of an incidence $xy$ of tag
displacement $\tau$ impose
\[
 \phi_x\notin\tau+L_x,\qquad
 \phi_x+\phi_y\notin\tau+L_x+L_y.
\]
Greedy assignment works with any power of two
$J_0>2d[(d+1)+(d+1)^2]$. It prevents the tag of the image $D^*$
of $D$, whether thick or thin, from coinciding with the tags of
$A$ or $B$.

Concatenate each bundle and divide its bits evenly into $Q_d$
pieces paired with the $CD$ fields. Relative masses are multiplied
by $p_0$. Since $Q_d/3=K_d/4$, Cauchy--Schwarz bounds the demand
energy by $Y^2+O(n^2)$ including rounding. Indeed dividing $b$
evenly into $s$ integer parts gives sum of squares at most
$b^2/s+s/4$. Apply \eqref{tensor:mp:energy} with $31/16<J'_{\rm s}<2$.
In placement one put each thin position at its assigned $A$,
and put $M$ at $A$, $N$ at $D^*$. This makes the first supply
group local. Placement two puts the thin position at $B$, $N$
at $B$ and $M$ at $D^*$, making the other group local. Choose
the smaller retained total energy over the whole disjoint union,
with deterministic tie breaking. This costs at most half the
supply energy because the histograms fix both alternatives
before the placements. In particular this optimization
changes no coefficient. For each fixed histogram the two
placements evaluate the same sum over orders of the selectors,
since only the order of contraction of internal indices changes.
In the first placement the four surviving types join respectively
$B$ to $A$, $B$ to $D^*$, $A$ to $D^*$ and $D^*$ to $A$.
The second placement interchanges the roles of the supply groups.

Every new position occurs $dQ_d$ times in each role $A,B,D^*$.
For the first two count starting and ending bundles. For $D^*$
the mixed fields contribute $dK_d/2$ thick ends. The thin--thin
destinations contribute $dK_d/4$ uniformly over tags and slots.
In placement one their tags are permuted, and in placement two
each of $d$ incoming bundles brings $K_d/4$ such destinations
with uniquely determined preimage tags and lanes.

Here is the count in coordinates. Use addition of binary vectors
for tag and lane displacements. Fix a source base $x$, a slot $i$,
and the tag and remaining lane of its assigned bundle. The old
tag and remaining lane of each assigned thin position are forced.
There are $K_d/(2d)$ choices of its color vector $U$. Each has
$d$ outgoing fields with this thin end as $C$. For each of the
$d$ incoming incidences, precisely $K_d/(4d)$ choices have the
opposite end thick and $K_d/(4d)$ have it thin. This follows by
fixing two different color bits of $U$, since a displacement only
flips prescribed bits. Thus $3K_d/4$ fields use these positions
as $C$, and $K_d/4$ use them as a thin $D$. Sending the latter
to the start or end of the assigned bundle gives $dK_d/4$ at
each destination, since the incoming and outgoing tag and lane
translations are bijections. For a $CD$ incidence of displacement
$\tau$ out of a thin $C$ at tag $j$, the possible destination
tags for $C$ belong to $j+\phi_x+L_x$. A thick $D$ stays at
$j+\tau$, and a thin $D$ goes to $j+\tau+\phi_y+L_y$.
The two exclusions above separate these sets. Thus every split
supply arc joins distinct bases, also before the empty slots are
added.

Choose a sufficiently large fixed power of two $d'$ and use mass
$p'=1/(n'd')$. For each surviving type $e$ split its field into
$\lfloor p_0q_e/p'\rfloor$ nearly equal arcs of mass $p'$,
oriented in fixed role order. The counts in each direction agree
and are at most $dQ_d(4/3)p_0/p'=d'$ by the role counts. Fill
the common deficit by empty arcs to the cyclically next tag.
Keep a mass fraction $1-\delta_0$ on every type by taking $d'$
large, with $\rho=J'_{\rm s}/(2(1-\delta_0))<1$. Rounding adds
$O(n^2)$ as before. Hence
\begin{equation}\label{tensor:mp:shrink}
     (Y')^2\le\rho Y^2+O\left(n^2m^2+n\sum f^2\right).
\end{equation}
The new slots are independent of widths. Indeed, before
the final rounding there are $ndQ_d/K_d$ six-vertex diagrams.
Summing their additive errors costs
$O(p_0^{-1}(nm^2+\sum f^2))$. For each split field of length $u$
on $k$ new arcs the energy is bounded by
$u^2/(kp')+k/(4p')$, with $kp'\ge(1-\delta_0)p_0q_e$.
Thus the total rounding charge is $O(n^2)$, and the factor on
the old energy is $J'_{\rm s}/(2(1-\delta_0))$. Sort their identifiers
by the $CD$ field, surviving type and parallel index with lanes
relative to the position being numbered. All assignments then
commute with translations in $g$. They require only fixed length
lists after the greedy scans and can be made without enumerating
the remaining lanes.
\smallhead{Returning to a bounded degree}
For trees the following elementary graph construction suffices.
At every sufficiently large power-of-two order $D_0$ there is a
connected loopless symmetric directed multigraph of fixed degree
$d_H=64$ such that for any assignment of its vertices to a tree
\begin{equation}\label{tensor:mp:ports}
 \frac1{D_0^2}\sum_{u,v}d(u,v)^2
 \le\frac{\gamma_H}{D_0d_H}\sum_{(u,v)\ {\rm arc}}d(u,v)^2
\end{equation}
with an absolute $\gamma_H$. Take $32$ independent permutations
and their inverses. For a fixed $s$-set with $s\le D_0/2$, the
probability of fewer than $2s$ outgoing arcs among the original
permutations is at most
$\binom{32s}{2s}(s/D_0)^{30s}$, by exposing prescribed images
without replacement. Multiplying by $\binom{D_0}{s}$ gives at
most $[3(48)^2(s/D_0)^{29}]^s$, summable with total tending to
zero. By inclusion-exclusion the probability all permutations
are derangements is at least $(1/3)^{32}$. Thus one can have
both the expansion and no loops.

For a nonnegative function $g$ supported on at most half the
vertices, integrating boundary sizes over levels of $g^2$ gives
$\sum_{\rm arc}|g(u)^2-g(v)^2|\ge 2\sum_u g(u)^2$.
Cauchy--Schwarz and regularity give
$\sum g^2\le d_H\sum_{\rm arc}(g(u)-g(v))^2$.
In the finite tree spanned by the images, choose a point $o$
minimizing the sum of distances. Each component off $o$ contains
at most half the images, by the one-sided derivative along its
first edge. Apply the estimate to distance from $o$ on each
component extended by zero. The squared differences sum on an
arc to at most $d(u,v)^2$. Bounding pairwise squared distances
by twice the sum of squared distances to $o$ proves
\eqref{tensor:mp:ports}, for instance with $\gamma_H=4d_H^2$.

Fix a power of two $d_0\ge\max(4,d_H+1)$. At current degree $D_0$
convert $\log D_0$ high lane bits to port numbers, retaining $n$
positions. On an old base arc at each remaining lane concatenate
its $D_0$ fields in source order on one arc between ports given
by the two slot numbers. At mass $p'=D_0p_0/d_0$ this costs at
most $d_0Y^2$ by Cauchy--Schwarz. At either end, connect the
old arguments at port $u$ to their segments at slot port $v$.
Ties with $u=v$ are local. The others give two copies of all ordered
pairs at each port group, with total energy at most $2Y^2$ at
mass $p_0$. Supply these by \eqref{tensor:mp:ports} at mass $p'$,
using \eqref{tensor:mp:energy} with $J=2\gamma_Hd_0/d_H$ and fixed
$J'_{\rm f}>J$. One concatenation slot and $d_H$ graph slots
fit in $d_0$ in both directions. Pad by empty arcs to the next
port. This gives \eqref{tensor:mp:shrink} with factor $d_0+2J'_{\rm f}$
instead of $\rho$.

First fix enough shrinking steps that $\rho$ raised to their count
times this last factor is at most $1/4$. Then choose their degrees
successively, ending at an available $D_0$. These steps followed
by degree restoration constitute a compression block. Repeat it
$r$ times for a fixed integer $r$. For a structural $A_r$, with
primes denoting the result,
\begin{align}
 Y'&\le 2^{-r}Y+A_r(nm+\sqrt{n\sum f^2}),\label{tensor:mp:dose}\\
 M'_j&\le A_r M_j\ (j=1,2),\qquad \ell'_{\max}\le A_r\ell_{\max},
 \nonumber\\
 \sum(f-A_r U)_+^2&\le A_r\sum_x(\ell(x)-U)_+^2\qquad(U\ge m).
 \nonumber
\end{align}
The first estimate follows by composition, with position counts
decreasing. For the others, each new load, field length and
correction count is bounded by a fixed multiple of $m$ plus the
sum of loads on a bounded list of old positions. Each old position
occurs a bounded number of times by the slot assignments, also
after any fixed number of compositions. Use Cauchy--Schwarz,
replacing old loads by $U+(\ell-U)_+$ for the last bound.
For the mean on one base, the contributors range over translated
slices with only boundedly many bits fixed, of mean at most a
fixed multiple of the original base mean by nonnegativity.
\smallhead{Repacking}
A round begins at degree $d_0$ with a reference $X$ and
\begin{equation}\label{tensor:mp:mix}
       \sum\ell\le X,\qquad M_1,M_2\le Dx,\qquad x=X/n\ge m .
\end{equation}
Here $D\ge1$ is fixed later. Repack first, then perform $r$
compression blocks. Repacking is necessary since the error bound
controls $\sum f$ whereas \eqref{tensor:mp:dose} needs $\sum f^2$.
Only the high part of a lane address can be consumed. Its cardinality
$H_{\rm hi}$ is at least a fixed power of two $R\ge\max(2,D^2)$
throughout, as checked below. For fixed high part the low indices
are called one coset.

At base $v$ let $\mu_v,a_v$ be lane averages of $\ell,\ell^2$.
Using undirected base graph distances, put
\[
 \nu_v=\max\{x,\max_u (4d_0)^{-\operatorname{dist}(u,v)}\mu_u\},
 \qquad t_v=2^{\lfloor\log(Rx/\nu_v)\rfloor}.
\]
Thus $1\le t_v\le R$, adjacent sizes differ by a factor at most
$8d_0$, and $t_v\mu_v\le Rx$. Only bounded distances matter by
$\mu_v\le Dx$. The bound $(2d_0)^j$ for the number of vertices
at distance $j$ gives $\sum_v\nu_v\le3x\,\#\{v\}$.
In new coordinates group together the $t_v$ lanes varying in the
first $\log t_v$ high bits only. Incorporate the remaining bits
of the first $\log R$ high bits into the new base address.
There are between $n/R$ and $6n/R$ groups.

Use a common change from new to old high and low coordinates
\[
               (g,l)\longmapsto (Ag+B,l+Mg)
\]
where $A\ne0,B$ are in the field of order $H_{\rm hi}$. For
existence, the roots of $z^{H_{\rm hi}}-z$ in a splitting field
in characteristic two are distinct by the derivative and form
a field by the power-of-two identity. Take $M$
from a fixed list of $O_R(\log H)$ binary linear maps satisfying
\[
 |\operatorname{avg}_M\chi(Mg')|\le1/R
\]
for each nonzero $g'$ and nontrivial low character $\chi$. Such
a list exists by choosing independent uniform maps. For each of
at most $H$ tests the signs are independent and unbiased, so the
failure probability for list length $L$ is at most
$2\exp(-L/(2R^2))$ by the exponential moment bound.

Call a base exceptional if the mean load on any slice specified
by the first $\log R$ new high bits exceeds $\mu_v+x$. For each
group $G$ at $v$ let $S_G$ be its total load. Uniform independent
choices of $A,B$ and the shear list index satisfy
\begin{align*}
 \mathbb E\frac{\#\{\text{exceptional bases}\}}{\#\{v\}}
   &\le D^2R^2/H_{\rm hi},\\
 \mathbb E \sum_{v,G}(S_G-t_v\mu_v)^2&\le 2nM_2^2 .
\end{align*}
Indeed distinct high indices sample old high indices uniformly
without replacement in pairs. A slice mean has variance at most
$a_vR/H_{\rm hi}$ by averaging first over low coordinates.
Chebyshev over the $R$ slices gives the first bound.
For the second, center at $\mu_v$. If $F_1,F_2$ are two resulting
rows on the low coordinates, character orthogonality gives
\[
 \operatorname{avg}_{l,M}F_1(l+Mg_1)F_2(l+Mg_2)
 =\sum_\chi \widehat F_1(\chi)\widehat F_2(\chi)
       \operatorname{avg}_M\chi(M(g_1+g_2)).
\]
For $g_1\ne g_2$ the constant term has nonpositive expectation
over $A,B$ since the centered row means sum to zero. The other
terms have expected absolute contribution at most $a_v/R$ by
Parseval and Cauchy--Schwarz. The mean square for a group,
averaged also over the low coordinate, is therefore bounded by
$(t_v+t_v(t_v-1)/R)a_v\le2t_va_v$. Choose the first transform
meeting both bounds with factor four slack, possible by Markov.

At every base arc incident to an exceptional base reserve a cut
for \emph{every} lane, even a lane of width zero. Keep the active
field as a shared argument summed later, forcing all unused bits
of the reserved cut to zero. A base arc exceptional at both ends
is cut just once. The reserved length per lane is specified below.
Thus the decision to reserve a cut uses only the announced base
statistics, independently of which lanes carry nonempty fields.
Move each group intact. In the new coordinates an old arc still
uses a translation since coordinate change is affine. A group
meets boundedly many groups across a base edge by comparability
of $t_v$. Bundle their intersections in source order using the
translated order at the other end. Use outgoing and incoming
trunks at each group with bounded trees of trivalent tables for
splitting and combining. Add empty reverse arcs and complete to
degree $d_0$ with empty arcs. For each deficit one may use a
directed triangle through two fresh bases and fill their remaining
slots by two-cycles between them. The auxiliary tables for empty
arcs have value one.

For adjacent bases $u,v$ the translated subspaces of sizes $t_u$
and $t_v$ vary in initial runs of the same coordinates. Translating
one group from $v$ gives precisely $\max(1,t_v/t_u)\le 8d_0$
nonempty intersections at $u$ on an uncut arc. The intersections
are independent of the remaining lane index. In particular the
trunk trees use $O_{d_0}(1)$ vertices per group, independently of
$R,D$. Each branching vertex receives and sends the same total
width, bounded by the incidence width of that group. Hence its
load including the fixed $m$ is at most $2S_G$. These facts keep
the constant $C_0$ independent of the later choice of $R$.

For the resulting quantities with bars there is a constant $C_0$
depending only on $d_0$ such that
\begin{align*}
 n/R\le\bar n&\le C_0n/R,\qquad
 \bar M_1,\bar M_2\le C_0 X/\bar n,\qquad
 \bar Y\le C_0 X,\\
 \bar\ell_{\max}&\le2R\ell_{\max},\quad
 \sum(\bar\ell-C_0Rx)_+^2\le C_0 nD^2 x^2 .
\end{align*}
Indeed each group produces a bounded number of positions with
load at most $2S_G$. On nonexceptional bases the chosen slices
bound the new base mean of $S_G$ by $t_v(\mu_v+x)\le2Rx$, while
exceptional bases have no active fields left. The centered square
bound gives the displayed tail since $t_v\mu_v\le Rx$. It implies
$\bar M_2=O(Rx)$ by $R\ge D^2$. Finally
$\bar Y\le\sqrt{d_0}\bar n\bar M_2$.
\smallhead{Iteration and precision}
At each substitution allow high and low corrected widths at most
$\delta X$ each, counting a template of multiplicity
$m/\mathfrak d$ with weight $\mathfrak d$. Put $F=\sum f$ over the
round, so $F=O_r(\delta X)$. Apply \eqref{tensor:mp:dose} after repacking
with threshold $C_0 Rx$. Since $f^2\le2uf+(f-u)_+^2$ for
$u=A_rC_0Rx$, this gives
\[
 \bar n\sum f^2\le B_r(XF+D^2X^2/R),\qquad
 \sum\ell'\le 2^{1-r}C_0X+
    O_r(X/R+\sqrt{XF}+DX/\sqrt R).
\]
The second bound uses $\sum\ell'\le mn'+2Y'$ and $nm\le X$.
All implied constants are independent of $D,R,\delta$. Choose
$r$ so the first term is at most $X/4$, then $D\ge2A_rC_0$,
then $R$ sufficiently large and finally $\delta$ small. In particular, if $C$ bounds
the constants in the last error term, one may impose
$C(1/R+D/\sqrt R)\le1/8$ first, followed by
$C\sqrt{F/X}\le1/8$ using $F=O_r(\delta X)$.
The load sum halves, $\bar n\le n$, and
$M'_j\le A_r C_0X/\bar n\le D(X/2)/n'$. This propagates
\eqref{tensor:mp:mix} with $X$ halved.

Initially bundle the bottom $\log w$ lane bits for
$w=2^{\lfloor.25\log h\rfloor}$ and use the leading $\log U_0$
bits as high bits. Within a bundle the old translations are
permutations of arguments. Subdivide loops by identities and
pad to degree $d_0$ as above. Initial loads are $O(w)$ for
large $h$ compared with fixed $m$, so a fixed $C_S$ works.
Each round consumes only boundedly many high bits. The number
of bases, maximal load and lengths of lists of contributing
old positions and fields increase by bounded factors. Choose
$\gamma=.002$ and then $a<.001$ small enough that through
$a\log h$ rounds each of these factors in total is smaller
than $h^\gamma$ with a power to spare, including the loss of
high indices. Consequently
\[
 H_{\rm hi}\ge h^{\beta-\gamma},\qquad
 \#\{\text{bases in block }i\}\le s_i h^\gamma,\qquad
 \ell_{\max}\le h^{.25+\gamma}.
\]
Thus all requested high bits exist. There are $O(S/w)$ positions.
Local contraction expressions trace back through at most $h^\gamma$
nodes each, counting unevaluated operations. Pad each cut field
to $\lceil h^{.25+\gamma}\rceil$ bits. The fraction of exceptional
bases is $O(1/H_{\rm hi})$ in each round, so total cut width is
\[
    O\left(N(S/w)h^{-\beta+\gamma}h^{.25+\gamma}\right)
                 \le Sh^{-.03}.
\]  Indeed, if a fraction $\alpha$ of bases is exceptional,
at most $2d_0\alpha$ times the number of positions require cut
fields, counting them in source orientation. This counts the
empty reservations as well. The exponent in the last estimate,
before the logarithmic factor and constant, is $-\beta+2\gamma
=-.046$.

Repacking keeps ternary tables. At each substitution fix the
histograms and placement, and absorb the local fields by summing
their bits. Only boundedly many fields of length
$O(h^{.25+\gamma})$ enter each resulting integer table $B$.
Use its exact expansion
\[
 B=\sum_{d\ge0}2^d B_d,\qquad
 B_d(v)=\operatorname{sgn}(B(v))\operatorname{bit}_d(|B(v)|).
\]
There are at most $\lceil h^{.3}\rceil$ levels. Choose one level
for the whole table in a summand, adding its exponent once.
This restores ternary tables.

Apply Lemma~\ref{tensor:mp:digits} at each substitution to the full
current expression with $U=X$ and accuracy exponent $2z$.
All internal widths, opened demand widths and template
multiplicities total $O(X)$ by the load bound, $mn\le X$ and
bounded incidence within the fixed round. Cut fields contribute
$o(X_*)$ bits and the signed sums outside cost $o(X_*)$ bits.
Earlier histories consist of $V^{o(1)}$ exterior bits and
$O(S/w)$ histograms or levels with $O(\log h)$ bits per substep,
through $O(\log h)$ substeps. Their total is $o(X_*)$. These choices
determine all placements and cuts, so the absolute path count in
the cut expression is at most $2^{bX}$ for a fixed sufficiently
large $b\ge2c_z$. Its choice is independent of accuracy and $m$,
since the history costs are lower order for any fixed templates.
Now choose the two accuracies and then a common large enough $m$.
By estimating the total expression after each replacement, errors
add without amplification. More explicitly, subtract consecutive
full sums and telescope. The high components still sum to a
multiple of $2^{2z}$, while the sum of the low components has
absolute value at most $O(\log h)2^{-2z}\le2^{-z}$.
Each new exponent is $O(S)$ before choosing levels, so even adding
$O((S/w)h^{.3})$ for levels gives $|j'|\le Sh$.
Final active widths sum to at most $X_*$. Including the histories,
cut fields and exterior sums gives at most $2^{X_*+o(X_*)}$ paths.
\smallhead{Reports and tasks}
Connections and message sizes must be chosen before reading any
lane data. We describe the witnesses which achieve this without
multiplying the number of paths. Public reports give load sums
and squared sums per base, and for every candidate affine change
give slice sums and squared centered group totals. There are
$O(h^{2\beta}\operatorname{polylog}h)$ candidates. Also report
population counts, both placement energies, both corrected widths,
histogram and level exponents, and total widths per arc bundle.
Global reports $\xi$ collect block totals or maxima, including
$W_i$. With $j(\eta)$ they determine all global decisions, the
exponent $j'$ and global checks. Use rational tolerances, fixed
tie rules and clear denominators. Totals fit in $O(h)$ bits.
This costs $V^{o(1)}$ bits and work since there are $V^{o(1)}$
blocks with basic numbers of global reports.

Local reports $\tau_i$ contain base statistics which must sum
or combine correctly into $\xi$. Issue plans by the unweighted
slot procedures and the deterministic choices based on these
reports. There are at most $s_i h^\gamma$ bases per phase, with
only basic lists of high indices, ancestors and transforms. Every
low coset moves by a known translation to one coset, also under
the shear. Several cosets may arrive together in fixed order.
The scans with bounded lists use $s_i h^{O(1)}$ work with basic
power, including all headers, connections and prescribed lengths.
Even sorting the base records by comparison at each phase costs
this much since their addresses have $O(h)$ bits.

The tasks check the reports against the actual data. Represent
each table by a tree whose leaves are the $w$-bundles, with local
displacements. A node records the operation, ordered inputs,
field slices, role, widths, ties, internal sums, histogram and digit
level as applicable. A cut records its exposed argument and forced
zero padding. Local identifiers suffice, so each of $O(h^\gamma)$
nodes needs only $(\log h)^{O(1)}$ lane-dependent bits.
Use tasks for cosets, grouped at a base when needed. For each
substitution read old widths, form demands, guess each histogram
once and check its counts. Scan bundles or port sets, using the
same subdivision origins at both ends. Send the widths and roles
to the new positions, gather and combine the trees and guess
each digit level once. Check every announced statistic where
computed. Use canonical padded records, verifying all copies
at the sender. These operations need bounded phases per substep.
Allow $O(h^{2\gamma}\operatorname{polylog}h)$ bits per record
and $O(h^{4\gamma}\operatorname{polylog}h)$ work per position,
enough even for quadratic joins. The tests of mixing add
$O(h^{2\beta}\operatorname{polylog}h)$ work per lane by indexed
scans of all transforms. For $L$ lanes at a base, verify
\[
 L\sum_G(S_G-t_v\mu_v)^2
    =L\sum_G S_G^2-t_v(\sum_x\ell(x))^2.
\]
These integers fit in $O(\log h)$ bits as $L\le H=h^K$.
Public checks handle the global comparisons, including $X/n$.

To specify the verification order, use a computation at each base
for all its lanes in a phase. For each fixed transform the phase
computes its statistics by looking up the transformed lane indices
in that array. The globally chosen transform and placement are
already in the headers. The public procedure checks these decisions
from the announced reports, while the tasks verify the reports
for \emph{all} candidates. In a substitution choose one owner per
occurrence, the source of the bundle or the least port of the port
set. Route the old widths to that owner, guess the histogram there,
and send the resulting slices and local data to the prescribed
destinations. An old table travels as a whole to one position.
Each new position chooses its digit level once. A transmitted
record is one fixed padded array per contributing pair of cosets,
in the source order translated at the receiving end. An equality
check at the sender determines every record bit including padding.
Every phase depends only on checked decisions and earlier records,
so induction from the initial arrays forces the reports and messages
once the histograms and levels are given. The field values still
to be contracted are separate variables in the final evaluation.

In particular, discarding a false public report never removes a
valid term. Given an ordered history of histogram and digit
choices, the actual widths at each phase determine all reported
statistics, hence the next placement and change of coordinates.
Conversely these statistics can be announced in advance and
checked in that order. No task has a free choice among the
transforms that satisfy the two bounds. Only the first one in the
fixed order passes the public check. The same convention applies
to ties between the two placement energies.

At each phase the number of these arrays per base is bounded by the
number of high indices times the bounded number of directions in
the slot lists. Even allowing all ancestors gives only a basic
number of arrays. Their lengths involve the number of low indices,
but the plans use just a length and a displacement for each array.
In particular the public computation never enumerates the low
indices. Work at a base to scan all candidates is its lane count
times $O(h^{2\beta}\operatorname{polylog} h)$. The scan uses no
inter-base messages for individual candidates. For varying tables,
any basic computation on long words can be simulated on short words
with basic overhead by keeping a list of the touched memory cells
and scanning that list at each access. For identical tables the
single copy per leaf in the dictionary key avoids this cost.

A final task at each base receives one string per active base
arc in source lane order. Both ends check its total length and
use the translated widths for parsing. For a cut arc, transmit
a string per old high index carrying its entire padded low
coset. The two final tasks are known from the coset translations.
The basic ancestor counts bound their numbers of ports. Each
initial open interval is a full low coset of $w$-bundles, so
the interval requirement holds. Query the dictionary at each
position on its tree, layout, leaf tables and active, cut and
open bits. Varying tables can be generated individually, while
a uniform base table is recorded once per leaf with a repeat flag.
This saves an otherwise unnecessary $w$ steps per leaf. The key
has $O(h^\gamma)$ leaves and field occurrences using
$O(h^{.25+\gamma})$ bits each, hence fits in $h^{.8}$ bits.
In counting these bits number each tree locally in traversal order.
The headers carry base addresses and coordinate changes. Once a field
is read, a local number and a slice specify its place in the key.
Include the ordered tree, local operations, leaf tables and argument
bits. Even allowing local references the length is
$O(h^{1/4+2\gamma}(\log h)^{O(1)})=o(h^{.8})$.
There are fewer than $2^{1+\lfloor h^{.8}\rfloor}$ possible keys.
Two answer bits per key suffice. The $2^{O(h^{.8})}=V^{o(1)}$
dictionary bits can be specified independently of exterior inputs
by evaluating the finite contractions and taking signed digits.
Malformed keys return zero. Reject a zero answer and otherwise
use the returned sign. In the uniform case, precomputed endpoints
let the task stream bits in polylogarithmic time per bit, with
$O(h^{4\gamma}\operatorname{polylog}h)$ extra work per position.

Every surviving path has unique auxiliary data. Indeed, given
histograms and levels, all decisions and reports are forced
in computation order. The checks verify exactly these choices
and every required duplicate and padding bit. Internal selector
sums are already evaluated in the tables. The path bound is
therefore unchanged. The additional record work and traffic,
apart from generating varying leaf tables, cost at most
\[
 s_i h^{O(1)}+
 O\left(s_i h^\gamma(H/w)
        (h^{2\beta}+h^{4\gamma})\operatorname{polylog} h\right)
 \le S_i h^{-.07},
\]
using large $K$ and $\gamma-.25+\max(2\beta,4\gamma)=-.148$.
Summing the active and padded cut widths and this overhead gives
$\sum W_i\le X_*+Sh^{-.01}$. In the uniform case the input cost
including both message ends yields the stated improved work bound.
Varying tables use basic extra work per position. Task work is at
most $Hh^{O(1)}$ and block work $S_i h^{O(1)}$.

Finally set caps from the declared lengths, position counts and
table rules with slack in the above bounds. A local public check
rejects overlong lists before allocation, verifies total message
length $W_i$, counting each shared bit once, and checks all plan
and work bounds, including the sum of caps. Global checks enforce
the $W_i$, their sum and the exponent bound. Every task rejects
if it exceeds its cap. Thus even false reports reaching execution
respect all resource bounds. Templates, binary field data, shear
lists and the dictionary constitute common advice of $V^{o(1)}$
bits. This completes the proof.
\end{proof}

\subsection{From short computations to exact tagged permutations}\label{tensor:mp:speedsec}

We give the verification step in the network descent of \cite{ATG},
using the sorting construction of \cite{Geom}. We include the two
combinatorial facts needed here and in the routing step. All
logarithms in the size bounds are binary.

\begin{lemma}[Sparse compaction]\label{tensor:mp:compact}
Fix $C\ge1$. For $n\le Cm$ there is a bounded-degree bipartite graph
on $n$ inputs and $m$ outputs in which any set of at most $m/2$ active
inputs can be matched to distinct outputs in $O_C(m)$ deterministic
word operations. The two degree bounds depend only on $C$. Adjacency
lists may be supplied as advice.
\end{lemma}
\begin{proof}
Pad the inputs to $q=\lceil C\rceil$ groups of $m$ and choose $d$
independent random permutations onto the outputs for each group.
For a fixed set of $s\le m/2$ inputs, the chance that every edge
lands in a prescribed set of $r=\lfloor 3s/2\rfloor$ outputs is at
most $(r/m)^{ds}$ by sampling without replacement. For $s\ge1$ a
union bound at that size is at most
\[
 \binom{qm}{s}\binom mr(r/m)^{ds}
 \le \left[\exp(5/2)\,q(m/s)^{5/2}(3s/(2m))^d\right]^s .
\]
For $d$ sufficiently large the bracket is at most $1/3$ uniformly,
so the sum is below one. Fix a graph with $|N(S)|\ge3|S|/2$ for
all such sets.

Start with zero prices and no assignments. Give an unmatched active
input its cheapest neighbor, breaking ties by index. Raise that
output's price by one and displace the previous owner if present.
The outputs of price at least $j+1$ have distinct current owners,
each of whose neighbors has price at least $j$, by the last choice
of that owner and monotonicity of prices. Thus their number is at
most $2/3$ the number of outputs of price at least $j$. At any time
the sum of prices is bounded by the geometric series starting at
$m$. This sum counts iterations, so a queue implements the procedure
in the claimed time.
\end{proof}

\begin{lemma}[Sorting longer lists]\label{tensor:mp:sort}
Let $N\ge16$ be a power of two. A stable sorter of length $N$,
fixed permutations and padding suffice to sort any $L\ge N$ records
stably. The total number of positions processed by sorters and
permutations is
\[
             O\big(L(1+\log L/\log N)^{O(1)}\big).
\]
When $L\le N^c$ this uses $O_c(1)$ layers and $O_c(1+L/N)$ calls.
\end{lemma}
\begin{proof}
Carry original positions for tie breaking and pad to a power of two
with distinct sentinels. At a length $l>N$ take the largest power of
two $C\le\min(l/N,(l/4)^{1/3})$ and put $R=l/C$. Then $C\ge2$,
$C\mid R$, $R\ge N$, and $R\ge4C^2$. Sort $C$ columns of length $R$.
Send the entries of each column cyclically to $C$ new columns in
order of row index, and sort these new columns. At any key threshold
the counts below it in the new columns differ by at most $C$, since
each old column contributes counts differing by at most one.
Read by rows. For the binary sequence given by the threshold all
disorder lies in at most $C+1$ consecutive rows, of total length
at most $R/2$. Sort consecutive blocks of length $R$ and then blocks
shifted by $R/2$, padding the ends with ordered sentinels. The first
pass either sorts the threshold sequence or leaves disorder within
the original interval straddling a boundary. The second pass covers
that interval. Comparisons commute with thresholds, proving the
claim simultaneously for all keys.

Recurse on the four passes of length-$R$ sorts. Each level multiplies
volume by at most an absolute constant, including the permutations.
Either $R=N$ or $R<2\cdot4^{1/3}l^{2/3}$. Thus the recursion depth is
$O(1+\log(\log L/\log N))$ (below a fixed absolute length use
$R\le l/2$). This gives the volume bound and bounded parallel depth
when $c$ is fixed.
\end{proof}

\smallhead{Calls and stages}
Write $\operatorname{Tag}(g,w)$ for the zero-one tensor on $2^g$
input and output words of $w$ bits, with a $g$-bit address at each
output. Its support requires the addresses to be a permutation and
each output to equal its addressed input. A switchable call adds
a flag. When disabled it requires identity addresses and zero data
on both sides. A call has height $g$ and volume $2^gw$.

A stage on the original $T$ elementary factors is a sum indexed by
valid binary descriptors $\theta$, weighted by $2^{j(\theta)}$ with
$|j(\theta)|\le V^3$. For each descriptor there are $T/b$ independent
copies of a fixed configurable block with $b$ slots of $P$ pins each,
$b$ a power of two. The descriptor permutes the factors among the
slots and prescribes the settings. Descriptor length, aggregate
settings length and Boolean circuit size for computing validity,
exponent, permutation and settings are $V^{o(1)}$. All rails stay
open. Size counts the hardware in all copies, including pin and
call incidences. A trivalent stage uses only the elementary integer
tables. A tagged stage also allows the indicated permutation calls.
Set
\[
 g_0=h-(A+10)\log h,\qquad n_0=2^{g_0}=P/h^{10},\qquad
 w(g)=\lceil g^{1+\kappa}\rceil .
\]

\begin{lemma}[One compression step]\label{tensor:mp:speed}
Suppose there is a modular spectral line but no modular spectral
plane. Take $a$ from Lemma~\ref{tensor:mp:compressor}, $0<\kappa<1$ and
$K$ sufficiently large independently of $A$. Let a trivalent stage
have size at most $Y$, where $e\le Y\le V^{1.1}$ and
$\log b=O((\log h)^2)$. Put $D=Yh^{-a}+e$. There is a tagged stage
of size $O(Dh^\kappa(\log h)^{O(1)})$ using only nonswitchable
$\operatorname{Tag}(g_0,w(g_0))$ calls. The number of slots per block
increases by a factor $h^{O(1)}$ at most. In every entry the change
belongs to $2^{2048E}\Z+[-2^{-2048E},2^{-2048E}]$.
\end{lemma}

\begin{proof}
\smallhead{An exact verifier}
Use Boolean word operations, shifts, addition, subtraction,
comparisons, jumps and indirect memory addressing. A word guess
can supply all bits of a word in one step. The short task
dictionary will be implemented separately by table lookups.
A signed random-access computation on $O(h)$-bit words, of length
$L\le V^3$ including program, inputs and advice, can be verified
using $\operatorname{Tag}(g_0,g_0)$ and trivalent tables in size
\begin{equation}\label{tensor:mp:ram}
              O\big((L+n_0)h(\log h)^{O(1)}\big).
\end{equation}
Guess a chronological trace including each nondeterministic word.
Check processor transitions, prescribed padding after halting and
sign parity. Local operations cost $O(h(\log h)^{O(1)})$ bit gates,
using successive shifts by powers of two controlled by the offset
bits. Each Boolean gate with two inputs is a trivalent relation,
and a tree of equality gates copies bits. Record every memory access,
including fetches and initialization, with its address, serial number
and values before and after the access. Sort by address and serial
number and check continuity of values, starting at zero at each
address, with reads leaving the value unchanged.

Lemma~\ref{tensor:mp:sort} uses $O(1+L/n_0)$ short sorts, padding if
necessary, since $g_0\sim h$. For each sort guess the permutation
addresses once and share them among the boundedly many $g_0$-bit
fields. Check output order with original positions and unique
padding indices, breaking any residual tie by source position
in this call. This costs $O(n_0 h)$ per call and forces a unique
permutation. Thus every accepting computation has precisely one
accepting verification, weighted by its own sign.

\smallhead{Packing the small computations}
For a task of Lemma~\ref{tensor:mp:compressor} with cap $L'\le h^{O(1)}$
including its input bits, the large-word program itself needs only
\begin{equation}\label{tensor:mp:packet}
             O\big((1+L'/h)(\log h)^{O(1)}\big)
\end{equation}
steps given consecutively packed inputs and shared tables of at most
$V^{1/2}$ bits. Indeed, expand a task into $O(L')$ records of
$O(\log h)$ bits with one access at most per record, including
registers, time, instruction, guesses and signs. Initialize input
bits in order. A dictionary query reads the assembled key in
successive steps between a length marker and an answer record.
The memory test checks that these are the assembled bits.

Take a power of two $t=\Theta(h/\log h)$ small enough that a packet
of $t$ records uses at most $h/100$ bits. Guess whole packets with
fixed padding. Tables on neighboring packets and the associated
packed input bits test initialization and transitions and give
the packet sign. Each query beginning in the first packet ends by
the end of the second, since its key has at most $h^{.8}$ bits.
Indeed the query uses one record per key bit and
$(h^{.8}+O(1))/t\to0$. Use an empty successor after the last packet.
The two-packet table checks every query beginning in its first
packet, so each answer is checked exactly once. Two packets occupy
at most $h/50$ bits, leaving room for input bits and local indices
within $h/4$ bits. The tables, including the prescribed dictionary,
polynomially many types and $O(h)$ bits per output, can be stored in
$h^{O(1)}2^{h/4}<V^{1/2}$ bits for large $h$.

For the memory test, pad to a power of two at least $t$. Sort by
address and time with a bitonic network, then test adjacent records.
For completeness, recursively sort two halves in opposite orders
and merge by comparing opposite positions, smaller first, then
merging each half recursively. At any binary threshold the ones
before the merge form a circular interval. After the opposite
comparisons each half still has this property, and the first is
all zero or the second all one, according as the number of ones
is at most or at least half the length. Induction proves correctness
and depth $O((\log h)^2)$. At a layer the partner index differs by
one fixed bit. Low bits act within packets and higher bits pair
whole packets. The comparison directions are specified by the
layer and position. Thus tables keyed by fewer than $h/4$ bits,
including indices and auxiliary data, with $O(h)$-bit answers
suffice for all tests and each layer. Even with polynomially many
types of table this fits $V^{1/2}$ bits. There are $O(1+L'/t)$
packets. This proves \eqref{tensor:mp:packet}, with all work after the
trace guesses deterministic.

\smallhead{Applying the compressor}
Group $H=h^K$ old blocks as the lanes of each of $I_s=T/(bH)$
graph blocks. This divides exactly for large $h$, since
$\log T=(\log h)^4$. Every lane displacement is zero and each base
table is common to the lanes. Different settings are supplied as
open pins. Put
\[
 s=\left\lceil Y/(I_sH)\right\rceil,\qquad S_i=Hs,\qquad S=I_sHs .
\]
The bound $s$ on base vertices satisfies $s\ge bP\ge V^{.9}$,
$S=Y+O(T)\le V^{1.2}$, and the open leg counts satisfy
$\sum_i F_i\le e+V^{o(1)}$. The old descriptor is the exterior
setting of Lemma~\ref{tensor:mp:compressor}. Its map just fixes settings
and permutes slots, selecting a single entry. With $X_0=C_SS$ take
\[
 N=\max\{1,\min(\lfloor a\log h\rfloor,\lfloor\log(X_0/e)\rfloor)\},
 \qquad X_*=2^{-N}X_0,\qquad z=2048E .
\]
The two cutoffs give $X_*=\Theta(\max(Yh^{-a},e))=\Theta(D)$,
also when the lower bound on $N$ intervenes. Hence $h\le z\le c_zX_*$
for fixed sufficiently large $c_z$. Applying the lemma to the
entire sum gives the required precision.

Append its global string $\xi$ to the descriptor. This determines
$|j'|\le Sh\le V^3$ and the lengths $W_i\le S_i h^{O(1)}$ with
$\sum_i W_i=O(D)$ since $a<.001$. Sum local reports $\tau_i$ by
guessing and checking them within graph block $i$. Generate the
task plans, guess each internal message just once, send it to both
ends, distribute the inputs and headers, verify the tasks by
\eqref{tensor:mp:packet} and multiply their signs. Unused slots have fixed
padding. Keeping the bits of a base pin in lane order, the intact
intervals take $O((F_i+W_i)/h)$ word operations plus constant work
per endpoint, even for an unaligned interval by shifts and masks.
For a guess occupying a partial final word require all unused
bits to be zero. Thus packing a message or local report introduces
no extra multiplicity, even when the prescribed length is zero.
The basic polynomial bounds on the public computation, endpoints
and number of task starts give overhead $s h^{O(1)}$ with the
exponent independent of $K$. Initializing the shared tables and
advice takes $O(V^{.6})$ further work. Both fit $S_i h^{-1-.04}$
for large fixed $K$, since $S_i=h^K s$ and $s\ge V^{.9}$.
The uniform-table work estimate therefore permits caps
\[
 L_i=O\left(\frac{F_i+W_i+S_i h^{-.04}}h(\log h)^{O(1)}\right).
\]
Reject invalid or overlong executions. Up to this point all
operations following compression are exact.

\smallhead{Equal hardware for unequal loads}
Use rounded upper bounds for $L_i$ determined by the global
descriptor. They sum to at most
$L_{\rm tot}=(D/h)(\log h)^{O(1)}$. Each is bounded by
$h^{O(1)}L_{\rm tot}/I_s$ because $S_i=S/I_s$ and $D\ge Yh^{-a}$.
Take a common power of two $d_b=h^{O(1)}$ dominating this ratio,
which divides $I_s$ for large $h$. Order the graph blocks by
decreasing cap, with fixed ties, and distribute them cyclically to
$I_s/d_b$ new blocks. In a block, each cap after the first is at
most the average of the preceding full row of the cyclic distribution.
The sum in each block is therefore at most
\[
              \max_i L_i+d_b L_{\rm tot}/I_s
                  \le 2d_b L_{\rm tot}/I_s .
\]
Ordering $V^{o(1)}$ records, computing the new settings and
permuting factor labels all cost $V^{o(1)}$ Boolean gates.
Run the listed graph blocks in sequence, with disjoint address
ranges and the common cap, on the same hardware. The input layout
is fixed and the addresses still fit $O(h)$ bits. Each new block
has $bHd_b$ slots. By \eqref{tensor:mp:ram} the total size is at most
\[
 O\big((L_{\rm tot}+Tn_0)h(\log h)^{O(1)}\big)
            =O\big(D(\log h)^{O(1)}\big)
\]
because $Tn_0=e/h^{10}$. Finally enlarge the data fields from
$g_0$ to $w(g_0)$ by pinning unused bits to zero at both ends.
This costs the stated additional factor $O(h^\kappa)$.
\end{proof}

\subsection{Routing on three layers}\label{tensor:mp:routesec}

We give the routing step of \cite{ATG} for one axis. The layout and
potential are adapted from \cite[Sections~9--10]{Geom}. In this
dimension the no-plane assumption reduces each finite test to a
tree. Long segments in that tree share a common subsegment. We shall
use this observation directly, including an error bound for the
positions of their centers.
Logarithms in the size estimates are binary. A constant called
\emph{structural} may depend on the layout parameters but is uniform
in the requested precision and in the sizes of the calls.

\begin{lemma}[Reduction of tagged permutations]\label{tensor:mp:routing}
Suppose there is a modular spectral line but no modular spectral
plane. Fix $0<\kappa<1$, put $w(j)=\lceil j^{1+\kappa}\rceil$ and
abbreviate $w=w(g)$, $n=2^g$, $R=nw$. For arbitrarily small
$t=2^{-W}$ there are fixed integers $M\ge1,b_0\ge0$ and a fixed
$d_1\in(0,1/10)$ with the following property. Take
\[
 V=2^h,\quad T=2^{(\log h)^4},\quad
 (\log h)^2\le g\le h,\quad
 g'=\lfloor tg\rfloor-b_0,\qquad
 (t/2)g^{1-d_1}\le l\le (2/t)g^{1-d_1}.
\]
The two new heights are $g'$ and any integer $l$ in this interval.
For $r\le T$ cells of $m\ge1$ parent calls each, let
$V^{0.9}\le U=rmR\le V^2$. There is a fixed reserve $I_c$ for each
parent, consisting of $N_c=O(R)$ binary identities between the two
outer terminals. Here the subscript denotes the reserve, independent
of the positive integer precision $c$. For each fixed $c$ and all
sufficiently large $h$ there is an identity of tensors
\begin{equation}\label{tensor:mp:routeidentity}
 \big(\operatorname{Tag}(g,w)\otimes I_c\big)^{\otimes rm}
 =G+L+\sum_{\zeta}2^{a(\zeta)}\bigotimes_{i=1}^r D_i(\zeta).
\end{equation}
Entrywise, $G\in 2^{cU}\Z$, $|L|\le 2^{-cU}$ and the $D_i$ are
integral. There are $O(h)$ descriptor bits per cell. Validity, the
integer exponent $a(\zeta)=O_c(U)$, the class of a descriptor and
its settings and counts can be computed in Boolean size $V^{o(1)}$.
There are two classes.
\begin{enumerate}
\item In the discarded class, put all ordinary pins at $0$ and the
reserve ends at $-1,1$. For any log spectral
evaluations $H_i$ in base two on these three points, with the
wire widths given by their distances,
\[
                 \sum_i H_i(D_i)\le 2rmN_c-U/(2M).
\]
The same bound holds separately for the sum over cells of the two
binary logarithmic flattening ranks isolating the left and right
terminals.
\item In the retained class the same configurable circuit in each
cell realizes its tensor in size $O_c(mR(\log h)^{O(1)})$ including
incidences. Besides trivalent tables, it uses switchable calls at
$g'$ of physical volume $O(mR)$ per cell and enabled volume at most
$100U$ in total. The prescribed enabled count in each cell is checked
even with all call incidences open. It also uses nonswitchable calls
at $l$ of physical volume $o(mR)$ per cell. Upon removal of all
calls, counting even the open ports and free incidences, there are
at most $2^{BmR}$ nonzero assignments per cell. The constants in the
reserve and physical first-child bounds and $B$ are structural.
\end{enumerate}
\end{lemma}

\begin{proof}
We first fix all structural choices for a single permutation, including
the maximum number of rounds. We then perform the tensor substitutions
on the entire product, grouping by counts to separate the cells.
Finally we realize the short calls and verify the computations
determining their tags.

\smallhead{A layout with linear control cost}
Fix a rational $1<p_0<1+\kappa/2$ and let $W$ run through sufficiently
large integers with $Wp_0$ integral. Write $d=1/t$.
We need $N=12(d-1)+1$ stages. At each stage there are fixed pairs
of equally long input and output lists, called groups, of length
$2^{tg+O_W(1)}$. There are at most $C_W n$ positions on either
side of a stage. Within the groups there are $n$ matched pairs
called tiles, one for each word, using distinct positions on each
side. Grouping and the connections from stage to stage are fixed.
The tiles are computed from the permutation by $O_W(n)$ operations
on $O(g)$-bit words with $O_W(n)$ such words of advice.

Here are construction details. Put $D_*=2^{\lfloor g/(6d)\rfloor}$
and write $D=D_*$ in this paragraph. Start with one matching on
lists of length $n$. In any current matching of list length $m_1$,
use consecutive blocks of $D^6$ positions, padding the last. Color
the edges greedily in fixed order with $D$ colors, forbidding each
color in a block once it has been used $4D^5$ times there. Each
endpoint forbids at most $D/4$ colors. In each block allot $4D^5$
positions to each color, assigning them in order at both ends.
An entering and a leaving stage now take place in groups of size
$4D^6$, with unused positions padded. Between them there are $D$
matchings of length $4D^5\lceil m_1/D^6\rceil$, by the fixed
relabeling according to color and block. Repeat $6(d-1)$ times
and use a central stage on the final lists. Indeed, after $j$ rounds
each list has length $\Theta_W(D^{6d-j})$ and the total length grows
by a factor at most eight per round. Reversing the order of the
leaving stages finishes the construction.

For the time bound choose $D^4$ test strings of $\lceil Cg\rceil$
colors each. They can be fixed so that for any set of at most
$D/4$ colors fewer than $D$ strings have half or more of their
entries in the set. Independent uniform entries give failure
probability at most
$2^D\binom{D^4}{D}\exp(-c_1 CgD)<1$
for large fixed $C$, by the exponential binomial tail bound.
At each block maintain a mask of the forbidden entries for each
string. Initializing and updating with lists of occurrences costs
$O(D^4g)$ per block over the whole matching, since each color
becomes forbidden only once. Index the test string by the two
within-block positions modulo $D^2$. The union of the two masks
reveals a free color in constant time if there is one, using a
first-free-bit table on chunks of $\lfloor g/2\rfloor$ bits.
Otherwise inspect all $D$ colors and charge this search to a
block with at least half the string forbidden. Its final forbidden
set allows fewer than $D$ such strings and each can be tried there
only $D^4$ times, by the residue of that endpoint. The charged
work is $O(D^6)$ per block, proving the bound.

\smallhead{Links, tests and costs}
Make a column of three points, labeled $-,0,+$, for every position.
Join each outside point to its center by a link of length $M$.
Use links at each level between corresponding positions of every
tile (length one), and for fixed identifications including the
external ones (length zero). Inside each group include fixed
zero-length joins from the output list to the input list, at
each of the three levels. For any fixed $\delta>0$ these can have
bounded degree and meet every pair of subsets of relative size
at least $\delta$. Indeed $D_0$ independent random bijections of
lists of length $b$ miss a specified pair with probability at most
$\exp(-D_0\delta^2 b)$. Sum over at most $4^b$ pairs and fix the
advice. We shall also buy matchings between input and output
centers of individual groups, called probes, of length one.

The demand list contains a data pair per word, the two external
centers connected by the word's path of length $N$. For each tile
$b\to c$ include two signed pairs from the center of $b$ to the
outside points of $c$, of path length $M+1$. Denote these prescribed
lengths by $a_i$. The reserve pairs are the opposite ends of each
column. Core means all links before the probes. Charge each
transmitted bit its link length divided by $R$, and for each
tile link or probe add $t^{p_0}/n$ once, even if it is unused.
This will cover rounding to a whole short word. Initial padding is
$3Nt^{p_0}\le1$ for large $W$. Every column and fixed connection
is chosen before seeing tags. For links depending on tags reserve
input and output slots by group, level and round, one per position
on each side. The number of rounds will be a constant.

Put $T_0=t^2$, $H_0=\lceil 32/T_0\rceil$, and take
$4H_0\delta C_W<T_0^2/8$. Use balls about all points in the
undirected core with a fixed hop radius, say $4(N+H_0+2)$.
A data path or a chain of $H_0$ tiles connected by successive
joins, including all their columns, lies in the ball at its
initial center. Each point or pair is in boundedly many balls.
For a common vector $0\le x_i\le a_i$ test each ball separately.
Seek a modular spectral metric on it, allowing zero scale, giving
each demand pair its proposed distance $x_i$, every reserve pair
distance $2M$, and all core and tested probe links distances at
most their lengths. Only pairs with both endpoints in the ball
enter. The discrepancy is the smallest maximum violation, using
absolute differences for equalities. A minimum exists. The zero
metric bounds the required error, and the sum of the distances
on a core spanning tree bounds the scale, since a shared bit can
be made along that tree. Compactness at bounded scale suffices.

Write $\langle x,y\rangle=n^{-1}\sum_i x_i y_i$. The sum of the
discrepancies divided by $n$ is Lipschitz for the corresponding
norm, uniformly in $g$, since one test is $1$-Lipschitz in the
supremum norm and the overlaps are bounded. Tests to fixed
tolerances with slack use finite tables on nets, with only
finitely many ball patterns. The tables need no algorithm for
deciding modular monotonicity. Call arrays consistent if the mean
discrepancy tends to zero, specifying which probes, if any, are
tested.

\smallhead{A common segment in a finite tree}
We give a quantitative version of the geometric test. Put
$\eta=T_0/100$ and $J_0=4(N+H_0+2)$. Take $J_1=2J_0$ and fix an
integer $M>4J_1+2$. Let $B_*$ bound the number of columns met in
a ball, using the bounded degrees. Take a discrepancy tolerance
$0<\varepsilon<1$ so small that $(8B_*+6)\varepsilon\le\eta$.
All these choices are independent of $g$.

Consider one data path or one chain in its starting ball, including
the columns along it. Assume the ball passes the test within
$\varepsilon$. By the tree consequence of the no-plane assumption
in Section~\ref{tensor:mp:goal}, its finite distance array, after identifying
points at distance zero, embeds in a real tree. Write $b^-,b^0,b^+$
for the points of column $b$, let $m_b$ be the midpoint of
$[b^-,b^+]$, and let $\ell_b$ be the length of this segment. Then
\[
 |\ell_b-2M|\le\varepsilon,\qquad
 d(b^0,m_b)=\max_{\alpha=\pm}d(b^0,b^\alpha)-\ell_b/2
                \le 3\varepsilon/2 .
\]
The equality follows by resolving the tripod on the three points.
At each outside level we can follow the same horizontal links as
on the given path or chain. There are at most $J_0$ hops of
length at most $1+\varepsilon$. Thus for a reference column $a$
we have $d(a^\alpha,b^\alpha)\le J_1$ for both signs.

Project $b^-$ and $b^+$ onto the reference segment. Their
projections lie within $J_1$ of its respective ends, by the
tripod identity. They are distinct. The path from $b^-$ to $b^+$
therefore contains the whole segment left after trimming $J_1$
from both reference ends, in the same orientation. Moreover $m_b$
lies in this common segment. Indeed the distance from either
$b^\alpha$ to the corresponding trimmed end is at most $2J_1$,
strictly less than $\ell_b/2$. This works simultaneously for every
column on the indicated path or chain.

Give this common segment its oriented length coordinate. The
midpoint coordinates for centers joined by one fixed identification
or zero-length join differ by at most $4\varepsilon$. On each
connected component of these relations among the indicated
centers choose one representative midpoint coordinate, denoted
$z_b$ for every member. This changes a midpoint coordinate by at
most $4B_*\varepsilon$. A proposed data distance therefore differs
from the corresponding $|z_c-z_b|$ by at most $\eta$. A tested probe
across a chain gives $|z_c-z_b|\le1+\eta$. For a tile $b\to c$
write $x_{b,c,\alpha}$ for the proposed distance from $b^0$ to
$c^\alpha$, where $\alpha=\pm1$. Finally, writing $u_b$
for the original midpoint coordinate, the exact identity
$d(m_b,c^\alpha)=\ell_c/2+\alpha(u_c-u_b)$ gives
\[
 \left|(x_{b,c,\alpha}-M)_+-
              \big(\alpha(z_c-z_b)\big)_+\right|\le\eta ,
              \qquad \alpha=+1,-1 .
\]
Here taking the positive part is $1$-Lipschitz. The estimates use
only this one ball, so no compatibility of coordinates on distinct
balls is required.

\smallhead{Detecting expensive assignments}
Let $v_i=(x_i-M)_+$ for signed pairs and put
\[
 f(x)=c_0\|x\|^2+\frac{1}{W^4 nN}
              \sum_{i\ {\rm signed}}(v_i/T_0)^2 ,
 \qquad j(s)=W^{-2}\min(s^{-1},t^{-8}).
\]
Choose rational $c_0>0$ so that $c_0\|a\|^2\le W^{-4}$.
At a fixed rational $0<s\le1$ test for excess $f(x)-j(s)$.
At $s=1$ also test the mean proposed data distance minus one,
taking the larger excess. Write
$\mathcal D(y,x)= f(y)-f(x)-\langle\nabla f(x),y-x\rangle$,
with the gradient taken for the normalized inner product.
For a core-consistent sequence on the $g^{-2}$ mesh with excess
bounded away from zero on the positive side, we can install
probes with total padding $P$ forcing, on every sequence $x'$
consistent with the core and those probes,
\begin{equation}\label{tensor:mp:forced}
       \liminf_{g\to\infty}
           \left(\frac{s}{2}\mathcal D(x',x)-P\right)>0 .
\end{equation}

To prove this claim, first note that eventually
$s\sum_i(v_i/T_0)^2\ge nN$, the sum here over signed pairs only.
For $s<t^8$, even the maximum $v_i\le1$ gives $f(x)<j(s)$.
For $s\ge t^8$ failure of the inequality gives
$sf(x)\le 2W^{-4}<sj(s)$. In the latter case at $s=1$
consider the paths whose starting balls meet the geometric
tolerance, omitting $o(n)$ others each of length at most $N$.
The norm of the positive and negative parts of a real number
equals its absolute value. Thus Cauchy--Schwarz on the $nN$
tiles bounds the mean data distance by
$\eta+N(T_0+\sqrt2\eta)+o(1)<1$, excluding the other excess.

Mark each eligible tile by one of its signs satisfying
$s(v_i/T_0)^2\ge1/4$, with fixed tie breaking. The unmarked
tiles contribute at most $nN/2$ and each marked tile at most
$2/T_0^2$, so at least $T_0^2 nN/4$ tiles are marked.
Greedily take disjoint chains of $H_0$ tiles of one mark in a group,
following the joins. This is linear time in $n$ since degree and
chain length are fixed. In a group of length $b$ put
$u=\lceil\delta b\rceil$. If $2H_0u$ unused tiles of one mark
remained, split them into $H_0$ sets of $2u$. At least $u$ tiles
of each next set can be reached from $u$ reachable tiles of its
predecessor by the join property. This contradicts maximality.
The number left over all groups is at most
$4H_0\delta C_W nN+o(n)$ since the minimum list length diverges.
We obtain $\Omega(n)$ chains.

Buy the probe between the initial and final centers of each chain.
This forms a matching in each group. All but $o(n)$ of these chains
in a consistent $x'$ obey the coordinate estimates. On each such
chain at least one marked component has fallen by a factor of two
or more. Otherwise displacement along the common sign telescopes
to at least $H_0(T_0/4-\eta)>1+\eta$. The divergence of
$(u-M)_+^2$ is at least the squared change of $(u-M)_+$,
by separating the two sides of $M$. That component therefore
contributes to $(s/2)\mathcal D$ at least
\[
 \frac{s v_i^2}{8W^4 nNT_0^2}
       \ \ge\ \frac{1}{32W^4 nN}\ >\ \frac{2t^{p_0}}{n}
\]
for large $W$, because $N=O(t^{-1})$ and $p_0>1$.
If $k$ chains were bought then $P=kt^{p_0}/n$, and the
contributions are disjoint. Thus the difference in
\eqref{tensor:mp:forced} is bounded below by
$(k-o(n))t^{p_0}/n$. Since $k=\Omega(n)$ and $t$ is fixed, the
lower limit is strictly positive.

\smallhead{A substitution for a failing ball}
We next convert local metric inconsistency into wire savings
using Lemma~\ref{tensor:mp:templates}. In a failing ball select one
bit on each positive-distance demand pair in the ball and one
on each reserve pair there. Write $L_*$ for the sum of their
proposed distances, including $2M$ for a reserve bit.
It is positive since otherwise the zero metric would suffice.
Potential supply edges are all internal demand and reserve pairs,
and all tested links inside the ball, with caps equal to the
proposed distances or the stated lengths. They include pairs of
cap zero. Increase all caps slightly to positive rational lengths
$l_e$. They can be chosen together with a rational $0<L_-<L_*$
so that at each normalized modular spectral point with wire
distances $d_e$,
\[
     \sum_{e\ {\rm selected}}d_e
                  <L_- \max_{e\ {\rm supply}}d_e/l_e .
\]
For if this fails along approximations from above with
$L_-\uparrow L_*$, normalize the violating metrics by setting the
maximum ratio to one. The maximum is positive by the spanning
tree bound. This same bound gives compactness of the rescaled
points, so the limit respects all caps. The selected distances
sum to at least $L_*$, forcing equality at each selected cap,
while zero demand caps force zero. This contradicts failure.
A singleton has only local wires and needs no such substitution.

Multiply the demand by a sufficiently large integer $q_0$.
Alternative $e$ consists only of $\lfloor q_0 L_-/l_e\rfloor$
bits on $e$. Compactness at unit normalization absorbs the rounding
in the preceding strict inequality. Every alternative costs
strictly less than the demand, with the following accounting.
A supply on a demand pair is returned to the list of outstanding
bits. A supply on a reserve pair goes via the column center.
Other supplies use the specified links. Above any fixed discrepancy
threshold only a finite menu of substitutions is needed. The
positive selected demands stay positive and the strict saving
persists in a neighborhood. Take a finite such cover of the compact
sets in all ball formats, with smaller neighborhoods for slack.
This gives a common positive lower bound on selected distances
and a uniform positive saving per bit.

Use the template on powers giving a large fixed block width $b$,
a multiple of $q_0$. An ordinary term needs at most $\rho b+1$
bits of code for arbitrarily small fixed $\rho$, including rounding.
It uses only the supplied bits, local signed tables and a scalar
power of two. A high or low correction has no supply bits and can
be coded with $O(b)$ bits with structural constant. When applying
the block substitution repeatedly, specify the histogram of
term choices and sum inside the network over all ordered strings
with that histogram. Communicate the string along the bounded
core tree. Supply widths and the scalar exponent depend on the
histogram alone. Fix $\rho$ small and take $b$ large enough that
the ordinary codes and indicators of corrections consume less
than half the uniform saving. Track the extra correction-code
bit lengths separately at a structural cost per bit of corrected
width. This procedure applies to each histogram, including those
with corrections. The signed tables and all code orders are
checked as part of the contraction.

More explicitly, let $\sigma b$ be a lower bound for the
unnormalized saving on a block of width $b$ before transmitting
its code. Such a $\sigma>0$ exists by the finite menu, since the
sum of the costs of at most $b/q_0$ alternatives is at most
$bL_-$ at the indicated cap bounds. If the tree used to
communicate a bit has weighted length at most $C_*$, choose
$\rho$ and then the block size so that
$C_*(\rho b+3)\le\sigma b/2$. The extra two bits distinguish the
ordinary, high and low cases. A corrected block has an additional
code of length $O(b)$ by Lemma~\ref{tensor:mp:templates}, uniformly in
the two precisions. This is the only surcharge excluded from the
potential below.

\smallhead{Controlling all the local substitutions}
Let $wz_i$ be the current integral number of outstanding bits on
demand $i$. With $S_0$ the installed normalized cost so far, use
the potential
\[
 S_0+F_s(z),\qquad
 F_s(z)=\max_{0\le x\le a}\{\langle z,x\rangle-s f(x)\}.
\]
Include padding in $S_0$ but omit extra correction codes. Subtract
$2M/R$ per fresh reserve bit used in a substitution. At the end
each unused bit of the prescribed reserve is routed through its
center and credited by the same amount, a net change of zero. A
substitution's first-order accounting is now literal. Selected
demands remove their proposed length, selected reserve bits give
their credit, and supply wires either incur installed cost or
increase outstanding demand at proposed length.

Let $x=x_s(z)$ be the maximizer. The strong convexity parameter
of $f$ for our norm is $\mu_0=2c_0$. Its gradient with respect to
this inner product vanishes in coordinate $i$ at $x_i=0$, so
\[
 z_i\ \ge\ s\nabla_i f(x)\ \ge\ s\mu_0 x_i.
\]
Use an integer cap above all gradient coordinates for $z_i$.
Route any excess immediately along the prescribed core path. Its
cost exactly offsets the decrease in $F_s$, since above the cap
the maximizing coordinate equals $a_i$. For bounded demands and
$s$ in any fixed compact positive interval, $F_s$ has linear
variation $\langle x,\Delta z\rangle-f(x)\Delta s$ with a uniform
quadratic error. In fact testing each maximizer in the variational
inequality for the other gives
\[
 \mu_0\min(s,s')\|x_s(z)-x_{s'}(z')\|
       \le \|z-z'\|+C|s-s'|.
\]
Evaluate each objective at both maximizers and use this bound.
Here the norm of the gradient is uniformly bounded because there
are only $O(n)$ entries. The one-variable quadratic maximizations
can be tabulated for clipped multiples of $1/w$ with outputs
rounded to $g^{-2}$, using polynomially many entries in $g$.

If the mean discrepancy exceeds a fixed tolerance then
$\Omega(n)$ balls fail a smaller fixed tolerance by the uniform
upper bound on each discrepancy. Bounded overlap lets us greedily
take $\Omega(n)$ vertex-disjoint such balls. On each apply the
specified substitution $\lfloor\alpha w/b\rfloor$ times with
$\alpha>0$ small and fixed. There are enough demand bits by the
positive lower bounds on selected distances, the bound on $z_i$
from below and the positive lower bound on $s$. For every
histogram the linear change is at most $-c_2\alpha$, uniformly
for large $g$, since we changed a positive proportion of the
locations. Each normalized demand changes by at most $C\alpha$.
Choose $\alpha$ small enough to absorb the quadratic error.
We get a fixed decrease $\gamma>0$ per round. Rounding the maximizing
coordinates in the finite tests causes $o(1)$ error, absorbed
by slack. All threshold decisions may use separated inner and
outer tolerances. More explicitly, test at half a target positive
tolerance to absolute error less than a quarter of that tolerance.
Success certifies the target bound and failure certifies violation of
a quarter of it. One uses the corresponding smaller threshold in
the finite substitution menu.

\smallhead{Paying for a probe round}
Fix a finite mesh of parameters $s$ bounded away from zero.
When the core discrepancy is small and the excess of the rounded
maximizer exceeds $1/4$, install the probes selected on that
rounded vector. There are fixed positive tolerances before and
after this choice and a constant $\xi_0>0$ such that every
subsequent array $y$ passing the new tests within tolerance obeys
\[
               (s/2)\mathcal D(y,x)\ge P+\xi_0 .
\]
Otherwise tolerances tending to zero and margins tending to zero
give a sequence contradicting \eqref{tensor:mp:forced}. The probe list
comes from the rounded vector, but replacing the second argument
of the divergence by the unrounded $x$ costs $o(1)$, by the
gradient bound. Only the core and the current probe list need
be tested. Earlier probes remain paid for.

Keep half the present demand bits in reserve and begin at
$(z/2,s/2)$, where the value of $F$ is halved. In a finely
subdivided interval restore the held bits at rate $z/s$ while
increasing the parameter at rate one. Use the original $z$
for this rate. Before each increment run the failing-ball
substitutions until the current maximizer $y$ passes the tests.
By box optimality at $x$ the directional derivative is bounded by
\[
 \langle z/s,y\rangle-f(y)
 \ \le\ F_s(z)/s-\mathcal D(y,x)
 \ \le\ F_s(z)/s-2(P+\xi_0)/s .
\]
Over the half interval this adds at most
$F_s(z)/2-P-\xi_0$ before remainders. The sum of quadratic
errors is bounded by a constant times the mesh size. Take the
mesh sufficiently small, still fixed, and round each cumulative
restoration to bits, restoring all original totals exactly. The
rounding cost is $o(1)$ because each normalized coordinate changes
by at most $1/w$ at each mesh point. This pays for the probes
and saves at least $\xi_0/2$.

Let $B_{\rm cap}$ bound $\langle z,a\rangle$ on the clipped box.
If the local tests keep failing, stop after a fixed number $L_0$
of reductions such that
$L_0\gamma>P+B_{\rm cap}+2\xi_0$ for every possible padding cost.
Restore all remaining bits directly to the demand list and
complete the parameter increase. All restorations together cost
at most $B_{\rm cap}$ and increasing the parameter alone costs
nothing. Thus this stopping rule gives the same saving. All
intermediate uses of local reductions may use the parameter
range down to half the minimum outer mesh value.

\smallhead{A bounded number of rounds}
Start at $s=1$ with $z=0$ and the initial padding cost at most one.
First insert one word on every data pair, in equal small fractions,
then decrease $s$ to a fixed rational $s_0>0$ with $s_0 f(a)<1$.
Choose both meshes fine before choosing tolerances for the probe
rounds. Before each increment reduce the excess to at most $1/2$
by the preceding two operations, testing the core and using probes
when needed. There is slack for rounding, for example by acting on
rounded excess above $3/8$. The derivative during insertion is the
mean data distance, bounded by $3/2$ at the mesh points. During
the decrease of $s$ the derivative per unit decrease is at most
$j(s)+1/2$. Since
\[
       \int_0^1 j(s)\dd s=W^{-2}(1+8W\ln 2)\le1 ,
\]
each phase adds at most two, with remainders and bit rounding.
Route the outstanding bits on their core paths at cost
$\langle z,a\rangle\le F_{s_0}(z)+s_0 f(a)<F_{s_0}(z)+1$.

This procedure has a structural cutoff even if $S_0$ becomes
negative. All data insertions, parameter decreases and direct
completion together cost at most $N+f(a)+B_{\rm cap}$ plus
rounding, without any excess condition. Cap the number of
outer reductions and probe rounds when their uniform decreases
exceed this amount plus the initial padding and two units of
slack. At the cap complete the unfinished work directly. Thus in
either case $S_0\le10$. Each round uses $O(w)$ bits per column
and $O(n)$ links of bounded incidence. Pad by empty rounds to
a fixed number $D_1$ of substitution steps. Use a fixed reserve
per column covering the worst case, with $N_c=O(R)$ in all.
The unnormalized weighted length including all padding is bounded
for a single parent by
\begin{equation}\label{tensor:mp:routecost}
               2MN_c+10R+\text{length of extra correction codes}.
\end{equation}
The cutoffs, bit bounds and number of columns are independent of
the precision. Taking template powers larger later does not affect
them, since for each fixed power the floor losses disappear as
$g\to\infty$.

\smallhead{From local identities to the sum over cells}
Expand over external permutation addresses, pinning their values.
For one fixed history of addresses and histograms all subsequent
demand counts, scalar exponents and routing lengths are determined.
At each substitution the list of term types has fixed size for fixed
accuracy. The histogram uses $O_c(\log g)$ bits per substitution
site, since its counts are $O(w)$. The network sums over strings
realizing it exactly once per ordered string, with a sign from the
local tables. There is no multinomial scalar to insert.

Here are bounds for implementing and checking this description.
All links have width $O(w)$ with structural constants. The
advised control computation on a parent needs
$O_c(n(\log g)^{O(1)})$ steps on $O(g)$-bit words. It checks the
permutation by marking an array, performs the layout and scans
bounded neighborhoods for the finite menus and chains. Each
bundle of prescribed length is assigned a consecutive interval of
bits. Bounded incidence and a fixed number of rounds let each end
store the offsets with bounded lists of counters. Only the local
order within a bundle depends on the term string. In particular
the control never scans the individual payload bits. All length
totals can be counted in fixed rational units. Table operations
with fixed parameters and masks on $O(g)$ bits use boundedly
many word operations, and elementary arithmetic on the short
counters costs at most $(\log g)^{O(1)}$ per site.

Once the settings are given, an individual site takes
$O_c(w(\log g)^{O(1)})$ trivalent gates. Guess the codes and
contracted bit lists in buffers of structural length $O(w)$.
Verify the counts, decode the signed tables and implement
the offsets by prefix sums and fixed compare-exchange circuits
on $O(w)$ records with $O(\log g)$ address bits. For instance,
sorting by address can use recursive bitonic merging with
$O(w\log^2(2w))$ comparators. Check unused fields are zero and
reject invalid indices. After the guessed buffers the operations
are deterministic, including the sign. Large finite tables depend
on precision, but decoding them creates no additional choices.
For clarity, bitonic merging pads to a power of two, compares the
two halves coordinatewise and merges each half recursively. For
thresholded keys in cyclic bitonic order, the ones form a cyclic
interval. The first half after comparison has a one only if the
second half is full of ones, and both are again cyclic intervals.
This proves merging for every threshold and hence for ordered
keys. Combining two recursively sorted lists in opposite orders
gives the claimed comparator bound.

The control just described is local to the contraction in the
following precise sense. After fixing the addresses and histograms,
all counts, offsets between bundles, and choices of the connecting
links are fixed. The order of the terms within a histogram is
still summed. Generate each ordered string at one site and copy
its code over the charged tree, checking the prescribed counts.
Use fixed-length injective codes within each type, with unused
bits zero. Consequently, in a cut between layers the charged
code wires suffice for all the choices still being summed, and
no communication of the full control trace is required.

At each of the $D_1$ steps use Lemma~\ref{tensor:mp:digits} on all $rm$
parents jointly, retaining the previous addresses and histograms
as settings and their scalar as a power of two. The total width
replaced is $O(U)$. After opening both ends of all demands about
to be replaced, the absolute integer path sum at any fixed entry
is at most $2^{C U}$ with a structural $C$. Indeed address and
histogram choices use
$O_c(rmn(g+\log g))=o(U)$ bits, and all outstanding, routed,
reserve, free and buffer bits together occupy $O(U)$ bits by
the preceding bounds. Each path before its scalar has absolute
value at most one.

Use level $(c+1)U$ in Lemma~\ref{tensor:mp:digits}, enlarging its path
bound parameter to at least $c+1$ if necessary. Measure corrected
width by the number of bits on one demanded edge of a substitution
block, so a power of multiplicity $b/q_0$ has weight $b$.
Limit high and low corrected widths separately to $\delta_1 U$
per step. Choose structural $\delta_1>0$ so small that all extra
code lengths in \eqref{tensor:mp:routecost} summed over steps and parents
then cost at most $U$. The menus were fixed before this choice.
Now fix the required template accuracies and block widths. The
lemma applies to entire histograms, as the exponent and both
corrected widths are fixed by their counts. Telescoping the
discarded numerical parts over the steps yields an integer term
divisible by $2^{cU}$ and an entrywise error at most
$D_1 2^{-(c+1)U}\le 2^{-cU}$. Surviving exponents are $O_c(U)$.

Record separately for each cell its signed exponent increments,
both corrected widths at each step, the total weighted length,
the two crossing lengths at the two gaps between consecutive
layers, the part on tile and probe links
with padding, and the number of enabled first children described
below. The list is of constant length and the totals fit $O(h)$
bits per cell since $U\le V^2$. The descriptor $\zeta$ is the list
of records. It enforces global bounds and scalar truncations by
adding the records, in Boolean size $V^{o(1)}$ since $r\le T$.
Reject any record outside the size bounds and pin unused bits to
zero. Prescribe the records to the individual cells, and within
each cell sum over matching address and histogram histories.
If there are no such histories the cell gives zero. No joint
condition remains, which proves the factorization in
\eqref{tensor:mp:routeidentity} with integral $D_i$ and a separate power
of two.

Let $C_{\rm cross}$ be the recorded total weighted length between
layers and $K_*=2MrmN_c$. Put all descriptors with
$C_{\rm cross}<K_*-U$ in the discarded class. In a cell, for
fixed addresses and histograms, identify each layer with its
one point at $-1,0,1$. All same-layer operations are local.
A crossing bit contributes at most its length divided by $M$,
including all transmitted codes. This also follows directly for
the two flattening ranks by cutting the wires at the two gaps
between layers. A wire crossing both gaps is counted twice.
The number of histories per cell has logarithm
$O_c(mn(g+\log g))=o(mR)$. Folding their sum on the three fixed
points therefore adds $o(mR)$ to the logarithmic value.
For the ranks, let $C_{i,\pm}$ be the weighted crossing
lengths at the two gaps in cell $i$, summed to its recorded
crossing length. The separate records matter because different
histories may divide the total differently. For example, take a
$k$-dimensional wire on the first gap and a fixed nonzero vector
at the right endpoint, then take the reflected tensor with
disjoint support at the central site. Choose the fixed outer
vectors within the corresponding $k$-dimensional spaces. The
individual pairs of outer ranks are $(k,1)$ and $(1,k)$, but
the sum has ranks $(k,k)$.
At each gap the rank for one history is at most
$2^{C_{i,\pm}/M}$ by expanding the cut bits. Subadditivity of
rank under addition therefore adds at most the logarithm of the
history count at each gap. Summing over the cells gives, for
either the spectral bound or the sum of the two log ranks,
\[
 C_{\rm cross}/M+o(U)\le 2rmN_c-U/(2M)
\]
for large $h$.
For every retained record the full cost is at most $K_*+11U$
by \eqref{tensor:mp:routecost}. Consequently at most $12U$ remains for
tile and probe links including their padding. The discarded
class remains in the tensor identity, separately from $G,L$.

\smallhead{First children}
Concatenate all traffic on a tile or probe in an agreed order
and divide it into words of $w'=w(g')$ bits. For large $g$,
\[
                 \tfrac12t^{1+\kappa}\le w'/w\le t^{p_0}.
\]
Thus at most a bounded number of slots per original position
is needed. Padding the last word by zeros stays within the
installed charge, so there are at most $12U$ transported bits
including padding. Treat a contracted wire as a word equality
with either end designated the source. Fixed links of bounded
incidence require only ordinary connections and local switches.

Duplicate the slot lists on input and output sides as needed,
using fixed allocations. Group whole lists by next-fit packing
into predetermined bins of capacity $C 2^{tg}$ per side, with
$C$ chosen so that each list occupies at most half a bin. Use
the larger side length if padding is necessary. There are
$O(1+n/2^{tg})$ bins per parent, with constants independent of
$b_0$. Divide the actual transports in each bin into batches of
$2^{g'-1}$, except possibly the last. Reserve a physical child
for every possible batch. Enable exactly the nonempty ones.
The full batches cost at most $24U$ in enabled volume. The
incomplete batches add at most
\[
           O\big(rm(1+n/2^{tg})\,2^{\lfloor tg\rfloor-b_0} w'\big).
\]
Choose $b_0$ sufficiently large to bound this by $U$. This
choice is structural, and total physical volume is $O(mR)$
per cell. We can enforce the weaker enabled cap $100U$ in
the descriptor test.

For each batch independently, Lemma~\ref{tensor:mp:compact} puts the
active slots of the two sides into separate lists of $2^{g'}$
positions by fixed bounded-degree switches. Indeed the bin
has at most a constant times $2^{g'}$ candidates and at most
half the child capacity is active in the batch. The number
of potential batches per bin is bounded structurally. Send
the matching determined by the transports to the child tags,
matching unused slots in order with zero words. Use the specified
inactive assignment on disabled children. The control is
deterministic with the fixed tie rules, so all these operations
have unique extensions for the prescribed wire data. Check
the number of enabled calls against the cell's record with
ordinary gates attached to the flags. This check is still present
when the calls are cut out. In particular, copy each enable flag to a separate binary
adder tree and compare its output with the prescribed count. At
level $j$ above $L$ leaves there are $O(\lceil L/2^j\rceil)$
additions on $O(j)$ bits, of total size $O(L)$ over the tree.
The flag test thus uses no calls.
The control steps, the local gate
count and the structural buffer size stay within the bounds above.

\smallhead{Checking the control with calls at height $l$}
Guess the chronological execution of the deterministic random
access computation and check each transition. Sort its memory
records by address and time and scan to check consistency with
initial memory and the previous access. Supply a canonical
padding convention and skip dummy records during the scan.
For exact sorting this forces the entire trace. There are
$O_c(n(\log g)^{O(1)})$ records of $O(g)$ bits per parent.
Outside sorting, all checks use $O_c(ng(\log g)^{O(1)})=o(R)$
gates, since the elementary word operations here are comparisons,
addition, Boolean operations, indexing, fixed shifts or shifts
implemented by $O(\log g)$ layers of switches. An additional
$O(h)$ gates per parent or first child for totals is harmless
because $g\ge(\log h)^2$.

Put $N_l=2^l$. A stable sort of $N_l$ words uses one tagged
call, guessing the sorted list, testing the indicated
permutation and checking the order of the pairs consisting of
key and original position. All witnesses are then unique.
Write $C_0$ for the exponent in Lemma~\ref{tensor:mp:sort} lifting this
sort to longer lists. Choose $d_1>0$ so small that
\[
            1+d_1(C_0+2)<(1+\kappa)(1-d_1).
\]
A power-of-two pack size $b'\asymp g^{d_1(C_0+2)}$ then fits
$b'$ records, including keys and positions, in $w(l)$ bits.

Pad to at least $n$ records and sort by stable radix passes in
order of increasing significance with $\lfloor l/3\rfloor$ bits
per digit. Divide each current list into blocks of $2^{l-1}$
records. Sort each block stably by the current digit with
dummies last. Within the block pad the run of each digit to a
multiple of $b'$. Give blocks the same enlarged length, a
multiple of $b'$ below $2^l$, costing $O(b'2^{l/3})$ extra
slots per block. A scan computes the new addresses, including
the ones of preexisting dummies. To avoid a costly variable
permutation use one reversed tagged call. On its output side
put the old records with their new addresses. Complete the
output side with fixed dummies whose tags must be strictly
increasing. Bijectivity then forces the ordered complement of
the prescribed addresses. This determines all bits including
the new gaps uniquely. Positions beyond the common enlarged
length contain only new dummies.

Each resulting pack contains at most one real digit value.
Sort packs stably by this value with empty packs last, carrying
their current positions to break ties. Real records of a given
digit stay in order by stability first within each block and
then across blocks. This proves correctness even with interspersed
dummy slots after a pass. For a current length $L_1$, the growth
factor is $1+O(b'2^{-2l/3})$ with $O(2^l)$ additional end padding.
Hence the length remains $O_c(n(\log g)^{O(1)})$ through $O(g/l)$
passes. The lifted pack sort, local sorts and insertions use in all
\[
 O\left(L_1+\frac{L_1}{b'}
                  (1+\log(L_1)/l)^{C_0}\right)=O(L_1)
\]
bottom slots per pass by Lemma~\ref{tensor:mp:sort}. The list of packs
has length greater than $N_l$ for large $g$. The total physical
volume per parent at the delayed height is therefore
\[
 O_c\big(n(\log g)^{O(1)}w(l)g/l\big)
       =O_c\big(R g^{-d_1\kappa}(\log g)^{O(1)}\big)=o(R).
\]
The checks, scans and fixed rearrangements are linear in this
bit volume. All bounds hold uniformly in the stated range of $l$.

Finally remove the exact calls. Count every bit of the control
trace and delayed sorting circuits, whether or not its intended
semantics survives the removal. These contribute $o(mR)$ bits.
All call incidences and exterior pins and the guessed local
buffers require only $O(mR)$ further bits, with structural
constant. The larger decoding circuits are deterministic once
these bits are fixed. Every invalid address is rejected and all
unused slots have specified values. The assignment bound in the
lemma follows, including the flag checks on free incidences.
\end{proof}

\subsection{Iterating the shorter calls on a line}\label{tensor:mp:assembly}

We now combine Lemmas~\ref{tensor:mp:speed} and~\ref{tensor:mp:routing}. The
following argument specializes the network descent of \cite{ATG}
to one dimension. A single cut of a matrix suffices to account for
every auxiliary identity, even after several rounds of substitution.
All ranks in the argument are over the characteristic-zero field
of the dyadic tensors. As before all logarithms in this construction
are binary.

\begin{lemma}[One descent]\label{tensor:mp:descent}
Use the hypotheses of Theorem~\ref{tensor:mp:accelerate} and the parameters
of Lemma~\ref{tensor:mp:speed}, with $0<\kappa<\min(1,a/10)$.
Suppose the input is a trivalent stage of size at most $Y$, where
$e\le Y\le TV$, with $b$ elementary factors per block and
$\log b=O((\log h)^2)$. Put $D=Yh^{-a}+e$. There is another
trivalent stage of size at most $Dh^{4\kappa}$ in which the number
of factors per block increases by a power of two at most
$2^{O((\log h)^2)}$. After any choice of nonrail pins the difference
of the stages is a sum of the following tensors.
\begin{enumerate}
\item At most $2^{V^{o(1)}}$ matrices, each of rank at most
$2^{(1-\delta)E}$ for some fixed $\delta>0$. Their entries have
a common dyadic denominator dividing $2^{eh^{O(1)}}$.
\item An integer tensor divisible by $2^{1800E}$ and a tensor with
entries bounded in absolute value by $2^{-1800E}$.
\end{enumerate}
All constants are uniform in the stage and the assignment of the
nonrail pins.
\end{lemma}

\begin{proof}
Lemma~\ref{tensor:mp:speed} first produces a tagged stage of size
$O(Dh^\kappa(\log h)^{O(1)})$ using calls at height
$g_0=h-(A+10)\log h$. Its hypotheses apply since
$TV=V^{1+o(1)}$. The error at this step already meets the
stronger bounds with $2048E$ in place of $1800E$.

\smallhead{Scheduling the shorter calls}
Choose $t$ in Lemma~\ref{tensor:mp:routing} so that
$13/\log(1/t)<\kappa$. With $b_0,d_1,M$ from that lemma write $d=d_1$ and form
\[
 g_{i+1}=\lfloor t g_i\rfloor-b_0,\qquad
 J=\min\{i:g_i<(\log h)^2\},\qquad R_i=2^{g_i}w(g_i).
\]
Use the budgets
\[
       B_i=2^{13i}\lceil D h^{2\kappa}\rceil .
\]
Then $J\le1+\log h/\log(1/t)$ and $e\le B_i=O(Dh^{3\kappa})$
for $i\le J$. Also $TR_i=o(e)$, since $2^{g_0}=P/h^{10}$
and $w(g_0)\le 2h^{1+\kappa}$. Process the heights $g_i$ in
order for $0\le i<J$. At height $g_i$, postpone the verification
calls to the first later $g_j$, $j\le J$, with $g_j\le g_i^{1-d}$.
If no such height occurs use $\lfloor g_i^{1-d}\rfloor$, which
is then below the cutoff. The choice lies in the permitted interval
because $g_{j}/g_{j-1}\ge t/2$ uniformly for large $h$.
Calls below the cutoff will be executed exactly.

\smallhead{Balancing simultaneous calls}
At step $i$ we maintain two bounds for all calls now due, including
the ones postponed from earlier steps. Their physical volume is
at most $C B_i$, with equal physical capacity in every block.
The enabled volume is at most $B_i/16$, with its distribution
among blocks determined by the descriptor and enforced even with
call incidences cut open. An unconditional call always counts as
enabled. Here $C\ge1$ is a fixed constant chosen from the structural
bounds of Lemma~\ref{tensor:mp:routing}, independently of its precision.
Both assertions hold at the first step by the bound on the size
of the tagged stage.

Let $d_b\ge16C$ be a fixed power of two. Collect $d_b$ blocks in
each of $r$ cells by sorting the blocks by decreasing enabled load,
breaking ties by their indices and distributing them cyclically.
The largest and smallest cell loads differ by at most one block
capacity. Indeed, the differences of the first and last loads in
each consecutive group of $r$ blocks sum to at most the initial
maximum by telescoping. Thus each cell has enabled volume at most
\[
              \frac{B_i}{16r}+\frac{CB_i}{rd_b}
                    \le\frac{B_i}{8r}.
\]
Provide $m=\lceil B_i/(rR_i)\rceil$ new parent slots per cell.
Their total volume $U_i=rmR_i$ satisfies
\[
       B_i\le U_i\le B_i+TR_i\le2B_i,\qquad
       V^{0.9}\le U_i\le V^2 .
\]
There are at most $Cm$ candidate calls and at most $m/8$ enabled
ones per cell. Use Lemma~\ref{tensor:mp:compact}
to match enabled calls to distinct parents. Transfer both words
and addresses along the chosen edges. Impose zero words and
identity addresses on disabled slots and on unused parents.
Check the prescribed flag counts. The matching algorithm is
deterministic with fixed ties, so a valid original assignment has
exactly one extension through this circuit. Checking its computation
trace, including the fixed advice, takes $m h^{O(1)}=o(mR_i)$
trivalent gates per cell since $g_i\ge(\log h)^2$.
The bounded-degree switches and copies require $O(mR_i)$ more.
The individual flags are internal wires, never descriptor bits.

Insert the catalyst identities by the arrangement below and apply
Lemma~\ref{tensor:mp:routing} to the full product with these $r,m,g_i$.
Append its descriptor. In retained products the next first children
have enabled volume at most $100U_i\le200B_i$ and physical volume
$O(B_i)$, with the latter constant independent of $C$ and of the
precision. The delayed calls from all previous steps due next
have volume $o(B_i)$, since the little-oh estimate is uniform and
$\sum_{j\le i} B_j=O(B_i)$. Thus $2^{13}/16>200$ propagates the
enabled bound, and choosing $C$ sufficiently large once propagates
the physical bound. Every merger uses identical hardware and adds
the prescribed counts. The count restrictions remain in the
trivalent part even when calls are removed.

\smallhead{Placing the catalyst pairs}
Each cell now owns $E/r$ of the original rails, including both
open pins of each. Let $N_c$ be the number of catalyst bits per
parent at this step. Divide the cells into rows of $Q$ columns
with $Q$ a power of two satisfying
\[
          Q\asymp B_i/E,\qquad
          (Q-1)E/r\ \ge\ mN_c .
\]
This is possible since $N_c=O(R_i)$ and $rmR_i\le 2B_i$.
Indeed, write $N_c\le C_N R_i$ with $C_N$ structural and
choose $Q$ to be the next power of two above $2+2C_N B_i/E$.
Then $Q-1\ge rmN_c/E$, and
$Q\le(4+4C_N)B_i/E$ since $B_i\ge E$.
In each row, each cell assigns its $mN_c$ pairs to distinct rails
owned by the other cells in that row. The same rail can be assigned
once in each of several different cells. Use identical assignments
in the different rows.

For each rail, in order from its left exterior pin to its right
exterior pin, visit the columns that use it and the column owning
it. In a using column the two ports are a new catalyst pair.
In the owning column the two ports are the two old open rail pins
of the block, without any equality requirement between them.
Join successive ports of distinct visits by equality wires, and
join the two ends of this chain to the exterior pins. Before
substitution each catalyst pair has the identity tensor. Hence
the two exterior bits propagate independently to the two old
pins, and every intervening bit is forced. This operation preserves
the entire tensor.

Each row forms a block after substitution. Earlier wiring is internal
to the new cell and no connections join different rows. At each step
$d_b Q$ is polynomial in $h$ since $Y/E=O(h^A)$.
Including the first merger in Lemma~\ref{tensor:mp:speed}, the product
of the merger factors is at most $2^{O((\log h)^2)}$.
All the divisions of block counts used here are exact. Indeed
the counts and factors are powers of two, and
$\log T=(\log h)^4$ leaves more than enough bits even after
the full list of mergers.

\smallhead{A cut through the substituted cells}
Fix a descriptor set aside by Lemma~\ref{tensor:mp:routing} and fix
the nonrail pins. If any cell tensor vanishes, there is nothing
to prove. For cell $v$ and side $\epsilon\in\{-,+\}$ let
$b_{v,\epsilon}$ be the logarithm of the matrix rank obtained
by separating that side's $mN_c$ catalyst ports from the other
catalyst ports and all noncatalyst ports of this cell tensor.
The discarded-term bound gives
\[
 \sum_v\big((mN_c-b_{v,-})+(mN_c-b_{v,+})\big)\ge U_i/(2M).
\]
Group the nonnegative deficits by the $2Q$ pairs of a column
and a side. For one pair $(j_*,\epsilon_*)$,
\[
 \sum_{v\ {\rm in\ column}\ j_*}(mN_c-b_{v,\epsilon_*})
                  \ge U_i/(4MQ).
\]
Choose this pair once for the descriptor, simultaneously for
all rows. Individual cells need not favor the same side.

For the minus side, cut all rows just before that column.
The visits along each rail are wired in increasing column order.
Hence exactly one bit wire crosses per rail, including rails with
no visit in that column. For every cell in the
chosen column, replace the $mN_c$ crossing wires entering its
left catalyst ports by a rank factorization of its left flattening.
The left factor takes precisely those wires and the right factor
has all the remaining ports, so only an index of dimension
$2^{b_{v,-}}$ now crosses there. The sets of wires thus replaced
are disjoint. The plus side uses the cut just after the column and
the right flattenings. In either case all old circuitry, including
earlier splicings, is entirely on one side of the cut within each
cell. There are $r/Q$ cells in column $j_*$. Exactly
$(r/Q)mN_c$ of the $E$ rail wires have been replaced at the cut.
Its total index dimension is at most
\[
  2^{\,E-(r/Q)mN_c}
       \prod_{v\ {\rm in\ column}\ j_*}2^{b_{v,\epsilon_*}} .
\]
Factoring through this index proves
\[
     \log\operatorname{rank}\le E-\frac{U_i}{4MQ}
                              \le(1-\delta)E,\qquad
     \delta=\frac{1}{4M(4+4C_N)} .
\]
In particular the saving is uniform over the heights, the
precisions and the valid descriptors. The descriptor permutation
of labels only permutes the left and right exterior indices separately.
This proof accounts for the identities already present in the
discarded-term estimate without any extra cost for those wires.

\smallhead{Controlling the errors under contraction}
A descriptor records the mergers and permutations, the settings
and the successive exponent changes. At most $T$ cell records
of $O(h)$ additional bits occur in a step. Deterministic sorting
of the block records, choice of assignments and computation of
the new settings use only $V^{o(1)}$ Boolean operations, since
$T^{O(1)}=V^{o(1)}$ and the fixed wiring for each row needs no
individual rail settings. This estimate also holds for the full
list of steps.

Before each simultaneous substitution cut the parents and new
identity tensors, and also the pending calls. Count nonzero
assignments to the remaining network with all exterior pins free,
including all old descriptors, before multiplication by the old
scalar. This count is at most $2^{C_1 B_i}$ for some $C_1$
independent of the requested precision. The initial tagged stage
has $o(B_0)$ incidences. At previous step $j$ the exposed
retained hardware contributed at most $O(U_j)$ to the logarithm
of this count, by Lemma~\ref{tensor:mp:routing}. Compaction and the
new connections use $O(B_j)$ additional incidences, also at the
current step. Identification of wires cannot increase the count.
The descriptor contribution to its logarithm is $V^{o(1)}$.
Summing these bounds gives the assertion. This argument uses the
bound on assignments with calls removed, since the total number
of trivalent gates need not have a precision-independent constant.

Fix one integer $c>C_1+5000$ in Lemma~\ref{tensor:mp:routing} for all
steps. Retain at step $i$ only old exponents $j$ in the interval
\[
             -2048E-(C_1+2)B_i\ \le j<2048E .
\]
Above it, entire terms are divisible by $2^{2048E}$ by integrality.
Below it, their absolute sum in any entry is bounded by
$2^{-2048E-2B_i}$. For a retained old exponent the divisible part
of the routing error stays divisible by $2^{2048E}$ since
$cU_i+j\ge2048E$ using $U_i\ge B_i\ge E$. The small part summed
over all assignments has absolute value at most
\[
                 2^{C_1B_i+2048E-cU_i}\le2^{-2048E}.
\]
In this bound the new descriptor sum has already been performed
in the routing identity, so only assignments of the old network
are counted. Substitution changes the exponent by $O_c(U_i)$.
Thus every resulting exponent is $O_c(B_i)$ in absolute value,
and in particular at most $V^3$ for all large $h$. The common
denominator for all set-aside terms divides a power of two of
exponent $eh^{O(1)}$. There are at most $2^{V^{o(1)}}$ such
terms including the sum over steps. Telescoping the errors over
$O(\log h)$ substitutions and the original compression step
gives the claimed divisibility and absolute bounds.

\smallhead{Termination}
The accumulated retained hardware uses
$O_c(B_{J-1}(\log h)^{O(1)})$ gates by the geometric growth of
the budgets. The physical volume left below the cutoff is
$O(B_{J-1})$. To execute an exact call of height $g<(\log h)^2$,
sort the output words by their attached addresses. Require the
addresses in sorted order to be exactly the full consecutive
list and require the words to match the corresponding input words.
For a disabled call enforce the prescribed inactive data.
These are deterministic checks.

For completeness a comparator circuit of depth $O(g^2)$ suffices.
Sort two halves in opposite orders and merge their concatenation
by comparing antipodal positions, moving the smaller entries to
the first half and recursively merging each half. To check the
merge, threshold the keys at any value. The ones of the resulting
binary sequence form a cyclic interval. After the antipodal
comparisons the first half has the intersections of the paired
ones and the second half their unions. In each half the ones
still form a cyclic interval, and either the first half has no
ones or the second has no zeros. Induction sorts every threshold
and hence the original keys, since thresholding commutes with
comparisons. The depth of a merge is $g$, proving the asserted
total depth. Passing the full records through a comparator takes
$O(w(g)+g)$ trivalent gates, so the exact calls cost only
$(\log h)^{O(1)}$ times their volume. All auxiliary bits have
unique valid extensions. The final size is therefore
$O_c(Dh^{3\kappa}(\log h)^{O(1)})\le Dh^{4\kappa}$ for large $h$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{tensor:mp:accelerate}]
Choose $0<\kappa<\min(1,a/10,\epsilon/8)$, then choose $K$
as in Lemma~\ref{tensor:mp:speed}. Begin with one factor per block,
exponent zero and size bound $TV=eh^A$. Use Lemma~\ref{tensor:mp:descent}
as long as the size bound exceeds $eh^{\epsilon/2}$. The normalized
bound $y=Y/e$ changes by $y\mapsto h^{-(a-4\kappa)}y+h^{4\kappa}$.
After $j$ steps it is at most
\[
 h^{A-j(a-4\kappa)}
       +\frac{h^{4\kappa}}{1-h^{-(a-4\kappa)}} .
\]
For a fixed $j>A/(a-4\kappa)$ this is $o(h^{\epsilon/2})$.
While a step is required its input bound stays between $e$
and $TV$ since the recursion strictly reduces the bound in that
range above the stopping threshold. The total factor count
per block still has logarithm $O((\log h)^2)$. Summing the
divisible and small errors over a bounded number of steps gives
the stated bounds $2^{1000E}$ and $2^{-1000E}$. The matrix $C$
formed by the remaining errors has the asserted common denominator
and satisfies
\[
       \operatorname{rank} C
             \le 2^{V^{o(1)}}2^{(1-\delta)E}
             \le 2^{(1-\delta/2)E}.
\]
The two-terminal value $2\log\operatorname{rank}C$ is therefore
at most $(2-\delta)E$, with the convention that the zero matrix
has value $-\infty$.

\smallhead{A fixed network for the slot permutations}\label{tensor:mp:benes}
There are enough final identical blocks to group them in batches
of $H$, as $H$ and the block count are powers of two and
$\log H=K\log h$. In numbering the internal elementary slots use
the low $\log H$ bits for the replica index, and use the same
convention on the exterior. Bundle corresponding pins, including
configuration pins, and carry the $P$ pins of one factor as one
record.

Any permutation of $T$ records can be realized by $O(\log T)$
layers pairing addresses that differ in one prescribed bit.
Indeed, pair on the same bit in the first and last layers and
use two half-size networks in between. Draw one edge per record
from its input pair to its requested output pair. In this
bipartite multigraph every vertex has degree two. Alternating
two colors on each even cycle sends exactly one record of each
pair to each inner network. Recurse on the remaining bits.
This gives the binary Bene\v{s} network and a deterministic
polynomial-size Boolean procedure for the switch settings, by
using the least unvisited edge to start each cycle.

A layer on a replica bit accesses its partner by the corresponding
exclusive-or displacement. A layer on another bit connects equal
replica indices at distinct base addresses. Each record switch
uses the same circuit in all copies, with only its setting supplied
through a pin. This is precisely the required replication.
The additional cost $O(TP\log T)=O(e(\log h)^4)$, together with
the previous size $eh^{\epsilon/2}$, is at most $eh^\epsilon$
for large $h$. The settings, validity tests, exponent calculations
and bundle padding require only $V^{o(1)}$ bits and Boolean gates.
\end{proof}

\subsection{Programming the accelerated contraction}\label{tensor:mp:controller}
We finish the planar argument by making the original product compute
a compressed version of its replacement plus an identity. This is the
self-application step of \cite{ATG}, here with one rail direction. We
keep each rail interval in its original position within a bundle.
For this purpose we balance several coordinates at once. There are
at most $h^{.05}$ such positions, and the number of resulting classes
is still $V^{o(1)}$.

The point of the construction is an exact identity for the original
program and an approximate identity for its replacement. The original
program will sum two branches. One gives the identity matrix and
the other verifies a compressed computation of the replacement.
The cost of choosing a branch and prescribing its instructions must
be small on the scale $E$ of the logarithm of the matrix size.
In particular, the program that writes the instructions will only
handle descriptions of long strings.

\smallhead{The two computations}
Use Lemma~\ref{tensor:mp:compressor} with its constant $a$, and choose
a rational $0<\epsilon<a/10$ in Theorem~\ref{tensor:mp:accelerate}. Throughout this argument
a basic overhead has a fixed exponent independent of $K,A$ and
the precision ratios. Take an integer $c$ larger than the exponents
of all the finitely many basic overheads below, including products of
them, with at least one unit of slack. Then choose $K>100c$
sufficiently large and $A>10c$ sufficiently large. The elementary factor is a universal signed machine on
$128h$-bit words with a program field of $h^2$ bits and step limit
$L=\lfloor V/h^{c_0}\rfloor$, for a sufficiently large absolute
$c_0<c$. It reads its other pins as data. It fits in $V$ trivalent
vertices. Indeed, guess a chronological trace, check the instructions
and sort accesses by address and time. Check the first value against
initialization and each later value against its predecessor. These
checks give exactly one trace per accepting path, with unused bits
fixed. Comparisons, simulation, initialization of the $P$ pins and
a sorting network cost $(L+P)h^{O(1)}$ gates. All tables are fixed
before choosing which program to load. Fix a finite instruction set,
with bounded fan-in Boolean and word operations costing a polynomial
in $h$ per instruction. Unused guess fields are zero and the sign
register starts at $+1$. Only its final value is emitted as a weight.
A run of the deterministic controller below, in contrast, takes the
program as a read-only argument and produces instruction data,
without evaluating the signed programs described by those data.

Here one may sort $n$ records, padded to a power of two, in
$O(\log^2(2n))$ layers, each pairing by a single bit flip. Recursively
sort the halves in opposite orders, then merge by comparing opposite
positions and merging the resulting halves the same way. To verify
the merge, threshold at any key. Ones then form a circular interval.
The comparisons put all ones into the upper half if they fit,
otherwise they fill that half. The remaining nonconstant half again
has its ones in a circular interval. Induction and all thresholds
prove correctness. A fixed tie rule makes every operation deterministic.

Fix the accelerator for this universal factor, leaving all its
program bits among the free pins. Let $\delta>0$ be a uniform saving in the exponent of the rank bound
in Theorem~\ref{tensor:mp:accelerate}, so that it is at most $(1-\delta)E$ in binary
logarithms. With $\sigma$ a sufficiently small fixed power of two set
\[
 \lambda=\sigma e<\min(E/100,\delta E/4),\qquad
 p_w=16\lambda/T,\qquad 2p+p_w<P .
\]
Use the three budgets
\[
 D=e h^{-K+c},\qquad B=e h^{-K+10c},\qquad m=e h^{-K+20c}
\]
for fixed advice, writable auxiliary pins and controller steps,
respectively. For large $h$ the capacities $p,p_w,B/T$ and $\lambda$
are powers of two divisible by $H$, and $H$ divides $T$.
Since $B/T=Ph^{-K+10c}$, the remaining pins suffice for all $B/T$
bits, including the $h^2$ program bits. Fix the exterior rail order
once and for all.
Group the $E$ consecutive pairs into bundles of $H$, each consisting
of $U_0$ consecutive intervals of $Q=H/U_0$ pairs. A pair always
has its first end on the row side and its second on the column side.

For now allow any deterministic program $u$ of $h^2$ bits. Supply
public parameters and read-only inputs $Y,u,d$, where the advice
$Y$ has at most $D$ bits and will be fixed independently of $u$.
The selector $d$ ranges over all binary strings of length at most $m$,
with its length supplied. Reject nondeterministic instructions and
use the controller only to produce unsigned data.
Use only accepting runs within $m$
steps with the following legal outputs.
\begin{itemize}
\item Specify an integer $|j_d|\le100E$ and $B/T$ bits per factor
including that factor's program.
\item Assign the fixed rail intervals to factors, keeping both ends
together, preserving their sides and the order within each interval.
Each factor receives exactly $p/H$ intervals of each position in a
bundle. The routing procedure below determines their order at the
destination.
\item Choose a multiple $\ell$ of $H$ between zero and $\lambda$.
For a string $w$ of $\ell$ bits take two copies, each padded with
zeros to length $\lambda$, then extend the array with zeros to
$Tp_w$. Allocate whole bundles of this array to factors, $p_w/H$
bundles per factor.
\end{itemize}
Use fixed disjoint pin fields and zero-fill all other pins. Write $Z(u)$
for the sum of the resulting products over $d,w$ weighted by $2^{j_d}$.
The two exterior indices are the two lists of $E$ rail bits. Let
$\widehat Z(u)$ use the same assignments in the accelerated sum.
For each fixed $d,w$ the rail matching only reorders rows and columns.
Subadditivity of rank and the bound of $2^{m+1+\lambda}$ summands give
\begin{equation}\label{tensor:mp:difference}
 Z(u)-\widehat Z(u)=C+G+L_0,\qquad
                \operatorname{rank} C\le2^{(1-\delta/2)E}.
\end{equation}
Indeed $m/E=64h^{-K+20c}\to0$, so $m+1+\lambda\le\delta E/2$
eventually. Every assignment of the nonrail pins and permutation
of the rail indices is fixed before the row and column bits vary.
The bound therefore applies to the whole matrix for a summand.
The common denominator exponent of $C$ is at most the largest
original exponent plus $100E$, hence $eh^{O(1)}$. Multiplication by
$2^{j_d}$ loses at most $100E$ in either precision. Thus $G$ is
entrywise divisible by $2^{900E}$ and
$\|L_0\|_\infty\le 2^{-900E+m+1+\lambda}\le 2^{-100E}$.

\smallhead{A router preserving interval positions}
We give the routing detail since a general permutation of all the
individual bits would be too expensive. On $n$ ports, $n$ a power
of two, we first construct a fixed linear-size network that matches
any two equally large selected subsets on opposite sides in an order
chosen by the network planner. Precomputed graphs are allowed.
All switch settings can be computed in linear work on port records.

For this, fix a sufficiently small constant $\alpha>0$. A constant
number $d$ of independent uniform perfect matchings suffices to hit
every pair of opposite sets of size $\lceil\alpha n\rceil$, since
$4^n(1-\alpha)^{d\alpha n}<1$ for large enough $d$. Greedily match
along these edges. Fewer than $\lceil\alpha n\rceil$ selected ports
remain on either side. Each side can be injected into $n/2$ ports
on a fixed graph with eight choices per input. Indeed choose the
eight destinations independently with replacement. For $1\le j\le
\alpha n$, the probability of some $j$ inputs having at most $4j$
neighbors is bounded by
\[
 \binom nj\binom{n/2}{4j}(8j/n)^{8j}
       \le\big(\mathrm e^5 8^4(j/n)^3\big)^j .
\]
Choose $\alpha$ so the sum over $j$ is less than one. In every
remaining nonempty subset of inputs some destination has exactly
one incident selected edge. Assign it and delete that input. A
queue of degree-one destinations and incidence counters give linear
work. Fixed fan-in trees realize even high-degree destinations with
linear total size, by selecting a single signal and fixing unused
values. Reverse this construction at the output side. Recurse on
$n/2$ ports, ending at one port. The geometric series proves the
size and work bounds. Use fixed priorities throughout.

Apply this construction to bundles, independently for each interval
position. Split by the next destination factor bit, making two
copies for the two halves. At each position exactly half of the
current bundles must go to each half, by the quotas. Route the
corresponding selected inputs to those output ports. Iterate for
$\log T$ levels. The two rail ends use identical settings. Shared
strings use the same procedure with a whole bundle as one interval.
There is no prescribed matching within the selected half.
At each level record the actual output port of each selected
input and carry its remaining destination bits to that port.
The quotas at the next level are consequently preserved, and
the last recorded order gives the addresses for the instructions.
All positions use identical topology. Broadcast one control bit
per interval by successive doublings within the interval, starting
from a single designated lane with zeros elsewhere and using OR
with XOR partners. These are deterministic trivalent circuits. Route the
two copies of an input through their respective subnetworks with
the unselected branch masked to zero. Fix all unused signals and
switch settings deterministically. Each routing therefore has one
internal realization for the prescribed data.
For each group of $H$ factors transpose the $H$ rows of $H$ lanes
at each bundle location to get the required pin order. To exchange
one row and column address bit, the output at a position with
unequal bits takes its input from the other row and the lane displaced
by that bit. Equal bits use the original position. Two candidate
edges, fixed copies and a selector depending on lane and base
address implement this exchange. Doing this for all bits costs
$O(\log H)$ layers.
The router therefore has replicated topology of size
$e(\log h)^{O(1)}$, with $(e/Q)(\log h)^{O(1)}$ control bits and
$(e/H)h^{O(1)}$ description and planning work. The last bound counts
records of intervals, never their individual bits.
\smallhead{Separating the long sum from the short records}
Build one replicated graph containing the accelerated hardware and
routers. Pair the two ends of each open rail at one base vertex
with the four-index table $\ind_{a=x}\ind_{b=y}$ connecting them
independently to their continuations. A free bit at each of the
first $\ell$ shared positions, copied once, sums over $w$ internally.
Make this graph independent of $\ell$ by exposing activity controls
per bundle, forcing inactive positions and unused pins to zero.
Expose the $B$ auxiliary bits, the accelerator settings and the
designated switch and activity controls. All fixed zeros are imposed
locally. In particular a control bundle needs only its designated
bits as transmitted data, even when represented by a full bundle of
open pins. An interval of $Q$ lanes uses one designated lane for a switch
bit, with the other lanes fixed to zero at the input of the
broadcast. Thus a base switch needs at most $U_0$ transmitted
bits for all $H$ lanes. All graphs and orders here are independent
of $u$. The total size fits
$S=H\lceil e h^{2\epsilon}/H\rceil$, with $s=S/H$ base vertices.

For fixed rail bits $r$, let $A_0(r,b)$ denote this contraction on
the remaining pins $b$. At each $|j_0|\le V^4$ the exterior linear
map takes the sum
\[
  (\mathcal L_{u,j_0}A_0)(r)=
  \sum_{\substack{d,\theta\ \mathrm{valid}\\ j_d+j(\theta)=j_0}}
                    A_0(r,b_{u,d,\theta}).
\]
Here validity includes checking $u$ on its selector and the accelerator
on descriptor $\theta$, and the pins include all switch controls.
Each pair contributes separately, also when the pin assignments
agree. Canonical encoding gives at most $2^{m+V^{o(1)}}$ terms.
The weighted sum over $j_0$ with weights $2^{j_0}$ is $\widehat Z(u)$.

\smallhead{Compression before the choice of advice}
The side computation will read advice describing the compression
itself. We therefore first retain \emph{all} assignments $(r,b)$
of the open pins of $A_0$. For each integer $|j_0|\le V^4$ let
$\iota_{j_0}$ insert an array into the $j_0$ component of a direct
sum of arrays, with zero elsewhere. The exterior map for $j_0$ in
Lemma~\ref{tensor:mp:compressor} is $\iota_{j_0}$. Its exponent is $j_0$.
There are $O(h)$ bits in this index and each output coordinate
uses at most one entry per map. Apply the lemma to
$\sum_{|j_0|\le V^4}2^{j_0}\iota_{j_0}A_0$ with
\[
    N=\left\lceil\log(256 C_S S/\lambda)\right\rceil,\quad
    X_*=C_S S/2^N,\quad z=21E .
\]
Indeed $s\ge V^{.9}$, $S\le V^{1.2}$ and
$N=2\epsilon\log h+O_\sigma(1)\le a\log h$ for large $h$.
Also $\lambda/512<X_*\le \lambda/256$, so $h\le z=O_\sigma(X_*)$
and $m+V^{o(1)}=o(X_*)$. Write $v=(j_0,\xi,\tau_1)$ for a public
setting. In particular, at every $(r,b)$ we have
\[
  2^{j_0}A_0(r,b)
  -\sum_{v:\,v_1=j_0}2^{j'_v}N'_v(r,b)
   \in 2^{21E}\Z+[-2^{-21E},2^{-21E}],
\]
where $N'_v$ denotes the task tensor without its scalar. The
templates, reports and task plans are independent of the still
unspecified exterior sums $\mathcal L_{u,j_0}$.

We can therefore fix $Y$ now, including the base graph, routing
graphs, orders and control locations, the accelerator's configuration
circuits and the compressor's dictionary and fixed data. These
require $s h^{O(1)}+V^{o(1)}\le D$ bits. Given $d,\theta,j_0$, the
side computation checks the controller run by a fixed interpreter,
checks the quotas and the required exponent, and computes all
transmitted pins in $m h^{O(1)}$ steps. It processes only the $B$
auxiliary bits, $V^{o(1)}$ accelerator settings and
$(e/Q)(\log h)^{O(1)}$ sparse controls, with basic overhead. The
$\ell$ freely summed bits stay inside the graph.

Now apply the integer maps $\mathcal L_{u,j_0}$ to the separate
components and add. Even counting repeated assignments, the total
number of entries used for each $r$ is bounded by
$(2V^4+1)2^{m+V^{o(1)}}=2^{o(X_*)}$. Divisibility by $2^{21E}$
is preserved, and the small error is at most $2^{-21E+o(X_*)}$.
The number of surviving paths is at most $2^{X_*+o(X_*)}$ after
this summation, by the same count and the entrywise path bound.

Retain only settings of exponent $-30E\le j'_v<20E$.
Higher terms are divisible by $2^{20E}$ by integrality of each
task contraction. Lower terms together have absolute value at
most $2^{-30E+X_*+o(X_*)}\le 2^{-21E}$, since $X_*\le\lambda/256$.
For the resulting sum
$F(u)=\sum_{v\ {\rm retained}}2^{j'_v}\mathcal L_{u,j_0}N'_v$
we obtain, entrywise,
\begin{equation}\label{tensor:mp:remaining}
 F(u)-\widehat Z(u)\in2^{20E}\Z+[-2^{-19E},2^{-19E}].
\end{equation}

\smallhead{Verifying the exterior map}
Each surviving public setting describes a main task graph with the
original pin intervals. Attach a trace verifier summing over
$d,\theta$ for the exterior map. Its instructions, memory accesses
and final output reads have $m h^{O(1)}$ rows of $O(h)$ bits.
Reserve consecutive rows for initialization from $Y,u,j_0$ and the
public parameters, guesses of canonical encodings of $d,\theta$,
deterministic execution, and a trailing read for each transmitted
pin. Order the reads by destination bundle, using the corresponding
output addresses. Include program fetches and all memory accesses,
with one access per row and a unique time index. Check successive
processor states. In the list sorted by address and time require a
zero initial value at each address, consistency of consecutive values
and unchanged contents on reads. Require acceptance and prescribe
all padding and unused fields uniquely. A failed check gives zero.
The only choices on a successful trace are the pair $d,\theta$.

To keep the individual caps small, pad the trace to a power of two
and split it into aligned tiles of $2^{\lfloor .4h\rfloor}$ rows.
Each tile handles its own rows. Adjacent tiles exchange boundary
records for chronology and sorted memory checks. In a sorting
layer across tiles a whole tile exchanges records with its XOR
partner. Each task verifies the data it sends and computes its
own output rows from the two inputs. The tile plan follows from
its address and layer numbers. Each tile has work and communication
$V^{.4}h^{O(1)}$. Deliver dense pin outputs in the prescribed bundle
order by splitting the output list at tile and interval boundaries.
Deliver sparse controls only once and impose the remaining zeros
locally. Each accepted pair gives exactly one checked trace.
The open rail intervals stay with the main tasks, the two ends of
an interval assigned together by the compressor.

We record the bounds paid even for a public setting whose tasks
subsequently reject. The setting fits in $D$ bits, and the full plan
of caps, connections and intervals takes $D h^{O(1)}$ work and bits.
Indeed the main plan uses $s h^{O(1)}+V^{o(1)}$, there are at most
$V^{.7}$ tile addresses, and splitting dense outputs introduces at
most the sum of the numbers of old boundaries. There are at most
$4S/Q$ dense intervals and $(e/Q)(\log h)^{O(1)}$ sparse controls.
The fixed initialization data cost $D h^{O(1)}$. To see this,
put the advice in consecutive initialization rows and store in each
tile only its own slice of these rows. Initialization with zeros,
the layout of the variable guesses and the regular sorting layers
are specified by ranges and addresses. Thus the planner writes
neither a full trace nor a copy of the $D$-bit advice per factor.
The common dictionary of $V^{o(1)}$ bits can be copied to every
factor, since $TV^{o(1)}=V^{o(1)}$. The length of
messages, counted once each, is at most
\[
 X_*+Sh^{-.01}+m h^{O(1)}<\lambda/64.
\]
Total work is $Sh^{O(1)}$ and each task uses at most $V^{.5}$ steps,
including its actual reads. Each task description includes its
header, a nonzero length allowance, and $O(h)$ bits per connection
or incident interval for indices and offsets.

\smallhead{Packing the instructions}
Assign to a task the following coordinates. Use its work cap, incident
message length counting both endpoints, description length, and the
number of rails it receives at each of the $U_0$ interval positions.
Count rails in pairs, so the mean at one position is $p/U_0$.
Record zero separately and bin positive coordinates geometrically
with ratio $1+\rho$, for a small fixed rational $\rho>0$. There are
at most $(O_\rho(h))^{U_0+3}=V^{o(1)}$ joint classes. Sorting the
records by class and cycling through the $T$ factors within each
class gives for each coordinate the estimate
\[
               |z_i-\bar z|\le\rho\bar z+V^{.7}.
\]
Indeed paired tasks of two factors in one class differ by at most
$\rho$ times the second load, and at most one task remains unpaired,
with coordinates at most $V^{.6}$. For this last bound, every
incident bit or rail is covered by the task's work cap, and a tile
has at most $V^{.4}h^{O(1)}$ bits of initial data and port records.
Main tasks have at most $Hh^{O(1)}$ such bits. Sum over classes and average over
the second factor. Only occupied classes need listing, and their
records, including the $U_0$ coordinates, have basic processing cost. For example the
rational endpoints through the last occupied bin have $O_\rho(h)$
bits, so direct comparisons and sorting require only basic work per
record.

For each position move whole rail intervals from excess factors to
deficient ones, without moving the tasks. The quota $p/H$ intervals
is integral. Always match a surplus with a deficit until one is exhausted,
so no factor both gives and receives intervals in one position.
Forward both ends of a moved interval from its new factor to the
original task by messages checked against the new factor's rail
pins. Each factor thus
adds at most $2(\rho p+U_0 V^{.7})\le\lambda/(16T)$ incident bits
for sufficiently small $\rho$, since $\lambda/(pT)$ is fixed and
$T=V^{o(1)}$. The old mean was at most $\lambda/(32T)$, so every
new incident load is at most $\lambda/T$. Pack the messages in
order for each ordered pair of factors, including equal factors.
Pad each string by checked zeros to a multiple of $H$. This gives
$\ell\le\lambda/2+T^2H\le\lambda$, and incident length at most
$\lambda/T+2TH<p_w$. Send one copy of each bundle to its sender
and the other to its receiver, filling unused slots from the zero
tail. The two copies determine a single assignment of all messages.
All wire checks therefore count such assignments exactly once.

Use the actual computed router order in the instructions. Cutting
strings at both message and bundle boundaries adds at most the sum
of their boundary counts. The extra forwarding needs $O(P/Q)$
ports per factor. With the common code and dictionary each factor
fits, since its description length and execution cap are at most,
respectively,
\[
 \begin{aligned}
 &(D/T)h^{O(1)}+V^{.8}+(P/Q)h^{O(1)}=o(B/T),\\
 &(S/T)h^{O(1)}+V^{.8}+P h^{O(1)}=o(L).
 \end{aligned}
\]
The first bound includes the balanced headers. Indeed
$D/B=h^{-9c}$, $(P/Q)/(B/T)=U_0 h^{-10c}$ and $B/T=V^{1+o(1)}$.
Here even splitting a message at every bundle boundary costs
at most $O(p_w/H)$ extra records per factor, since the incident
bit strings are concatenated before splitting. For the second use
$S/T=O(P h^{2\epsilon})$, $P=V/h^A$ and
$A>10c>c_0+c+2\epsilon$. The second bound includes
gathering and checking all bits, performing the tasks in separate
memory regions and multiplying their signs. Addresses and clocks
fit the stated machine words since all array lengths are less
than $V^4$. The controller uses $(D+B)h^{O(1)}=o(m)$ steps for
public checks, allocations, route planning and writing the
instructions. Here $T^2=o(D)$, $e/Q\le D$ and $B/m=h^{-10c}$. The controller
writes interval addresses and lengths without processing the
individual rail and message bits. These are basic overheads, with
$c,K,A$ chosen in the stated order.

\smallhead{A fixed program}
Now load the program performing exactly this planning algorithm.
Its fixed interpreters use the public parameters and read-only
advice, so its code fits the $h^2$ bits for large $h$. Reject all
other selector encodings, checking the supplied length first.
One branch accepts one selector with exponent and shared length zero,
and assigns every factor the program testing equality along each
of its rails. This gives the identity $I$. The other branch accepts
one canonically encoded selector of length at most $D+1$ per valid retained public setting
$v$, emitting $j'_v$ and the packed instructions. In describing
the initial rows of the side trace it copies the $h^2$ bits of
its own read-only input. To make the dependence precise, first
write this algorithm with an arbitrary $h^2$-bit argument $x$ for
those initialization rows. It writes the instructions testing $x$
and never runs the trace being checked. The program can therefore
be finished before setting $x$ equal to its own padded code $u$.
The same $Y$, accelerator and main task plans work for this choice.
The trace executes the controller only to verify its output data.
The programs specified by those data are not run inside that trace.

Fix the rail bits and a retained setting $v$. An accepting side
trace determines $d,\theta$ and its output bits, with weight $+1$.
For each signed path of the main tasks at these bits there is a
unique string $w$ encoding all inter-task messages, forwarded rails
and forced padding. Conversely, in an accepting collection of local
runs the two ends of every message agree, giving one main path
together with its side trace. Local guesses remain local, and the
product of the emitted signs
is exactly the path sign. Hence the second branch for $v$
contributes precisely
$2^{j'_v}(\mathcal L_{u,j_0}N'_v)(r)$ at rail bits $r$. The old
selector guessed in the side trace is independent of the public
selector. The trace and padding rules preserve even the multiplicity
of repeated pin assignments. Consequently $Z(u)=I+F(u)$ exactly.
Combining \eqref{tensor:mp:difference} and \eqref{tensor:mp:remaining} gives
\[
      I-C\in2^{20E}\Z+[-2^{-18E},2^{-18E}]
                       \quad\text{entrywise}.
\]
The denominator exponent is at most $eh^{O(1)}=E^{1+o(1)}$.
The rank bound in Lemma~\ref{tensor:mp:rank} contradicts
$\operatorname{rank} C\le2^{(1-\delta/2)E}$. This proves the
existence of the modular plane.

\smallhead{Return to natural logarithms}
The proof of Theorem~\ref{tensor:mp:flat} is complete. Multiplying the
binary log values by the natural logarithm of two restores
\eqref{tensor:eq:soft} with natural logs and the same metric and widths.
Modular inequalities are unchanged by this normalization.

\clearpage

\secmark{The square construction and the height bound}{The height bound}\label{app:square}
We bound one integer modulus for each tensor power. Its prime
factors may vary freely with the power. The terms of high spectral
value in a binomial expansion are divisible by a large power of
this modulus. We transfer that power to the scalar of a comparison
map before rounding the map. This leaves just one family of
coefficients to estimate on the boundary of the square.
The geometry of the square, the rounding argument and the treatment
of binary labels follow \cite[Sections A2--A6 and A8]{ACH} and
\cite[Appendix A]{ATG}.

The square has two different roles. A comparison in the blocked
order attaches a large value to the full square. After contraction
of its interior, an upper bound at \emph{ordinary} spectral points
allows exact simulation of the terms with many occurrences of the
lower-valued summand. We will separate these two assertions by
tensors supported on a fixed mesh. The very last step uses that
the evaluation of Lemma~\ref{tensor:ac:min} is itself blocked.

\subsection{Comparison on bounded blocks}\label{tensor:sq:blocks}

Logarithms are natural again. We work over $\Q$. In the order of
Section~\ref{tensor:mp:pre} an individual matrix can involve all copies of
its input. Here we will need to choose coefficients separately on
bounded groups of copies. We give the rational argument of
\cite[Appendix A2]{ACH}. A prescribed initial partition is essential
because the common coarsening of two partitions into pairs can have
arbitrarily large parts.

\smallhead{The test}
On a fixed set of at least two parties choose integral representatives
of $X,Y$. Write $X\preceq_b Y$ if the following holds for every
$\epsilon>0$ and all integers $c,s\ge1$. For every sufficiently
large $n$ and every partition of $[n]$ into sets of size at most $s$,
called \emph{seeds}, require
\begin{equation}\label{tensor:sq:test}
 \begin{gathered}
 X^n=P_n+G_n+L_n,\qquad
 (G_n)_i\in 2^{cn}\Z,\qquad |(L_n)_i|\le 2^{-cn},\\
 P_n=\sum_{\nu=1}^{N_n}\lambda_\nu
 \bigotimes_{D\in\mathcal D_\nu}
 \left[\left(\bigotimes_v A_{\nu,D,v}\right)Y^{|D|}\right],
 \qquad N_n\le e^{\epsilon n}.
 \end{gathered}
\end{equation}
The errors are entrywise. Each $\mathcal D_\nu$ is a partition
coarsening the seeds. At party $v$ the integral map $A_{\nu,D,v}$
has the output format of $X$ on the positions in $D$. The factors
in the formula are put back in their original positions. Block
sizes are bounded and the maps come from a finite list.
The $\lambda_\nu$ are dyadic of absolute value at most $e^{O(n)}$
and denominator dividing $2^{O(n)}$. All bounds, the list and the
threshold for $n$ may depend on $X,Y,\epsilon,c,s$ but are uniform
in $n$ and in the seeds.

One may first use finitely many rational maps and real scalars of
at most exponential size, allowing a margin in the low error.
Clear denominators block by block into each scalar. The unscaled
integral terms have entries bounded by $2^{O(n)}$, even after
summing their absolute values over $\nu$. Rounding the scalars to
multiples of $2^{-an}$ therefore costs at most $2^{O(n)-an}$ per
entry. Choose the integer $a$ last. This changes only the low error.

\begin{lemma}\label{tensor:sq:pre}
Blocked comparison is a semiring preorder extending rational
restriction. It is preserved by grouping parties and adjoining
trivial legs, and $X\preceq_b Y$ implies $X\le_M Y$.
\end{lemma}
\begin{proof}
Apply exact restriction maps separately at every position, taking
their products on the seeds and rounding as above. In
any blocked test with singleton seeds take the product of the
block maps at each party and absorb each scalar at one party.
For binary rate $\epsilon$ use term rate $\epsilon\ln 2$ in
\eqref{tensor:sq:test}. Before tensoring, the matrices are from a fixed
finite integral list. Their tensor products have at most exponential
entry size. Including the scalar keeps the dyadic heights $O(n)$.
Putting the maps side by side gives a restriction from at most
$2^{\epsilon n}$ direct copies of $Y^n$, with precisely the same
two errors. This is \eqref{tensor:mp:def}. In particular $X\preceq_b0$ forces $X=0$ by
Lemma~\ref{tensor:mp:order}.

For transitivity take an outer test for $X\preceq_b Y$ at rate
$\epsilon/2$ and accuracy $c+1$. Its maps including the scalars
have common denominator dividing $2^{Cn}$ and their sum of
absolute row sums over the terms is at most $2^{Cn}$ for some
fixed integer $C$. In each term use its blocks as the seeds of a
test for $Y\preceq_b U$ at rate $\epsilon/2$ and accuracy $c+C+2$.
The new high errors remain divisible by $2^{cn}$ and the new low
errors together cost at most $2^{-(c+2)n}$. The inner blocks are
unions of outer blocks, so composing the maps within them again
gives a finite list. The inner seed bound can be taken to be the
outer block bound, fixed before the inner test is chosen. Its
threshold is therefore uniform over all outer terms, including
when their number increases with $n$. Term counts multiply. This proves transitivity
and hence independence of representatives. Grouping parties or
adding trivial legs works on every block. Tensoring with an integral
tensor $V$ uses the identity on the corresponding factors of $V^n$,
increasing the starting accuracy to absorb their exponential size.

For addition suppose $X\preceq_b Y$ with $Y\ne0$, and adjoin $V$.
Choose a large fixed $d\ge s$ with $\log(3d+1)/d<\epsilon/3$.
Collect seeds until the size reaches $d$, repeating and attaching
a final short remainder to the preceding group. Group sizes are in
$[d,3d]$. Sort the words of $(X\oplus V)^n$ by the counts of
first-summand positions in these groups. There are at most
$(3d+1)^{n/d}$ patterns.

Fix a pattern with total count $j\ge\theta n$, where $\theta>0$
will be fixed below. Use the test for $X^j$ from $Y^j$ at rate
$\epsilon/3$, using the nonempty sets of first positions in the
groups as seeds in their common order. Choose its accuracy $c'$
so that $2^{-c'j}\max(1,\|V\|_{\max})^{n-j}\le 2^{-(c+1)n}$ and
$c'j\ge cn$, where $\|V\|_{\max}$ is the largest absolute entry.
A single term works for every word with this pattern. Enlarge
each block to include the whole groups supplying its seeds, leaving
zero-count groups separate. At each party, read the local summand
tags, reject incorrect counts, order the first positions within
each group, apply the chosen map and restore the positions and tags,
passing the other positions unchanged. These are bounded integral
block maps from a finite list. The input tags agree at all parties
and distinct output words have disjoint support, so the error
bounds hold entrywise without a factor for the number of words.

For $j<\theta n$ write $X$ exactly as a sum of $R$ rational
restrictions of $Y$, possible by extracting a nonzero entry and
expanding $X$ in coordinates. Use the same tag rule with at most
$R^j$ terms, taking $\theta$ so small that $\theta\log R<\epsilon/3$.
Rounding last, the total rate including the patterns is below
$\epsilon$. The case $Y=0$ was settled above.
\end{proof}

Call a spectral point \emph{blocked} when it is monotone for
$\preceq_b$. These points form a compact family and contain all
points monotone for $\le_M$, in particular all nontrivial
flattening ranks by Lemma~\ref{tensor:mp:order}.

\smallhead{Batching without splitting seeds}
We record the argument also for a single test. Suppose $Y\ne0$.
For given $\epsilon,c,s$ it suffices to find integers $h,r\ge1$
with $\log r<\epsilon h/3$ and tests of $X^h$ from $rY^h$ in
units of length $h$, with rate $\epsilon h/3$, accuracy $(c+1)h$
and seed bound $s$. Here $r$ denotes direct copies. These tests
must work for all sufficiently large numbers of units.

Indeed, batch seeds of the same size $u$ in groups of $h$. Align
their first positions to make one unit, their second positions
to make another, and so on. The $u$ units together form one new
seed. Fewer than $h\sum_{u=1}^s u$ positions remain. Apply the
test on the $m$ units so obtained, where $hm=n-O(1)$. Expanding
the copy tags gives at most $r^m$ choices per term, each obtained
by inclusions on the individual blocks. The resulting blocks
respect every original seed in the batches. On the remaining
positions tensor the equality with the actual integral target,
expressing that factor in the main term by a bounded sum of
rational restrictions from the corresponding power of $Y$.
Keep the remaining seeds together as a single block if needed.
Integrality preserves the high error and the bounded loss on the
low error leaves room to round last. Since $(c+1)hm\ge cn+n/2$
for large $n$, both precisions hold. The number of terms is at
most $O(1)e^{\epsilon hm/3}r^m\le e^{\epsilon n}$.

\begin{lemma}[Blocked comparison]\label{tensor:sq:order}
For tensors on the same party set,
\[
 X\preceq_b Y \quad\Longleftrightarrow\quad
 F(X)\le F(Y)\quad\text{for every blocked spectral point }F .
\]
\end{lemma}
\begin{proof}
Only the reverse implication needs proof. The zero cases follow
from restriction and flattening ranks. For nonzero tensors the
separation and strict comparison proofs of
Lemmas~\ref{tensor:sp:cone} and~\ref{tensor:sp:strict} apply with the preorder
of Lemma~\ref{tensor:sq:pre}, just as in Lemma~\ref{tensor:mp:order}. Indeed
each nonzero class lies between $1$ and a positive integer,
addition and multiplication preserve the order, and a flattening
rank witnesses the ordinary order on integers. For each fixed
$a\ge1$ the tensor $2Y^a$ strictly dominates $X^a$ at every
blocked point. Thus for an integer $C_a$ independent of $j$,
\[
 X^{aj}\preceq_b (C_a2^j)Y^{aj}\qquad(j\ge1).
\]
Choose $a$ and then $j$ large enough that
$\log(C_a2^j)/(aj)<\epsilon/3$. Batching with $h=aj$ proves
the required test.
\end{proof}

\subsection{A minimal plane for blocked comparison}\label{tensor:sq:plane}

A spectral space is blocked if its spectral points on every finite
set of positive width are blocked. The property passes to sublists
and repetitions by Lemmas~\ref{tensor:sq:pre} and~\ref{tensor:sp:scale}, and
to completions and pointed ultralimits by Lemma~\ref{tensor:sp:limit},
since the extra inequalities are closed.

\begin{lemma}\label{tensor:sq:extend}
Every finite blocked spectral space has a complete geodesic
$\mathrm{CAT}(0)$ blocked extension retaining all old values.
\end{lemma}
\begin{proof}
Use the midpoint criterion \eqref{tensor:eq:midcond} with the compact
family of blocked points on $B\cup\{p\}$. In the notation of
Section~\ref{tensor:gm:middle}, its premise gives
$L^2\preceq_b U^2Z^{2k}$ by Lemma~\ref{tensor:sq:order}. As in
Lemma~\ref{tensor:mp:geodesic} we remove $p$, this time separately
on each block. On a block of length $l$ the target at $p$ is
one-dimensional, so the map there is an integral covector.
Formula~\eqref{tensor:eq:midreplace} with $r=kl$ realizes the contraction
of $Z^{2kl}$ by this covector from $P^{kl}$ using only zeros,
ones and covector entries. Tensor these maps with the identities
on $U^{2l}$ and compose with the old maps on the block. The list
remains finite and integral. Seeds, scalar, term count and both
errors are unchanged. Hence
\[
                        L^2\preceq_b U^2P^k
\]
on $B$. Applying the old log values gives \eqref{tensor:eq:midcond}.
Insert the midpoints of all current pairs in successive finite
rounds and complete as in Lemma~\ref{tensor:gm:extension}. The curvature
inequality is Lemma~\ref{tensor:gm:curvature}.
\end{proof}

\begin{lemma}\label{tensor:ac:min}
There is a homogeneous blocked spectral functional $H$ on the
Euclidean plane such that any blocked spectral functional $\Psi$
on that plane with $\Psi\le H$ equals $H$.
\end{lemma}
\begin{proof}
The modular plane of Theorem~\ref{tensor:mp:flat} is blocked by
Lemma~\ref{tensor:sq:pre}. We use its values in natural units as
specified at the end of Appendix~\ref{app:modular}. For any blocked
plane $\Phi$ and any $t>0$ put
\[
                    \Phi_t(T;x)=t^{-1}\Phi(T;tx)
\]
for a nonzero tensor $T$ at a list $x$ of sites. This again
gives a blocked plane with the Euclidean metric. Convexity
along simultaneous segments and the zero value at coincidence
give $0\le\Phi_s(T;x)\le\Phi_t(T;x)$ for $0<s<t$.
Thus $\Phi_0=\lim_{t\downarrow0}\Phi_t$ exists pointwise,
is homogeneous by rescaling $t$, and satisfies $\Phi_0\le\Phi$.

All these limits preserve the spectral rules. Indeed the widths
on finite sets are fixed by Lemma~\ref{tensor:gm:width}, and the rules
at fixed widths, including the blocked inequalities, are closed.
The values on each placement are bounded by moving all legs to
the origin in \eqref{tensor:sp:travel}. Thus homogeneous blocked planes
form a nonempty compact space for pointwise convergence. For
each decreasing chain the closed sets of lower bounds of its
individual members have the finite intersection property. The
maximal principle gives a pointwise minimal homogeneous member
$H$. If $\Psi\le H$ is any blocked plane, then
$\Psi_0\le\Psi\le H$. Minimality gives $\Psi_0=H$, proving the
claim. In particular a dominated limit on the plane need not first
be shown homogeneous. This is important when passing to the local
limits of a square.
\end{proof}

\subsection{One integral congruence}\label{tensor:sq:prepare}

Write $H=\cH$ for the minimal homogeneous evaluation of
Lemma~\ref{tensor:ac:min}. Norms in this appendix are Euclidean unless
specified otherwise. Powers of tensors are tensor powers.

\begin{lemma}[Height bound for a single modulus]\label{tensor:sq:unlabelled}
Fix a nonzero placed integer tensor $X$. Along any sequence of
positive integers $m\to\infty$, let $Z_m$ be integral tensors of
the format of $X^m$, and $M_m$ positive integers. If
\[
 X^m\equiv Z_m\pmod {M_m}\quad\text{entrywise},\qquad
 d_m=mH(X)-H(Z_m)\longrightarrow+\infty ,
\]
then
\[
 \limsup_m\frac{\log M_m}{m}\le\log\|X\|_{\rm E}.
\]
We allow $Z_m=0$, with $H(0)=-\infty$.
\end{lemma}

We first produce the fixed data used throughout the proof.
Suppose along a subsequence
$\log M_m\ge m(\log\|X\|_{\rm E}+\varepsilon)$ for some
$\varepsilon>0$. The norm of $X^m$ is $\|X\|_{\rm E}^m$, so
$Z_m\ne0$. At a single site all nonzero values vanish, hence
we may assume at least two distinct sites.
Choose a rational $0<\alpha<1$ so small that
\[
 (1-\alpha)(\log\|X\|_{\rm E}+\varepsilon)
              -\log\|X\|_{\rm E}>\varepsilon/2 .
\]
Let $S$ be the set of sites, $l$ the length of a spanning tree on
$S$, and $W_*=1+4l$. Fix one $m$ large enough that
$m\varepsilon/2>100$ and
$\alpha d_m-W(S)\log 2>200W_*$. Put
\[
 T=X^m,\qquad Z=Z_m,\qquad E=T-Z,\qquad M_*=M_m .
\]
Both summands are nonzero. We have $E\equiv0\pmod{M_*}$ and
$H(E)\le H(T)+W(S)\log2$ by \eqref{tensor:eq:fold}. We obtain
\begin{equation}\label{tensor:sq:tile}
 \begin{aligned}
 (1-\alpha)\log M_*-\log\|T\|_{\rm E} &>100,\\
 (1-t)H(E)+tH(Z)&<H(T)-100W_*
                   &&(\alpha\le t\le1).
 \end{aligned}
\end{equation}
Translate one site to the origin and approximate the others by
rational points, preserving these strict inequalities. This is
possible by \eqref{tensor:eq:move} for the three fixed tensors and
continuity of the tree length. Dilate by a common denominator
at least one to arrange $S\subset\Z^2$. The spectral gap scales
linearly, and $W_*$ grows by at most the dilation factor.
We call the resulting placed tensor $T$ a tile. The first
inequality of \eqref{tensor:sq:tile} controls the real norm after
division by the modulus. The second controls words with at least
a fraction $\alpha$ of factors $Z$.

\subsection{Two estimates on a square}\label{tensor:sq:section}
We prove the rational case of \cite[Lemma A.7]{ACH}. A common
average over the length of a displacement will let us work at scale
$1/J$ without assuming any rate of convergence to a Euclidean square.

Take the minimal blocked plane $H$ of Lemma~\ref{tensor:ac:min}. It is
translation invariant by Lemma~\ref{tensor:lem:motion} and has widths $W$
by Lemma~\ref{tensor:gm:width}. Any blocked plane on the same Euclidean
metric with values everywhere at most $H$ agrees with $H$.
Fix a nonzero tensor $T$ on a finite set $S\subset\Z^2$ containing
the origin $O$ and a finite list of nonzero alternatives $L$ in the
same format, here $E$ and $Z$. Let $W_*=1+4l$ for the length $l$ of a spanning
tree on $S$. Use the unit square $K=[0,1]^2$ with two lists of parties.
Retain the dyadic mesh $B$ of step $2^{-b}$. The hidden parties are
the grid $K\cap J^{-1}\Z^2$, distinct from the retained parties even
at the same coordinates. Construct $G_J$ as follows.
\begin{itemize}
\item For each grid origin $x$ with $x+S/J\subset K$, put a copy of
$T$ on those hidden parties. There are $J^2+O_S(J)$ such tiles.
\item On each horizontal and vertical grid line list the hidden parties
in order, adjoining the nearest retained party to each end. Partition
the path into consecutive pieces of $\asymp\sqrt J$ edges, sharing
endpoints. Put a diagonal of size $q_0$ on each piece. Denote the
product of these diagonals by $D_J$.
\end{itemize}
There are $O(J^{3/2})$ pieces and only $O(J)$ meet $B$. Thus for
fixed integer $q_0\ge2$ and $A=\log q_0$ the log Euclidean norm of $D_J$ is $o(J^2)$
and the sum of the log dimensions on $B$ is $O(J)$.
Scale ordinary log spectral points on $B$ to width $W(B)$.
An extension must preserve all values on $B$ at this scale.
Thus if a full log functional has positive boundary width $w'$,
multiply its values by $W(B)/w'$ before restricting. Sites of zero
mutual distance may be identified by \eqref{tensor:sp:travel}.

\begin{lemma}[Square estimates]\label{tensor:sq:estimate}
One can fix $A$, $B$ and a neighborhood $\mathcal U$ of $H|_B$
in the ordinary spectrum at this scale so that, with $N=2A+H(T)>2$,
the following hold for all sufficiently large $J$.
\begin{enumerate}
\item Every blocked extension $p$ of a member of $\mathcal U$
satisfies $p(G_J)\ge (N-1)J$.
\item Every member of $\mathcal U$ has an ordinary extension $p$
with $p(D_J)\le(2A+1)J$, width at most $W_*/J$ on each tile, and
\[
             Jp(L;x+S/J)\le H(L)+e_x
\]
for all alternatives, where $e_x\ge0$ have average at most one
over the tile origins.
\end{enumerate}
\end{lemma}
\begin{proof}
We work in the complete geodesic extensions, using joint convexity,
\eqref{tensor:gm:cn} and \eqref{tensor:sp:travel}. Use Lemma~\ref{tensor:gm:extension} in the ordinary case and
Lemma~\ref{tensor:sq:extend} in the blocked case. For a finite set of
labels assigned to points of such an extension, pull back the
values by grouping labels with the same image. This gives
compatible values even if some grid points coincide with retained
points. All limits below allow the target spaces and their log
evaluations $p$ to vary.

\smallhead{Averaging a placement}
For a finitely supported random point $Y$, let $b$ minimize
$V(z)=\mathbb E d(z,Y)^2$. The midpoint case of \eqref{tensor:gm:cn}
makes every minimizing sequence Cauchy. By completeness $b$ exists,
and applying the same inequality at a fraction tending to zero
from $b$ toward $z$ gives
\[
                    V(z)\ge V(b)+d(z,b)^2 .
\]
A continuous jointly convex function at the marginal minimizers of
a finite joint law is bounded by its mean. Indeed, take independent
samples of that law and, in each coordinate, move the current average
toward sample $n$ by fraction $1/n$, starting at sample one.
In one coordinate, if $a_n$ is the expected squared distance of this
average to $b$, conditioning on the previous average gives
\[
 a_n\le (1-1/n)^2 a_{n-1}+V(b)/n^2
       \le V(b)/n .
\]
This follows from \eqref{tensor:gm:cn} and the preceding variance bound.
The averages converge in probability to the marginal minimizers,
and convexity bounds their function value by the sample mean, which
converges in probability to its expectation by the variance formula.
This proves the assertion. In particular distance between two such
averages is bounded by expected distance under any coupling.

\smallhead{Smoothing}
As $b\to\infty$ choose neighborhoods $\mathcal U_b$ enforcing distance
errors $\le 2^{-b}$ on the whole mesh and value convergence on every
fixed dyadic configuration. Use successively longer finite parts of
the countable list of rational tensors on dyadic sites. Write $a(x)$
for a nearest retained party in the reference square. Thus
$d(a(x),a(y))=|x-y|+O(2^{-b})$ uniformly.
Suppose $f$ is a finite-valued step map on $K$ with
$\int_K d(f,a)=o(1)$. Smooth it to $g(x)$ by averaging $f(x+z)$
as above with a smooth radial nonincreasing probability density
of fixed small support radius, at centers whose support stays in $K$.

Then $d(g(x),a(x))=o(1)$ uniformly. Indeed replacing $f$ by $a$
costs $o(1)$ by coupling identical translates. For the anchor law
the squared distance objective at $a(x)$ is $\mathbb E|z|^2+O(2^{-b})$.
At any point the objective is at least
$\tfrac14\mathbb E d(a(x+z),a(x-z))^2=\mathbb E|z|^2+O(2^{-b})$
by symmetry and the triangle inequality. Apply the variance bound.
Moreover $g$ has Lipschitz constant $1+o(1)$. Couple the common mass
of the densities at $x,x+h$ identically and reflect the excess across
the perpendicular bisector. All displacements are nonnegative
multiples of $h$, so their mean length is $|h|$. The excess densities
are $O(|h|)$ by smoothness. Thus the additive distance error and
the two errors $d(f,a)$ cost only $o(1)|h|$ in this coupling.
By \eqref{tensor:sp:travel} and dyadic approximation the log values at
images under $g$ of fixed configurations converge to $H$.

\smallhead{Short displacements}
More generally suppose $g$ is defined on a fixed open square, is
$(1+o(1))$-Lipschitz and has the preceding convergence on fixed
configurations as $J\to\infty$. The convergence is uniform on compact
sets for each tensor by \eqref{tensor:sp:travel}. For $x$ uniform on a closed
interior subsquare and any fixed nonzero rational tensor $U$ at
rational vectors $w_i$, we claim
\begin{equation}\label{tensor:sq:micro}
 \mathbb E_x\big(Jp(U;(g(x+w_i/J))_i)-H(U;(w_i)_i)\big)_+=o(1).
\end{equation}
Pair distances multiplied by $J$ converge in mean to $|w_i-w_j|$.
For blocked targets \eqref{tensor:sq:micro} also holds with absolute value.

To see this, set $h=1/J$ and average also over $r$ uniform in
$[\delta,2\delta]$, with $\delta>0$ small enough for all shifts.
For one vector $w$ put
\[
 F(x,r)=d(g(x),g(x+rw)),\qquad
 D=\frac{F(x,r)-F(x+hw,r-h)}{h}.
\]
Let $B'$ be the integration box for $(x,r)$ and put
$v=(hw,-h)$, $E(x,r)=F(x,r)-r|w|$. Then
\[
 \left|\mathbb E D-|w|\right|
 \le\frac{|B'\mathbin{\triangle}(B'+v)|}{h|B'|}
      \sup_{B'\cup(B'+v)}|E|=o(1).
\]
Indeed the symmetric difference has volume $O(h)$, while the
supremum tends to zero with no rate required. Averaging the length
$r$ as well as the center $x$ is what permits this cancellation.
Consequently
\[
 \mathbb E D=|w|+o(1),\qquad
 D\le h^{-1}d(g(x),g(x+hw))\le(1+o(1))|w|.
\]
Both bounded quantities converge to $|w|$ in mean. Translating the
starting box by $hw_i$ gives the pair assertion for $w=w_j-w_i$.

Let $y$ be the point at fraction $t=h/r$ from $g(x)$ to $g(x+rw)$.
Applying \eqref{tensor:gm:cn} and substituting $F(x+hw,r-h)=F-hD$ gives
\[
 h^{-2}d(g(x+hw),y)^2
 \le (1-t)(1+o(1))|w|^2-2FD/r+tD^2+F^2/r^2 .
\]
The right side tends to zero in mean. Use the same $r$ for all $w_i$.
Moving to these interpolated positions costs $o(1)$ in mean at
scale $J$. Joint convexity from coincidence bounds their scaled value
by $p(U;(g(x+rw_i))_i)/r$, tending uniformly to $H(U;(w_i)_i)$
by translation invariance and homogeneity. This proves \eqref{tensor:sq:micro}.

In the blocked case, a persistent deficit would occur on a set of
area bounded below, since the scaled values are bounded for fixed
tests by \eqref{tensor:sp:travel}. Along a subsequence choose points in this
set where the upper and distance estimates hold with errors tending
to zero on growing finite lists of all rational configurations and
rational tensors. More precisely, if the deficit is at least
$\eta>0$ on a set of probability at least $\kappa>0$, pass far
enough along the subsequence for the sum of the mean errors on
the first $j$ tests to be below $\kappa/(2j)$. The union of their
bad sets at threshold $1/j$ then has probability at most $\kappa/2$.
All the tests may thus be made at the \emph{same} center, and the
list can include the rational vector zero for the basepoint.
In the pointed limit at $g(x)$ with distances and values multiplied
by $J$, Lemma~\ref{tensor:sp:limit} yields a blocked rational plane dominated
by $H$ with strict inequality on the test in question. Completion
gives the same on the real plane, contradicting minimality.

\smallhead{Choosing the ordinary extension}
Fix $A$ and let $b,J$ tend to infinity. Smooth $f=a$ and precompose
$g$ with a contraction about the center of ratio $r<1$ close to one.
Choose the smoothing radius small enough for the composite to be
defined on a slightly enlarged square. After scaling the target by
$1/r$ the hypotheses of \eqref{tensor:sq:micro} hold. In the original scale
the upper limits are $rH(L)\le H(L)$. Place the hidden grid by this
composite after a common uniform shift in $[0,1/J]^2$. The expected
average of the maximum positive excess over the finite list tends to
zero by \eqref{tensor:sq:micro}, since the translated origin cells have disjoint
interiors and total area tending to one. Choose a shift with average
at most one. The width of each tile is at most
$r(1+o(1))l/J\le W_*/J$ by Lemma~\ref{tensor:sp:scale} and the tile tree.
The sum of piece widths along each line is at most the path
length, bounded by $1+O(1-r)+o(1)$ including the two jumps to the
anchors. Taking $r$ close enough to one at fixed $A$ proves the
second assertion. In detail the bound is
$2A(J+1)(1+O(1-r)+o(1))$. Choose $r$ before the mesh so that
the loss in its leading coefficient from $1-r$ is less than
$1/2$. For this fixed $A$ the assertion holds for all
$b\ge b_0(A)$, $J\ge J_0(A)$ and all members of $\mathcal U_b$.
Failure would give a sequence of counterexamples with both
$b$ and $J$ tending to infinity.

\smallhead{Forcing the blocked lower bound}
Suppose there were no fixed choice of $A,B,\mathcal U$ giving
both conclusions for all sufficiently large $J$. Take
$A=\log q_0\to\infty$ and for each $A$ choose one
$b\ge b_0(A)$ with $A2^{-b}\to0$. With this mesh and its
$\mathcal U_b$ now fixed, there must be blocked violations of
the first assertion for arbitrarily large $J$, since the second
holds for $J\ge J_0(A)$. Choose one such $J\ge J_0(A)$ with
$J\to\infty$ and $A/J\to0$. Along a line the sum of
piece diameters is at least the distance $1+O(2^{-b})$ between its
two anchors. Thus $p(D_J)\ge (2A-o(1))J$ by Lemma~\ref{tensor:sp:scale}.
The mean excess of those diameter sums over endpoint distances is
$O(1/A)+o(1)$, by the assumed upper bound on $p(G_J)$ and
nonnegativity of the tile values.

At a grid point the triangle excess through that point between
the two anchors is at most the line excess plus the diameter of
its piece. The latter has mean $O(J^{-1/2})$ over grid points, since
each piece meets $O(\sqrt J)$ points and the mean diameter sum
is bounded. Hence in both directions the point approaches its
endpoint segment in measure. Indeed for distances $a,b$ to the
endpoints at distance $c$ apart, \eqref{tensor:gm:cn} at fraction
$a/(a+b)$ bounds squared distance to the segment by
$((a+b)^2-c^2)/4$. Every point of that segment is uniformly
$o(1)$ from the anchor at the same fraction of the reference line,
by \eqref{tensor:gm:cn} and the mesh distance estimates. The two reference
lines intersect at the given grid coordinate, so proximity to both
segments and the mesh distance estimates imply proximity to its own
anchor in measure. The distance is bounded by a constant plus the
horizontal line excess, giving convergence in mean as well.

Use the hidden point at the lower left of each grid cell for $f$.
Then $\int_K d(f,a)=o(1)$. Smooth with a fixed radius small enough
to apply \eqref{tensor:sq:micro} on a closed interior square $Q$ satisfying
$(1-|Q|)H(T)<1/2$. By the blocked assertion and joint convexity,
\[
 |Q|H(T)+o(1)
 =J\int_Q p(T;(g(x+w/J))_{w\in S})\dd x
 \le J^{-1}\sum_{\text{tiles }y}p(T;y+S/J).
\]
Indeed use the same smoothing shift for all legs. The integral offsets
in grid units make the unsmoothed value constant on each origin cell
and each cell receives integrated weight at most $J^{-2}$.
Adding the bound for $D_J$ yields
\[
 J^{-1}p(G_J)\ge 2A+|Q|H(T)-o(1)>N-1
\]
eventually, contradicting the chosen violations.
\end{proof}

\smallhead{Choosing the boundary tensors}
We give the rational construction of \cite[Section A5]{ACH}.
Fix the data in Lemma~\ref{tensor:sq:estimate}, with $N>2$, and write
$h_J=(1+o(1))J^2$ for the number of tiles in $G_J$. We call the product $D_J$
of the shared labels the scaffold. Let $K_B$ be
the compact space of ordinary spectral functionals on $B$ at scale
$w=W(B)>0$. Its reference point is $p_0=H|_B$.

For an integer $m_0\ge1$ and a nonzero tensor $C$ on $B$, set
\[
 R=G_J^{m_0}C^J,\qquad a=m_0h_J.
\]
A \emph{chunk} of length $\ell\ge1$ is a
summand of $R^\ell$ obtained as follows. Keep the scaffold and
boundary factors. For each of the $a$ tile positions $u$ in $R$,
replace $T^\ell$ by the indicated coefficient, with a separate
choice of $i_u$ at each position,
\[
 [z^{i_u}](E+z Z)^{\otimes\ell},\qquad 0\le i_u\le\ell .
\]
The weight of this chunk is $\sum_u(i_u-\alpha\ell)$.
A \emph{closure} is any rational restriction of the chunk leaving
only the legs on $B$. Thus each hidden party is contracted by
its own covector, which may couple all the registers at that
party within the chunk. The retained parties may apply arbitrary
rational local maps. We retain the length and weight as part of
the data of a closure.

\begin{lemma}[Boundary comparison]\label{tensor:sq:boundary}
There are nonzero integral tensors $C,D,Y$ on $B$ and an integer
$m_0\ge1$ such that, for every sufficiently large $J$,
\[
 H(Y)<H(D),\qquad D^J\preceq_b R .
\]
Let $Q$ be a nonzero product of closures of total length $L>0$ and nonnegative total weight. Then
\[
                   p(Q)<JL\,p(Y)\qquad(p\in K_B).
\]
\end{lemma}
\begin{proof}
First we bound the cost of the closures uniformly in $C,m_0$.
For $p\in\mathcal U$ use the ordinary extension in
Lemma~\ref{tensor:sq:estimate}. At a given tile, each word contributing
to the coefficient of degree $i$ has the same value, by permuting
copies locally. Folding a direct sum of $\binom{\ell}{i}$ such words
onto their sum adds at most
$(W_*/J)\ell\log2$ to this value. This uses the width on the tile
alone. In the bound for the words themselves, each origin $x$
occurs $m_0L$ times, so the mean of the errors $e_x$ is at most one.
The overall proportion of $Z$ is at least $\alpha$.
Thus \eqref{tensor:sq:tile} and the scaffold bound give
\[
 \frac{p(Q)-JL\,p(C)}{m_0JL}
 \le 2A+1+\frac{h_J}{J^2}
       \bigl(H(T)-100W_*+1+W_*\log 2\bigr)
 \le N-10
\]
for large $J$, since $W_*\ge1$.

On all of $K_B$ the left hand side is bounded above by a constant
$M>N$ independent of $J,C,m_0$. Indeed, apply the covectors at the
hidden points first. They leave $C^{JL}$ untouched. All tile legs
are hidden, and the scaffold has only $O(J)$ incidences with $B$
per copy of $G_J$. Hence the remaining tensor apart from $C^{JL}$
has product of leg dimensions at most $\exp(O(m_0JL))$. This
bounds its rank, and its log value is at most $w$ times the log
rank. The maps at $B$ can only decrease the value.

\smallhead{A finite test for the boundary}
Choose nonzero tensors $X_1,\ldots,X_k$ on $B$ and $\delta>0$
so that
\[
  \sum_i|p(X_i)-p_0(X_i)|<\delta\quad\Longrightarrow\quad
  p\in\mathcal U.
\]
This is possible by the definition of the pointwise topology.
Write $\Delta=\Delta_B(2)$ and $c=w\log2$. For a large integer $r$
take $b_i$ nearest to $r p_0(X_i)/c$ and put
\[
 U=\prod_i (X_i^r\oplus_B\Delta^{b_i})^2,\qquad
 V=\prod_i \bigl(\Delta^2 X_i^r\Delta^{b_i}\bigr),\qquad
 f(p)=\frac{p(U)-p(V)}r .
\]
Indeed $rf$ is the sum of the centered differences
\[
  2p(X_i^r\oplus_B\Delta^{b_i})-2c-rp(X_i)-b_i c .
\]
Each is nonnegative by the centered eñe product
\eqref{tensor:eq:mtest}. By \eqref{tensor:eq:mabs} at width $w$ each differs
from $|rp(X_i)-b_i c|$ by at most $2c$. Rounding adds at most
$c/2$ per index, whence
\[
 \left|f(p)-\sum_i|p(X_i)-p_0(X_i)|\right|
       \le \frac{5kc}{2r}.
\]
Thus $f(p_0)=O(1/r)$ and $f\ge\delta/2$ off $\mathcal U$ for large $r$.

Choose an integer $l_0$ with $l_0\delta/2>\max(N,M-N+6)$, then take
$r$ sufficiently large. Choose nonnegative integers $a_0,a_1,a_2$
so that $c(a_1-a_0)/r$ and $c(a_2-a_0)/r$ approximate $N-2$
and $N-5$, respectively, to within $c/r$. Take
\[
 m_0=r,\qquad C=(UV)^{l_0}\Delta^{a_0},\qquad
 D=V^{2l_0}\Delta^{a_1},\qquad Y=U^{2l_0}\Delta^{a_2}.
\]
Clear scalar denominators, which preserves all geometric values.
Then
\[
 d=\frac{p(D)-p(C)}r=N-2-l_0 f(p)+O(1/r),\qquad
 y=\frac{p(Y)-p(C)}r=N-5+l_0 f(p)+O(1/r).
\]
At $p_0$ we have $y<d$, so $H(Y)<H(D)$. Everywhere $d<N-1$
and $y>N-10$. Outside $\mathcal U$ we have $d<0$ and $y>M$.
The two bounds on $y$ give the assertion about closures.

Finally, at a full blocked spectral functional of positive width
on $B$, rescale to width $w$ there and denote its restriction by
$p$. If $p\in\mathcal U$, Lemma~\ref{tensor:sq:estimate} gives
$m_0p(G_J)\ge m_0J(N-1)>m_0Jd$, using the same letter for the
full functional. Outside $\mathcal U$ the factor $C^J$ suffices. At
zero boundary width the target has log value zero. Thus
Lemma~\ref{tensor:sq:order} gives $D^J\preceq_b R$.
\end{proof}

\begin{lemma}[Simulation on bounded blocks]\label{tensor:sq:simulate}
Fix such a $J$ and a finite list of closures
with output formats $D^{J\ell}$ for their respective lengths $\ell$.
For $\epsilon>0$, any product from the list of total length $L$
and nonnegative total weight is a sum of at most
$C_\epsilon e^{\epsilon L}$ terms obtained from $Y^{JL}$.
Each term uses integral restrictions from a finite list on bounded
blocks of whole chunks, possibly nonconsecutive, and a rational
scalar of absolute value at most $e^{O(L)}$ with denominator
dividing $b^{O(L)}$ for some fixed positive integer $b$.
\end{lemma}
\begin{proof}
Multiply all weights by a common denominator, possible since
$\alpha$ is rational. Add an auxiliary symbol of weight $-1$ and
let $k$ bound all absolute weights, including its own. Complete any
admissible multiset to weight zero by auxiliary symbols. Split it
into minimal nonempty zero-sum submultisets. Each has size at most
$2k+1$. Indeed, order its elements by starting anywhere and always
taking a weight of sign opposite to the current nonzero partial sum.
Such a weight remains because the final sum must be zero. All partial
sums lie in $[-k,k]$, and those before the last, including the initial
zero, are distinct by minimality. Removing auxiliary symbols from
each part now gives finitely many generators for the admissible
multiplicities.

For each generator $g$ of length $L_g$ let $Q_g$ be its product.
A zero product can be omitted from consideration since the entire
output would vanish. By Lemmas~\ref{tensor:sq:boundary} and~\ref{tensor:sp:strict},
$Q_g^t$ is a rational restriction of $c_g$ direct copies of
$Y^{JL_gt}$ for every $t\ge1$, with $c_g$ independent of $t$.
Choose $t_g$ so that $\log c_g\le\epsilon t_gL_g$. Form batches
of $t_g$ occurrences of $g$ and one possible smaller remainder.
Splitting each direct sum into its copies expands a batch into at
most $c_g$ terms. The full batches contribute at most $e^{\epsilon L}$
choices, the remainders at most $\prod_g c_g$. Undoing permutations
returns every chunk to its assigned positions. Only finitely many
batch and remainder maps occur up to this relabeling. Clearing their
denominators yields integral maps and one of finitely many rational
multipliers per block, proving the scalar bounds.
\end{proof}

\subsection{Divisibility and dyadic rounding}\label{tensor:sq:trace}

\smallhead{Two parts of one binomial expansion}
Expand $T=E+Z$ at all $an$ tile positions of $R^n$. Write
\[
 R^n=F_n+C_n,\qquad
 C_n=\sum_{\# Z\ge\alpha an}\text{expanded term},\qquad
 k_n=\lfloor(1-\alpha)an\rfloor .
\]
For any partition of the $n$ copies into chunks, $C_n$ is the
sum of all products of chunks with nonnegative total weight.
This follows by adding the exponents of $z$ in the coefficients
defining a chunk. In $F_n$ every word has at least $k_n$ factors
$E$. The scaffold and the boundary tensor $C$ are integral.
Consequently
\begin{equation}\label{tensor:sq:divpart}
        F_n\equiv0\pmod{M_*^{k_n}}\quad\text{entrywise}.
\end{equation}
The real norm of the entire tensor after division satisfies
\begin{equation}\label{tensor:sq:realpart}
 \begin{aligned}
 \log\|M_*^{-k_n}R^n\|_{\rm E}
 &=an\log\|T\|_{\rm E}-k_n\log M_*
    +m_0 n\log\|D_J\|_{\rm E}+Jn\log\|C\|_{\rm E}\\
 &\le -100an+\log M_*+O(m_0J^{3/2}n+Jn)
 \le -20J^2n .
 \end{aligned}
\end{equation}
Indeed, use \eqref{tensor:sq:tile}, the number of scaffold pieces and
$a=m_0h_J$ with $h_J\sim J^2$. The last bound holds for every
$n\ge1$ once $J$ is large, since $M_*,m_0,C$ are already fixed.

\begin{lemma}[Dyadic rounding]\label{tensor:sq:lift}
Let $A_1,\ldots,A_b$ be integral matrices, $b\ge1$, and let $l$ be
a nonnegative integer with $2^l\lambda\in\Z$. For
$M=\lambda\bigotimes_{i=1}^b A_i$ there is a random integral map $U$
that is a sum of at most
\[
               N=1+l(b+1)\binom{l+b}{b}
\]
tensor products of integral matrices of the same formats, with integer
multipliers of magnitude at most $1+|\lambda|$. The entries of each
local matrix factor are bounded in absolute value by
$3+\max_i\|A_i\|_{\max}$. For every fixed real
input $F$ and output coordinate $y$,
\[
       \big(\mathbb E |((M-U)F)_y|^2\big)^{1/2}
                         \le N3^b\|F\|_{\rm E}.
\]
\end{lemma}
\begin{proof}
Round each entry $x$ to an adjacent multiple $R_j(x)$ of $2^j$
with mean $x$, keeping exact multiples. Use independent choices
across entries and matrix occurrences. Then $R_0(x)=x$ and
$D_j=2^{-j}(R_j-R_{j+1})$ has centered integral entries bounded
by three. Keep the integer part of $\lambda$ truncated toward zero.
For each remaining signed binary digit distribute its denominator
through the matrices in order. With residual exponent $t>0$ use
\[
          2^{-t}A=2^{-t}R_t(A)+\sum_{j=0}^{t-1}2^{-(t-j)}D_j(A).
\]
In the first branch, $2^{-t}R_t(A)$ is integral with entries of
magnitude at most $\|A\|_{\max}+1$. Stop and keep this product in
$U$, leaving later matrices unchanged. In each other branch continue with exponent
$t-j$. A branch reaching the end without stopping has coefficient
of magnitude at most one times a product of centered matrices.
For each digit and stopping position, including no stop, the list
of indices has sum at most $l$ and at most $\binom{l+b}{b}$ choices.
In a fixed row of an unstopped branch, distinct input columns differ
in at least one matrix entry. Independence and centering cancel their
cross term in the second moment. For a fixed unstopped branch with indices $j_i$ this gives
\[
 \mathbb E\left|\sum_x F_x
       \prod_{i=1}^b D_{j_i}(A_i)_{y_i x_i}\right|^2
 \le 3^{2b}\sum_x |F_x|^2 .
\]
Here $x=(x_i)$ and $y=(y_i)$ are the product column and row
indices. Use the same $R_j$ in both adjacent differences at a
given occurrence, so the scalar identity telescopes exactly.
Summing the bounds by the triangle inequality in $L^2$ requires
no independence between different branches.
\end{proof}

\begin{proof}[Conclusion of the proof of Lemma~\ref{tensor:sq:unlabelled}]
We prove $D\preceq_b Y$, contradicting Lemma~\ref{tensor:sq:boundary}.
Fix a rate $0<\epsilon<1$, accuracy $c$ and seed bound $s$.
By the batching argument preceding Lemma~\ref{tensor:sq:order}, it suffices to compare
$D^J$ with $Y^J$ at rate $\epsilon J/3$, accuracy $(c+1)J$ and
seed bound $s$ for one large $J$. Put $\tau=\epsilon/100$,
$h=(c+4)J$, increasing $c$ to an integer if necessary. Fix $J$ large enough for the preceding estimates,
$100h\le J^2$ and $\#\{\text{entries of }D^J\}\le e^{J^2/100}$.

\smallhead{Moving the modulus to the comparison map}
Apply $D^J\preceq_b R$ at rate $\tau$ and accuracy $2h$ to the
given seeds, with main term $\mathcal M R^n$. Set
\[
 s_n=2^{hn}M_*^{-k_n},\qquad V_n=s_nR^n,\qquad
 \mathcal M'=s_n^{-1}\mathcal M .
\]
By \eqref{tensor:sq:divpart} and \eqref{tensor:sq:realpart},
\[
 V_n-s_nC_n\in2^{hn}\Z\quad\text{entrywise},\qquad
 \|V_n\|_{\rm E}\le e^{-10J^2 n}.
\]
The scalar $s_n^{-1}=2^{-hn}M_*^{k_n}$ is dyadic for every
integer modulus. Thus all scalar coefficients of $\mathcal M'$
remain dyadic, with magnitudes and denominators bounded by
$2^{C_J n}$ for a fixed integer $C_J$.
Here and below $J$ is fixed, as are the rate, accuracy and seed
bound of this test. The uniformity over the seeds in \eqref{tensor:sq:test}
is used at this point.

\smallhead{Rounding the maps}
Take $d$ larger than the original block bound.
In each term collect whole blocks until their total length reaches
at least $d$. Repeat and merge any final short remainder into the
preceding chunk. All chunk lengths then lie in $[d,3d]$.
With $s_J$ parties there are at most $s_J n/d$ matrices after
grouping by chunk and party. Choose $d$ so large that for all
large $n$, $l=C_J n$ and $1\le b\le s_J n/d$,
\[
 N3^b\le e^{\tau n},\qquad (3d+1)^{an/d}\le e^{\tau n}.
\]
This follows from $\log\binom{l+b}{b}\le b\log(e(l+b)/b)$,
since $C_J$ was fixed before $d$.

Apply Lemma~\ref{tensor:sq:lift} to the products in $\mathcal M'$ and
sum the integral parts to obtain $\mathcal U$. In each term the
grouped matrices and their input and output formats come from
a finite list up to ordering of the positions, since $J,d$ are
fixed and a chunk uses at most $3d$ units. The rounded matrices
therefore also range over a finite list by integrality and the
entry bound. Keep the integer multipliers of the lemma outside
these matrices. There are at most
$e^{\tau n}$ original terms. Apply the $L^2$ triangle inequality
in each row and sum the squared bounds over rows. Some realization
then satisfies
\[
 \|(\mathcal M'-\mathcal U)V_n\|_{\rm E}
 \le e^{J^2n/200+2\tau n-10J^2n}\le 2^{-hn}.
\]
In the exact identity
\[
 \mathcal M R^n =
 \mathcal U(V_n-s_nC_n)+(\mathcal M'-\mathcal U)V_n
                           +s_n\mathcal U C_n
\]
the first two terms meet the high and low error requirements with
slack. Only the integral map acts on the divisibility in
\eqref{tensor:sq:divpart}. The norm estimate was applied to $V_n$ as
a whole. Neither of the partial sums $s_nF_n,s_nC_n$ needs a
small archimedean norm.

\smallhead{Simulation}
For each product in $\mathcal U$, collect the terms of $C_n$ by
the count of $Z$ at each tile position in each chunk. There are
at most $(3d+1)^{an/d}$ profiles. Each gives a product of closures
of nonnegative total weight. A rounded matrix at a hidden
party has one output coordinate, since the target $D^J$ has
only boundary legs. Thus the restrictions just obtained really
are closures, and their list is finite by the bounds above.
Apply Lemma~\ref{tensor:sq:simulate}
at rate $\tau$. The new blocks are unions of chunks and preserve
the seeds. The test, rounding, profiles and simulation give at
most $O(e^{4\tau n})$ terms from $Y^{Jn}$. Their scalar multipliers,
including $s_n$, have at most exponential magnitude. They may
now have odd denominators. Round only these final multipliers as
in \eqref{tensor:sq:test}, making the total entrywise error at most
$2^{-hn}$. The high error lies in $2^{hn}\Z$ entrywise, while
the total low error is at most $2^{-2hn}+2\cdot 2^{-hn}$ per
entry. These bounds suffice at accuracy $(c+1)J$ by the choice of
$h$. Since $4\tau<\epsilon J/3$,
the rate is sufficient.
\end{proof}

\subsection{A directional bound for binary codes}\label{tensor:sq:parity}

The parity construction of \cite[Lemma A.11]{ACH} needs a lower
bound on the value of the code left at the outer registers.
The determining coordinates may depend on the direction in the
plane. This dependence is essential, since integrating the same
linear functional over the entire circle gives zero.

Here is the part of the Gaussian cut formula of
\cite[Appendix A]{ATG} that we need. For a binary linear code
$C\le\F_2^J$ of dimension $k$, put
\[
 B_C=\sum_{c\in C}\bigotimes_{j\in J}e_{c_j}
\]
over $\Q$, with leg $j$ at $y_j$. An information set is a set of
$k$ coordinates on which projection is bijective onto $\F_2^k$.
For almost every unit vector $u$, choose an information set $I(u)$,
constant in each open sector cut out by finitely many lines through
the origin. Then
\begin{equation}\label{tensor:sq:information}
 \cH(B_C)\ \ge\ (\log 2)\int_{\mathbb S^1}
               \sum_{j\in I(u)}u\cdot y_j\dd\mu(u).
\end{equation}

For $k=0$ the tensor is a product of basis vectors, or the scalar
one if $J$ is empty, and both sides vanish. Assume $k>0$ and
include the two coordinate axes among the lines.
For one normal $a$ per line take the Minkowski sum $K$ of the
segments $[-a,a]$. Each sector exposes a single vertex $v$ of $K$
by choosing the maximizing endpoints. Vertices of different sectors
are distinct since at least one endpoint choice is strictly worse
in the other sector. Write $V$ for the vertex set, $\Gamma_v$ for
its open sector of exposure and $I_v$ for the corresponding information
set. Dilate $K$ until $h_K(u)>\max_j|u\cdot y_j|$ on the unit circle.

For $t>0$ form the tensor with each $c_j$ repeated on $y_j+tV$.
Its value is at most
\[
                  \cH(B_C)+tkW(K)\log 2 .
\]
Indeed, convexity from Lemma~\ref{tensor:lem:motion} and homogeneity imply
subadditivity in the list of positions of a fixed tensor. Split the
list $y_j+tv$ into $y_j$ and $tv$. In the first placement local
duplication is reversible. In the second, a whole word of $C$ is
shared on $tV$.

For each $v$ send the bits $j\in I_v$ to $(t+1)v$. By
Lemma~\ref{tensor:lem:reveal}, using the original holding set $y_j+tV$
at each invocation and leaving all previous copies in place,
the extra cost for one such bit, divided by $\log 2$, is at most
\[
 \int_{\mathbb S^1}
 \big[t(u\cdot v-h_K(u))+u\cdot(v-y_j)\big]_+\dd\mu(u)
 \ \longrightarrow\
 \int_{\Gamma_v}(h_K(u)-u\cdot y_j)\dd\mu(u).
\]
Indeed the integrand is bounded by $|v-y_j|$ and tends to zero
off the closed sector. Each receiving vertex now decodes the
whole word. Forgetting the other registers gives a diagonal of
value $(t+1)kW(K)\log 2$. Subtract $tkW(K)\log 2$ and let $t$
increase without bound. The $k$ support terms on each sector
cancel the remaining width, giving \eqref{tensor:sq:information}.

This is the directional estimate used in
Lemma~\ref{lem:parity}. To summarize, Lemma~\ref{tensor:ac:min} chooses the
evaluation, Lemma~\ref{tensor:sq:unlabelled} gives its arithmetic bound and
\eqref{tensor:sq:information} controls shared labels. None uses the
relative height inequality. Those three results are the inputs
to Appendix~\ref{app:angle}.

\clearpage
\secmark{A common quotient for several primes}{One quotient for all primes}\label{app:common}

Consider several rational approximations to the same integral
tensor, each good at its own prime. We can combine the divisibilities
in a single quotient lattice. The real metric on that quotient then
measures the cost of the \emph{whole} span of the approximations.
This gives a finite form of the prime sum in
Theorem~\ref{th:labelleddegree} and a second proof of its inequality.

\subsection{Integral lifting and the joint gap}

Fix the placement $\Sigma$ and its width $w=W(\Sigma)$, keeping
them fixed also for tensor powers. Let $A$ be the free entry
lattice of a tensor format, with its Euclidean
metric, and take $0\ne X\in A$. For a finite nonempty set $\cP$ of
primes, let $Y_p\in A_\Q$ and $k_p\in\Z_{\ge0}$ satisfy
\begin{equation}\label{eq:commondata}
 \norm{X-Y_p}_p\le p^{-k_p},\qquad
 L=\sum_{p\in\cP}\Q Y_p,\qquad M=\prod_{p\in\cP}p^{k_p}.
\end{equation}
The norm at $p$ is the maximum entry norm. For a finite family $B$
of nonzero vectors put
\[
 h(B)=
 \begin{cases}
 w\log\displaystyle\sum_{Y\in B}\exp(\cH(Y)/w),&w>0,\\
 \max_{Y\in B}\cH(Y),&w=0.
 \end{cases}
 \qquad h(\varnothing)=-\infty .
\]
We use the evaluation of Lemma~\ref{tensor:ac:min}. The first assertion
of the next lemma is purely integral.

\begin{lemma}[Lifting in a common quotient]\label{lem:commonlift}
There is a single $Z\in A\cap L$ such that $X-Z\in MA$.
For any rational basis $B$ of $L$, one has
$\cH(Y)\le h(B)$ for every $Y\in L$. In particular, if
$h(B)\le\cH(X)-\Delta$ with $\Delta>0$, then $X$ has nonzero
image in $Q=A/(A\cap L)$ and its content in $Q$ is divisible by $M$.
\end{lemma}
\begin{proof}
The sublattice $A\cap L$ is saturated, so $Q$ is free.
Each $Y_p$ is $p$-integral since $X$ is integral and $k_p\ge0$.
Its image in $Q\otimes\Z_p$ vanishes since it vanishes after
inverting $p$. Hence the image $\bar X$ lies in
$p^{k_p}(Q\otimes\Z_p)$ at every indicated prime. In any integral
basis of $Q$ this says $\bar X\in MQ$. Choose $U\in A$ lifting
$\bar X/M$ and set $Z=X-MU$. For the spectral bound expand any
$Y\in L$ in the basis $B$, omit zero coefficients, and use rational
scalar invariance and folding. The positive gap excludes $X$ from $L$.
\end{proof}

A basis can be selected among the nonzero approximations. If its
size is $r>0$ the loss in folding is at most $w\log r$ above their
largest value. This depends on the dimension of their span, even
when many distinct primes use the same directions.

\begin{corollary}[Finite-prime height bound]\label{cor:finiteprimes}
Let $U\ne0$ be a fixed integral tensor. Suppose that for arbitrarily
large common powers $l$ and every $p\in\cP$ there are rational tensors
$Y_{p,l}$ in the format of $U^l$ with
\[
 \cH(Y_{p,l})\le l(\cH(U)-\eta),\qquad
 \log\norm{U^l-Y_{p,l}}_p\le-l\beta_p
\]
for fixed $\eta,\beta_p>0$. Then $\sum_{p\in\cP}\beta_p\le\log\norm U$.
\end{corollary}
\begin{proof}
Apply Lemma~\ref{lem:commonlift} to $X=U^l$ with
$k_p=\lceil l\beta_p/\log p\rceil$. For the integral lift $Z_l$
the gap is at least $l\eta-w\log|\cP|$, which tends to infinity.
Apply Lemma~\ref{tensor:sq:unlabelled} with the resulting modulus $M_l$.
Since $\log M_l\ge l\sum_p\beta_p$, the result follows.
\end{proof}

This recovers \cite[Lemma B.5]{FS} from one varying integer modulus.
The proof has used neither parity checks nor the labelled height theorem.

\subsection{The angle and the finite places}

\begin{theorem}[Several primes with an angular term]\label{th:jointangle}
In \eqref{eq:commondata} let $X=X_0D$, with $X_0$ integral and
$D$ a product of independent binary diagonals on nonempty subsets
of the placement, possibly the empty product. Suppose
$h(B)\le\cH(X)-\Delta$ for some basis $B$ of $L$ and $\Delta>0$.
Let $\alpha$ be the angle of $X$ to $L_\R$, taken equal to $\pi/2$
if $L=0$. Define $\rho$ by $w\HB(\rho)=\rho\Delta$ with $0<\rho<1$
when $w>0$, and take $\rho=0$ at width zero. Then
\begin{align}
 (1-\rho)\sum_{p\in\cP}k_p\log p+
        \tfrac12\mathcal I_\rho(\cos^2\alpha)
    &\le \log\norm{X_0},\label{eq:jointangle}\\
 \sum_{p\in\cP} k_p\log p-\log\sin\alpha
    &\le \log\norm{X_0}+R_\rho(\log\norm{X_0}).
        \label{eq:jointdistance}
\end{align}
Here $\mathcal I_\rho$ and $R_\rho$ are the functions in
Theorem~\ref{th:relheight}.
\end{theorem}
\begin{proof}
The gap on $L$ follows from Lemma~\ref{lem:commonlift}.
Write $g$ for the content of $\bar X$. Then $M\mid g$.
Use \eqref{eq:relstrong} with $\log M\le\log g$.
Substituting \eqref{eq:relline} in \eqref{eq:relweak} gives
\[
 \log g-\log\sin\alpha
       \le \log\norm{X_0}+R_\rho(\log\norm{X_0}).
\]
The term $\log\norm D$ has cancelled. This gives
\eqref{eq:jointdistance}.
\end{proof}

\begin{example}[Two different primes]\label{ex:joint}
Put two sites at distance one. For a nonzero matrix the evaluation
is the logarithm of its rational rank, by reduction to a diagonal.
For distinct primes $p,q$ take
\[
 X=\diag(p,q,pq),\qquad
 Y_p=\diag(0,q,0),\qquad Y_q=\diag(p,0,0).
\]
Each local exponent can be taken equal to one. The quotient
content is $pq$, while the gap on the two-dimensional span is
$\log3-\log2$. In the quotient the only surviving entry is $pq$,
so $\sin\alpha=pq/\sqrt{p^2+q^2+p^2q^2}$.
Delete the third row and column from each matrix. Each
approximation still has smaller rank than $X$, but now their span
contains $X$. Individual strict gaps do not imply a joint gap.
\end{example}

\begin{corollary}[Labelled congruences and near equality]\label{cor:free}
Let $T=T_0D$ with the same label convention. If $T^n\equiv Z_n\bmod M_n$
entrywise, $Z_n$ integral, $M_n\ge1$ and
$\cH(Z_n)\le n\cH(T)-\Delta_n$ with $\Delta_n>0$, then
\begin{equation}\label{eq:freefinite}
              (1-\rho_n)\log M_n\le n\log\norm{T_0},
\end{equation}
where $\rho_n$ is the threshold above at gap $\Delta_n$.
For $\Delta_n\to\infty$ at fixed width,
\[
                 \limsup_n n^{-1}\log M_n\le\log\norm{T_0}.
\]
More generally, for several approximations to $T^n$ satisfying the
joint gap of Theorem~\ref{th:jointangle}, let $M_n$ denote the product
in \eqref{eq:commondata} and $\alpha_n$ the angle to their span. Then
\begin{equation}\label{eq:angularlimit}
 \limsup_n\frac{\log M_n-\log\sin\alpha_n}{n}\le\log\norm{T_0}
 \qquad(\Delta_n\longrightarrow\infty).
\end{equation}
Consequently, along any subsequence at fixed width for which
$\Delta_n\to\infty$ and $n^{-1}\log M_n\to\log\norm{T_0}$,
we have $\sin\alpha_n=\exp(-o(n))$.
\end{corollary}
\begin{proof}
For $M_n>1$ use $Y_p=Z_n$ at every prime divisor with exponent
$v_p(M_n)$, so the common space is $\Q Z_n$ (zero if $Z_n=0$).
Apply \eqref{eq:jointangle} with the independent copies of $D$
and discard its nonnegative angular cost. For $M_n=1$ the first
bound is immediate. As $\Delta_n\to\infty$ we have $\rho_n\to0$
and $R_{\rho_n}(n\log\norm{T_0})=o(n)$. Now use
\eqref{eq:jointdistance} on the full span. The last assertion uses
$-\log\sin\alpha_n\ge0$.
\end{proof}

\subsection{A test using only the first ghost of each list}

Suppose that, for each $p\in\cP$, we have a rational decomposition
$\mathcal D_p=(Y_{p,i})_i$ of the same $X=X_0D$ into nonzero terms.
Choose prices $\lambda_p>0$ independently. Write
\[
 a_{p,i}=\cH(Y_{p,i})+\lambda_p\log\norm{Y_{p,i}}_p,\qquad
 c_p=s_w((a_{p,i})_i).
\]
When $w>0$ this is $w\log\chi_1(K_p(\mathcal D_p))$ for
\[
 K_p(\mathcal D_p)=\prod_i(1-\exp(a_{p,i}/w)z).
\]
At width zero all occurrences of $s_w$ mean a maximum.

\begin{proposition}[A finite test for simultaneous approximation]\label{prop:ghostspan}
For chosen integers $k_p\ge0$, suppose
\begin{equation}\label{eq:ghostspan}
 s_w\big((c_p+\lambda_p k_p\log p)_{p\in\cP}\big)
                              \le\cH(X)-\Delta,\qquad \Delta>0 .
\end{equation}
Then both conclusions of Theorem~\ref{th:jointangle} hold with the
angle to the span of
\[
           Y_p=\sum_{\log\norm{Y_{p,i}}_p>-k_p\log p}Y_{p,i}.
\]
\end{proposition}
\begin{proof}
The omitted terms sum to a vector of $p$-adic norm at most $p^{-k_p}$.
Each retained term has value at most $a_{p,i}+\lambda_pk_p\log p$.
Folding, using only the selected terms of the positive first ghost
when $w>0$, gives $\cH(Y_p)\le c_p+\lambda_p k_p\log p$. The same
holds for an empty selection. A basis extracted from the $Y_p$ can
only decrease the outer sum in \eqref{eq:ghostspan}. Apply the theorem.
\end{proof}

\smallhead{A direct proof of the prime bound}
Let $h_0=\cH(T)$ and $b_p(T)=\sup_{\lambda>0}
(h_0-P_{p,\lambda}(T))/\lambda$. For each of finitely many primes
with $b_p(T)>0$, choose $0<\beta_p<b_p(T)$ and $\lambda_p>0$ such that
\[
        P_{p,\lambda_p}(T)+\lambda_p\beta_p<h_0 .
\]
For $X=T^n$ take lists of cost
$c_p=nP_{p,\lambda_p}(T)+o(n)$, possible by \eqref{eq:cost}.
Take $k_p=\lceil n\beta_p/\log p\rceil$. As the set of primes is
fixed, the strict inequalities imply \eqref{eq:ghostspan} with
$\Delta=n\eta$ for a common $\eta>0$ and all large $n$. Indeed the
rounding cost is bounded and the outer folding costs at most
$w\log|\cP|$ above the maximum. Proposition~\ref{prop:ghostspan}
and \eqref{eq:jointangle} give
\[
       (1-\rho_n)\sum_{p\in\cP}\beta_p\le\log\norm{T_0}.
\]
Let $n$ grow, take suprema over the rates on each finite set, and
then over the finite sets. This proves $\sum_p b_p(T)\le\log\norm{T_0}$
without the flag-limit formula. The latter identifies the same sum
with the limit of integral degrees, as in Theorem~\ref{th:labelleddegree}.

\clearpage
\phantomsection
\addcontentsline{toc}{section}{\protect\numberline{}References}

\end{document}